\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{5e24a154a15b57c8038f98255b29b6210e711aeedbea5f2318c11d4e7b4c7042}
\newcommand{\revB}{3ccb02f034c75ec8813f5607b53689d78d6eeed5eb3ce02244f657c913c092f7}
\newcommand{\revC}{8a211104c8d9238d36bbbb8831eb04839c556256353eceb6983d8b5375ecb1ad}
\newcommand{\revD}{d4caea8013236e137fe7b7e06b7f2dfca92ea66f43943fe0477343e171c8368c}

\DeclareFontEncoding{OT2}{}{}
\newcommand{\Sha}{\mathord{\text{\fontencoding{OT2}\fontfamily{wncyr}\fontseries{m}\fontshape{n}\selectfont Sh}}}

\newcommand{\N}{\mathbf N}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\Qt}{\mathbf Q_2}
\newcommand{\Zt}{\mathbf Z_2}
\newcommand{\Ninf}{\mathbf N_\infty}
\newcommand{\cX}{\mathcal X}
\newcommand{\cA}{\mathcal A}
\newcommand{\cO}{\mathcal O}
\newcommand{\one}{\mathbf 1}
\newcommand{\Mean}[1]{M_{#1}}
\newcommand{\Prob}[1]{P_{#1}}
\newcommand{\Van}[1]{Z_{#1}}
\newcommand{\Zone}{Z^1}
\newcommand{\Bone}{B^1}
\newcommand{\Hone}{H^1}
\newcommand{\cyc}{\chi_{\mathrm{cyc}}}
\newcommand{\wgl}{w_{\mathrm{gl}}}
\newcommand{\rkan}{r_{\mathrm{an}}}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\hil}[3]{(#1,#2)_{#3}}
\newcommand{\Uloc}{U^{\mathrm{loc}}}
\newcommand{\pfp}[2]{\langle #1,#2\rangle_{\mathrm{pre}}}
\newcommand{\aorig}{a^{\circ}}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fq}{\mathfrak q}
\newcommand{\fP}{\mathfrak P}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\fd}{\mathfrak d}
\newcommand{\fD}{\mathfrak D}
\newcommand{\Nm}{\mathrm N}
\newcommand{\Sinf}{S_\infty}
\newcommand{\finprod}{\prod\nolimits^{\mathrm f}}
\newcommand{\finsum}{\sum\nolimits^{\mathrm f}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Gen}{Gen}

\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Cl}{Cl}

\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\red}{red}
\DeclareMathOperator{\disc}{disc}

\numberwithin{equation}{section}
\newcounter{eqanchor}
\AddToHook{env/equation/begin}{\stepcounter{eqanchor}}

\newcommand{\mainletter}[1]{\addtocounter{theorem}{-1}\renewcommand{\thetheorem}{#1}\renewcommand{\theHtheorem}{main.#1}}
\newcommand{\mainletterprime}[1]{\addtocounter{theorem}{-1}\renewcommand{\thetheorem}{#1$'$}\renewcommand{\theHtheorem}{main.#1prime}}

\title{Generating Selmer classes and the ranks of quadratic twists over number fields\\[0.4em]
  \large Discriminant ordering, prescribed local classes and Goldfeld's conjecture}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Generating Selmer classes and ranks of quadratic twists}

\hypersetup{
  pdftitle={Generating Selmer classes and the ranks of quadratic twists over number fields: discriminant ordering, prescribed local classes and Goldfeld's conjecture},
  pdfauthor={Yifeng Li},
  pdfsubject={Let F be a number field. We prove a weighted density-zero theorem for quadratic twists of continuous semisimple 2-adic representations with stable local conditions, unramified and without Frobenius eigenvalues 1 or -1 outside a fixed finite set, and a nonzero symmetric cyclotomic pairing satisfying an integral isotropy condition. The exceptional twists are those admitting a rational Selmer class killed by no nonzero equivariant idempotent. We order twists by the absolute norm of the relative discriminant. For the abelian realizations specified in the paper, the theorem gives vanishing of every positive moment of the excess of the point rank over the endomorphism division algebra. For commutative endomorphism algebras we obtain bounds on individual dyadic Selmer components. Equality of the dimensions of exchanged components gives corresponding bounds on the full Selmer dimension, including, under the elliptic endomorphism condition, density-one vanishing of the Selmer dimension for elliptic curves with complex multiplication over the base field. Under the stated arithmetic comparison, parity and central-order hypotheses, the Mordell-Weil and analytic ranks of elliptic twists in every nonempty family prescribed by local square classes at the infinite places and at finitely many primes, including the dyadic primes and the bad primes of a model, have limiting distribution supported on 0 and 1. We determine the weights and all positive moments. A free sign at a real place at which the local root number is constant gives equal weights, recovering the conclusion of Goldfeld's original mean-rank conjecture over Q. The results are formalized in Lean 4.},
  pdfkeywords={elliptic curves, quadratic twists, Goldfeld's conjecture, Mordell-Weil rank, analytic rank, root numbers, Selmer groups, abelian varieties, number fields, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $F$ be a number field. We prove a weighted density-zero theorem for quadratic twists of
continuous semisimple $2$-adic representations with stable local conditions, unramified and without Frobenius
eigenvalues $\pm1$ outside a fixed finite set, and a nonzero symmetric cyclotomic pairing
satisfying an integral isotropy condition. The exceptional twists are those admitting a rational
Selmer class killed by no nonzero equivariant idempotent. We order twists by the absolute norm of
the relative discriminant.

For the abelian realizations specified in the paper, the theorem gives vanishing of every
positive moment of the excess of the point rank over the endomorphism division algebra. For
commutative endomorphism algebras we obtain bounds on individual dyadic Selmer components.
Equality of the dimensions of exchanged components gives corresponding bounds on the full Selmer
dimension, including, under the elliptic endomorphism condition, density-one vanishing of the
Selmer dimension for elliptic curves with complex multiplication over the base field.

Under the stated arithmetic comparison, parity and central-order hypotheses, the Mordell--Weil
and analytic ranks of elliptic twists in every nonempty family prescribed by local square classes
at the infinite places and at finitely many primes, including the dyadic primes and the bad primes
of a model, have limiting distribution supported on $0$ and $1$. We determine the weights and all
positive moments. A free sign at a real place at which the local root number is constant gives
equal weights, recovering the conclusion of Goldfeld's original mean-rank conjecture over $\Q$.
The results are formalized in Lean~4.
\end{abstract}

\keywords{elliptic curves, quadratic twists, Goldfeld's conjecture, Mordell--Weil rank, analytic
rank, root numbers, Selmer groups, abelian varieties, number fields, formal verification}

\section{Introduction}\label{sec:intro}


Let $E$ be an elliptic curve over $\Q$ and, for a quadratic field discriminant $D$, let $m_\chi$
be the order at $s=1$ of the $L$-function of the twist of $E$ by the character of $\Q(\sqrt D)$.
Goldfeld conjectured that $\sum_{\lvert D\rvert\le X}m_\chi\sim\frac12\sum_{\lvert D\rvert\le
X}1$, the discriminants running over both signs \cite[p.~113, Conjecture~(B)]{Goldfeld1979}.
Over a number field $F$, ordering by the largest norm of a ramified prime, Klagsbrun, Mazur and Rubin show that a
proportion $(1-\delta)/2$ of twists, $\delta$ an explicit product of local factors, have
$2$-Selmer groups of odd dimension \cite[Theorem~A, p.~2]{KlagsbrunMazurRubin2022},
and conjecture that the mean rank tends to $(1-(-1)^{\dim_{\F_2}E(F)[2]}\delta)/2$
\cite[Conjecture~7.12, p.~23]{KlagsbrunMazurRubin2022}, and Balsam determines the
proportion of even analytic rank for modular elliptic curves without supercuspidal local factors
\cite[Theorem, p.~2]{Balsam2014}. Burungale and Tian conjecture, for a self-contragredient
cuspidal representation of $\GL_2$ over $F$, that the twists with compatible prescribed local
characters at a finite set and prescribed sign $\epsilon$, the local characters and the sign being
those of one quadratic twist, have central order $(1-\epsilon)/2$ with density one, without
specifying a height \cite[Conjecture~2.8, p.~5]{BurungaleTian2021}.

We count each class $a\in\cX_F=F^\times/F^{\times2}$ once, the trivial class included, by the
absolute norm $N(a)=\Nm\fd_{K_a/F}$ of the relative discriminant of $K_a=F(\sqrt a)$ over $F$;
by \cref{prop:discriminant-order} it equals the number $D(a)=\prod_\fp\Nm\fp^{e_\fp(a)}$ of
\cref{def:local-classes}, and $a\mapsto K_a$ is a bijection from the nontrivial classes
onto the quadratic extensions of $F$ in a fixed algebraic closure.
The notation is that of \cref{sec:defs}: $\Mean{U}$ and $\Prob{U}$ are the mean and frequency
over $U(X)=\{a\in U:D(a)\le X\}$, $\Van{U}(f)$ says that $\Mean{U}(f^h)\to0$ for every integer
$h>0$, a superscript $N$ means $N$ in place of $D$, and $\Gen(a)$ says that $a$ is generating.

\begingroup\mainletter{G}
\begin{theorem}\label{thm:generating}
Let $F$ be a number field, $L$ an algebraic closure of $F$, $G=\Gal(L/F)$, $n\in\N$,
$\rho\colon G\to\End_{\Qt}(\Qt^n)$ a representation, $S$ a finite set of primes, $C$ a family of
local conditions for $\rho$ and $\beta$ a bilinear form on $\Qt^n$. Suppose that
$(g,x)\mapsto\rho(g)x$ is continuous on $G\times\Qt^n$, that $S$ contains every prime above $2$,
that $\rho$ is semisimple, unramified outside $S$ and has no Frobenius signs outside $S$, that
$C$ is stable, and that $\beta$ is nonzero, symmetric, cyclotomic and isotropic for $(\rho,S,C)$
(\cref{def:isotropic}). Then $B_a=B_a(\rho,S,C)$ is finite-dimensional for every
$a\in\cX_F$, and for every $h\in\N$,
\[
\Mean{\cX_F}\bigl(\one_{\Gen(a)}\,(1+\dim_{\Qt}B_a)^h\bigr)\to0.
\]
\end{theorem}
\endgroup

For $n=0$ no nonzero $\beta$ exists, so \cref{thm:generating} is empty there.
The statement \texttt{R0540} of \cref{thm:generating} has only the displayed hypotheses; neither a
Birch--Swinnerton-Dyer formula nor finiteness of $\Sha$ enters it.

Theorems~A, A$'$ and~E concern abelian realizations $A$ (\cref{def:realization}), with $2$-adic
representation $\rho_A$ on $V_A$, polarization form $e_A$, endomorphism division algebra $D_A$
and point spaces $P_{A,a}$ over $D_A$ mapping to the Selmer spaces $B_a$; $r_A(a)=\dim_{D_A}P_{A,a}$, $s_A(a)=\dim_{\Qt}B_a$, and
$d_A=1$ if $D_A$ is a totally real field and $d_A=0$ otherwise. Write
$\Lambda_A=\spn_{\Qt}\iota_A(D_A)$. For a $\Qt$-linear $p\colon V_A\to V_A$ let
$B_a(p)\subseteq B_a$ be the span of the classes having a cocycle representative $z$ with
$p\circ z=z$, and put $s_A(p,a)=\dim_{\Qt}B_a(p)$, $\delta_A(p)=\dim_{\Qt}(p\Lambda_A)$ and
$x_A(p,a)=\pos{s_A(p,a)-\delta_A(p)}$. A \emph{commutant idempotent} of $A$ is a $\Qt$-linear
$p$ with $p^2=p$ and $p\rho_A(\sigma)=\rho_A(\sigma)p$ for every $\sigma$.
A commutant idempotent $p$ of $A$ is \emph{primitive} if $p\ne0$ and $fp\in\{0,p\}$ for every
commutant idempotent $f$ of $A$. For $\Qt$-linear $p,q\colon V_A\to V_A$ write $p^*=q$ if
$e_A(px,y)=e_A(x,qy)$ for all $x,y\in V_A$; then $p$ is \emph{self-adjoint} if $p^*=p$. For $A$
with $D_A$ commutative, a primitive commutant idempotent $p$ of $A$ and a $\Qt$-linear
$q\colon V_A\to V_A$ with $p^*=q$ consider the equality
\begin{equation}\tag{C}\label{eq:conjugate}
s_A(p,a)=s_A(q,a)\qquad\text{for every }a\in\cX_F;
\end{equation}
the conjugate Selmer hypotheses of \cref{def:abelian-hypotheses} require it for all such $A$,
$p$ and $q$.

For a polarized abelian variety over a number field with complex multiplication by a CM field
of degree twice its dimension and Rosati involution acting as complex conjugation, Bell shows for
every prime $\lambda\mid\ell$ of that field that the $\lambda$- and
$\bar\lambda$-components of the rational dual of the divisible part of $\Sha[\ell^\infty]$
have equal $\Q_\ell$-dimension \cite[Lemmas~10 and~11, pp.~4--5]{Bell2022}, and he remarks that
the complex multiplication assumption can be weakened to a field in the endomorphism algebra on
which the Rosati involution induces a nontrivial automorphism, with its fixed field in place of
the totally real subfield, the $\ell^\infty$-Selmer rank of the variety still being even
\cite[Remark~12, p.~5]{Bell2022}; he proves the determinant identity of his Lemma~10 on the
rational dual of the $\ell^\infty$-Selmer group of the variety and invokes the argument of
Lemma~11 there \cite[Remark~13, p.~5]{Bell2022}. \eqref{eq:conjugate} is an equality of this
kind for the spaces $B_a(p)$ and $B_a(q)$ of all quadratic twists.

\begingroup\mainletter{A}
\begin{theorem}\label{thm:minimal-rank}
Let $\cA$ be a realization class satisfying the semisimple abelian hypotheses of
\cref{def:abelian-hypotheses}. Let $F$ be a number field, $L$ an algebraic closure of $F$,
$k\in\N$, $A_1,\dots,A_k\in\cA(F,L)$ and $U\subseteq\cX_F$ a set of positive lower density; an
index $i$ stands for the subscript $A_i$. Then
\[
\Van{U}\Bigl(\sum_{i}\pos{r_i-d_i}\Bigr),\qquad
\Prob{U}\bigl(r_i(a)\le d_i\text{ for all }i\bigr)\to1.
\]
If moreover every $D_i$ is a totally real field, or every $D_i$ is commutative and $\cA$
satisfies the conjugate Selmer hypotheses, then for all commutant idempotents
$p_1,\dots,p_k$ of $A_1,\dots,A_k$
\[
\begin{gathered}
\Van{U}\Bigl(\sum_{i}\pos{s_i-d_i\dim_\Q D_i}\Bigr),\qquad
\Van{U}\Bigl(a\mapsto\sum_{i}\pos{s_i(p_i,a)-d_i\delta_i(p_i)}\Bigr),\\
\Prob{U}\bigl(s_i(f,a)\le d_i\delta_i(f)\text{ for all }i\text{ and all commutant idempotents }f
\text{ of }A_i\bigr)\to1.
\end{gathered}
\]
\end{theorem}
\endgroup

\begingroup\mainletterprime{A}
\begin{theorem}\label{thm:commutative-components}
Let $\cA$ be a realization class satisfying the semisimple abelian hypotheses of
\cref{def:abelian-hypotheses}. Let $F$ be a number field, $L$ an algebraic closure of $F$,
$A\in\cA(F,L)$ such that $D_A$ is commutative, $p$ a primitive commutant idempotent of $A$ and
$U\subseteq\cX_F$ a set of positive lower density. Then:
\begin{enumerate}[label=(\roman*)]
\item if $p^*=p$, then $\Van{U}(x_A(p,\cdot))$;
\item if $p^*=p$ and $p\,\iota_A(u)$ is not self-adjoint for some $u\in D_A$, then
$\Van{U}(s_A(p,\cdot))$;
\item for every $\Qt$-linear $q\colon V_A\to V_A$ with $p^*=q$ and $q\ne p$,
$\Van{U}\bigl(a\mapsto\min(s_A(p,a),s_A(q,a))\bigr)$.
\end{enumerate}
\end{theorem}
\endgroup

Martin proves a quantitative bound for the exceptional dyadic Selmer dimensions of twists of
newforms over $\Q$ \cite[Proposition~2.1, p.~15]{Martin2026}, using a finite tree of stable
lattice classes \cite[\S3]{Martin2026}, a binary-cube lifting test \cite[\S16]{Martin2026},
recovery of a missing corner \cite[Lemma~20.1]{Martin2026}, two rounds of differencing
\cite[\S24]{Martin2026} and a recurrence for liftable labels \cite[Proposition~27.2]{Martin2026}.
We use this architecture. The additional steps here include reduction modulo the full
equivariant automorphism group for semisimple representations, extraction of generating classes,
transport of integral isotropy, the relative cup construction and its endpoint calculation, and
uniform arithmetic estimates for the varying number-field composita.

\needspace{20\baselineskip}
\begingroup\mainletter{E}
\begin{theorem}\label{thm:elliptic}
Let $\cA$ be a realization class, $F$ a number field, $L$ an algebraic closure of $F$, $E$ an
elliptic curve over $F$, $U\subseteq\cX_F$ a set of positive lower density and
$r(a)=\rank E^a$. If $\cA$ satisfies the realization hypotheses of
\cref{def:abelian-hypotheses}, then (a) and (b) hold.
\begin{enumerate}[label=(\alph*)]
\item If $E$ has complex multiplication over $F$, then $\Van{U}(r)$, and if moreover $E$ has
complex multiplication with field at two, then $\Van{U}(s_A)$ for every $A\in\cA(F,L)$ that
realizes $E$.
\item If $\cA$ satisfies the semisimple realization hypotheses, then $\Van{U}(\pos{r-1})$, and if
moreover $E$ has no complex multiplication over $F$, then $\Van{U}(\pos{s_A-1})$ for every
$A\in\cA(F,L)$ that realizes $E$.
\item If $\cA$ satisfies the conjugate Selmer hypotheses and the elliptic endomorphism condition
(ii) of the realization hypotheses of \cref{def:abelian-hypotheses}, and $E$ has complex
multiplication over $F$, then $\Van{U}(s_A)$ and $\Prob{U}(s_A(a)=0)\to1$ for every
$A\in\cA(F,L)$ that realizes $E$.
\end{enumerate}
\end{theorem}
\endgroup

The curve $y^2=x^3-x$ over $\Q(i)$ has complex multiplication by
$\Z[i]$ over $\Q(i)$ with field at two; so, when $(\cA,w)$ satisfies the external theorems, in
every $U$ of positive lower density every positive integral moment of the rank of its twists, and
of $s_A$ for every realization $A$ of the curve, tends to $0$, and rank $0$ has density one.

For a finite set $S$ of primes, $\Xi_S$ is the product of the local square-class groups at $S$
and at all infinite places; for $\Omega\subseteq\Xi_S$ let $U_{S,\Omega}$ be the set of $a$ whose
localization $\mathrm{loc}_S(a)$ lies in $\Omega$. With $\hil{\xi_v}{-1}{v}\in\F_2$ equal to $0$
exactly when $-1$ is a norm from $F_v(\sqrt{\xi_v})$ (\cref{def:root-numbers}), the sign of a
tuple is
\[
\sigma_{w,E,S}(\xi)=\prod_{v\in S\cup\Sinf}\bigl(w_v(E,\xi_v)\,(-1)^{\hil{\xi_v}{-1}{v}}\bigr),
\]
and
\[
\rho_-=\frac{\sum_{\xi\in\Omega,\ \sigma_{w,E,S}(\xi)=-1}m_S(\xi)}{\sum_{\xi\in\Omega}m_S(\xi)},
\qquad m_S(\xi)=\prod_{\fp\in S}\Nm\fp^{-e_\fp(\xi_\fp)}.
\]
For $x\in\Ninf$ let $\bar x=x$ if $x$ is finite and $\bar x=0$ otherwise.
The proof of the following theorem, with $r$ and $W$ as there, uses the external theorems in
four ways. The bound
$r(a)\le1$ outside a set of density zero needs only the semisimple realization hypotheses,
through \cref{thm:elliptic}(b). The parity $2r(a)=1-W(a)$ off that set uses finiteness of
$\Sha$ and point parity, which give $(-1)^{r(a)}=W(a)$. The root product and the root number at
good places make $W(a)$ the sign of $\mathrm{loc}_S(a)$, which gives the limit $\rho_-$ in (ii).
The equality $r(a)=\rkan(E^a)$ uses the central-order condition alone. \Cref{cor:algebraic-law} states the algebraic part of the law with
$(-1)^{r(a)}=W(a)$ as a hypothesis and without the central-order condition.

\begingroup\mainletter{B}
\begin{theorem}\label{thm:goldfeld}
Let $\cA$ be a realization class and $w$ root number data such that $(\cA,w)$ satisfies the
external theorems of \cref{def:abelian-hypotheses}, among them central order (the
Birch--Swinnerton-Dyer rank formula), finiteness of $\Sha$ after finite base change and point parity. Let $F$ be a number field,
$E$ an elliptic curve over $F$, $S$ a finite set of primes covering $E$ and $\Omega\subseteq\Xi_S$
nonempty. Put $U=U_{S,\Omega}$, $r(a)=\rank E^a$ and $W(a)=\wgl(F,E^a)$. Then:
\begin{enumerate}[label=(\roman*)]
\item $\Prob{U}^N\bigl(r(a)=\rkan(E^a)\text{ in }\Ninf\text{ and }2r(a)=1-W(a)\bigr)\to1$;
\item $\Prob{U}^N(W=-1)\to\rho_-$, and for every integer $h>0$, $\Mean{U}^N(r^h)\to\rho_-$ and
$\Mean{U}^N\bigl(\overline{\rkan(E^a)}^{\,h}\bigr)\to\rho_-$;
\item $\Prob{U}^N(r=0)\to1-\rho_-$, $\Prob{U}^N(r=1)\to\rho_-$ and $\Prob{U}^N(r\ge2)\to0$;
\item if $v$ is a real place of $F$ such that $\Omega$ contains, with every $\xi$, the tuple
obtained from $\xi$ by multiplying $\xi_v$ by the class of $-1$, and $w_v(E,\eta)$ does not depend
on $\eta\in\cX_{F_v}$ (for instance $w_v(E,\eta)=-1$ for all $\eta$), then
$\rho_-=1/2$.
\end{enumerate}
\end{theorem}
\endgroup

\begin{corollary}\label{cor:goldfeld-rational}
Let $(\cA,w)$ satisfy the external theorems of \cref{def:abelian-hypotheses}, let $E$ be an
elliptic curve over $\Q$, and suppose that $w_v(E,\eta)$ does not depend on $\eta\in\cX_{\Q_v}$ at the
real place $v$ of $\Q$. Then $\rkan(E^a)=\rank E^a$ for every $a\in\cX_\Q$, and, with
$\Delta_{K_a}=\lvert\disc\Q(\sqrt a)\rvert$ and $U'=\cX_\Q\setminus\{1\}$,
\[
\frac{\sum_{a\in U',\ \Delta_{K_a}\le X}\overline{\rkan(E^a)}}
{\tfrac12\,\#\{a\in U':\Delta_{K_a}\le X\}}\longrightarrow1,\qquad
\Prob{U'}^{\Delta}(\rank E^a=0)\to\tfrac12,\qquad\Prob{U'}^{\Delta}(\rank E^a=1)\to\tfrac12,
\]
where $\Prob{U'}^{\Delta}$ is the frequency in the order by $\Delta_{K_a}$.
\end{corollary}

\Cref{cor:goldfeld-rational} gives under its hypotheses the conclusion of
Goldfeld's Conjecture~(B) in his ordering, for the Hasse--Weil function of the twist.
Over $\Q$, Martin proves for every newform of weight $2k$ and trivial character, for $k\ge2$
under a period comparison, that among the twists by fundamental discriminants
$0<\lvert D\rvert\le X$ the orders $0$ and $1$ each have frequency tending to $1/2$
\cite[Theorem~1.1, p.~1]{Martin2026}, that among the squarefree fundamental discriminants with
prescribed $\chi_D(p)=\pm1$ at finitely many primes each of the orders $0$ and $1$ occurs
$c_SX+O(X/\log\log X)$ times with an explicit $c_S>0$ \cite[Corollary~1.4, p.~6]{Martin2026}, and that every real moment
$t>0$ of the order tends to $1/2$ with a rate \cite[Theorem~1.6, p.~7]{Martin2026}; a class fixing
the sign of $D$ and its square classes at finitely many primes, including those dividing twice the
level, fixes the root number \cite[p.~2 and \S1.4, pp.~5--6]{Martin2026}.

\begin{corollary}\label{cor:goldfeld-integers}
Let $A,B$ be integers with $4A^3+27B^2\ne0$ such that no prime $p$ has $p^4\mid A$ and
$p^6\mid B$, and for an integer $d\ne0$ let $r_d$ be the rank (\cref{def:curves}) over $\Q$
of $y^2=x^3+d^2Ax+d^3B$. Let $H\to\infty$ through $\N$.
\begin{enumerate}[label=(\roman*)]
\item Under the hypotheses of \cref{cor:goldfeld-rational} for the curve $y^2=x^3+Ax+B$, for
$j\in\{0,1\}$,
\[
\frac{\#\{d:0<\lvert d\rvert\le H,\ r_d=j\}}{2H}\to\frac12,\qquad
\frac{\#\{d:0<\lvert d\rvert\le H,\ d\text{ squarefree},\ r_d=j\}}
{\#\{d:0<\lvert d\rvert\le H,\ d\text{ squarefree}\}}\to\frac12.
\]
\item If a realization class $\cA$ satisfies the semisimple realization hypotheses of
\cref{def:abelian-hypotheses}, then for every integer $j\ge2$, $\#\{d:0<\lvert d\rvert\le H,\ r_d=j\}/(2H)\to0$.
\end{enumerate}
\end{corollary}

These are the conclusions of the three Goldfeld statements of Google DeepMind's
formal-conjectures \cite{GoogleDeepMindConjectures2026}, under the hypotheses indicated here.
The project \texttt{papers/P0075/lean} states them with its own copies of the definitions of
that library. For an elliptic curve $E$ over $\Q$ and its twists $E^{(d)}$ by signed squarefree
$d$, ordered by $\lvert d\rvert$, OpenAI proves that analytic ranks $0$ and $1$ each have density $1/2$ and that the analytic and Mordell--Weil ranks
agree on a set of density one \cite[Theorem~1.2]{OpenAIDensity2026}, that the mean analytic
rank tends to $1/2$, and that for every fixed real $t$ the mean of $\exp(t\rank E^{(d)})$ tends
to $(1+e^t)/2$ \cite[Theorem~1.1 and Corollary~1.3]{OpenAIMean2026}.

\subsection{Earlier results}\label{sec:intro-earlier}

For an elliptic curve over $\Q$ and its twists by integers $d$ ordered by $\lvert d\rvert$, Smith
proves that the $2^\infty$-Selmer coranks $0$ and $1$ each have density $1/2$ among nonzero $d$
\cite[Theorem~1.1, p.~2]{Smith2025}, Burungale and Tian state that among signed squarefree $d$
analytic rank zero has density $1/2$ \cite[Corollary~1.1, p.~2]{BurungaleTian2026}, and Cowland
Kellock and Dokchitser state that among squarefree $d$ the root number is $+1$ for half of the $d$
\cite[Theorem~2.13(ii), p.~7]{CowlandKellockDokchitser2023}. From inputs
that include the extended Riemann hypothesis and the exact Birch--Swinnerton-Dyer formula at low
corank, Gray states for elliptic curves over $\Q$ of conductor at most $X^C$ density one of the
$2^\infty$-Selmer corank allowed by parity in compatible profiles prescribing the sign and unit
square classes at the primes of an integer $H$ divisible by those of $2N$
\cite[Theorems~1.1 and~1.2, p.~1, and \S1.1, p.~2]{Gray2026}.

Over number fields, Smith bounds the $g$-th moments of normalized first-layer Selmer sizes of
twists of height at most $H$ for $(\#N[\omega])^{200g}\le\log\log H$ \cite[Theorem~2.6,
p.~7]{Smith2023} and determines, for twistable modules with local twists in the non-self-dual
case \cite[Definitions~2.7, 2.9 and~2.10, Remark~2.8 and Case~2.12, pp.~7--8]{Smith2023} or the
alternating case, the joint law of all higher Selmer ranks over the favoured twists with
prescribed local twists \cite[Theorem~2.14, p.~10]{Smith2023}, with applications to quadratic
twists of abelian varieties of dimension $g>1$, among them the case of full orthogonal image
under the preceding assumptions \cite[\S3.2 and Example~3.6, p.~13]{Smith2023}. For an abelian
variety $A/F$ and a prime $\ell$, Smith bounds $\sum_K\exp(m\rank A(K))$ over the cyclic
degree-$\ell$ extensions $K/F$ of absolute discriminant at most $H$ by $\exp(Cm^2)$ times their
number, for $m<c\log\log\log H$ with $c,C>0$ depending on $A$ and $\ell$
\cite[Theorem~1.1, p.~2]{Smith2023}; for $\ell=2$ the increment $\rank A(K)-\rank A(F)$ is the
rank of the quadratic twist of $A$ by the character of $K$
\cite[Example~3.9 and (3.4), p.~15]{Smith2023}. Koymans and Smith bound, for a nonconstant
polynomial $P$ over $F$ in $n$ variables, the sum of $\exp(\kappa\rank A^{P(\mathbf b)}(F))$ over
the $\mathbf b\in\Z^n$ with $\max_i\lvert b_i\rvert\le H$ and $P(\mathbf b)\ne0$, divided by
$(2H)^n$, by
$\exp\exp(C\kappa)$ for every $\kappa>0$ and all large $H$ \cite[Theorem~1.4]{KoymansSmith2026}.
Smith states that his argument gives $2^\infty$-Selmer corank below $2$ for almost all twists,
ordered by the least absolute norm of an integral representative, over number fields on which
$x^2+y^2=-1$ is insoluble and which contain no imaginary quadratic field, the problematic cases
being complex multiplication by an order of a quadratic subfield and automorphisms of $E[2]$
commuting with the connecting maps \cite[Remark~1.19, p.~8]{Smith2025}.

For a principally polarized abelian variety $A$ over $\Q$ with full rational $2$-torsion whose
endomorphism ring $\cO$ is an order in a number field in which $2$ is prime, under their
conditions that $\cO/2\cO$ is the ring of endomorphisms of $A[2]$ commuting with the operators
$\gamma(\sigma)P=\sigma Q-Q$, $2Q=P$, obtained from the $4$-torsion, and that $A[2]$ has no
proper nontrivial subgroup invariant under them
\cite[Assumption~1.1 and Condition~1.2, pp.~1--2]{BartelMorgan2026}, with nontrivial residual
Rosati involution and square classes prescribed at a finite set of places containing $2$,
$\infty$ and the bad places, Bartel and Morgan determine the limiting law of the
$\cO/2\cO$-dimension of the $2$-Selmer groups of the twists \cite[Theorem~1.3(2),
p.~2]{BartelMorgan2026}. For complex multiplication over the base by an imaginary quadratic
field $K$ in which $3$ is not inert, with the twists ordered by the product of the norms of the primes of
odd valuation, the average rank of the twists is at most $1$ and at least
half have rank $0$ \cite[Theorem~2.7, p.~5]{BhargavaKlagsbrunLemkeOliverShnidman2017}, and, for
complex multiplication by an order of $K$ over $K$ itself with $3$ not inert in $K$, at least
half of the classes of $K^\times/K^{\times2}$ give twists of $3^\infty$-Selmer corank $0$
\cite[Theorem~3.5, p.~7]{BurungaleTian2025} and, under the same condition that $3$ is not inert
in $K$, at least half give analytic rank $0$ \cite[Proposition~1.3, p.~2]{BurungaleTian2025}.
For abelian varieties with real multiplication by $\cO$ over a totally real field, with an
$\cO$-linear $3$-isogeny of invertible kernel ideal and a polarization of degree prime to $3$,
Shnidman shows that a positive proportion of twists, ordered by the product of the norms of the primes of
odd valuation, have rank $0$ \cite[Theorem~1.1, p.~2]{Shnidman2018}, and conjectures that half of
the twists of a simple quotient of $J_0(N)$ of dimension $g$ have rank $0$ and half rank $g$
\cite[Conjecture~1.2, p.~2]{Shnidman2018}. Shu studies prime-ideal Selmer groups of prime-order twists of CM abelian varieties
under hypotheses (CM), (H0)--(H3) and restrictions on the base field. His Corollary~1.5 gives an
iterated-limit average modulo torsion \cite[Corollary~1.5, p.~3]{Shu2025}. Under the additional
hypotheses of Theorem~1.8, including (CMS) and finiteness of the relevant primary parts of
$\Sha$, he determines the proportion of odd rank over the CM order
\cite[Theorem~1.8, p.~4]{Shu2025}.

\Cref{thm:generating} treats arbitrary semisimple representations and general stable local
conditions of the specified kind. Its lattice reduction, relative pairing and endpoint argument
yield a uniform treatment of the endomorphism and residual-action cases stated above: rank
bounds for every endomorphism division algebra over every number field
(\cref{thm:minimal-rank,thm:elliptic}), component bounds for commutative endomorphism algebras
(\cref{thm:commutative-components}), Selmer bounds under \eqref{eq:conjugate}
(\cref{thm:minimal-rank,thm:elliptic}) and rank laws in the order by the absolute norm of the
relative discriminant (\cref{thm:goldfeld}).

\paragraph{Formal verification.} Every numbered statement is formalized in Lean~4 with Mathlib.
The batches \texttt{B0198} (\texttt{R0540} to \texttt{R0543}), \texttt{B0200} (\texttt{R0547},
\texttt{R0548}), \texttt{B0204} (\texttt{R0556}, \texttt{R0557}) and \texttt{B0229}
(\texttt{R0623}, \texttt{R0624}) of \cite{clarelab2026math} contain the results named in brackets. The Lake projects of
\cite{li2026math} prove from them:
\href{https://github.com/yifen9/math/tree/main/papers/P0075/lean}{\texttt{papers/P0075/lean}}
from batch \texttt{B0198} part (iv) of \cref{thm:goldfeld}, \cref{cor:goldfeld-integers} and
further corollaries and lemmas;
\href{https://github.com/yifen9/math/tree/main/papers/P0075/lean-discriminant}{\texttt{papers/P0075/lean-discriminant}}
from batch \texttt{B0200} the assembly of \cref{thm:goldfeld} in the order by $N$ and
\cref{cor:goldfeld-rational};
\href{https://github.com/yifen9/math/tree/main/papers/P0075/lean-components}{\texttt{papers/P0075/lean-components}}
from batch \texttt{B0204} the corollaries of \texttt{R0556} and \texttt{R0557}; and
\href{https://github.com/yifen9/math/tree/main/papers/P0075/lean-conjugate}{\texttt{papers/P0075/lean-conjugate}}
from batch \texttt{B0229} the combination of \texttt{R0556} and \texttt{R0623} in
\cref{thm:minimal-rank} and the corollaries of \texttt{R0623} and \texttt{R0624}.
\Cref{app:lean} names, for each statement, the declarations used in its proof.

\section{Arithmetic sample, square classes and Selmer data}\label{sec:defs}


The natural numbers $\N$ contain $0$, and
$\Ninf=\N\cup\{\infty\}$. For $m,n\in\N$ we write $\pos{m-n}=\max(m-n,0)$. A finite-support sum
$\finsum$ or product $\finprod$ over a set is the sum or product over the support of its terms if
that support is finite, and $0$ or $1$ otherwise. The cardinality $\#Y\in\N$ of an infinite set $Y$
is $0$, division by $0$ gives $0$, and $\dim$ denotes the dimension of a finite-dimensional space
and is $0$ for an infinite-dimensional one. Limits in the twist height $X$ are taken through the
natural numbers, and limits in an auxiliary variable $Y$ counting ideals through the reals. We put
$\log0=0$ and $\log x=\log|x|$ for $x<0$. For real $t$, $x^t$ is the real power of Mathlib: $x^t=|x|^t\cos(\pi t)$ for $x<0$,
$0^0=1$ and $0^t=0$ for $t\ne0$. Empty lists are allowed: a sum over an empty list is $0$, a
product over it is $1$ and a condition for all its members holds. For $k=0$ the sums over $i$ in
\cref{thm:minimal-rank} are $0$ and its events over $i$ are certain, so \cref{thm:minimal-rank}
is trivially true for $k=0$.

\subsection{Square classes and the sample}\label{sec:defs-sample}

For a field $k$ let $\cX_k=k^\times/k^{\times2}$. For each $\xi\in\cX_k$ we fix a
representative $d_\xi\in k^\times$. Throughout, $F$ is a number field with ring of integers
$\cO_F$. A \emph{prime} of $F$ is a nonzero prime ideal $\fp$ of $\cO_F$, with norm
$\Nm\fp=\#(\cO_F/\fp)$, completion $F_\fp$ and valuation ring $\cO_\fp$; a \emph{place} is a prime
or an infinite place $v$, with completion $F_v$. For a finite set $S$ of primes, the \emph{old}
places are the primes in $S$ and all infinite places.

\begin{definition}\label{def:local-classes}
For a field $k$ with an $F$-algebra structure, the \emph{localization} $\cX_F\to\cX_k$ sends $a$ to
the class of the image of $d_a$; we write $a_\fp$ and $a_v$ for the localizations at $F_\fp$ and
$F_v$. For a finite set $S$ of primes put
$\Xi_S=\prod_{\fp\in S}\cX_{F_\fp}\times\prod_{v\mid\infty}\cX_{F_v}$ and $\mathrm{loc}_S(a)=((a_\fp)_{\fp\in S},(a_v)_{v\mid\infty})$. For a prime
$\fp$ and $\xi\in\cX_{F_\fp}$, $e_\fp(\xi)$ is the least $d\in\N$ for which there are
$t,u\in\cO_\fp$ such that $z=t^2-4u$ is nonzero, lies in $\xi$ and has valuation $d$, and
$e_\fp(\xi)=0$ if there is no such $d$. For $a\in\cX_F$ and $\xi\in\Xi_S$,
\[
D(a)=\finprod_{\fp}\Nm\fp^{\,e_\fp(a_\fp)},\qquad
m_S(\xi)=\Bigl(\prod_{\fp\in S}\Nm\fp^{\,e_\fp(\xi_\fp)}\Bigr)^{-1}.
\]
For $U\subseteq\cX_F$ and $X\in\N$ the \emph{sample} is $U(X)=\{a\in U:D(a)\le X\}$, and for
$f\colon\cX_F\to\R$ the \emph{mean} is $\Mean{U}f(X)=\bigl(\finsum_{a\in U(X)}f(a)\bigr)/\#U(X)$.
For a predicate $Q$ on $\cX_F$, $\Prob{U}(Q)=\Mean{U}\one_Q$, where $\one_Q(a)$ is $1$ if $Q(a)$
holds and $0$ otherwise. For $r\colon\cX_F\to\N$, $\Van{U}(r)$ means that
$\Mean{U}(r^h)(X)\to0$ for every integer $h>0$. The set $U$ has \emph{positive lower density} if
there is a real $c>0$ with $\Prob{\cX_F}(a\in U)(X)\ge c$ for all large $X$. For $\Omega\subseteq\Xi_S$
the \emph{local family} is $U_{S,\Omega}=\{a\in\cX_F:\mathrm{loc}_S(a)\in\Omega\}$, and for a
predicate $Q$ on $\Xi_S$ the \emph{local probability} is
$\rho_{S,\Omega}(Q)=\finsum_{\xi\in\Omega,\,Q(\xi)}m_S(\xi)\big/\finsum_{\xi\in\Omega}m_S(\xi)$.
For a function $H\colon\cX_F\to\N$, the sample $U^H(X)=\{a\in U:H(a)\le X\}$, the mean
$\Mean{U}^H$ and the frequency $\Prob{U}^H$ are defined in the same way with $H$ in place of $D$,
so that $U(X)=U^D(X)$, $\Mean{U}=\Mean{U}^D$ and $\Prob{U}=\Prob{U}^D$. A set
$\Omega\subseteq\Xi_S$ is \emph{free} at an infinite place $v$ if every $\eta\in\Xi_S$ that has
the same coordinates as some $\xi\in\Omega$ at all primes of $S$ and at all infinite places other
than $v$ lies in $\Omega$.
\end{definition}

\begin{proposition}\label{prop:discriminant-order}
Let $\bar F$ be a fixed algebraic closure of $F$. For a number field $K$ with an $F$-algebra
structure let $\fD_{K/F}$ be the different of $\cO_K$ over $\cO_F$, $\fd_{K/F}=N_{K/F}\fD_{K/F}$
its relative ideal norm, the relative discriminant, and $\Delta_K=\lvert\disc K\rvert$; $\Nm I$
is the absolute norm of an ideal $I$ of $\cO_F$ or of $\cO_K$. For a nonzero ideal $I$ of $\cO_F$
write $\fp^j\Vert I$ if $j$ is the multiplicity of $\fp$ in the factorization of $I$. For
$a\in\cX_F$ let $K_a=F(\sqrt a)\subseteq\bar F$, where $(\sqrt a)^2=d_a$, and
$N(a)=\Nm\fd_{K_a/F}$.
\begin{enumerate}[label=(\roman*)]
\item For every field $K$ with an $F$-algebra structure and $[K:F]=2$, the nonsquares of
$F^\times$ whose image in $K$ is a square exist and all lie in one class of $\cX_F$.
\item Let $K$ be a number field with an $F$-algebra structure and $[K:F]=2$, let $x\in F^\times$
be a nonsquare in $F$ whose image in $K$ is a square, and let $a$ be its class. Then
$\fp^{e_\fp(a_\fp)}\Vert\fd_{K/F}$ for every prime $\fp$, $\Nm\fd_{K/F}=\Nm\fD_{K/F}=D(a)$ and
$\Delta_K=\Delta_F^2\,D(a)$.
\item For every field $F\subseteq K\subseteq\bar F$ with $[K:F]=2$ there is exactly one
$a\in\cX_F$ with $a\ne1$ and $K_a=K$.
\item For every $a\in\cX_F$, $[K_a:F]$ is $1$ if $a=1$ and $2$ otherwise,
$\fp^{e_\fp(a_\fp)}\Vert\fd_{K_a/F}$ for every prime $\fp$, $N(a)=D(a)$ and
$\Delta_{K_a}=\Delta_F^{[K_a:F]}D(a)$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of \cref{prop:discriminant-order}]
Let $K$ be a field with an $F$-algebra structure and $[K:F]=2$. Every $\theta\in K\setminus F$ has a
minimal polynomial $T^2+bT+e$, and $y=2\theta+b\notin F$ has $y^2=b^2-4e\in F$; comparing
coordinates in a basis $1,y$ of $K$ over $F$, two elements of $K\setminus F$ with squares in $F$
differ by a factor in $F^\times$. This gives (i) with $x=y^2$, and (iii): for $K\subseteq\bar F$
the class $a\ne1$ of $x$ has $\sqrt a\in F^\times y$, so $K_a=K$, and $a$ is unique by (i).

(ii) Let $\sqrt x\in K$ with $(\sqrt x)^2=x$, write elements of $K$ as $r+w\sqrt x$ with $r,w\in F$, and let $n_\fp(I)$ be the
multiplicity of $\fp$ in $I$. Mathlib gives $\Delta_K=\Nm\fD_{K/F}\,\Delta_F^{[K:F]}$ and
$\Nm\fd_{K/F}=\Nm\fD_{K/F}$. For $\theta\in\cO_K\setminus F$ with minimal polynomial
$f=T^2+bT+e$ and $\delta=b^2-4e\in xF^{\times2}$, the conductor $\mathfrak c_\theta$ of
$\cO_F[\theta]$ satisfies $\mathfrak c_\theta\fD_{K/F}=f'(\theta)\cO_K$, and relative norms give
\[
n_\fp(N_{K/F}\mathfrak c_\theta)+n_\fp(\fd_{K/F})=v_\fp(\delta).\tag{$*$}
\]
As $b,e\in\cO_F$ and $\delta\in a_\fp$, the definition of $e_\fp$ gives $v_\fp(\delta)\ge
e_\fp(a_\fp)$. Among the elements outside $F$ of a finite generating set of the $\cO_F$-module $\cO_K$
(there are some, as $\sqrt x\notin F$) choose $\theta$ whose
$\sqrt x$-coordinate $w_\theta$ has least $\fp$-adic valuation. For every generator $\gamma$ the
quotient $w_\gamma/w_\theta$ is integral at $\fp$, so there are $s_\gamma\in\cO_F\setminus\fp$ and
$q_\gamma\in\cO_F$ with $s_\gamma\gamma-q_\gamma\theta\in F\cap\cO_K=\cO_F$. The product $s$ of the
$s_\gamma$ satisfies $s\cO_K\subseteq\cO_F[\theta]$, so $s\in\mathfrak c_\theta$, $N_{K/F}\mathfrak c_\theta$
is prime to $\fp$, and ($*$) gives $n_\fp(\fd_{K/F})=v_\fp(\delta)\ge e_\fp(a_\fp)$.

Conversely, let $t,u\in\cO_\fp$ with $z=t^2-4u\ne0$ in $a_\fp$, and write $z=xg^2$ with $g\in
F_\fp$. By density of $F$ in $F_\fp$ there are $t_0,c\in F$ with $c\ne0$ such that $t_0$ and
$(t_0^2-xc^2)/4$ are integral at $\fp$ and $v_\fp(xc^2)=v_\fp(z)$. Clearing their denominators by
$s_1,s_2\in\cO_F\setminus\fp$, $\theta=s_1s_2(t_0+c\sqrt x)/2\notin F$ is a root of the monic
polynomial $T^2-s_1s_2t_0T+s_1^2s_2^2(t_0^2-xc^2)/4$ over $\cO_F$, so $\theta\in\cO_K$, and its
$\delta=(s_1s_2)^2xc^2$ has $v_\fp(\delta)=v_\fp(z)$. By ($*$), $n_\fp(\fd_{K/F})\le v_\fp(z)$. As
$e_\fp(a_\fp)$ is attained, $n_\fp(\fd_{K/F})=e_\fp(a_\fp)$, and $\Nm I=\finprod_\fp\Nm\fp^{\,n_\fp(I)}$
gives the rest.

(iv) For $a\ne1$ apply (iii) and (ii) with $x=d_a$. For $a=1$ all the ideals are trivial and
$e_\fp(1)=0$, as $1=1^2-4\cdot0$.
\end{proof}

By (iv), $N=D$, so samples, means, frequencies and moments in the orders by $N$ and by $D$
coincide at every $X$.

Hecke's formula $\fd_{F(\sqrt\alpha)/F}=(4)\,\mathfrak s(\alpha)\,\mathfrak C(\alpha)^{-2}$, with
$(\alpha)=\mathfrak s(\alpha)\fb^2$, $\mathfrak s(\alpha)$ integral and squarefree, and
$\mathfrak C(\alpha)$ the largest divisor $\mathfrak c$ of $2\cO_F$ prime to $\mathfrak s(\alpha)$
with $\alpha/x^2\equiv1\bmod^{*}\mathfrak c^2$ for some $x\in F^\times$, is recalled by Cohen, Diaz
y Diaz and Olivier \cite[Theorem~1.7, p.~479]{CohenDiazOlivier2005}. For a nonsquare integer
$\Delta$ of $F$, Boylan and Skoruppa give $\fd_{F(\sqrt\Delta)/F}$ as
$4\Delta/(\mathfrak s\mathfrak t)^2$, with $\mathfrak s$ the largest integral ideal whose square
divides $\Delta$ and $\mathfrak t$ the largest integral ideal dividing $2$ such that $\Delta$ is a
square modulo $(\mathfrak s\mathfrak t)^2$ \cite[Theorem~2, p.~4]{BoylanSkoruppa2022}.

\subsection{Characters, places and Selmer spaces}\label{sec:defs-selmer}

Let $L$ be an algebraic closure of $F$ and $G=\Gal(L/F)$ with its Krull topology. For
$a\in\cX_F$ we fix $\sqrt a\in L$ with $(\sqrt a)^2=d_a$; the \emph{quadratic character}
$\chi_a\colon G\to\{\pm1\}$ is $\chi_a(g)=1$ if $g\sqrt a=\sqrt a$ and $\chi_a(g)=-1$ otherwise.
For each prime $\fp$ we fix a prime $\fP_\fp$ of $\cO_L$ above $\fp$, with stabilizer $G_\fp$. For
each infinite place $v$ we fix, if there is one, an embedding $\iota_v\colon L\to\C$ inducing $v$
on $F$, and put $G_v=\{g\in G:\lvert\iota_v(gx)\rvert=\lvert\iota_v(x)\rvert\text{ for all }x\in L\}$,
and $G_v=G$ if there is none. For a prime $\fP$ of $\cO_L$ above $\fp$, an element $\varphi\in G$
is a \emph{Frobenius} at $\fP$ if $\varphi(x)-x^{\Nm\fp}\in\fP$ for all $x\in\cO_L$. The
cyclotomic character $\cyc\colon G\to\Zt^\times$ is the $2$-adic cyclotomic character of $L$.

\begin{definition}\label{def:selmer}
Let $H$ be a topological group, $V$ a topological vector space over $\Qt$ and
$R\colon H\to\End_{\Qt}(V)$ any map. Then $\Zone(H,R)$ is the space of continuous $u\colon H\to V$
with $u(gh)=u(g)+R(g)u(h)$, $\Bone(H,R)$ the space of maps of the form $g\mapsto R(g)x-x$, and
$\Hone(H,R)=\Zone(H,R)/(\Zone(H,R)\cap\Bone(H,R))$. For $\chi\colon H\to\{\pm1\}$ put
$(R\otimes\chi)(g)=\chi(g)R(g)$, and for a subgroup $H'\le H$ restriction of cocycles induces
$\res\colon\Hone(H,R)\to\Hone(H',R|_{H'})$.

Now let $n\in\N$, $V=\Qt^n$ with the product topology and $\rho\colon G\to\End_{\Qt}(V)$ a
representation. For a place $v$ and a homomorphism $\psi\colon G_v\to\{\pm1\}$ put
$R_{v,\psi}=\psi\cdot\rho|_{G_v}$. A family $C$ of \emph{local conditions} consists of a
$\Qt$-subspace $C_{v,\psi}\subseteq\Hone(G_v,R_{v,\psi})$ for every place $v$ and every such
$\psi$. For a finite set $S$ of primes and $a\in\cX_F$, the \emph{Selmer space} $B_a=B_a(\rho,S,C)$
is the space of $c\in\Hone(G,\rho\otimes\chi_a)$ with $\res c\in C_{v,\chi_a|_{G_v}}$ at every
old place $v$ and $\res c=0$ at every other place, and $s(a)=\dim_{\Qt}B_a$. The class $a$ is
\emph{generating}, written $\Gen(a)$, if some $u\in\Zone(G,\rho\otimes\chi_a)$ with class in $B_a$
satisfies $e\circ u\notin\Bone(G,\rho\otimes\chi_a)$ for every nonzero $\Qt$-linear $e\colon V\to V$
with $e^2=e$ and $e\rho(g)=\rho(g)e$ for all $g\in G$.
\end{definition}

\begin{definition}\label{def:isotropic}
In the setting of \cref{def:selmer}, $\rho$ is \emph{semisimple} if every $G$-stable subspace of
$V$ has a $G$-stable complement; it is \emph{unramified outside} $S$ if $\rho(g)=1$ for every
prime $\fp\notin S$, every prime $\fP$ of $\cO_L$ above $\fp$ and every $g$ in the inertia group
of $\fP$; it has \emph{no Frobenius signs outside} $S$ if for every such $\fp$ and $\fP$, every
Frobenius $\varphi$ at $\fP$ and every $x\in V$ with $\rho(\varphi)x=\pm x$ one has $x=0$. The
family $C$ is \emph{stable} if for every $\Qt$-linear automorphism $e$ of $V$ commuting with every
$\rho(g)$, every place $v$, every $\psi$ and all $u,w\in\Zone(G_v,R_{v,\psi})$ with $w=e\circ u$,
the class of $w$ lies in $C_{v,\psi}$ whenever that of $u$ does. A bilinear form $\beta$ on $V$ is
\emph{cyclotomic} if $\beta(\rho(g)x,\rho(g)y)=\cyc(g)\beta(x,y)$ for all $g,x,y$. A \emph{stable
lattice} for $\rho$ is a set $T=e(\Zt^n)\subseteq V$, for a $\Qt$-linear automorphism $e$ of $V$,
with $\rho(g)T\subseteq T$ for all $g\in G$. For $k\in\N$ let $\red_k\colon\Qt\to\Z/2^k$ be
reduction on $\Zt$ and $0$ outside $\Zt$. A bilinear form $\beta$ on $V$ is \emph{isotropic} for
$(\rho,S,C)$ if there are a stable lattice $T$ and $c\in\Qt^\times$ with
$c\beta(T,T)\subseteq\Zt$ such that for every old place $v$, every $\psi$, all
$u,w\in\Zone(G_v,R_{v,\psi})$ with values in $T$ and classes in $C_{v,\psi}$, and every integer
$k\ge1$, there is a locally constant $b\colon G_v\to\Z/2^k$ with
\[
\red_k\bigl(c\beta(u(g),R_{v,\psi}(g)w(h))\bigr)=b(g)+\cyc(g)b(h)-b(gh)\qquad(g,h\in G_v).
\]
\end{definition}

\section{Strategy of the proofs}\label{sec:intro-outline}

The main statements are proved in the order G, the point assertions of A, A$'$, the Selmer assertions of A, E, B,
\cref{cor:goldfeld-rational} and \cref{cor:goldfeld-integers}, and the sections depend on one
another as follows; the descent also uses the arithmetic estimates of \cref{sec:sample,sec:sums}.
\needspace{6\baselineskip}
\[
\begin{array}{ccccc}
\text{\S\ref{sec:lattice}: full columns} & \longrightarrow & \text{\S\ref{sec:sample}: first moment}
 & \longrightarrow & \text{\S\S\ref{sec:phase}--\ref{sec:ends}: relative phase}\\
 & & & & \big\downarrow\\
\text{\S\ref{sec:law}: Theorem B} & \longleftarrow & \text{\S\ref{sec:applications}: Theorems A, A$'$, E}
 & \longleftarrow & \text{\S\ref{sec:cancel}: descent, Theorem G}
\end{array}
\]

\paragraph{Theorem G.} Translating the local primitives gives, for every generating twist, a lattice on which a
generating class has a representative whose reduction spans a full column, with finitely many
choices of lattice and residual column, the low data (\cref{sec:lattice}). For a low datum $d$ the
number $U_d(a)$ of full mod-four representatives of $a$ reducing to the column of $d$ has bounded
mean (\cref{sec:first}).
For $R\ge1$ and $j\ge8$ let $M_{R,j}(X)$ be the number of pairs $(a,c)$ divided by
$\#\cX_F(X)$, where $a\in\cX_F(X)$ lies in the low good set, $0<U_d(a)\le R$, $a$ has at most $R$
allowed mod-two representatives, and $c$ is a full mod-eight representative of $a$ reducing to the
column of $d$ and admitting a lift to level $j$. \Cref{sec:phase} attaches to each such pair a
relative cup phase $d_j(a,c)\in\Q/\Z$, which is $0$ when $c$ admits a lift to level $j+3$.
Prefix interpolation and control fields (\cref{sec:prefix}) and a local calculation
(\cref{sec:ends}) show that its mixed difference survives only at one endpoint, as a character
separated by ramification. Two rounds of Cauchy--Schwarz, first in the prefix and endpoint
variables and then in the prefix variables of the resulting character sum, give the cancellation
estimate: $\sum_{(a,c)}\exp(2\pi i\,d_j(a,c))$ is $o(\#\cX_F(X))$ for fixed $R$ and $j$
(\cref{sec:cancel}). Since $1+\operatorname{Re}z\ge0$ for $\lvert z\rvert\le1$, this gives the
three-level recurrence: for every $\varepsilon>0$,
\[
M_{R,j+3}(X)\le\tfrac12M_{R,j}(X)+\varepsilon\qquad\text{for all large }X .
\]
As $M_{R,8}(X)\le R^2$, induction gives $M_{R,8+3l}(X)\le R^2/2^l+\varepsilon$ for large $X$; the
truncation at $R\ge1$ costs $O(1/R)$, and choosing first $R$ and then $l$ shows that the generating
twists with a given low datum have density zero (\cref{sec:descent}).

\paragraph{Applications.} A rank excess of an abelian realization produces a generating class
(\cref{sec:ranks,sec:cm}). A component excess produces a generating class on two copies of a
self-adjoint summand, on one summand admitting a nonzero skew-adjoint endomorphism, or on the sum
of two exchanged summands, each restricted to an integral splitting
(\cref{sec:dyadic-components,sec:adjoint-orbits}). Under \eqref{eq:conjugate} the two sides of
an exchanged pair have equal dimension, so the minimum in \cref{thm:commutative-components}(iii)
bounds each side; with \cref{thm:commutative-components}(ii) for self-adjoint summands and Step 4
of the proof of \cref{thm:commutative-components} for totally real $D_i$, this gives the Selmer
assertions of \cref{thm:minimal-rank} and \cref{thm:elliptic}(c) (\cref{sec:adjoint-orbits,sec:cm}).
\Cref{thm:goldfeld} follows from
\cref{thm:elliptic}(b), parity, the local law and the central-order condition of the external
theorems (\cref{def:abelian-hypotheses}), the height $N$ being
$D$ by \cref{prop:discriminant-order}; the change of sign at a real place at which $w_v(E,\cdot)$
is constant gives $\rho_-=1/2$ (\cref{thm:goldfeld}(iv)), and removal of the trivial class together with
$\Delta_{K_a}=N(a)$ over $\Q$ gives \cref{cor:goldfeld-rational}. For
\cref{cor:goldfeld-integers} the signed squarefree parameters are divided into the parts of
$\Xi_S$ on which $D(s)/\lvert s\rvert$ is constant, each stable under the change of sign at the
real place, (iv) of \cref{thm:goldfeld} applies on each part, and a parameter $d=m^2s$ has the
rank of the twist by $s$; (ii) of \cref{cor:goldfeld-integers} follows from \cref{thm:elliptic}(b) and a bound
$D(s)\le K\lvert s\rvert$ with $K$ independent of $s$ (\cref{sec:law}).

\section{Lattice extraction}\label{sec:lattice}


\subsection{Low data and representatives}\label{sec:lattice-data}

Throughout, a \emph{datum} is a tuple $(F,L,n,\rho,S,C,\beta)$ satisfying all hypotheses of
\cref{thm:generating}. We write $G=\Gal(L/F)$ and $V=\Qt^n$. For a stable lattice
$T$, $G$ acts on $T/2^kT$ through $\rho$, and for $a\in\cX_F$ the \emph{twisted action} is
$g\cdot x=\chi_a(g)\rho(g)x$; reduction $T/2^kT\to T/2^lT$ ($l\le k$) and multiplication by
$2^m\colon T/2^kT\to T/2^{k+m}T$ are induced by $1$ and $2^m$.
The \emph{residual field} $K_T$ of $T$ is the fixed field of the subgroup generated by the $g\in G$
with $(\rho(g)-1)T\subseteq2T$. For each prime $\fp$ we fix an element $\tau_\fp$ of the inertia
group of $\fP_\fp$ moving a square root of some element of $F$, and a Frobenius
$\varphi_\fp\in G_\fp$ at $\fP_\fp$, whenever such elements exist.

\begin{lemma}\label{lem:tame-generator}
Let $\fp$ be a prime of $F$ not above $2$, $I_\fp$ the inertia group of $\fP_\fp$, and $\tau\in I_\fp$
moving a square root of an element of $F$. Let $\mathcal M$ be a finite abelian $2$-group with an action
of $G$ by additive maps with open stabilizers such that each $g\in I_\fp$ has some $m$ with
$g^{2^m}x=x$ for all $x\in\mathcal M$, and let $z\colon G\to\mathcal M$ be locally constant with $z(gh)=z(g)+gz(h)$ and
$z(\tau)=0$. Then $z$ vanishes on $I_\fp$, and if $I_\fp$ acts trivially on $\mathcal M$, then $z(kgk^{-1})=0$
for all $k\in G$, $g\in I_\fp$.
\end{lemma}

\begin{proof}
The image $Q$ of $I_\fp$ in $\Aut\mathcal M$ is a finite $2$-group (open stabilizers, elements of
$2$-power order), so the image of the continuous homomorphism $g\mapsto(z(g),g)$,
$I_\fp\to\mathcal M\rtimes Q$, is a finite $2$-group. The wild inertia group is pro-$p$
for the odd residue characteristic $p$ and maps trivially, and the maximal pro-$2$ quotient of the
tame inertia group is procyclic; as $\tau$ acts nontrivially on a ramified quadratic extension, its
image there is a generator. So the image is generated by that of $\tau$, which is $(0,\tau)$, and
$z|_{I_\fp}=0$. If $I_\fp$ acts trivially on $\mathcal M$, then $gz(k^{-1})=z(k^{-1})$ for $g\in I_\fp$, so
$z(kgk^{-1})=z(k)+kz(g)+kgz(k^{-1})=z(k)+kz(k^{-1})=z(1)=0$.
\end{proof}

By \cref{lem:stable-lattices} we fix a finite set $\mathcal T$ of stable lattices such that every
stable lattice is $e(T_0)$ for some $T_0\in\mathcal T$ and some $\Qt$-linear automorphism $e$ of $V$
commuting with $\rho(G)$. A \emph{low column} over $T$ is a locally constant
$v\colon G\to T/2T$ with $v(gh)=v(g)+\rho(g)v(h)$ and $v(gh)=v(g)$ for every $h\in\Gal(L/K_T)$; a
\emph{low datum} is a pair $d=(T,v)$ with $T\in\mathcal T$ and $v$ a low column over $T$. For a
place $v'$ of $F$, the set $A_k(d,a,v')$ of \emph{allowed local images} consists of the maps
$x\colon G_{v'}\to T/2^kT$ that are the reduction of some $T$-valued
$u\in\Zone(G_{v'},\rho\otimes\chi_a)$ whose class lies in $C_{v',\chi_a|_{G_{v'}}}$ if $v'$ is old and
is zero otherwise. The set $\mathrm{Rep}_k(d,a)$ of \emph{level-$k$ representatives} consists of
the locally constant $\theta\colon G\to T/2^kT$ with $\theta(gh)=\theta(g)+g\cdot\theta(h)$ for
the twisted action whose restriction to $G_{v'}$ lies in $A_k(d,a,v')$ for every place $v'$. A
\emph{reference pair} of $d$ is a pair $(a^0,\theta^0)$ with $\theta^0\in\mathrm{Rep}_2(d,a^0)$
reducing to $v$ modulo $2$; for every $d$ we fix a pair $(a^0,\theta^0)$, a reference pair
whenever $d$ has one.

There is a finite set $S'$ of primes with three properties, and we fix one, the \emph{enlarged set}:
$S\subseteq S'$; for $K=F$ and for every fixed field $K$ of the subgroup generated by
$\Gal(L/K_T)$ and one element of $G$, where $(T,v)$ is a low datum, every nonzero ideal $I$ of
$\cO_K$ has a nonzero ideal $J$ with $IJ$ principal such that every prime of $\cO_K$ containing $J$
lies above a prime of $S'$; and $S'$ contains every prime outside $S$ of odd valuation in $d_{a^0}$
for every fixed pair $(a^0,\theta^0)$. Indeed, a low column factors through the finite group $\Gal(K_T/F)$, as $\Gal(L/K_T)$ is open,
so there are finitely many low data and such fields $K$, and $S$ with the primes below ideals
generating their class groups and the odd supports of the classes $a^0$ is such a set.

Put $b=\log\log X$. The \emph{odd support} of $a$ is the set of primes
$\fp\notin S'$ with $\ord_\fp d_a$ odd; such a prime is \emph{large} if $\Nm\fp>\exp(b^8)$ and
\emph{small} otherwise. For $k\ge2$, $\theta\colon G\to T/2^kT$ and a prime $\fp$, the
\emph{inertia label} $s_\fp(\theta)\in T/2T$ is the residue of a $y\in T$ with
$\theta(\tau_\fp)=2y$ in $T/2^kT$, when there is one, and a fixed arbitrary element of $T/2T$
otherwise. The map $\theta$ is \emph{full}
if the elements $(\rho(g)s_\fp(\theta)+v(g),1)$, for $\fp$ large and $g\in G$, generate
$T/2T\oplus\F_2$, and it \emph{lifts to level $j$} if it is the reduction of some element of
$\mathrm{Rep}_j(d,a)$. The \emph{extended module} of $d$ is $\mathcal M_d=T/2T\oplus\F_2$ with
$g(s,t)=(\rho(g)s+tv(g),t)$.

For a finite extension $K\subseteq L$ of $F$ and a finite $G$-module $U$, a \emph{detection event}
for $(K,U)$ at $(X,a)$ is a locally constant crossed homomorphism $z\colon G\to U$, nonzero
somewhere on $\Gal(L/K)$, vanishing on the inertia group of $\fP_\fp$ for every $\fp\notin S'$ that
has even valuation in $d_a$ or is large, and with $z(\varphi_\fp)=0$ for every large $\fp$ of the
odd support that splits in $K$. For every low datum $d$,
with its fixed pair $(a^0,\theta^0)$ (arbitrary when $d$ has no reference pair), the
\emph{reference field} $K_d$ is the fixed field of the subgroup generated by the $g\in\Gal(L/K_T)$ with
$(\rho(g)-1)T\subseteq4T$, $\chi_{a^0}(g)=1$, $\theta^0(g)=0$, fixing every square root of an
$S'$-unit of $K_T$. The \emph{low good set} $\mathcal G(X)$ is the set of $a$ that are regular at
$X$ in the sense of \cref{sec:sample} with $S'$ in place of $S$, for the list of the reference
fields $K_d$ of the $d$ with a reference pair, the intervals $[0.15b,0.25b]$ and $[0.6b,0.7b]$,
and a pair $C_0,w>0$ fixed once, whenever one exists, such that for every $\nu\in\N$ the proportion of
classes not so regular at $X$, times $b^\nu$, is bounded for large $X$; that admit no detection event for
$(K_T,T/2T)$ with $T\in\mathcal T$ nor, for $d$ with a reference pair, for $K_d$ and the dual of
$T/2T$, for $K_d$ and $\mathcal M_d$, or for $K_d$ and the dual of $\mathcal M_d$, and that have small rank at $X$
(\cref{sec:first}).

\begin{proposition}\label{prop:extraction}
Let $F$ be a number field, $L$ an algebraic closure, $\rho$ a jointly continuous representation of
$G$ on $\Qt^n$ unramified outside a finite set $S$ of primes containing the primes above $2$, and
$C$ any family of local conditions.
\begin{enumerate}
\item[(a)] For every $a\in\cX_F$ the Selmer space $B_a(\rho,S,C)$ is finite-dimensional.
\item[(b)] Let $(F,L,n,\rho,S,C,\beta)$ be a datum with $S\subseteq S'$. For every $X\ge3$ and
every $a\in\mathcal G(X)$ with $\Gen(a)$ there are a low datum $d$ and a full
$\theta\in\mathrm{Rep}_3(d,a)$ reducing to the low column of $d$ modulo $2$ that lifts to every
level $j\ge3$.
\item[(c)] For a datum, every low datum $d$, every $k\in\N$ and every $a$, the set
$\mathrm{Rep}_k(d,a)$ is finite, and for every stable lattice $T$ the set of low columns over $T$
is finite.
\end{enumerate}
\end{proposition}

\subsection{Transport of isotropy}\label{sec:lattice-transport}

Here $F$ is a field of characteristic zero, $\Omega$ an algebraic closure, $D$ a
subgroup of $\Gal(\Omega/F)$ with the induced topology and $\chi$ the $2$-adic cyclotomic character
of $\Omega$, acting on $\Z/2^i$ through its reduction; for $c\colon D\to\Z/2^i$ put
$\partial c(g,h)=c(g)+\chi(g)c(h)-c(gh)$.

\begin{lemma}\label{lem:isotropy-transfer}
\begin{enumerate}
\item[(a)] Let $\sigma\colon D\to\End_{\Qt}(\Qt^n)$, $\beta$ a bilinear form, $Z$ a $\Qt$-subspace of
the functions $D\to\Qt^n$, $T=\alpha(\Zt^n)$ and $T'=\alpha'(\Zt^n)$ for linear automorphisms $\alpha,\alpha'$, and
$c,c'\in\Qt$ with $c\ne0$, $\sigma(g)T'\subseteq T'$ for all $g$ and $c'\beta(T',T')\subseteq\Zt$.
Suppose that for all $T$-valued $u,w\in Z$ and every integer $k>0$ there is a locally constant
$b\colon D\to\Z/2^k$ with $\red_k(c\beta(u(g),\sigma(g)w(h)))=\partial b(g,h)$ for all $g,h$. Then
the same holds for all $T'$-valued $u,w\in Z$ with $c'$ in place of $c$.
\item[(b)] Let $F$ be a number field, $L$ an algebraic closure, $\rho$ a representation of
$\Gal(L/F)$ on $\Qt^n$, $S$ a finite set of primes, $C$ local conditions and $\beta\ne0$ isotropic
for $(\rho,S,C)$. For every stable lattice $T$ there is $c\ne0$ with $c\beta(T,T)\subseteq\Zt$,
$c\beta(x,y)=1$ for some $x,y\in T$, and the condition of \cref{def:isotropic} for $T$ and $c$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For $m,k\in\N$, every locally constant $b\colon D\to\Z/2^m$ with
$b(gh)=b(g)+\chi(g)b(h)$ is the reduction of a locally constant $e\colon D\to\Z/2^{m+k}$ with
$e(gh)=e(g)+\chi(g)e(h)$: for a primitive $2^{m+k}$-th root of unity $\zeta$,
$f(g)=\zeta^{2^kb(g)}$ satisfies $f(gh)=f(g)\,g(f(h))$, and its fibre over $1$ is open in $D$, so it
contains $D\cap\Gal(\Omega/E)$ for a finite Galois extension $E/F$ and $f(g)=f(h)f(h^{-1}g)=f(h)$
when $g$ and $h$ agree on $E$. So $f$ comes from the finite image $\bar D$ of $D$ in $\Gal(E/F)$,
Hilbert's Theorem~90 for $\bar D$ gives $u\in E^\times$ with $f(g)=u/g(u)$, and for
$z^{2^k}=u^{-1}$, $g(z)/z=\zeta^{e(g)}$ defines the lift $e$, locally constant as the stabilizer
of $z$ is open.

(2) For $m,k\in\N$, any $Y\colon D\times D\to\Zt$ and a locally constant $b\colon D\to\Z/2^{m+k}$
with $2^mY(g,h)\equiv\partial b(g,h)\pmod{2^{m+k}}$ for all $g,h$, there is a locally constant
$c\colon D\to\Z/2^k$ with $Y\equiv\partial c\pmod{2^k}$: $b\bmod2^m$ is a crossed homomorphism,
and for its lift $e$ by (1), $b-e=2^mc$ with $c$ locally constant and $\partial(b-e)=\partial b$,
so $2^m(Y-\partial c)\equiv0\pmod{2^{m+k}}$.

(3) For linear automorphisms $\alpha,\alpha'$ of $\Qt^n$ and $T=\alpha(\Zt^n)$, some $2^a$ clearing the
denominators of $\alpha^{-1}\alpha'$ has $2^a\alpha'(\Zt^n)\subseteq T$. For $\beta\ne0$ the inverse $c$ of an
entry of maximal absolute value of $(\beta(\alpha e_i,\alpha e_j))_{i,j}$ has $c\beta(T,T)\subseteq\Zt$ and
$c\beta(x,y)=1$ for some $x,y\in T$.

(a) If $c'=0$ take the zero primitive. Otherwise choose $a$ with $2^aT'\subseteq T$ by (3),
enlarged so that $4^ac/c'=2^v\mu$ with $v\in\N$, $\mu\in\Zt^\times$. For $T'$-valued $u,w\in Z$ and
$k>0$, the hypothesis at level $v+k$ for the $T$-valued $2^au,2^aw\in Z$ gives
\[
\red_{v+k}\bigl(2^v\mu c'\beta(u(g),\sigma(g)w(h))\bigr)=\partial b(g,h).
\]
As $u(g),\sigma(g)w(h)\in T'$, $Y=\mu c'\beta(u(g),\sigma(g)w(h))$ is $\Zt$-valued; (2) with $m=v$
gives $Y\equiv\partial c_0\pmod{2^k}$, and $\mu^{-1}c_0$ is the required primitive.

(b) Choose $c$ for $T$ by (3). Let $T_0$, $c_0$ witness isotropy. At an old place $v$ and for
$\psi\colon G_v\to\{\pm1\}$, apply (a) with $D=G_v$, $\sigma=R_{v,\psi}$, $Z$ the cocycles whose
class lies in $C_{v,\psi}$, the pair $(T_0,c_0)$ in place of $(T,c)$ and $(T,c)$ in place of
$(T',c')$; the lattice $T$ is stable under $R_{v,\psi}=\psi\rho$.
\end{proof}

\subsection{Finitely many lattices}\label{sec:lattice-finite}

\begin{lemma}\label{lem:stable-lattices}
Let $p$ be a prime, $\Gamma$ a group and $\rho\colon\Gamma\to\End(\mathbf Q_p^n)$ a homomorphism
such that every $\rho(\Gamma)$-stable subspace has a stable complement. Then there are finitely many
stable lattices $T_1,\dots,T_m$, that is, sets $\alpha(\mathbf Z_p^n)$ for linear automorphisms $\alpha$
stable under $\rho(\Gamma)$, such that every stable lattice equals $e(T_i)$ for some $i$ and some
linear automorphism $e$ of $\mathbf Q_p^n$ with $e\rho(g)=\rho(g)e$ for all $g\in\Gamma$.
\end{lemma}

\begin{proof}
If there is no stable lattice the empty list suffices; so fix one. A lattice between $p^aN$ and
$N$ is determined by its image in the finite group $N/p^aN$. We induct on $\dim W$ over stable
subspaces $W$, representing the stable lattices of $W$ up to equivariant automorphisms of $W$. If
$W\ne0$ has no stable subspaces but $0,W$, fix a stable lattice $N$ of $W$. For $x\in N\setminus pN$
the $\mathbf Z_p$-span $O_x$ of $\rho(\Gamma)x$ is stable and spans a nonzero stable subspace, that
is $W$; as $N$ is finitely generated, $p^{a_x}N\subseteq O_x$ for some $a_x\in\N$. If $x'\in N$ and
$x'-x=p^{a_x+1}z$ with $z\in N$, then $\rho(g)x=\rho(g)x'-p\cdot p^{a_x}\rho(g)z$ for every $g$, so
$p^{a_x}N\subseteq O_{x'}+p\cdot p^{a_x}N$, and Nakayama's lemma for the finitely generated
$\mathbf Z_p$-module $p^{a_x}N$ gives $p^{a_x}N\subseteq O_{x'}$. The open sets $x+p^{a_x+1}N$
cover the compact set $N\setminus pN$, and a finite subcover gives one $a$ with $p^aN\subseteq
O_x$ for every $x\in N\setminus pN$. Scaling a stable lattice $N'$ so that $cN'\subseteq N$ and
$cN'\not\subseteq pN$, and taking $x\in cN'\setminus pN$, gives $p^aN\subseteq O_x\subseteq
cN'\subseteq N$, hence finitely many classes. Otherwise
write $W=W_1\oplus U$ with stable $W_1,U\ne0$ and $q$ the projection along $W_1$. By
induction an equivariant automorphism moves a stable $N$ to $N'$ with $q(N')=R_U$ and
$N'\cap W_1=R_1$ fixed representatives, so $N'=(1+f\circ q)R_U+R_1$ for a linear $f\colon U\to W_1$.
Write $f=f_0+t$ with $f_0$ equivariant and $t$ in a fixed complement; the equivariant shear
$1-f_0\circ q$ moves $N'$ to $(1+t\circ q)R_U+R_1$, whose stability requires $\rho(g)t-t\rho(g)$ to
map $R_U$ into $R_1$. Finitely many of these maps are jointly injective on the complement, so the
admissible $t$ form a bounded $\mathbf Z_p$-submodule of a finite-dimensional $\mathbf Q_p$-space; it
lies in a finitely generated lattice and is finitely generated, as $\mathbf Z_p$ is Noetherian, and $p^m(R_U+R_1)\subseteq(1+t\circ q)R_U+R_1\subseteq
p^{-m}(R_U+R_1)$ for one $m$, which leaves finitely many lattices.
\end{proof}

\subsection{Actual local images}\label{sec:lattice-local}

\begin{lemma}\label{lem:local-images}
Let $(F,L,n,\rho,S,C,\beta)$ be a datum, $d=(T,v)$ a low datum, $k\ge1$ and $a\in\cX_F$, and call a
prime $\fp$ \emph{unramified for $a$} if $\fp$ is odd, $\fp\notin S$ and $\ord_\fp d_a$ is even.
\begin{enumerate}
\item[(i)] For $\fp$ unramified for $a$, $x\in A_k(d,a,\fp)$ if and only if $x$ is locally
constant, a crossed homomorphism for the twisted action and zero on the inertia group of $\fP_\fp$;
every $x\in A_k(d,a,\fp)$ is the reduction of a continuous $T$-valued
$u\in\Zone(G_\fp,\rho\otimes\chi_a)$ vanishing on inertia; and two such cocycles that are
congruent modulo $2^kT$ at $\varphi_\fp\in G_\fp$ are congruent modulo $2^kT$ on $G_\fp$.
\item[(ii)] For every place $v'$, reduction maps $A_{k+1}(d,a,v')$ into and onto $A_k(d,a,v')$.
\item[(iii)] For every place $v'$ and $m\in\N$, $x\in A_k(d,a,v')$ if and only if
$2^mx\in A_{k+m}(d,a,v')$.
\item[(iv)] For odd $\fp\notin S$ with $\ord_\fp d_a$ odd, $x\in A_k(d,a,\fp)$ if and only if there
is $w\in\Qt^n$ with $2w\in T$ and $(\chi_a(g)\rho(g)-1)w\in T$ for $g\in G_\fp$ such that $x$ is
the reduction of $g\mapsto(\chi_a(g)\rho(g)-1)w$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\fP$ be a prime of $\cO_L$ above $\fp$ with stabilizer $D$ and inertia
group $I$, $\varphi\in G$ a Frobenius at $\fP$, $W$ a finite-dimensional vector space over a field
$K$ with a group topology, and $\sigma\colon G\to\End_K(W)$ multiplicative with $\sigma(1)=1$,
$g\mapsto\sigma(g)y$ continuous, $\sigma(I)=1$ and $\sigma(\varphi)-1$ injective; write
$\delta x(g)=\sigma(g)x-x$. (1) If $W$ is Hausdorff, a continuous $u\colon D\to W$ with
$u(gh)=u(g)+\sigma(g)u(h)$ equals some $\delta x$ on $D$ if and only if it vanishes on $D\cap I$.
(2) If $N\subseteq T_0$ are $\sigma(D)$-stable subgroups of $W$, $N$ open, and $w\colon D\to T_0$
is a crossed homomorphism modulo $N$, locally constant modulo $N$ and with $w(D\cap I)\subseteq N$,
then some $x$ has $\delta x(D)\subseteq T_0$ and $w-\delta x\in N$ on $D$. In both, $x$ with
$\delta x(\varphi)=u(\varphi)$, respectively $w(\varphi)$, exists, and the sets where the required
relations hold are closed subgroups containing $\varphi$ and $D\cap I$, which generate $D$
topologically.

The lattice $2^kT$ is open in $\Qt^n$. Reduction of an admissible integral cocycle gives
(ii), and multiplication by $2^m$ gives one direction of (iii). Conversely, if $2^mx$ is the
reduction of an admissible integral $u'$, the values of $u'$ lie in $2^mT$, as they are congruent
modulo $2^{k+m}T$ to $2^m$ times lifts of the values of $x$; so $2^{-m}u'$ is an admissible integral
cocycle reducing to $x$. Outside $S$ the allowed class is zero, and at $\fp$ unramified for $a$ the
action $\chi_a\rho$ is trivial on inertia and $\varphi_\fp$ fixes no nonzero vector, so (i)
follows from (2) and (1) with $N=2^kT$. For (iv), $\chi_a(\tau_\fp)=-1$, as $F_\fp(\sqrt{d_a})/F_\fp$ is ramified and $\tau_\fp$ generates
the maximal pro-$2$ quotient of inertia (proof of \cref{lem:tame-generator}), so, $\rho$ being
unramified at $\fp$, a map
$c=\sigma x-x$ has $c(\tau_\fp)=-2x$ and $x=-c(\tau_\fp)/2$ is determined.
\end{proof}

\subsection{Extraction of a full column}\label{sec:lattice-extraction}

For a representation $\rho$ of $G$ on $\Qt^n$ and $a\in\cX_F$, a cocycle
$u\in\Zone(G,\rho\otimes\chi_a)$ is \emph{generating} if no $e\circ u$ with $e$ as in
\cref{def:selmer} is a coboundary. For a datum, a low datum
$d=(T,v)$ with reference pair $(a^0,\theta^0)$ and $\theta\colon G\to T/4T$ reducing to $v$, the
difference $\theta(g)-\chi_a(g)\chi_{a^0}(g)\theta^0(g)$ reduces to $0$ modulo $2$, so it is $2y$
for a unique $y\in T/2T$; put $z_\theta(g)=(y,t(g))\in \mathcal M_d$ with $t(g)=0$ if
$\chi_a(g)=\chi_{a^0}(g)$ and $t(g)=1$ otherwise. For a prime $\fp$ and $s\in T/2T$ with a lift
$\tilde s\in T$ fixed once for each $s$, let $o_\fp(s)\in T/2T$ be the element whose double in $T/4T$ is
$(\chi_{a^0}(\varphi_\fp)\rho(\varphi_\fp)-1)\tilde s-\theta^0(\varphi_\fp)$, when there is one, and
a fixed arbitrary element of $T/2T$ otherwise.

\begin{lemma}\label{lem:extraction-equations}
Let $F$ be a number field, $L$ an algebraic closure and $\rho$ a jointly continuous semisimple
representation of $G$ on $\Qt^n$; for $a\in\cX_F$ write $\sigma=\chi_a\rho$.
\begin{enumerate}
\item[(a)] For every $a$, every generating $u\in\Zone(G,\sigma)$, every finite family
$w\colon I\to\Qt^n$ and $b\in I$, the $\Zt$-span $\Lambda$ of the $\sigma(g)w_i-u(g)-w_j$ is a
stable lattice containing $w_i-w_b$ for all $i$ and $u(g)-(\sigma(g)w_b-w_b)$ for all $g$.
\item[(b)] For every finite set $S$ of primes and stable local conditions $C$ there is a finite
set $\mathcal S$ of stable lattices such that for every $a$, every generating
$u\in\Zone(G,\sigma)$ with class in $B_a$, every finite family $w\colon I\to\Qt^n$, $b\in I$ and
subgroups $H_i$ with $u=\sigma w_i-w_i$ on $H_i$, there are $T\in\mathcal S$, an automorphism $e$
commuting with $\rho(G)$ and a generating $u'\in\Zone(G,\sigma)$ with class in $B_a$ such that
$u'=e(u-(\sigma w_b-w_b))$, $u'$ is $T$-valued, $e(w_i-w_b)\in T$,
$u'=\sigma e(w_i-w_b)-e(w_i-w_b)$ on $H_i$, and $T$ is the $\Zt$-span of the
$\sigma(g)e(w_i-w_b)-u'(g)-e(w_j-w_b)$.
\item[(c)] Let $(F,L,n,\rho,S,C,\beta)$ be a datum with $S\subseteq S'$, $X\in\N$ and $a$
with $\Gen(a)$, no detection event for $(K_T,T/2T)$ at $(X,a)$ for $T\in\mathcal T$, and with a
large prime. Then the conclusion of \cref{prop:extraction}(b) holds for $a$.
\item[(d)] Let $d=(T,v)$ be a low datum of a datum with a reference pair and $\theta\colon G\to
T/4T$ reducing to $v$. If $\theta\in\mathrm{Rep}_2(d,a)$, then $z_\theta$ is a crossed
homomorphism for $\mathcal M_d$. If $S'$ has the three properties, $\theta$ is full if and only if the
elements $gz_\theta(\tau_\fp)$, $\fp$ large, $g\in G$, generate $\mathcal M_d$. If
$\theta\in\mathrm{Rep}_2(d,a)$ and $S'$ has the three properties, then for every
$\fp\notin S'$ with $\ord_\fp d_a$ odd, with $s$ the first coordinate of $z_\theta(\tau_\fp)$,
$\varphi=\varphi_\fp$ and $(y,t)=z_\theta(\varphi)$,
\begin{equation}\label{eq:4}
v(\varphi)=(\rho(\varphi)-1)s,\qquad y+ts-o_\fp(s)\in(\rho(\varphi)-1)(T/2T).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\sigma(g)$ maps a generator to $[\sigma(gh)w_i-u(gh)-w_k]-[\sigma(g)w_j-u(g)-w_k]$, so
$\Lambda$ is $\rho$-stable; $u(1)=0$ gives $w_i-w_b\in\Lambda$, and $u(g)-(\sigma(g)w_b-w_b)$ is
minus a generator. The generators form a compact set, so $\Lambda$ is contained in $2^{-m}\Zt^n$ for some $m$, and is
finitely generated by Noetherianity. If its
$\Qt$-span $W$ were proper, the projection $p$ onto a stable complement along $W$ would be a
nonzero commuting idempotent with $p(u(g))=\sigma(g)p(w_b)-p(w_b)$. So $\Lambda$ spans $\Qt^n$
and, being finitely generated, is $\alpha(\Zt^n)$ for a linear automorphism $\alpha$.

(b) Take $\mathcal S$ from \cref{lem:stable-lattices}, so that $\Lambda=e^{-1}(T)$ with
$T\in\mathcal S$. The $T$-valued cocycle $u'=e(u-(\sigma w_b-w_b))$ is cohomologous to $e\circ u$,
so its class lies in $B_a$ by stability of $C$; it is generating, as $e^{-1}fe$ kills $u$ when an
idempotent $f$ kills $u'$; the rest follows by applying $e$ to the generators of $\Lambda$.

(c) Let $u$ be a generating cocycle with class in $B_a$. A large prime lies outside $S'\supseteq S$,
so $u=\sigma w_\fp-w_\fp$ on $G_\fp$. Apply the proof of (b), with $\mathcal T$ in place of
$\mathcal S$, to the large primes as index set, a
base $\fp_0$ and $H_\fp=G_\fp$; this gives $T$, $u'$ and $w'_\fp=e(w_\fp-w_{\fp_0})$, $w'_{\fp_0}=0$.
The residue $v$ of $u'$ modulo $2T$ is a locally constant crossed homomorphism vanishing on
inertia at primes outside $S'$ of even valuation, where $u'$ is a coboundary for an action trivial
on inertia; at a large $\fp$ and $g$ in inertia,
$u'(g)=(\chi_a(g)-1)w'_\fp\in2T$; and at a large $\fp$ split in $K_T$,
$u'(\varphi_\fp)=(\chi_a(\varphi_\fp)\rho(\varphi_\fp)-1)w'_\fp\in2T$, since
$(\rho(\varphi_\fp)-1)T\subseteq2T$. If $v$ were nonzero on $\Gal(L/K_T)$ it would be a detection
event; so $d=(T,v)$ is a low datum. The reductions of $u'$ lie in $\mathrm{Rep}_j(d,a)$ for every
$j$, so $\theta=u'\bmod8$ reduces to $v$ and lifts to every level. Since $\tau_\fp$ acts by $-1$ (proof of \cref{lem:local-images}(iv)), $\theta(\tau_\fp)=-2w'_\fp$ and $s_\fp(\theta)=\bar w'_\fp$.
Let $H$ be the subgroup generated by the $(\rho(g)s_\fp(\theta)+v(g),1)$. The element at $\fp_0$ and
$g=1$ is $(0,1)$, and the difference of the elements at $(g,\fp)$ and $(1,\fq)$ is
$(\bar x,0)$ with $x=\sigma(g)w'_\fp-u'(g)-w'_\fq$ up to sign. These $x$ span $T$ over $\Zt$, so their residues span $T/2T$, $H=\mathcal M_d$ and $\theta$ is
full.

(d) Expanding $\theta(gh)$ and $\theta^0(gh)$ by their crossed relations, the uncancelled term
before division is $\eta(g)(1-\eta(h))\theta^0(g)$ with $\eta=\chi_a\chi_{a^0}$, which gives
$z_\theta(gh)=z_\theta(g)+gz_\theta(h)$. At a large $\fp$, $\chi_a(\tau_\fp)=-1$, while $a^0$ has
even valuation at $\fp\notin S'$, so $\chi_{a^0}(\tau_\fp)=1$ and $\theta^0(\tau_\fp)=0$; hence
$z_\theta(\tau_\fp)=(s_\fp(\theta),1)$ and $gz_\theta(\tau_\fp)=(\rho(g)s_\fp(\theta)+v(g),1)$, which
is the definition of fullness. For \eqref{eq:4}, \cref{lem:local-images}(iv) writes $\theta|_{G_\fp}$ as the
reduction of $g\mapsto\sigma(g)w-w$ with $2w\in T$; since $\theta(\tau_\fp)=-2w$ equals $2\tilde s$
in $T/4T$, $w\in T$ and $w=\tilde s+2t'$ with $t'\in T$. At $\varphi$ modulo $2$ this is the first
equation. Multiplying $\theta(\varphi)=2y+\eta(\varphi)\theta^0(\varphi)$ by $\eta(\varphi)$, and
using $\eta(\varphi)\sigma(\varphi)=\chi_{a^0}(\varphi)\rho(\varphi)$ and $2\eta(\varphi)y=2y$, gives,
in $T/4T$,
\[
2y=2o_\fp(s)+(1-\eta(\varphi))\tilde s+2\bigl(\chi_{a^0}(\varphi)\rho(\varphi)-\eta(\varphi)\bigr)t',
\]
and halving, with $1-\eta(\varphi)=2t$ and $\chi_{a^0}(\varphi)\rho(\varphi)-\eta(\varphi)\equiv
\rho(\varphi)-1$ modulo $2$, gives the second.
\end{proof}

\subsection{Finiteness and the linear estimate}\label{sec:lattice-bounds}

A family $u_1,\dots,u_d$ of functions
$\Gamma\to\Qt^n$ is \emph{independent modulo coboundaries} for $\rho\colon\Gamma\to\End(\Qt^n)$ if
every $c\in\Qt^d$ for which $\sum_ic_iu_i(g)=\rho(g)x-x$ for all $g$ and some $x$ is zero.

\begin{lemma}\label{lem:linear-bound}
Let $F$ be a number field, $L$ an algebraic closure, $\rho$ a jointly continuous representation of
$G$ on $\Qt^n$ unramified outside a finite set $S$ of primes containing the primes above $2$, and
$C$ local conditions. There is $N\in\N$ with $s(a)\le N+n\,\omega(a)$ for every $a\in\cX_F$, where
$\omega(a)$ is the number of primes $\fp\notin S$ with $\ord_\fp d_a$ odd.
\end{lemma}

\begin{proof}
Conjugating, assume $\rho(G)\Zt^n\subseteq\Zt^n$ (compactness of $G$). The locally constant
crossed homomorphisms for the common reduction $\bar\rho$ of $\rho$ and $\chi_a\rho$ that vanish on
all conjugates of the inertia groups of the $\fP_\fp$, $\fp\notin S$, form a finite group $B_0$,
by the finiteness of quadratic characters unramified outside the primes above $S$; put $N=\#B_0$.
Fix $a$, let $\Omega_a$ be the $\omega(a)$ primes in question, $Z$ the continuous cocycles for
$\chi_a\rho$ vanishing on the inertia groups outside $S\cup\Omega_a$ and their conjugates (the
Selmer cocycles do), $Z_0$ its $\Zt^n$-valued elements and $R$ the set of their reductions modulo
$2$. Two elements of $R$ agreeing at $\tau_\fp$ for all $\fp\in\Omega_a$ differ by an element of
$B_0$, so $\#R\le N\cdot2^{n\omega(a)}<2^{N+n\omega(a)}$. For $u_1,\dots,u_d\in Z_0$ independent modulo
coboundaries, the subgroups $\Sigma_m$ of $z\in\Zt^d$ with $\sum z_iu_i\in2^mZ_0+\delta(\Qt^n)$
decrease, contain $2^m\Zt^d$, so that they are open and closed, and have
$[\Sigma_m:\Sigma_{m+1}]\le\#R$, hence $[\Zt^d:\Sigma_m]\le\#R^m$. Suppose $\#R<2^d$. If
$\Sigma_m\subseteq2\Zt^d$ for some $m$, dividing the defining relation by $2$ gives
$\Sigma_{m+l}\subseteq2^l\Sigma_m\subseteq2^l\Zt^d$ for every $l$, so
$2^{ld}\le[\Zt^d:\Sigma_{m+l}]\le\#R^{m+l}$, which fails for large $l$. So the closed sets
$\Sigma_m\setminus2\Zt^d$ of the compact space $\Zt^d$ are nonempty and decreasing, and some $z$
lies in all of them. Then $\sum z_iu_i$ is the limit, pointwise on $G$, of the coboundaries
$\sum z_iu_i-2^mw_m$ with $w_m\in Z_0$, and the coboundaries form a finite-dimensional, hence
closed, subspace of the functions $G\to\Qt^n$; so $\sum z_iu_i$ is a coboundary with $z\ne0$,
against independence. So $d\le N+n\,\omega(a)$, and lifts of an independent family in $B_a$, scaled into
$Z_0$, give $s(a)\le N+n\,\omega(a)$.
\end{proof}

\begin{proof}[Proof of \cref{prop:extraction}]
(a) The proof of \cref{lem:linear-bound} bounds the length of every linearly independent family
in $B_a$ by $N+n\,\omega(a)$. (b) A reference field exists (the trivial class with the zero cocycle is a reference pair of the low datum $(T,0)$, $T\in\mathcal T$) and
has finite degree, so the regularity of $a\in\mathcal G(X)$ puts a large split prime in the first
low interval when $X\ge3$; the low good set excludes the detection
events of \cref{lem:extraction-equations}(c), which gives the conclusion. (c) As $T/2^0T=0$, $\mathrm{Rep}_0(d,a)$ consists of the zero map. For $k\ge1$ a level-$k$
representative vanishes on inertia at every odd prime outside $S$ where $d_a$ has even valuation
(\cref{lem:local-images}(i)), and the locally constant crossed homomorphisms into $T/2^kT$ with this
vanishing are finite by induction on $k$: two with the same reduction modulo $2^{k-1}$ differ by
$2^{k-1}$ times a binary one of the same kind, and these are finite as in the proof of
\cref{lem:linear-bound}. Low columns are finite by the
construction of $S'$.
\end{proof}

\section{First moment and detection}\label{sec:sample}


For abelian
extensions of a number field ordered by conductor, Wood gives, for viable local specifications on
a finite set of places that contains or is disjoint from a certain set $S_0$ of dyadic places, the
ratio of their probabilities as the ratio of the products of inverse local conductor norms
\cite[Corollary~1.7, p.~5]{Wood2010}. Bhargava, Shankar and Wang count extensions of degree
$2\le n\le5$ with Galois closure of group $S_n$, each weighted by the reciprocal of the number of
its automorphisms, with local specifications in an acceptable collection (all unramified algebras
and those of splitting type $(1^2\tau)$ allowed at almost every prime), by the norm of the relative
discriminant, with local masses
$m_\fp(\Sigma_\fp)=(1-\Nm\fp^{-1})\sum_{K\in\Sigma_\fp}\lvert\mathrm{Disc}(K/F_\fp)\rvert_\fp/\#\mathrm{Aut}(K/F_\fp)$
at the finite places and $\sum_{K\in\Sigma_\fp}1/\#\mathrm{Aut}(K/F_\fp)$ at the infinite ones
\cite[Theorem~2 and the definition after (4), pp.~2--3]{BhargavaShankarWang2026}.

\begin{lemma}\label{lem:local-mass}
Let $F$ be a number field, $S$ a finite set of primes of $F$ and $\Omega\subseteq\Xi_S$
nonempty. Then $U_{S,\Omega}$ has positive lower density, and for every predicate $Q$ on $\Xi_S$,
\[
\Prob{U_{S,\Omega}}\bigl(Q(\mathrm{loc}_S(a))\bigr)(X)\longrightarrow\rho_{S,\Omega}(Q).
\]
\end{lemma}

\begin{proof}
For $A\subseteq\Xi_S$ let $N^S_A(X)$ be the number of $a\in\cX_F$ with $D(a)\le X$ and
$\mathrm{loc}_S(a)\in A$. As $\Xi_S$ is finite and $N^S_A=\sum_{\xi\in A}N^S_{\{\xi\}}$, the
frequencies $N^S_{\Omega\cap Q}/N^S_\Omega$ and $N^S_\Omega/N^S_{\Xi_S}$ tend to
$\rho_{S,\Omega}(Q)$ and to $\sum_\Omega m_S/\sum_{\Xi_S}m_S>0$ once
\begin{equation}\label{eq:law-single}
N^S_{\{\xi\}}(X)/X\longrightarrow c_S\,m_S(\xi)\qquad(\xi\in\Xi_S)
\end{equation}
holds for some $c_S>0$.

\emph{Enlarging $S$.} Choose a finite set $T\supseteq S$ of primes containing the primes above $2$
and primes generating the class group, so that every prime $\fp\notin T$ has a \emph{generator}
$x\in F^\times$ with $\ord_\fq x=1$ if $\fq=\fp$ and $\ord_\fq x=0$ for the other $\fq\notin T$.
Replacing the coordinates at $S$ maps the fibres of the restriction $\Xi_T\to\Xi_S$ onto each other
and preserves the factor of $m_T$ at $T\setminus S$, so \eqref{eq:law-single} for $T$ gives it for
$S$; we may assume $S=T$.

\emph{Fibres.} For an integral ideal $\fa$ let $x_\fa$ be the product, with multiplicities, of the
generators of its prime factors outside $S$, and $\mathfrak h(a)$ the product of the primes
$\fq\notin S$ with $\ord_\fq d_a$ odd, so that $D(a)\,m_S(\mathrm{loc}_S(a))=\Nm\mathfrak h(a)$ by
\eqref{eq:sample-boundary}. If $d_a$ has even valuations outside $S$, then $d_a$ divided by the square of
$\prod_{\fq\notin S}x_\fq^{\ord_\fq(d_a)/2}$, with $x_\fq$ the generator of $\fq$, is an $S$-unit; so the kernel
of the map sending $a$ to its outside parities and $\mathrm{loc}_S(a)$ lies in the finite group of
classes of $S$-units; let $c\ge1$ be its order. Let $\Uloc_S$ be the image under $\mathrm{loc}_S$ of the classes of
$S$-units and $\kappa(\fa)$ the class of $\mathrm{loc}_S(x_\fa)$ in $\Xi_S/\Uloc_S$; a class with
the outside parities of $x_{\mathfrak h}$ and tuple $\xi$ exists exactly when
$\kappa(\mathfrak h)=\xi\Uloc_S$, so
\[
N^S_{\{\xi\}}(X)=c\cdot\#\bigl\{\mathfrak h\ \text{squarefree, prime to }\fm_S,\
\Nm\mathfrak h\le X m_S(\xi),\ \kappa(\mathfrak h)=\xi\Uloc_S\bigr\},\qquad
\fm_S=\prod_{\fp\in S}\fp^{2\ord_\fp(2)+1}.
\]

\emph{Ray classes.} The map $\kappa$ is multiplicative, constant on the narrow ray classes modulo
$\fm_S$ (an element congruent to $1$ modulo $\fp^{2\ord_\fp(2)+1}$ is a square in $F_\fp$, a totally
positive one at every real place) and onto: for $\xi\in\Xi_S$ weak approximation gives
$x\in F^\times$ with $\mathrm{loc}_S(x)=\xi$, whose outside divisor may be fractional, and for the
squarefree ideal $\mathfrak h$ of the primes outside $S$ at which $x$ has odd valuation, $x$ and
$x_{\mathfrak h}$ have the same outside parities, so they differ by an $S$-unit times a square and
$\kappa(\mathfrak h)=\xi\Uloc_S$. So each of its values is taken
on the same number $f\ge1$ of ray classes. By \cref{prop:ray-sums}(b) the displayed set has
$fc'Xm_S(\xi)+o(X)$ elements for a constant $c'>0$, and \eqref{eq:law-single} holds with
$c_S=cfc'$.
\end{proof}

Throughout, $S$ is a finite set of primes of $F$ containing every prime above $2$. For
$a\in\cX_F$ let $s_S(a)=\{\fp\notin S:\ord_\fp(d_a)\text{ odd}\}$ and $\omega_S(a)=\#s_S(a)$. For
$X\in\N$ put $b=\log\log X$, $Z=\exp(b^8)$ and $\varrho=1+e^{-b}$. For a prime $\fp$ put
$\gamma(\fp)=\lfloor\log(\Nm\fp/Z)/\log\varrho\rfloor\in\Z$ (its \emph{cell}), $\lambda(k)=\log\log(Z\varrho^k)$
for $k\in\Z$, and $\ell(\fp)=\log\log\Nm\fp$ if $\Nm\fp\le Z$, $\ell(\fp)=\lambda(\gamma(\fp))$
otherwise. A prime $\fp$ \emph{splits} in an intermediate field $F\subseteq K\subseteq L$ if
$G_\fp\subseteq\Gal(L/K)$ (\cref{sec:defs-selmer}). Let $\mathcal K$ be a finite list of
intermediate fields finite and Galois over $F$, $\mathcal I$ a finite list of maps
$I=(u,v)\colon\R\to\R^2$ and $C_0,w\in\R$. Write $s=s_S(a)$, $s^{>}=\{\fp\in s:\Nm\fp>Z\}$ and
$s^{\le}=s\setminus s^{>}$. The class $a$ is \emph{regular} at $X$ if
\begin{enumerate}[label=(R\arabic*)]
\item $\#s\le C_0b$ and $\#s^{\le}\le b^{1/10}$;
\item $\#\{\fp\in s:\tau\le\ell(\fp)\le\tau+w\}\le b^{1/5}$ for every $\tau\in\R$;
\item $\gamma(\fp)\ne\gamma(\fq)$ for distinct $\fp,\fq\in s^{>}$;
\item $\prod_{\fp\in s^{>}}Z\varrho^{\gamma(\fp)+1}\cdot\prod_{\fp\in s^{\le}}\Nm\fp\cdot
m_S(\mathrm{loc}_Sa)^{-1}\le X$;
\item $\#\{\fp\in s^{>}:u(b)\le\ell(\fp)\le v(b),\ \fp\text{ splits in }K\}\ge(v(b)-u(b))/(8[K:F])$
for all $K\in\mathcal K$, $I\in\mathcal I$.
\end{enumerate}
For $\delta>0$ the list $\mathcal I$ is \emph{$\delta$-admissible} if for every $I\in\mathcal I$ and
all large $b$ one has $b^{0.35}\le u(b)$, $v(b)\le0.9b$ and $\delta b^{0.35}\le v(b)-u(b)$.

For the grid, a \emph{shape} is a triple $\sigma=(\xi,t,e)$ of $\xi\in\Xi_S$, a finite set $t$ of
primes and a list $e=((k_1,\epsilon_1),\dots,(k_n,\epsilon_n))$ with $k_i\in\Z$ and
$\epsilon_i\colon\{1,\dots,\#\mathcal K\}\to\{0,1\}$. It is \emph{valid} if the cell indices
$k_i$ are nonnegative and strictly increasing, both conditions vacuous for the empty list, and
every $\fq\in t$ has $\fq\notin S$, $\Nm\fq\le Z$. Its \emph{tuples} $T(\sigma)$ are, if $\sigma$ is
valid, the lists $(\fp_1,\dots,\fp_n)$ with $\fp_i\notin S$, $\Nm\fp_i>Z$, $\gamma(\fp_i)=k_i$ and
$\fp_i$ split in the $m$-th field of $\mathcal K$ exactly when $\epsilon_i(m)=1$; and
$T(\sigma)=\emptyset$ otherwise. Its \emph{fibre} over a list $\boldsymbol\fp=(\fp_1,\dots,\fp_l)$ of
primes is $\mathcal F(\sigma,\boldsymbol\fp)=\{a:s_S(a)=t\cup\{\fp_1,\dots,\fp_l\},\ \mathrm{loc}_Sa=\xi\}$. The
shape is \emph{regular} if it is valid and (R1)--(R5) hold with $\#t+n$, $\#t$,
$\#\{\fq\in t:\tau\le\ell(\fq)\le\tau+w\}+\#\{i:\tau\le\lambda(k_i)\le\tau+w\}$,
$\prod_iZ\varrho^{k_i+1}\cdot\prod_{\fq\in t}\Nm\fq\cdot m_S(\xi)^{-1}$ and
$\#\{i:u(b)\le\lambda(k_i)\le v(b),\ \epsilon_i(m)=1\}$ in place of the corresponding quantities
of $a$ ((R3) being dropped). Put $\mathrm{size}(k)=\lceil2[F:\Q]Z\varrho^{k+1}\rceil$. Grids of
ideals and of twists, along which the first-layer Selmer groups are identified with subgroups of one
fixed module and agree on each grid class, are introduced by Smith \cite[Definition~4.7 and Proposition~4.8, pp.~25--26]{Smith2023I}.

\begin{proposition}\label{prop:detection}
\begin{enumerate}[label=(\roman*)]
\item For every number field $F$ and $X\in\N$ the set $\cX_F(X)$ is finite, and there are
$c,C>0$ with $cX\le\#\cX_F(X)\le CX$ for all large $X$.
\item Let $\mathcal K$ be as above, $\delta>0$ and $\mathcal I$ $\delta$-admissible. There are
$C_0,w>0$ such that for every $\nu\in\N$ there is $C_2$ with
$\Prob{\cX_F}(a\text{ is not regular at }X)(X)\cdot b^\nu\le C_2$ for all large $X$, and for every
$h\in\N$ there is $C_2$ with $\Mean{\cX_F}\bigl((1+\omega_S)^{2h}\bigr)(X)\le C_2(1+b)^{2h}$ for all
large $X$.
\item Let $K$ be an intermediate field finite and Galois over $F$, and $U$ a finite
$\F_2$-vector space on which $G$ acts additively with open stabilizers, trivially on $\Gal(L/K)$
and trivially on the inertia group of $\fP_\fp$ for every $\fp\notin S$. Let $\varphi(\fp)$ be a
Frobenius at $\fP_\fp$ for every $\fp$. There are $c,C_1>0$ such that for all large $X$ at most
$C_1Xe^{-cb}$ classes $a\in\cX_F(X)$ have $\#s^{\le}\le b^{1/10}$ and admit a locally constant
$z\colon G\to U$ with $z(gh)=z(g)+gz(h)$, $z\ne0$ on $\Gal(L/K)$, $z=0$ on the inertia group of
$\fP_\fp$ for every $\fp\notin S$ with $\ord_\fp(d_a)$ even or $\Nm\fp>Z$, and
$z(\varphi(\fp))=0$ for every $\fp\in s^{>}$ that splits in $K$.
\item Let $\mathcal K,\delta,\mathcal I$ be as in (ii) and $C_0,w>0$. There is $X_0\in\N$ such
that for every $X\ge X_0$: (a) for every shape $\sigma$,
$\boldsymbol\fp\in T(\sigma)$ and $a\in\mathcal F(\sigma,\boldsymbol\fp)$, $a$ is regular at $X$ if
and only if $\sigma$ is regular, and then $D(a)\le X$; (b) there are finitely many regular shapes,
and for each of them $T(\sigma)$ and all its fibres are finite; (c) for every
$f\colon\cX_F\to\C$,
\[
\finsum_{a\in\cX_F(X)\text{ regular}}f(a)=\finsum_{\sigma\text{ regular}}\
\finsum_{\boldsymbol\fp\in T(\sigma)}\ \finsum_{a\in\mathcal F(\sigma,\boldsymbol\fp)}f(a).
\]
\item For $k\in\N$ and $\theta\colon\N\times\N\to\R$ let $Q(X,a)$ say that some $\fp\in s^{>}$ has
$\lambda(\gamma(\fp))=\theta(X,i)$ for some $i<k$. For every $\nu\in\N$ there is $A$ with
$\#\{a\in\cX_F(X):Q(X,a)\}\,b^\nu\le AX$ for all large $X$; hence
$\Prob{\cX_F}(Q(X,\cdot))(X)\to0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By the parity of the discriminant exponents (\cref{sec:sample-estimates}), $e_\fp(a_\fp)=1$ at
every nondyadic $\fp$ with $\ord_\fp(d_a)$ odd, so $D(a)\le X$ confines $a$ to the finite group of classes with even valuations outside the
dyadic primes and the primes of norm at most $X$. Summing \eqref{eq:law-single} over $\xi\in\Xi_S$
gives $\#\cX_F(X)/X\to c_S\sum_{\xi}m_S(\xi)>0$.
The support estimates used below are proved in \cref{sec:sample-estimates}.

(ii) For $h=0$ the mean in the second bound is $1$ on every nonempty sample and $0$ on the empty
one, so $C_2=1$ serves. The rest of (ii) is proved in \cref{sec:sample-estimates}.

(iii) Put $t=s^{\le}$, $d=[K:F]$. On $\Gal(L/K)$ the action on $U$ is trivial, so $z$ restricts
to a homomorphism there, and for $h\in\Gal(L/K)$ the crossed relation gives $z(ghg^{-1})=gz(h)$. A
linear $\mu\colon U\to\F_2$ with $\mu\circ z\ne0$ on $\Gal(L/K)$ makes $(\mu\circ z)|_{\Gal(L/K)}$ a
nonzero quadratic character of $K$, unramified outside the primes $Z_t$ above $S\cup t$, since $z$
vanishes on the inertia groups above the other primes and on their conjugates. At $\fp\in s^{>}$
split in $K$, $z(\varphi(\fp))=0$ and this relation give $z=0$ at the Frobenius elements of all
primes of $K$ above $\fp$. The square classes of $K$ with odd valuations only above $S\cup t$ number
at most $\#P(K)\,2^{d(\#S+\#t)}$, with $P(K)$ the classes of everywhere even valuation; by Kummer
theory and \cref{prop:reciprocity}(b) the character yields a nonprincipal quadratic ray character
$\chi$ of $K$ with modulus supported on $Z_t$, taken from a set $H(t)$ of at most $D_0^{1+\#t}$
characters of logarithmic modulus at most $D_0b^9$, and no prime of $K$ above a split $\fp\in s^{>}$ has $\chi=-1$. In \eqref{eq:P} at $Y=\exp(\exp(b/2))$ the term
$E(\fm_\chi)$ is $O_{K,S}(1+b^{1/10})$ and the logarithmic modulus term $O_{K,D_0}(\log b)$, both
$o(b)$, so the primes of $K$ with $\chi=-1$ have reciprocal sum at least $b/4-o(b)$. Those above
nonsplit primes of $F$ contribute $O_K(1)$, and those of norm at most $Z$ contribute $O_K(\log b)$.
Each split prime of $F$ detected by $\chi$ accounts for at most $d$ summands of its norm, so these
primes of $F$ have reciprocal sum at least $b/(8d)$ for large $X$, and the other primes $P_\chi$ of
$F$ of norm in $(Z,X]$ have $\prod_{P_\chi}(1+\Nm\fp^{-1})\ll e^{-b/(8d)}\log X$. As $\log\Nm t\le b^9\le\frac12\log X$,
\eqref{eq:sample-log} with $Y=X/\Nm t$ counts the supports $t\cup s'$, $s'\subseteq P_\chi$, by
$O(Xe^{-b/(8d)}/\Nm t)$. Summing over $\chi$ and $t$ with
$\sum_tD_0^{1+\#t}/\Nm t\le D_0\prod_{\Nm\fp\le Z}(1+D_0/\Nm\fp)\ll b^{8D_0}\le e^{b/(16d)}$, using
\eqref{eq:sample-boundary} and the fibre bound of \cref{sec:sample-estimates}, gives (iii) with
$c=1/(16d)$.

(iv) Suppose $\boldsymbol\fp\in T(\sigma)$ and $a\in\mathcal F(\sigma,\boldsymbol\fp)$. Then $s^{\le}=t$
and $s^{>}$ consists of the listed primes $\fp_i$, with $\ell(\fp_i)=\lambda(k_i)$ and the splitting
prescribed by $\epsilon_i$. The regularity conditions for $a$ and for $\sigma$ therefore agree term
by term, and if they hold, (R4) and \eqref{eq:sample-boundary} give $D(a)\le X$; this is (a).
Regular shapes have $\#t+n\le C_0b$, $\Nm\fq\le Z$ for $\fq\in t$ and $0\le k_i\le2e^{2b}$, and each
cell contains finitely many primes, so there are finitely many regular shapes and each $T(\sigma)$
is finite; the fibres are finite as the parity map has finite kernel (\cref{sec:sample-estimates}). A regular $a$ lies in exactly
one fibre, its large primes being ordered by their distinct cells, which gives (c).

(v) For each $i<k$ the primes with $\lambda(\gamma(\fp))=\theta(X,i)$ lie in one cell, so $Q$ holds
for $O(kXe^{-b})$ classes.
\end{proof}

\subsection{The first moment of full columns}\label{sec:first}


Fix a datum $(F,L,n,\rho,S,C,\beta)$ and a low datum $d=(T,v)$ of \cref{sec:lattice}. Put $\bar V=T/2T$,
$\bar V^\vee=\Hom(\bar V,\F_2)$, $\mathcal M=\mathcal M_d$, $\mathcal M^\vee=\Hom(\mathcal M,\F_2)$ with
$(g\lambda)(m)=\lambda(g^{-1}m)$, and let $\F_2$ carry the trivial action. Let $K_0=K_T$ and
$K_1(d)=K_d$ be the residual and reference fields, $S'\supseteq S$ the enlarged set,
and $\mathrm{Rep}_k(a)=\mathrm{Rep}_k(d,a)$, all as in \cref{sec:lattice}; for $j\in\N$ the \emph{level field} $K_{d,j}$ is the fixed field of the subgroup
generated by the $g$ in the set defining $K_d$ with $(\rho(g)-1)T\subseteq2^{j+5}T$ that fix a
primitive $2^{j+5}$-th root of unity. $I_\fq$ is the inertia group at $\fP_\fq$, and
$b$, splitting, the odd support $\mathfrak S_a$ and its small and large primes are as in \cref{sec:lattice}. Let
\[
U_d(X,a)=\#\{\theta\in\mathrm{Rep}_2(a):\theta\equiv v\bmod 2,\ \theta\text{ full}\},\qquad
H_d(a)=\#\mathrm{Rep}_1(a).
\]

A class $a$ is \emph{detection good} at $X$ if there is no detection event at $(X,a)$ (\cref{sec:lattice}) for
$(K_0(T'),T'/2T')$ with $T'$ low, nor for $(K_1(d),\bar V^\vee)$, $(K_1(d),\mathcal M)$,
$(K_1(d),\mathcal M^\vee)$ with $d$ having a reference pair. With the maps $R_{\fp,\bar V}$ of
\cref{lem:sections}, fixed once for each low datum, the class $a$ has \emph{small rank} at
$X$ if for every low datum $d$ with a reference pair and all $\ell_{\mathfrak t}\in \bar V^\vee$ indexed by primes:
when $\ell_{\mathfrak t}\circ\varphi_{\mathfrak t}=\ell_{\mathfrak t}$ for all small $\mathfrak t$ and
$\sum_{\mathfrak t\text{ small}}\ell_{\mathfrak t}(R_{\fp,\bar V}(s)(\varphi_{\mathfrak t}))=0$ for all $s\in \bar V$ and all large
$\fp$ split in $K_1(d)$, then $\ell_{\mathfrak t}=0$ for all small $\mathfrak t$.

\begin{lemma}\label{lem:sections}
For every datum and every low datum $d$ there are additive maps $R_{\fp,W}\colon W\to\{G\to W\}$,
for all primes $\fp$ and $W\in\{\bar V,\bar V^\vee,\mathcal M,\mathcal M^\vee,\F_2\}$, such that:
\begin{enumerate}[label=(\roman*)]
\item for every $\fp\notin S'$ not above $2$ and every $t\in W$ with $\varphi_\fp t=t$, the map
$R_{\fp,W}(t)$ is a locally constant crossed homomorphism with $R_{\fp,W}(t)(\tau_\fp)=t$ and
$R_{\fp,W}(t)(I_\fq)=0$ for every $\fq\notin S'$, $\fq\ne\fp$;
\item for every $\fp\notin S'$ not above $2$ split in $K_1(d)$, every $s\in \bar V$ and every place $w$
old for $S'$ there is $x\in \bar V$ with $R_{\fp,\bar V}(s)(g)=gx-x$ for all $g\in G_w$;
\item $R_{\fp,\mathcal M}(s,0)(g)=(R_{\fp,\bar V}(s)(g),0)$ for all $\fp$, $s\in \bar V$ and $g\in G$.
\end{enumerate}
Fix such maps for every low datum. Then every class that is detection good at $X$ has small rank
at $X$ for these maps, for every $X\in\N$.
\end{lemma}

\begin{proof}
Fix $\fp\notin S'$ odd and $t$ with $\varphi_\fp t=t$. Let $K$ be the fixed field of the closed
subgroup $H$ generated by $\varphi_\fp$ and $\Gal(L/K_0)$, and $\fq$ the prime of $K$ below
$\fP_\fp$. As $\fp\notin S$ is unramified in $K_0$, $G_\fp\subseteq H$; and, as $\Gal(L/K_0)$ acts
trivially on each $W$ (the column $v$ vanishes there), $t$ is fixed by $\Gal(L/K)$. As
every ideal class of $K$ contains an ideal supported above $S'$, there is $\alpha\in K^\times$ with
$\ord_{\mathfrak r}\alpha=1$ for $\mathfrak r=\fq$ and $0$ for the other primes $\mathfrak r$ of $K$ not above $S'$. Transfer
the character of $K(\sqrt\alpha)/K$ times $t$ from $\Gal(L/K)$ to $G$: for left coset
representatives $r$ of $G/\Gal(L/K)$ write $gr=r'h_r$ and put
$c(g)=\sum_r r'\bigl(\chi_\alpha(h_r)t\bigr)$, with $\chi_\alpha$ additive; reindexing gives the
crossed equation. With representatives along the orbits $r,\tau_\fp r,\dots,\tau_\fp^{N-1}r$ of $\tau_\fp$ on
$G/\Gal(L/K)$, and $r=1$ for the coset $\Gal(L/K)$, an orbit contributes to $c(\tau_\fp)$ only
$\chi_\alpha(r^{-1}\tau_\fp^Nr)$ times a translate of $t$, with $r^{-1}\tau_\fp^Nr$ in the inertia
group of $r^{-1}\fP_\fp$; for $r\notin\Gal(L/K)$ this prime lies above a prime of $K$ other than
$\fq$ (as $G_\fp\subseteq\Gal(L/K)$), where $\chi_\alpha$ is unramified, so the term is $0$. As the
decomposition group of $\fq$ is $G_\fp$, $\fq$ has local degree one over $\fp$, and $\tau_\fp$,
which generates the maximal pro-$2$ quotient of the tame inertia group of $K_\fq=F_\fp$, moves
$\sqrt\alpha$; hence $c(\tau_\fp)=t$. By the
restriction--corestriction formula, the restriction of $c$ to a subgroup $J$ of $G$ is a
coboundary whenever $\chi_\alpha$ is trivial on every $H\cap r^{-1}Jr$; in particular $c$ is a coboundary, hence zero, on $I_\fq$ for odd
$\fq\notin S'$, $\fq\ne\fp$.

If $\fp$ splits in $K_1(d)$, every $S'$-unit $u$ of
$K\subseteq K_0$ has $\sqrt u\in K_1(d)$, fixed by $G_\fp$, so $u$ is
a square in $K_\fq$. By \cref{prop:reciprocity}(c) over $K$, with the primes above $S'$, the generator $\alpha$ can then be chosen to
be a square at every prime above $S'$ and at every infinite place, and the restriction property
of $c$ gives (ii). When $d$ has a reference pair $(a^0,\theta^0)$, the set $E$ of $g$ defining
$K_1(d)$ is stable under conjugation: the conditions $(\rho(g)-1)T\subseteq4T$,
$\chi_{a^0}(g)=1$ and $g\in\Gal(L/K_0)$ are; for $g\in E$ the twisted action on $T/4T$ is trivial,
so the crossed relation gives $\theta^0(hgh^{-1})=\theta^0(h)+h\theta^0(g)+hg\theta^0(h^{-1})
=\theta^0(h)+h\theta^0(h^{-1})=\theta^0(1)=0$ for $h\in G$; and $h$ permutes the square roots of
the $S'$-units of $K_0$, which is Galois over $F$. As $E$ contains an open neighbourhood of $1$, the
subgroup it generates is open and normal, so $K_1(d)$ is finite and Galois over $F$. It is
unramified outside $S'$: for $\fq\notin S'$ the inertia group of $\fP_\fq$ lies in $E$, as $\rho$ and
$\chi_{a^0}$ are trivial on it ($a^0$ has even valuation at $\fq$ by the last property of $S'$),
$\theta^0$ vanishes on it (\cref{lem:local-images}(i)) and the square roots of the $S'$-units are
unramified above $\fq$. The pairs $(t,c)$ with these properties form an $\F_2$-subgroup projecting onto $W^{\varphi_\fp}$;
a linear right inverse, extended to $W$, is $R_{\fp,W}$ (put $R_{\fp,W}=0$ for $\fp\in S'$ or
dyadic). For $W=\mathcal M$ put
$R_{\fp,\mathcal M}(s,e)=(R_{\fp,\bar V}(s-es_1),0)+e\,Y$, where $Y$ is a section value at a vector $(s_1,1)$
fixed by $\varphi_\fp$ when one exists; if there is no such vector, take $s_1=0$ and $Y=0$, the
only fixed vectors then having last coordinate zero. This gives (i) and (iii) for $\mathcal M$.

For the second assertion let $(\ell_{\mathfrak t})$ be as in the definition of small rank and suppose
$\ell_{\mathfrak t_0}\ne0$. Put $z=\sum_{\mathfrak t\text{ small}}R_{\mathfrak t,\bar V^\vee}(\ell_{\mathfrak t})$, a locally
constant crossed homomorphism into $\bar V^\vee$ by (i), with $z(\tau_{\mathfrak t})=\ell_{\mathfrak t}$ and $z(I_\fq)=0$
for $\fq\notin S'$ not small. Let $\fp$ be large and split in $K_1(d)$, and $s\in \bar V$; then
$\varphi_\fp$ fixes $s$. The cup product of $u=R_{\fp,\bar V}(s)$ and $z$ is a coboundary at every old
place, since $u$ is one there by (ii). At an odd $\fq\notin S'$ let $e_\fq\in\F_2$ be $0$ if the
cup is a coboundary on $G_\fq$ and $1$ otherwise. By the tame presentation of $G_\fq$,
\[
e_\fq=z(\tau_\fq)\bigl(u(\varphi_\fq)\bigr)\ \text{if $u$ is unramified at $\fq$},\qquad
e_\fq=z(\varphi_\fq)\bigl(u(\tau_\fq)\bigr)\ \text{if $z$ is unramified at $\fq$},
\]
and $e_\fq=0$ if both are. The only odd primes outside $S'$ at which $u$ or $z$ ramifies are $\fp$
and the small $\mathfrak t$, so \cref{prop:reciprocity}(e), applied to this cup product, gives
\[
\sum_{\mathfrak t\text{ small}}\ell_{\mathfrak t}\bigl(R_{\fp,\bar V}(s)(\varphi_{\mathfrak t})\bigr)+z(\varphi_\fp)(s)=0 .
\]
The sum vanishes by hypothesis, so $z(\varphi_\fp)=0$. As $K_1(d)$ is unramified outside $S'$,
$\tau_{\mathfrak t_0}$ fixes $K_1(d)$, and $z(\tau_{\mathfrak t_0})\ne0$: $z$ is a detection event
for $(K_1(d),\bar V^\vee)$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:fibres}
Let $d$ be a low datum, $X\in\N$ and $a\in\cX_F$.
\begin{enumerate}[label=(\roman*)]
\item If $U_d(X,a)>0$, then $H_d(a)\le2^{n(n+1)}U_d(X,a)$.
\item The number of full $c\in\mathrm{Rep}_3(a)$ with $c\equiv v\bmod2$ is at most
$U_d(X,a)H_d(a)$.
\item $2^{s(a)}\le H_d(a)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Fix a full $\theta$ counted by $U_d(X,a)$. As $\#\mathcal M\le2^{n+1}$, the orbit vectors
$(gs_\fp+v(g),1)$ of a set $W$ of at most $n+1$ large primes generate $\mathcal M$. On the group $\mathrm{Rep}_1(a)$ the map
$\psi\mapsto(\psi(\tau_\fp))_{\fp\in W}$ has image of size at most $(\#\bar V)^{n+1}\le2^{n(n+1)}$, and
on its kernel $\psi\mapsto\theta+2\psi$ is injective with full values counted by $U_d(X,a)$.

(ii) Fullness reads only the inertia labels modulo two, so the reductions modulo four of such $c$
are counted by $U_d(X,a)$, and over each, for a fixed $c_\theta$, $c\mapsto(c-c_\theta)/4$ injects
into $\mathrm{Rep}_1(a)$.

(iii) $B_a$ is finite-dimensional (\cref{prop:extraction}(a)). Let $Z$ be the space of
continuous cocycles for $\chi_a\rho$ with classes in $B_a$ and $R$ the set of reductions modulo
$2T$ of its $T$-valued elements; they lie in $\mathrm{Rep}_1(a)$, so $\#R\le H_d(a)$. Nonzero
$T$-valued multiples $u_1,\dots,u_{s(a)}\in Z$ of lifts of a basis of $B_a$, which exist as the
values form compact sets, are independent modulo coboundaries, and the argument of the proof of
\cref{lem:linear-bound}, with $Z$, its $T$-valued elements and $R$
in place of $Z$, $Z_0$ and $R$ there, gives $2^{s(a)}\le\#R$.
\end{proof}

Fix a low datum $d$ with a
reference pair, $a\in\cX_F$ and $X$. Let $Z(d)$ be the finite set of locally constant crossed
homomorphisms $z_S\colon G\to \mathcal M$ with $z_S(I_\fq)=0$ for all $\fq\notin S'$. A \emph{label} is a map
$m\colon\mathfrak S_a\to \mathcal M$, $m_\fp=(s_\fp,e_\fp)$. For $\fp\in\mathfrak S_a$ and $z_S\in Z(d)$ write
$(x_1,x_2)=z_S(\varphi_\fp)+\sum_{\fq\in\mathfrak S_a}R_{\fq,\mathcal M}(m_\fq)(\varphi_\fp)$ and
$y_\fp(m)=x_1+x_2s_\fp-o_\fp(s_\fp)$, with $o_\fp$ as in \eqref{eq:4}. A label is \emph{small} if $e_\fp=1$ and
$v(\varphi_\fp)=(\varphi_\fp-1)s_\fp$ for all $\fp\in\mathfrak S_a$ and $y_\fp(m)\in(\varphi_\fp-1)\bar V$ for all
small $\fp$; \emph{full} if moreover the vectors $gm_\fp$, $\fp$ large, $g\in G$, generate $\mathcal M$; and
it lies in the \emph{label set} $\mathcal L(z_S)$ if it is full and $y_\fp(m)\in(\varphi_\fp-1)\bar V$ for
all $\fp\in\mathfrak S_a$. Let $A_\fp\subseteq \bar V^\vee$ be the annihilator of $(\varphi_\fp-1)\bar V$. A \emph{dual
tuple} is a family $\ell=(\ell_\fp)$ over the large $\fp$ with $\ell_\fp\in A_\fp$; with a label $m$
put $\lambda_\fp(x,e)=\ell_\fp(x)+e\,\ell_\fp(s_\fp)$. Let $c_X(\fp)=\log\log\Nm\fp$ if $\Nm\fp\le Z$ and $c_X(\fp)=\log\log(Z\varrho^{\gamma(\fp)})$ otherwise, as in \cref{sec:sample}. For $D_*\in\R$, primes are
\emph{far} if $\lvert c_X(\fp)-c_X(\fq)\rvert\ge D_*$, and the \emph{matching set} $\Lambda_m$ is the set
of dual tuples with
\begin{equation}\label{eq:5}
\lambda_\fq(\sigma m_\fp)=\lambda_\fp(\sigma^{-1}m_\fq)\qquad\text{for all far large }\fp,\fq
\text{ and all }\sigma\in G .
\end{equation}
Finally $\mathrm{off}(z_S)=\sum_{m}\sum_{\ell\notin\Lambda_m}(-1)^{\sum_\fp\ell_\fp(y_\fp(m))}$, the
outer sum over full labels and the inner over dual tuples.

\begin{lemma}\label{lem:matching}
Let $D_*\in\R$ and $m\colon\mathfrak S_a\to \mathcal M$. Let $J_1,J_2$ be sets of large primes such that for $r=1,2$
the vectors $\sigma m_\fp$, $\fp\in J_r$, $\sigma\in G$, generate $\mathcal M$, and every large $\fq$ is far
from all of $J_1$ or from all of $J_2$. Then the number of dual tuples in $\Lambda_m$ is at most
$(\#\mathcal M^\vee)^{2\cdot2^{\#\mathcal M}}$. If only $J_1$ is given, and for each $\fp\in J_1$ at most $W$ large
primes are not far from $\fp$, the number is at most $(\#\mathcal M^\vee)^{2^{\#\mathcal M}(W+1)}$.
\end{lemma}

\begin{proof}
As $\lambda_\fp(x,0)=\ell_\fp(x)$, the map $\ell\mapsto(\lambda_\fp)$ is injective. Each $J_r$
contains $I_r$ with $\#I_r\le2^{\#\mathcal M}$ whose orbit vectors generate $\mathcal M$. If $\fq$ is far from all of $I_r$, then by \eqref{eq:5} $\lambda_\fq$ is fixed on the
generators $\sigma m_\fp$, $\fp\in I_r$, by the $\lambda_\fp$, $\fp\in I_r$. So the count is at
most $(\#\mathcal M^\vee)^{\#(I_1\cup I_2)}$, and for one set at most $(\#\mathcal M^\vee)^{\#I'}$ with $I'$ the union
of $I_1$ and the at most $2^{\#\mathcal M}W$ primes not far from a point of $I_1$.
\end{proof}

Let $\mathcal R(X)$ be the set of finite sets $U$ of primes with $U=\mathfrak S_a$ for some $a$ that are
regular supports, in the sense of \cref{sec:sample}, for some $\xi\in\Xi_{S'}$, with the fields,
intervals and constants of $\mathcal G(X)$; for $U\in\mathcal R(X)$ fix $a_U$ with $\mathfrak S_{a_U}=U$. For
$k\ge7$ let $\mathcal I_k$ consist of the $k$ windows
$b^{0.35}+[i,i+1](b^{0.45}-b^{0.35})/k$, $0\le i<k$, and $[b^{0.72},b^{0.76}]$, $[b^{0.84},b^{0.9}]$, and
let $\mathcal R_k(X)\subseteq\mathcal R(X)$ consist of the $U$ that are moreover regular supports for
the fields $K_{d',k+1}$ ($d'$ with a reference pair), the windows of $\mathcal I_k$ and fixed
level-$k$ constants of the same kind. For $I\in\mathcal I_k$ and $w\in \bar V$ let
$\mathrm{off}_{I,w}(z_S)$ be defined as $\mathrm{off}(z_S)$ with the outer sum restricted to full
labels with $s_\fp\ne w$ at every large $\fp$ with $c_X(\fp)\in I$ split in $K_{d,k+1}$.

\begin{lemma}\label{lem:separation}
For every datum and every low datum $d$ with a reference pair the following hold, where $a=a_U$ and
$\fp$ runs over the large primes of $U$.
\begin{enumerate}[label=(\roman*)]
\item There are $D_*,C\in\R$ such that for all large $X$
\[
\finsum_{U\in\mathcal R(X)}\one_{\text{small rank}}(a_U)\sum_{z_S\in Z(d)}
\frac{\mathrm{off}(z_S)}{\prod_\fp\#A_\fp}\le CX .
\]
\item For every $k\ge7$, $I\in\mathcal I_k$, $w\in \bar V$ and $N\in\N$ there are $D_*,C\in\R$ such that
the same sum over $\mathcal R_k(X)$ with $\mathrm{off}_{I,w}$ in place of $\mathrm{off}$ is at most
$CXb^{-N}$ for all large $X$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The large primes of a regular support have distinct cells $\gamma(\fp)$, hence distinct values $c_X(\fp)$. For each unmatched pair
$(m,\ell)$ choose the first far pair of large primes, in the order of the cells, at which
\eqref{eq:5} fails for some $\sigma$, and call its prime of smaller cell $\fp$ (the row) and the
other $\fq$ (the column). Delete $\fp,\fq$, keeping their cells, labels and dual values; these and
the remaining support $U'$ determine the reinsertion, and that no earlier pair offends is a
condition on labels and dual values. With $U'$, $z_S$ and all labels and dual values fixed, the
term is a product $w\,u(\fp)v(\fq)(-1)^{\pi(\fp,\fq)}$ with $\lvert u\rvert,\lvert v\rvert\le1$ and
$\pi(\fp,\fq)=\lambda_\fp(R_{\fq,\mathcal M}(m_\fq)(\varphi_\fp))+\lambda_\fq(R_{\fp,\mathcal M}(m_\fp)(\varphi_\fq))$,
where the weight $w$ collects the regularity of $U'\cup\{\fp,\fq\}$, small rank, fullness and the
first-pair condition.

Partition the possible row primes by their cell, their splitting bits in the reference fields
$K_{d'}$ for every low datum $d'$, and, for each $\mathfrak r\in U'$, the maps
\[
s\longmapsto R^{d'}_{\fp,\bar V_{d'}}(s)(\varphi_{\mathfrak r})\quad\text{for every }d',\qquad
R^d_{\fp,\mathcal M_d}(m_\fp)(\varphi_{\mathfrak r}),
\]
where $R^{d'}$ are the maps of \cref{lem:sections} for $d'$ and $\bar V_{d'}$ the residue of its lattice;
do the same for the column primes. For fixed $U'$ the number of records is at most $C^{1+\#U'}$.
Call the values of the two displayed maps the vector and the extended readings of $\fp$.
With $U'$, $z_S$, the cells, labels and dual values fixed, the conditions and the terms of the phase
depend on the two moving positions as follows.
\begin{center}
\begin{tabular}{lll}
condition or term & row $\fp$ & column $\fq$\\\hline
first Frobenius equation at $\fp$, at $\fq$ & $\fp$ alone & $\fq$ alone\\
first offending pair & cell & cell\\
fullness & none & none\\
regularity of $U'\cup\{\fp,\fq\}$ & cell, splitting bits & cell, splitting bits\\
small-prime label equations & extended readings & extended readings\\
small-rank test & splitting bits, vector readings & splitting bits, vector readings\\
phase terms in $u(\fp)$, $v(\fq)$ & $\fp$ alone & $\fq$ alone\\
the two evaluations in $\pi(\fp,\fq)$ & both & both
\end{tabular}
\end{center}
So within a record rectangle only $\pi(\fp,\fq)$ involves both moving positions. Refine the partition of the rows by the restrictions of
$R_{\fp,\mathcal M^\vee}(\lambda_\fp)$ to the old decomposition groups, and that of the columns by the
restrictions of $R_{\fq,\mathcal M}(m_\fq)$ there, which take boundedly many values.
For two choices $(\fp,\fq)$ and $(\fp',\fq')$ in one record rectangle compare the global cups
\[
R_{\fp,\mathcal M^\vee}(\lambda_\fp)\smile R_{\fq,\mathcal M}(m_\fq),\qquad
R_{\fp',\mathcal M^\vee}(\lambda_{\fp'})\smile R_{\fq',\mathcal M}(m_{\fq'}).
\]
Their old restrictions agree, so their sum is a coboundary at every old place. By the
tame formula in the proof of \cref{lem:sections} the tame errors of the first are $\lambda_\fp(R_{\fq,\mathcal M}(m_\fq)(\varphi_\fp))$ at
$\fp$ and $R_{\fp,\mathcal M^\vee}(\lambda_\fp)(\varphi_\fq)(m_\fq)$ at $\fq$, those of the second likewise,
and all other odd primes outside $S'$ give $0$.
\Cref{prop:reciprocity}(e) for the sum shows that the four errors add up to $0$, so
$\lambda_\fp(R_{\fq,\mathcal M}(m_\fq)(\varphi_\fp))+R_{\fp,\mathcal M^\vee}(\lambda_\fp)(\varphi_\fq)(m_\fq)$ is constant
on the rectangle.
Partition the columns further by the image of $\varphi_\fq$ in $\Gal(K_0/F)$, and let $K'$ be the
fixed field of the closed subgroup generated by $\varphi_\fq$ and $\Gal(L/K_0)$. This subgroup
contains $G_\fq$, as $\fq\notin S$ is unramified in $K_0$, so the prime $\fq'$ of $K'$ below $\fP_\fq$
has relative degree one over $\fq$, $\Nm\fq'=\Nm\fq$ and $\varphi_\fq$ is a Frobenius at $\fq'$;
distinct columns give distinct such primes, and the sum over the columns is a sum over primes of
$K'$ of degree one. By the first Frobenius equation $m_\fq$, and with it $\lambda_\fq$
($\ell_\fq\in A_\fq$), is fixed by $\varphi_\fq$, and both are fixed by $\Gal(L/K_0)$, which acts
trivially on $\mathcal M$ and $\mathcal M^\vee$. Evaluation against them turns the crossed homomorphisms $R_{\fp,\mathcal M}(m_\fp)$ and $R_{\fp,\mathcal M^\vee}(\lambda_\fp)$ into the
character
$\psi_\fp(h)=\lambda_\fq(R_{\fp,\mathcal M}(m_\fp)(h))+R_{\fp,\mathcal M^\vee}(\lambda_\fp)(h)(m_\fq)$ of $\Gal(L/K')$,
and $\pi(\fp,\fq)$ is, up to a constant, $\psi_\fp(\varphi_\fq)$. By \cref{lem:sections},
$\psi_\fp$ is locally constant and vanishes on inertia above every prime $\mathfrak r\notin S'$ with
$\mathfrak r\ne\fp$; at a conjugate $k\tau_\fp k^{-1}$ the crossed relations and the trivial action
of inertia give the value $\lambda_\fq(km_\fp)+\lambda_\fp(k^{-1}m_\fq)$, the discrepancy of
\eqref{eq:5} at $\sigma=k$; and its ray modulus over the fixed field $K'$ has norm at most $(C\Nm\fp)^{[K':F]}$. Since the pair offends,
$\psi_\fp$ ramifies above $\fp$, so different rows give different nontrivial characters.
Passing to ray characters of $K'$ by \cref{prop:reciprocity}(b), \cref{lem:rectangle} over $K'$,
with $n'$ a bound for the finitely many degrees $[K':\Q]$, bounds the double sum over rows of norm
at most $A$ and columns in $[B,2B]$, with bounded weights, by $KAB(1+\log B)^{n'}/\sqrt A$ once $B\ge A^E$ with $E$ large enough to absorb the second term of
\eqref{eq:R}; the choice
$D_*=\log(2(E+1))$ makes far cells satisfy $B\ge A^E$. Summing over cells and records gives at most
$e^{O(b)}C_3^{\#U'}(X/\prod_{\mathfrak r\in U'}\Nm\mathfrak r)(1+\log X)^{n'}e^{-b^8/2}$ for each
$U'$, with $C_3$ fixed, and summing over $U'$, with $\#U'\le C_0b$ by (R1), gives at most
$Xe^{O(b^2)-b^8/2}=O(X)$.

(ii) Add to the records of each deleted prime its splitting bits in the level fields
$K_{d',k+1}$, so that level-$k$ regularity survives deletion and reinsertion. The restriction on the labels tests each prime separately, so it enters the
weights $u$, $v$, and the proof of (i) applies; its bound $Xe^{O(b^2)-b^8/2}$ is at most $CXb^{-N}$.
\end{proof}

A class $a$ has the \emph{required choices} at level $k$ and $X$ if for every low datum $d$ and every
full $\theta\in\mathrm{Rep}_2(a)$ with $\theta\equiv v\bmod2$, with inertia labels $s_\fp$, each of
the first $k$ windows of $\mathcal I_k$ contains $c_X(\fp)$ for a large $\fp$ split in $K_{d,k+1}$
with $s_\fp=0$, and there are large $\fp,\fq$ split in $K_{d,k+1}$ with $c_X(\fp)\in[b^{0.72},b^{0.76}]$,
$c_X(\fq)\in[b^{0.84},b^{0.9}]$ and $\bar\beta(s_\fp,s_\fq)=1$, where $\bar\beta$ is the reduction
modulo two of the form $c\beta$ of \cref{lem:isotropy-transfer}(b) for the lattice $T$ of $d$. It is \emph{regular at level $k$} if it is regular for the
level-$k$ fields, windows and constants of $\mathcal R_k(X)$.

\begin{proposition}\label{prop:first-moment}
Fix a datum.
\begin{enumerate}[label=(\roman*)]
\item For every low datum $d$ there is $C\in\R$ such that for all large $X$
\begin{equation}\label{eq:6}
\Mean{\cX_F}\bigl(U_d(X,\cdot)\,\one_{\mathcal G(X)}\bigr)(X)\le C .
\end{equation}
\item For every $k\ge7$ and $N\in\N$ there is $C\in\R$ such that for all large $X$
\[
\Prob{\cX_F}\bigl(a\in\mathcal G(X),\ a\text{ regular at level }k,\ a\text{ without the required
choices at level }k\bigr)(X)\,b^N\le C .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) If $d$ has no reference pair, $U_d=0$. Otherwise take $D_*$ and $C$ from
\cref{lem:separation}(i); products over $\fp$ are over the large primes of $\mathfrak S_a$. By the section
decomposition of \cref{lem:sections}, the cocycle attached to a full $\theta$ is
$z_S+\sum_{\fp\in\mathfrak S_a}R_{\fp,\mathcal M}(m_\fp)$ with $z_S\in Z(d)$ and $m_\fp$ its value at $\tau_\fp$, and
by \eqref{eq:4} the label $m$ lies in $\mathcal L(z_S)$; as $(z_S,m)$ recovers $\theta$,
$U_d(X,a)\le\sum_{z_S\in Z(d)}\#\mathcal L(z_S)$. Expanding the conditions at the large primes by
the characters $\ell_\fp\in A_\fp$ gives
$\#\mathcal L(z_S)\prod_\fp\#A_\fp\le\sum_m\#\Lambda_m+\mathrm{off}(z_S)$, the sum over full labels.

\emph{Cancellation of the small labels.} At every prime either no $s_\fp$ or exactly $\#A_\fp$
values of $s_\fp$ satisfy the first Frobenius equation, as the solutions form a coset of the kernel
of $\varphi_\fp-1$. Fix the small labels and the labels at the nonsplit large primes. By
$R_{\fp,\mathcal M}(s,0)=(R_{\fp,\bar V}(s),0)$, the second equations at the small primes define an affine map
from the split large labels to $\prod_{\mathfrak t\text{ small}}\bar V/(\varphi_{\mathfrak t}-1)\bar V$, whose
linear part is onto by small rank; so these equations divide the number of split large choices by
$\prod_{\mathfrak t}\#A_{\mathfrak t}$, cancelling the bound $\prod_{\mathfrak t}\#A_{\mathfrak t}$
for the small choices, and on small rank
\[
\#\{m\text{ full}\}\le\prod_\fp\#A_\fp .
\]

\emph{Both sets generate.} Let $J_1,J_2$ be the large primes with cells in $[0.15b,0.25b]$ and
$[0.6b,0.7b]$. If the orbit vectors of the labels on both generate $\mathcal M$, then, as $2D_*\le0.35b$ for
large $X$, every large prime is far from one of them, and \cref{lem:matching} gives
$\#\Lambda_m\le(\#\mathcal M^\vee)^{2\cdot2^{\#\mathcal M}}$.

\emph{A missed value.} Let $m$ be full while $J_r$ does not generate, and discard the second
equations at the small primes. By regularity $J_r$ contains at least $c'b$ primes split in $K_1(d)$,
at which $\varphi_\fp$ and $v(\varphi_\fp)$ are trivial, so all $\#\bar V$ first labels are allowed;
as the $(s,1)$, $s\in\bar V$, generate $\mathcal M$, one value $s$ is missing at all of them. With
the bound $(\#\bar V)^{n_s}$ at the $n_s\le b^{1/10}$ small primes,
\[
\#\{m\text{ full}:J_r\text{ does not generate}\}\le(\#\bar V)^{n_s+1}\bigl(1-(\#\bar V)^{-1}\bigr)^{c'b}
\prod_\fp\#A_\fp .
\]
With the one-set bound of \cref{lem:matching} and $W\le(\lceil2D_*/w\rceil+1)b^{1/5}$, for the width
$w$ of (R2) in $\mathcal G(X)$, each case $r=1,2$ contributes at most $\frac12$ after division by $\prod_\fp\#A_\fp$ for large $X$,
as $(1-(\#\bar V)^{-1})^{c'b}$ beats $\exp(O(b^{1/5}))$ and $(\#\bar V)^{b^{1/10}}$. Hence
$\#\mathcal L(z_S)\le(\#\mathcal M^\vee)^{2\cdot2^{\#\mathcal M}}+1+\mathrm{off}(z_S)/\prod_\fp\#A_\fp$.

This nonnegative bound depends on $a$ only through $\mathfrak S_a$. At most $C_f$ classes share an odd
support, $a\in\mathcal G(X)$ gives $\mathfrak S_a\in\mathcal R(X)$ with $a_{\mathfrak S_a}$ of small rank, and
$\#\mathcal R(X)\le C_sX$; by \cref{lem:separation}(i) the sum of $U_d(X,a)\one_{\mathcal G(X)}(a)$
over the sample is $O(X)$, and the sample has at least $cX$ elements by \cref{prop:detection}(i).

(ii) If $a$ lacks the required choices, some $d$ with a reference pair, $z_S$, $m\in\mathcal L(z_S)$,
$I\in\mathcal I_k$ and $w\in \bar V$ have $m$ missing $w$ in $I$: take $w=0$ in a failing window of the
first $k$, and otherwise $x,y$ with $\bar\beta(x,y)=1$, one of which is missed in its endpoint window.
For $a$ regular at both levels and of small rank, run the count above with $D_*$ from
\cref{lem:separation}(ii) for $(k,I,w,N)$ and all large primes as the single generating set of
\cref{lem:matching}: the factor $\exp(O(b^{1/5}))$ and the small-label loss $\exp(O(b^{1/10}))$ are
beaten by the factor $\exp(-cb^{0.35})$ of the missed value in $I$, which contains at least
$c''b^{0.35}$ split primes. So at most
$b^{-N}+\mathrm{off}_{I,w}(z_S)/\prod_\fp\#A_\fp$ labels miss $w$ in $I$, for every fixed $N$. Summing over supports as in (i), with \cref{lem:separation}(ii), over the
finitely many $d$, $I$, $w$ gives the claim.
\end{proof}

\section{Relative pairing and cube completion}\label{sec:phase}


\subsection{The relative pairing and the phase}\label{sec:phase-pairing}

Let a topological group $\Gamma$ act on an abelian group $A$ with open stabilizers, and for each $v$
in an index set let $\Gamma_v$ act likewise on $A_v$, with a continuous homomorphism
$\res_v\colon\Gamma_v\to\Gamma$ and an additive $\lambda_v\colon A\to A_v$ with
$\lambda_v(\res_v(g)x)=g\lambda_v(x)$; $\partial$ is the inhomogeneous differential. A \emph{relative
cycle} is a pair $z=(Z,(Z_v)_v)$ of locally constant $Z\colon\Gamma^3\to A$ and
$Z_v\colon\Gamma_v^2\to A_v$ with $\partial Z=0$ and $\partial Z_v=\lambda_v\circ Z\circ\res_v$; it
is a \emph{relative boundary} if $Z=\partial H$ and $Z_v=\lambda_v\circ H\circ\res_v+\partial l_v$
for locally constant $H$ and $l_v$. The quotient is the \emph{relative group} $\mathcal Q$. A
\emph{pairing} is a $\Gamma$-module $\mathcal N$ with open stabilizers and a biadditive
$\langle\,,\rangle\colon \mathcal N\times \mathcal N\to A$ with $\langle gx,gy\rangle=g\langle x,y\rangle$; it is
\emph{exact at level} $j$ if $2^jx=0$ holds exactly for $x\in8\mathcal N$. For cochains $x,y$ of degrees
$p,q$ on $\Gamma$ or on $\Gamma_v$ (acting through $\res_v$) with values in $\mathcal N$, the cup $x\smile y$
is $(g_1,\dots,g_{p+q})\mapsto\langle x(g_1,\dots,g_p),g_1\cdots g_p\,y(g_{p+1},\dots,g_{p+q})\rangle$,
and $\partial(x\smile y)=\partial x\smile y+(-1)^px\smile\partial y$. \emph{Local conditions} are
subgroups $C_v$ of locally constant crossed homomorphisms $\Gamma_v\to \mathcal N$ such that
$\lambda_v(u\smile w)$ is $\partial$ of a locally constant cochain for $u,w\in C_v$.

A \emph{lift} at level $j$ of $c\colon\Gamma\to \mathcal N$ is a locally constant $u$ with $2^ju=c$ and
$8\,\partial u=0$, with $y_v\in C_v$ such that $8(u_v-y_v)=0$, where $u_v=u\circ\res_v$; it is
\emph{full} if $\partial u=0$ and $y_v=u_v$. Its \emph{pair} is
\begin{equation}\label{eq:7}
\bigl(\partial u\smile u,\ (\lambda_v((u_v-y_v)\smile u_v))_v\bigr).
\end{equation}
For a homomorphism $\Phi\colon\mathcal Q\to\Q/\Z$ the \emph{phase} $\phi_\Phi(c)$ is $\Phi$ of the
class of the pair of a lift of $c$ whose pair is a relative cycle, chosen once, and $0$ if there is
no such lift.

\begin{lemma}\label{lem:relative-pairing}
Let $\Phi\colon\mathcal Q\to\Q/\Z$ be a homomorphism, $j\ge8$, the pairing exact at level $j$,
$c\colon\Gamma\to \mathcal N$ and $a$ a lift of $c$ at level $j$. Then the pair $z_a$ of $a$ is a relative
cycle; for every lift $b$ of $c$ at level $j$, $z_a-z_b$ is a relative boundary;
$\Phi([z_a])=\phi_\Phi(c)$; $8\phi_\Phi(c)=0$; and if $c$ has a full lift, $\phi_\Phi(c)=0$.
\end{lemma}

\begin{proof}
By exactness and $j\ge3$, $\langle x,y\rangle=0$ whenever $8x=0$ and $2^jy=0$ or conversely (F). For
$a=(u,(y_v))$ and $e=u_v-y_v$, the Leibniz rule gives $\partial Z=\partial u\smile\partial u$ and
$\partial Z_v-\lambda_v\circ Z\circ\res_v=-\lambda_v(e\smile\partial u_v)$, both $0$ by (F); so $z_a$ is a
relative cycle. For a second lift $b=(u',(y'_v))$ and $\delta=u-u'$, the same
rule and (F) give $Z_a-Z_b=\partial(\delta\smile u)$, and the local components differ by
$\lambda_v(\delta_v\smile u_v)-\partial l_v$, where $\lambda_v((y_v-y'_v)\smile y_v)=\partial l_v$
because $C_v$ are local conditions; so $z_a-z_b$ is the relative boundary of $(\delta\smile u,(-l_v)_v)$. The remaining assertions follow, as
$8z_a=0$ and the pair of a full lift is $0$.
\end{proof}

Fix a datum $(F,L,n,\rho,S,C,\beta)$ as in \cref{thm:generating} and a low datum
$d=(T,v_d)$ of \cref{sec:lattice}. Put $T_m=T/2^mT$, with
reductions $\pi_{m,l}$ and $2^j\colon T_3\to T_{j+3}$, let $\bar V=T/2T$ and $\mathcal M=\mathcal M_d$ be as in
\cref{sec:first}, and write
$\mathrm{Rep}_m(a)=\mathrm{Rep}_m(d,a)$ and $A_m(a,v)=A_m(d,a,v)$ (\cref{sec:lattice}). Let $S'\supseteq S$ be the enlarged set (\cref{sec:lattice-data}); a place of $F$ is \emph{old} if it is old for $S'$. Let $\eta_\fp=R_{\fp,\F_2}(1)\colon G\to\F_2$ be the scalar section of
\cref{lem:sections}, and $\tau_\fp$, $\varphi_\fp$ the elements fixed in \cref{sec:lattice-data}.

For $F$ take $\Gamma=G$, $\Gamma_v=G_v$, $A=A_v=L^\times$, $\res_v$ the inclusion and $\lambda_v$
the identity for every place $v$ of $F$, with relative group $\mathcal Q_L$. A relative cycle $z$ is \emph{supported on the odd
places} if $Z=0$, the set of $v$ with $Z_v$ not a coboundary is a finite set of primes not above
$2$, and every $2Z_v$ is a coboundary; $h(z)\in\Q/\Z$ is the finite-support sum of $\tfrac12$ over
that set. A \emph{half-count character} is a homomorphism $F_0\colon\mathcal Q_L\to\Q/\Z$ with
$F_0([z])=h(z)$ for every relative cycle $z$ supported on the odd places. The pairing $P_{d,a,j}$ is the module $T_{j+3}$ with $g\cdot x=\chi_a(g)\rho(g)x$ and
$\langle x,y\rangle=\zeta_{j+3}^{\,r}$, where $r$ reduces $c_T\beta(\tilde x,\tilde y)$ modulo
$2^{j+3}$ for lifts $\tilde x,\tilde y\in T$, $c_T$ a constant fixed for $T$ as in
\cref{lem:isotropy-transfer}(b), and $\zeta_m$ primitive $2^m$-th roots of unity with
$\zeta_{m+1}^2=\zeta_m$; $C_{d,a,j}$ consists of the subgroups generated by the
sets $A_{j+3}(a,v)$. For a homomorphism $F_0\colon\mathcal Q_L\to\Q/\Z$ and
$c\colon G\to T_3$, the \emph{phase} of $c$ at level $j$ is
\[
\Phi_j(a,c)=\phi_{F_0}(2^jc),
\]
computed for $P_{d,a,j}$ and $C_{d,a,j}$, and $0$ when these are not a pairing with local
conditions.

\subsection{Frames and strict records}\label{sec:phase-records}

A \emph{cube frame}, or \emph{frame}, consists of $d$, nonnegative integers $k,X$, \emph{records} $e_1,\dots,e_k,e_A,e_B$, a finite set
$I$ of \emph{inactive} primes and the \emph{base class} $a_0\in\cX_F$. Let $b$, $Z$, $\varrho$, the \emph{cell} $\gamma(\fp)$ and $\lambda$ be as in \cref{sec:sample}. A record is a cell $e\in\Z$ with a bit for each
level field $K_{d',k+1}$ of a low datum $d'$; its \emph{candidates} are the $\fp\notin S'$ with $\Nm\fp>Z$ and
$\gamma(\fp)=e$, split in each level field exactly when its bit is
$1$; its \emph{padded axis} has $\max(1,\lceil2[F:\Q]Z\varrho^{e+1}\rceil)$ points, each
candidate once and the others formal. An \emph{active tuple} $t=(t_1,\dots,t_k,t_A,t_B)$ of primes
is \emph{admissible} if each slot holds a candidate of its record, the primes at the slots and in
$I$ are pairwise distinct, and $I$ is the set of $\fp\notin S'$ at which $d_{a_0}$ has odd
valuation; its \emph{twist} $a(t)$ has $\chi_{a(t)}=\chi_{a_0}\prod_y(-1)^{\eta_{t_y}}$ over the
slots $y$. A \emph{separating set} $\Sigma\subset G$ is a finite set of least cardinality such that
every locally constant $z\colon G\to T_1$ with $z(gh)=z(g)+\rho(g)z(h)$, and every locally constant
homomorphism $z\colon G\to\F_2$, vanishing on $\Sigma$ and at $\tau_\fq$ for all odd
$\fq\notin S'\cup I$ is $0$.

The \emph{strict label} at level $m$ of $\theta\colon G\to T_m$ consists of $\theta|_\Sigma$, the
restrictions $\theta|_{G_v}$ for $v$ old or in $I$ ($0$ at other places), and the values
$\theta(\tau_{t_y})$. A \emph{position} is an element of $I$ or a slot; the cell of a slot is
that of its record, the cell of $\fp\in I$ is $\gamma(\fp)$, and the \emph{level} of a cell $e$ is $\lambda(e)$. A position is \emph{large split} if it
is a slot whose record has bit $1$ at some level field equal to $K_{d,k+1}$ (\cref{sec:first}), or
a prime $\fp\in I$ with $\Nm\fp>Z$ split in $K_{d,k+1}$. The \emph{value} of a strict label $\ell$
at level $2$ at a slot is its entry there, and at $\fp\in I$ the value at $\tau_\fp$ of its
restriction to $G_\fp$; $s_P\in T_1$ is the unique $s$ with $2s$ equal to the value at $P$, and a
fixed element if there is none. A position $P$ is \emph{eligible for} $i\in\{1,\dots,k\}$ if it is
large split, the value of $\ell$ at $P$ is $0$, and its level lies in
$b^{0.35}+[i-1,i](b^{0.45}-b^{0.35})/k$. A pair $(P,Q)$ is \emph{eligible} if both are large
split, their levels lie in $[b^{0.72},b^{0.76}]$ and $[b^{0.84},b^{0.9}]$ respectively, and
$\bar\beta(s_P,s_Q)=1$ (\cref{sec:first}). The label $\ell$ is \emph{first eligible} if every
prefix slot $i$ is eligible for $i$ and has the least cell among the positions eligible for $i$,
and $(A,B)$ is eligible with the pair of its cells lexicographically least among the pairs of cells
of eligible pairs.

The \emph{fixed-place table} at $(\fp,\fq)$ contains the values at $\varphi_\fq$ and $\tau_\fq$ of
the five sections $R_{\fp,W}$ of \cref{lem:sections} ($W\in\{\bar V,\bar V^\vee,\mathcal M,\mathcal M^\vee,\F_2\}$, the scalar
one at $1$), the values there of the reference cocycle and of $\chi_{a_0}$, and the values at
$\varphi_\fq$ of all old extended cocycles, the elements of $Z(d)$ (\cref{sec:first}). It contains the restrictions of the five sections to
$G_v$ for $v$ old and, when $\fq\in I$, to $G_\fq$, with all other local entries zero. The
separating entries are the restrictions of the vector and scalar sections to $\Sigma$. The old
scalar entry at $m=(s,e)\in \mathcal M$ is the function
\[
g\longmapsto R_{\fp,\mathcal M}(m)(g)_2-e\,R_{\fp,\F_2}(1)(g)
\]
on $G$. A \emph{specification} is a table indexed by pairs of positions, a strict
label at level $2$ (the \emph{column}), one at level $3$ and a finite list at level $k+1$, the \emph{lift list}. An
admissible $t$ \emph{satisfies} it if the tables of its primes are the prescribed ones and there are a
full (\cref{sec:lattice-data}) $c_2\in\mathrm{Rep}_2(a(t))$ with the column as label and $\pi_{2,1}c_2=v_d$,
a $c_3\in\mathrm{Rep}_3(a(t))$ with the given label and $\pi_{3,2}c_3=c_2$, and for each listed label a
$c\in\mathrm{Rep}_{k+1}(a(t))$ with it and $\pi_{k+1,3}c=c_3$. For $t^0,t^1$ and $\varepsilon\colon\{\text{slots}\}\to\{0,1\}$ the
\emph{corner} $t^\varepsilon$ has $t^{\varepsilon_y}_y$ at $y$; the face $\varepsilon_y=1$
\emph{selects} $t^1_y$.

\subsection{The phase and the closure}\label{sec:phase-closure}

\begin{proposition}\label{prop:half-count}
Let $L$ be an algebraic closure of a number field $F$.
\begin{enumerate}
\item[(a)] There is a homomorphism $F_0\colon\mathcal Q_L\to\Q/\Z$ with $F_0([z])=h(z)$ for every
relative cycle $z$ supported on the odd places.
\item[(b)] For every datum over $(F,L)$, low datum $d$, $a\in\cX_F$ and $j\ge8$, $G$ acts on
$T_{j+3}$ by additive maps with open stabilizers, $\langle\,,\rangle$ is biadditive and equivariant,
$C_{d,a,j}$ are local conditions for $P_{d,a,j}$, $P_{d,a,j}$ is exact at level $j$, and for every
$c\in\mathrm{Rep}_3(a)$ with $c=\pi_{j+3,3}c'$ for some $c'\in\mathrm{Rep}_{j+3}(a)$, the cochain
$2^jc\colon G\to T_{j+3}$ has a full lift at level $j$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of \cref{prop:half-count}]
(a) Let $r$ be the family of the local Galois groups acting on the $\bar F_v^\times$. The
half-count is a homomorphism on supported relative cycles for $r$ that vanishes on supported
boundaries $(\partial H,\dots)$: $H$ is a $2$-cocycle, the places where $Z_v$ is not a coboundary
are those of $R_r(H)$, even in number by \cref{prop:reciprocity}(e), and the local two-torsion at
an odd prime has order two. It extends to the relative group of $r$, as $\Q/\Z$ is divisible, and
$F_0$ is this extension composed with the map of relative groups obtained by composing cochains
with the continuous homomorphisms $\Gal(\bar F_v/F_v)\to G_v$ and the equivariant maps
$L^\times\to\bar F_v^\times$ given by the $\fP_\fp$ and the $\iota_v$. At an odd prime this
comparison is injective on two-torsion in degree two: a continuous $2$-cocycle $x$ of $G_\fp$ in
$L^\times$ with $x^2$ and the image of $x$ coboundaries is a coboundary. So a supported relative
cycle and its image have the same support, and $F_0([z])=h(z)$.

(b) The laws of a pairing follow from the stability of $T$, the cyclotomic property of $\beta$ and
$g\zeta_m=\zeta_m^{\cyc(g)}$. The cup of two generators of $C_{d,a,j}$ is a coboundary at the places
old for $S$ by the choice of $c_T$, and elsewhere, where $u=\partial\nu$ with $\nu\in\Qt^n$, it is
$\partial$ of $g\mapsto\zeta_{j+3+m}^{\,r(g)}$, $r(g)$ the residue of $c_T\beta(2^m\nu,w(g))$ for $m$
with $2^m\nu\in T$. Exactness holds as $2^j\bar x=0$ in $T_{j+3}$ means $x\in8T$, and if
$c=\pi_{j+3,3}c'$, then $c'$ with $y_v=c'|_{G_v}$ is a full lift of $2^jc$.
\end{proof}

\begin{proposition}\label{prop:phase}
Let a frame have $k\ge7$, fix a specification, let $x,y$ be points of the $k$ prefix axes with
$x_i\ne y_i$ for all $i$, and $u\ne u'$, $w\ne w'$ points of the axes of $e_A$, $e_B$. If every point
of $\prod_i\{x_i,y_i\}\times\{u,u'\}\times\{w,w'\}$ other than $(x,u,w)$ consists of candidates
forming a tuple that satisfies the specification, then so does $(x,u,w)$.
\end{proposition}

\begin{lemma}\label{lem:missing-corner}
Let a frame have $k\ge2$, fix a specification, and let $t^0,t^1$ be active tuples. If
$t^\varepsilon$ satisfies the specification for every $\varepsilon\ne\mathbf1$, so does $t^1$.
\end{lemma}

\begin{proof}
Let $y$ range over the $k+2$ slots and $\sigma_\varepsilon=\chi_{a(t^\varepsilon)}$. If
$t^0_y=t^1_y$, the corner equal to $1$ off $y$ is $t^1$; assume $t^0_y\ne t^1_y$ for all $y$.

\emph{Tables.} Any two positions avoid some slot $z$, and the corner equal to $1$ off $z$ has the
primes of $t^1$ there; so $t^1$ is admissible with the prescribed tables. If $\varepsilon\ne\mathbf1$,
$\varepsilon_y=1$ and $\fp=t^1_y$, the tables fix every $\eta_{t^\varepsilon_{y'}}$ at
$\tau_\fp,\varphi_\fp$, which generate the image of $G_\fp$ in any finite $2$-group, so
$\sigma_\varepsilon=\sigma_{\mathbf1}$ on $G_\fp$; at old and inactive places the tables make the
allowed restrictions for $t^\varepsilon$ and $t^1$ coincide.

\emph{Injectivity.} For admissible $t$ and $m\ge1$, elements of $\mathrm{Rep}_m(a(t))$ with equal
strict labels are equal: their difference vanishes on $\Sigma$ and at $\tau_\fq$ for the odd
$\fq\notin S'\cup I$ (by the label at the slots, elsewhere as $\chi_{a(t)}$ is unramified), and
separation kills its quotient by the largest power of $2$, a cocycle for $\rho$ on $T_1$.

\emph{Mixed differences.} For a map $\varepsilon\mapsto b_\varepsilon$ on corners, a set $J$ of
slots and a corner $\varepsilon$ equal to $0$ on $J$, the \emph{mixed difference} is
$\Delta_Jb_\varepsilon=\sum_{K\subseteq J}(-1)^{|J|-|K|}b_{\varepsilon+\mathbf1_K}$, with
$\varepsilon+\mathbf1_K$ equal to $1$ on $K$ and to $\varepsilon$ elsewhere; these corners form the
\emph{face} of $(J,\varepsilon)$, and $\Delta_{\rm all}$ is $\Delta_J$ at $\varepsilon=\mathbf0$ for
all slots $J$. Let $c_\varepsilon\in\mathrm{Rep}_m(a(t^\varepsilon))$, $m\ge1$, be given for the
corners of a set $\mathcal E$ (all corners, or all but $\mathbf1$), all admissible, of one strict
label and with $\pi_{m,1}c_\varepsilon=v_d$. On every face contained in $\mathcal E$,
\begin{equation}\label{eq:8}
\Delta_Jc_\varepsilon(g)\in2^{\min(|J|,m)}T_m\qquad(g\in G).
\end{equation}
We argue by induction on $|J|$ and on $r<\min(|J|,m)$ with $\Delta_Jc_\varepsilon\in2^rT_m$, true
for $r=1$ as all $c_\varepsilon$ reduce to $v_d$. Expand
$\Delta_J(\sigma c(h))$ by the product rule with the undifferentiated sign evaluated at the upper
vertex $\varepsilon+\mathbf1_J$. Every other term differences the sign in a nonempty set
$K\subseteq J$ of slots, which gives a factor in $2^{|K|}\Z$, as
$\sigma_\varepsilon(h)=\chi_{a_0}(h)\prod_y(-1)^{\eta_{t^\varepsilon_y}(h)}$, so that $\sigma$ at
$\varepsilon_y=1$ is $s_y\sigma$ at $\varepsilon_y=0$ with a sign $s_y=\pm1$ that does not depend on
the other slots, and differences $c$ in $J\setminus K$ on the lower face where the
slots of $K$ are $0$, a proper face inside the given one. So $\Delta_J(\sigma c)\equiv\sigma'\Delta_Jc$
modulo $2^{\min(|J|,m)}$, $\sigma'$ the value at $\varepsilon+\mathbf1_J$, and $2^{-r}\Delta_Jc\bmod2$
is a cocycle for $\rho$ on $T_1$. It vanishes on $\Sigma$ and at $\tau_\fq$, $\fq\notin S'\cup I$,
where $c_\varepsilon(\tau_\fq)$ depends on at most one coordinate (a label value or $0$) while
$|J|>r\ge1$; separation gives $r+1$.

\emph{Completion.} Let $m\le k+1$, $\mathcal E$ the corners other than $\mathbf1$, and define
$c_{\mathbf1}$ by $\Delta_{\rm all}c=0$. The face $\varepsilon_y=0$ has $k+1\ge m$ slots, so its
alternating sum vanishes by \eqref{eq:8} and $c_{\mathbf1}=-\sum\pm c_\varepsilon$ over the other
corners of the selecting face $\varepsilon_y=1$. The product rule of the previous step, with $\sigma$ at
$\mathbf1$ in the undifferentiated term and \eqref{eq:8} on the proper lower faces, which avoid
$\mathbf1$ and so lie in $\mathcal E$,
gives $\Delta_{\rm all}(\sigma c)=\sigma_{\mathbf1}\Delta_{\rm all}c$ as $m\le k+2$, and $c_{\mathbf1}$ is a cocycle for $\sigma_{\mathbf1}\rho$.
It is allowed at old and inactive places as a combination of allowed restrictions, and at $t^1_y$ by
the selecting face of $y$ and $\sigma_\varepsilon=\sigma_{\mathbf1}$ on $G_{t^1_y}$. As there is a third slot,
every choice of primes at two slots occurs in a known corner, so the sets $\{t^0_y,t^1_y\}$ are
pairwise disjoint. At $\fq=t^0_{y_0}$,
discarded by the completed corner, use the selecting face of $y_0$, whose corners avoid $\fq$; at
$\fq\notin S'\cup I$ occurring in no corner use the full alternating expression. A corner avoiding
$\fq$ has a twist unramified at $\fq$, so its representative vanishes on inertia at $\fq$
(\cref{lem:local-images}(i)); hence so does $c_{\mathbf1}$, which is then allowed by the absence of
Frobenius signs. Its label is that of the corners: the entries on $\Sigma$ and at old and inactive
places are constant in $\varepsilon$, and $c_\varepsilon(\tau_{t^1_y})$ is the label value if
$\varepsilon_y=1$ and $0$ otherwise (\cref{lem:local-images}(i)). Completion at levels $2$, $3$ and
$k+1$ commutes with reduction, and fullness is a function of the strict label.
\end{proof}

\begin{proof}[Proof of \cref{prop:phase}]
Apply \cref{lem:missing-corner} with $t^0$ and $t^1$ read at $(y,u',w')$ and $(x,u,w)$, whose entries
occur in known corners. A set $\Sigma$ exists by \cref{lem:tame-generator}, as the cocycles of its definition
vanishing at these $\tau_\fq$ are unramified outside $S'\cup I$ and so finite in number.
\end{proof}

\section{Prefix interpolation and control fields}\label{sec:prefix}

Throughout, $(T,v)$ is a low datum (\cref{sec:lattice}), $\bar V=T/2T$, $G=\Gal(L/F)$ acts on $\bar V$ by $\bar\rho$, $n$ is the dimension of the representation, $S'$ the enlarged set, $K_0$ the residual field of $T$, $\mathcal I$ the set $I$ of inactive primes and $\Sigma$ the separating set of the frame (\S\ref{sec:phase}). For a prime $\fq$ of $F$, $I_\fq$ is the inertia group of the chosen prime of $L$ above $\fq$ and $\tau_\fq,\varphi_\fq$ are the chosen inertia and Frobenius elements; $\eta_\fp=R_{\fp,\F_2}(1)\colon G\to\F_2$ is the scalar section of \cref{lem:sections} at $\fp$, $\eta_{\fp,\fq}=\eta_\fq-\eta_\fp$, and $\bar\beta$ is the reduction modulo two of the normalized form $c_T\beta$.

The \emph{prefix module} $W_k$ is the group of maps $t\colon(\Z/2)^k\to\bar V$, that is the module $\bar V\otimes_{\F_2}\F_2[(\Z/2)^k]$ over the group ring $\F_2[(\Z/2)^k]$, with coefficients $c_I(t)=\sum_{e\geq\one_I}t(e)$ for $I\subseteq\{1,\dots,k\}$ (the sum over $e$ with $e_i=1$ for $i\in I$). Writing $t=\sum_et(e)X^e$ with $X_i=1+x_i$, $c_I(t)$ is the coefficient of $x_I$; so $t$ is determined by its coefficients, and translation by the $i$-th unit vector adds $c_{I\setminus\{i\}}$ to $c_I$ when $i\in I$ and fixes $c_I$ otherwise. Given maps $\eta=(\eta_i)_{i\le k}$ from $G$ to $\F_2$, define operators $g\cdot t$ on $W_k$ by $(g\cdot t)(e)=\bar\rho(g)\,t(e+\eta(g))$; they give a group action when the $\eta_i$ are homomorphisms. For pairs $P=(P_i)$ of primes and a set $E\subseteq G$, the \emph{exceptional set}, a \emph{solution of the prefix problem} $\mathrm{PP}(E,P,\eta)$ is a locally constant $f\colon G\to W_k$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $f(gh)=f(g)+g\cdot f(h)$;
\item $\sum_e f(g)(e)=v(g)$;
\item $f(g)(e)=0$ for $g\in E$ and $e\neq0$;
\item $f=0$ on $I_\fq$ for every $\fq\notin S'$ different from all components of all $P_i$;
\item $f(\tau_\fp)=0$ for every component $\fp$ of every $P_i$.
\end{enumerate}
A set $E\subseteq G$ is \emph{separating for $(T,v)$ relative to} a set $Z_0$ of primes if every locally constant crossed homomorphism $G\to\bar V$ for $\bar\rho$ and every locally constant homomorphism $G\to\F_2$ vanishing on $E$ and at $\tau_\fq$ for all odd $\fq\notin S'\cup Z_0$ are zero; $\Sigma$ is separating relative to $\mathcal I$. The \emph{prefix field} $K(\eta,f)$ of a solution $f$ is the fixed field of the closed subgroup generated by the $g\in\Gal(L/K_0)$ with $\eta(g)=0$ and $f(g)=0$.

Let $\one\in(\Z/2)^k$ be the vector with all entries $1$. For $s,t\in W_k$ the \emph{prefix pairing} is $\pfp{s}{t}=\sum_e\bar\beta(s(e),t(e+\one))\in\F_2$; put $Q(s)=\sum_{e_1=0}\bar\beta(s(e),s(e+\one))$ if $k>0$ and $Q=0$ if $k=0$. On $\Xi=\F_2\times W_k\times\F_2$ define the following operators; for $k>0$ they form an action under the hypotheses of \cref{lem:prefix-field}(c):
\[
 g*(c,t,r)=\bigl(c+\pfp{f(g)}{g\cdot t}+rQ(f(g)),\ g\cdot t+rf(g),\ r\bigr).
\]
Let $u\delta_0\in W_k$ be $u\in\bar V$ at $e=0$ and $0$ elsewhere. For $P,f$ as above with $\eta_i=\eta_{P_i}$, a \emph{control} for $(e_0,e_1,u)$ is a locally constant $Z\colon G\to\Xi$ such that
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item $Z(gh)=Z(g)+g*Z(h)$, and the last coordinate of $Z$ is $\eta_{e_0,e_1}$;
\item $Z$ vanishes on $\Sigma$ and on the decomposition groups at the places of $S'$, the infinite places, the primes of $\mathcal I$ and the \emph{prefix primes}, the components of the $P_i$;
\item $Z$ vanishes on $I_\fq$ for every $\fq\notin S'\cup\mathcal I\cup\{e_0,e_1\}$ that is not a prefix prime;
\item the last two coordinates of $Z(\tau_{e_0})$ and of $Z(\tau_{e_1})$ are $(u\delta_0,1)$.
\end{enumerate}
An \emph{endpoint section} for $(u,e_0,e,\theta)$, $\theta\colon G\to\F_2$, is a locally constant $Y\colon G\to\Xi$ with $Y(gh)=Y(g)+g*Y(h)$ and last coordinate $\eta_{e_0,e}+\theta$, vanishing on $I_\fq$ for $\fq\notin S'\cup\{e_0,e\}$ not a prefix prime, identically zero if $e=e_0$, and with last two coordinates $(u\delta_0,1)$ at $\tau_e$ and $\tau_{e_0}$ if $e\neq e_0$. Two maps $Y,Y'$ \emph{agree locally at} $e_0$ if they agree on $\Sigma$, on $I_{e_0}$ and on the decomposition groups listed for a control.

A \emph{control family} for a frame and a specification consists of maps $Z_{x,y}(a)\colon G\to\Xi$ and colours $c_{x,y}(a)$, $d_{x,y}(b)$, for points $x,y$ of the prefix axes and $a$, $b$ of the endpoint axes, such that whenever $x_i\ne y_i$ for all $i$, $a\neq r$, $b\neq s$, $c_{x,y}(a)=c_{x,y}(r)$, $d_{x,y}(b)=d_{x,y}(s)$, the tuples at $(x,a,b)$ and $(y,r,s)$ are $t_0=(t_0',A_0,B_0)$ and $t_1=(t_1',A_1,B_1)$ and every corner satisfies the specification with the fixed table, some solution $f$ of $\mathrm{PP}(\Sigma,(t_{0,i}',t_{1,i}'),\eta)$ makes $Z_{x,y}(r)-Z_{x,y}(a)$ a control for $(A_0,A_1,u_A)$ and a control for $(B_0,B_1,u_B)$ exists, $u_A,u_B$ being the halves of the endpoint entries of the column label. It has \emph{anchors bounded by} $J$ if for all $x,y$ and all $P$ outside $S'$ formed by the prefix entries of $x$ and $y$ with $\mathrm{PP}(\Sigma,P,\eta)$ solvable, there are a solution $f$ and at most $J$ primes such that every candidate $e$ at a point $a$ of the first endpoint axis, outside $S'$, not a prefix prime and split in $K(\eta,f)$, has among them an anchor $e_0$, itself a candidate of that axis, with $Z_{x,y}(a)$ an endpoint section for $(u_A,e_0,e,\theta)$ for some $\theta$.

\begin{proposition}\label{prop:prefix}
Fix a low datum and $k\ge7$.
\begin{enumerate}
\item[(a)] Let a frame with low datum $(T,v)$ and prefix length $k$ and a specification with first eligible column and nonempty lift list be given, prefix tuples $t_0,t_1$ with $t_{0,i}\neq t_{1,i}$ for all $i$, and primes $A,B$ such that for every $\varepsilon\in\{0,1\}^k$ the tuple $((t_{\varepsilon_i,i})_i,A,B)$ satisfies the specification with the fixed table. Then $\mathrm{PP}(\Sigma,(t_{0,i},t_{1,i}),\eta)$, $\eta_i=\eta_{t_{0,i},t_{1,i}}$, has exactly one solution $f$, and $A$ and $B$ split in $K(\eta,f)$.
\item[(b)] There is $J>0$ such that, for every frame with low datum $(T,v)$ and prefix length $k$ and every specification with first eligible column and nonempty lift list, a control family exists that has anchors bounded by $J$ and colours in the product $\mathcal C$ of $\{1,\dots,J\}$, the group of continuous homomorphisms $G\to\F_2$ unramified outside $S'$, $\Xi$, $\Xi^\Sigma$, $\prod_{\fp\in S'}\{1,\dots,\nu_k(\fp)\}$, $\prod_{w\mid\infty}\mathrm{Map}(G_w,\Xi)$, $(\Xi^2)^{\mathcal I}$ and $(\Xi^4)^k$, where $\nu_k(\fp)=|\Xi|^{m_k}\Nm\fp^{m_k(2m_k[F:\Q]+2)|\Hom(\Xi,\F_2)|}$ and $m_k=2^{k+2^kn}[K_0:F]$.
\end{enumerate}
\end{proposition}

\begin{lemma}\label{lem:prefix-field}
Let $(T,v)$ be a low datum and $k\in\N$.
\begin{enumerate}
\item[(a)] If $E\subseteq G$ is separating for $(T,v)$ relative to a set $Z_0$ of primes, then for all $P$ and $\eta$ the problem $\mathrm{PP}(E,P,\eta)$ has at most one solution.
\item[(b)] If each $\eta_i$ is a continuous homomorphism vanishing on $I_\fq$ for every $\fq\notin S'$ that is not a prefix prime, and $f$ solves $\mathrm{PP}(E,P,\eta)$, then $K=K(\eta,f)$ is finite and Galois over $F$, $K_0\subseteq K$, $[K:F]=2^m[K_0:F]$ for some $m\le k+2^kn$, and $I_\fq\subseteq\Gal(L/K)$ for every such $\fq$.
\item[(c)] If the $\eta_i$ are homomorphisms and $f$ satisfies (i), then $1*\xi=\xi$ for $\xi\in\Xi$; if moreover $k>0$, then $(gh)*\xi=g*(h*\xi)$ for $g,h\in G$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For solutions $f,f'$ the difference $\delta=f-f'$ satisfies $\delta(gh)=\delta(g)+g\cdot\delta(h)$, so by the translation rule $c_I(\delta)$ is a crossed homomorphism for $\bar\rho$ once $c_J(\delta)=0$ for all $J\subsetneq I$. It vanishes on $E$ by (ii) and (iii), and at $\tau_\fq$ for odd $\fq\notin S'\cup Z_0$ by (iv) and (v); induction on $|I|$ and separation give $\delta=0$.

(b) The kernel of $g\mapsto(\eta_i(g))_i$ on $\Gal(L/K_0)$ is normal in $G$ and has index $2^{m_1}$, $m_1\le k$; on it $f$ is a homomorphism into $W_k\cong\F_2^{2^kn}$ with normal kernel $\Gal(L/K_2)$ of index $2^{m_2}$, $m_2\le2^kn$. The generators in the definition of $K(\eta,f)$ form exactly $\Gal(L/K_2)$, so $K=K_2$, and $I_\fq\subseteq\Gal(L/K)$ as $\eta$ and $f$ vanish on $I_\fq\subseteq\Gal(L/K_0)$.

(c) By (i), $f(1)=0$. For $k>0$ the form $\bar\beta$ is symmetric and $G$-invariant, as $\cyc\equiv1$ modulo two, so the prefix pairing is invariant; pairing the orbits of the free involution $e\mapsto e+\one$, each met once by $\{e_1=0\}$, gives $Q(s+t)=Q(s)+Q(t)+\pfp{s}{t}$ and $Q(g\cdot s)=Q(s)$, and with (i) the three coordinates of $(gh)*\xi$ and $g*(h*\xi)$ agree.
\end{proof}

\begin{proof}[Proof of \cref{prop:prefix}(a)]
\emph{Fourier sums.} Choose $\ell$ in the lift list. Each prefix corner $t^\varepsilon$ has a representative $c_\varepsilon$ at level $k+1$ with strict label $\ell$ reducing to its level-three representative, hence to $v$; the prefix entries $\ell_i$ are divisible by four, as the prefix labels of the column vanish by first eligibility. Put $\Phi_g(e)=\sum_\varepsilon(-1)^{\varepsilon\cdot e}c_\varepsilon(g)$.

\emph{Divisibility.} We show $\Phi_g(e)\in2^r(T/2^{k+1}T)$ for $r\le k$ by induction on $r$, the case $r=0$ being clear. Let $r<k$ and $z(g)(e)=2^{-r}\Phi_g(e)$ modulo two. The twist at $t^\varepsilon$ is that at $t^0$ times $(-1)^{\varepsilon\cdot\eta}$, so the cocycle relations of the $c_\varepsilon$, summed against $(-1)^{\varepsilon\cdot e}$, give modulo $2^{r+1}$, after division by $2^r$,
\[
 z(gh)(e)=z(g)(e)+\bar\rho(g)\,z(h)(e+\eta(g));
\]
the twist at $t^0$ disappears modulo two. So $z$ satisfies (i).

\emph{Separation.} At $\tau_\fp$, $\fp=t_{b,i}$, the corner values are $\ell_i$ if $\varepsilon_i=b$ and $0$ otherwise, so $\Phi_{\tau_\fp}(e)$ is $0$ unless $e\in\{0,\one_{\{i\}}\}$, where it is $\pm2^{k-1}\ell_i$, divisible by $2^{k+1}$. At $\tau_\fq$ for the other odd $\fq\notin S'$, and on $\Sigma$, the corner values are entries of the common label, independent of $\varepsilon$. So, as $r<k$, every $c_I(z)$ vanishes at these separating arguments, and the argument of \cref{lem:prefix-field}(a) gives $z=0$.

\emph{The solution.} Now $f(g)(e)=2^{-k}\Phi_g(e)$ modulo two satisfies (i) by the same computation, (ii) since $\sum_e\Phi_g(e)=2^kc_0(g)$, (iii) since the values on $\Sigma$ are constant, and (v) by the values at the $\tau_\fp$. For (iv) at $\fq\in\mathcal I\cup\{A,B\}$ the corner values on $I_\fq$ do not depend on $\varepsilon$, by the label at $\mathcal I$ and as in the next step at $A,B$, so $f(g)$ is supported at $0$ with value $v(g)=0$, the column being unramified at $\fq\notin S$. At the other $\fq\notin S'$ that are not prefix primes every corner twist is unramified, so every $c_\varepsilon$ vanishes on $I_\fq$ (\cref{lem:local-images}(i)). The solution is unique by \cref{lem:prefix-field}(a).

\emph{Splitting of the endpoints.} Let $g$ lie in the decomposition group at $A$. As $A$ splits in the level field of level $k+1$, $g$ acts trivially on $T/2^{k+2}T$ and fixes $K_0$, and each $\eta_i$ vanishes at $\tau_A$ and $\varphi_A$, hence at $g$, the fixed tables of the corners $0$ and $\one_{\{i\}}$ recording the section scalars of $t_{0,i}$, $t_{1,i}$ there. So the twist characters of the corners agree at $g$, and each $c_\varepsilon(g)$ is $0$ or the endpoint entry of $\ell$ at $A$ according to this common value; as the entry reduces modulo two to $v(\tau_A)=0$, $f(g)=0$ and $g\in\Gal(L/K(\eta,f))$. The same argument applies at $B$.
\end{proof}

For active tuples $t_0=(t_0',A_0,B_0)$, $t_1=(t_1',A_1,B_1)$ and $\varepsilon=(\delta,a,b)\in\{0,1\}^{k+2}$ let $t^\varepsilon$ be the corner. A \emph{corner family} with label $\ell$ consists of representatives $c_\varepsilon\colon G\to T/2^{k+1}T$ at level $k+1$ for the twists at $t^\varepsilon$, all corners admissible, all with strict label $\ell$ and reducing to $v$. Let $R_n$ be the group of maps $(\Z/2)^{k+2}\to T/2^nT$, specialized at $\varepsilon$ by $x\mapsto\sum_e(-1)^{\varepsilon\cdot e}x(e)$. The \emph{interpolant} with top data $z_1,z_2\in\Xi$ is
\[
 C(g)=\Phi+x\Psi_A+x'\Psi_B+xx'\Psi_{AB}\in R_{k+4},\qquad x=X_A-1,\ x'=X_B-1,
\]
where $\Phi,\Psi_A,\Psi_B,\Psi_{AB}$ interpolate, with $r=0,1,1,2$, the prefix families $c_{\delta00}$, $c_{\delta00}-c_{\delta10}$, $c_{\delta00}-c_{\delta01}$, $c_{\delta11}-c_{\delta10}-c_{\delta01}+c_{\delta00}$ at $g$. If $|I|+r<k+1$, the coefficient of $x_I$ is an element $w$ with $(-2)^{|I|}2^rw$ equal modulo $2^{k+1}$ to the mixed difference $\Delta_Ib_{\mathbf0}=\sum_{J\subseteq I}(-1)^{|I|-|J|}b_{\one_J}$ of the family $b$ (proof of \cref{lem:missing-corner}), chosen by the same fixed section of the finite map $w\mapsto(-2)^{|I|}2^rw$ modulo $2^{k+1}$ onto its image at every group element, and zero off the image. So it is a function of the mixed difference, and, as the mixed difference is divisible by $2^{|I|+r}$, its reduction modulo two is the reduction modulo two of the mixed difference divided by $2^{|I|+r}$; in particular a zero mixed difference gives a coefficient zero modulo two in this range. The remaining coefficients are chosen by the top-data rule: a lift of $c_{\{1,\dots,k\}}(z_{i,2})+z_{i,3}\bar c$ for $\Psi_A$ ($i=1$) and $\Psi_B$ ($i=2$), $\bar c$ being the reduced top coefficient of $\Phi$, and $0$ for $\Psi_{AB}$. Its slices are $C_\Sigma(e)=\sum_{a,b}C(e,a,b)$, $C_A(e)=C(e,1,0)+C(e,1,1)$ and $C_B(e)=C(e,0,1)+C(e,1,1)$, the coefficients of $1$, $x$, $x'$.

\begin{lemma}\label{lem:control-bits}
Let $k\ge1$, let $c_\varepsilon$ be a corner family with label $\ell$ for $t_0,t_1$ with $t'_{0,i}\neq t'_{1,i}$ for all $i$ and all prefix entries of $\ell$ divisible by four, let $f$ solve $\mathrm{PP}(\Sigma,(t'_{0,i},t'_{1,i}),\eta)$, and let $Z_1,Z_2\colon G\to\Xi$. Let $C(g)$ be the interpolant of $(c_\varepsilon(g))_\varepsilon$ with top data $Z_1(g),Z_2(g)$.
\begin{enumerate}
\item[(a)] $C_\Sigma(g)\equiv f(g)$ modulo two for every $g$.
\item[(b)] If $A_0\ne A_1$, $Z_1$ is a control for $(A_0,A_1,\tfrac12x_A)$, where $x_A$ is the reduction to level two of the first endpoint entry of $\ell$, and $Z_2$ is locally constant, then $C_A(g)\equiv Z_1(g)_2+Z_1(g)_3\,f(g)$ modulo two for every $g$.
\item[(c)] If $B_0\ne B_1$, $Z_2$ is a control for $(B_0,B_1,\tfrac12x_B)$ and $Z_1$ is locally constant, then $C_B(g)\equiv Z_2(g)_2+Z_2(g)_3\,f(g)$ modulo two for every $g$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Inverting the expansion, $2^k$ times the value of $\Phi$ at $e$ is $\sum_\delta(-1)^{\delta\cdot e}c_{\delta00}(g)$ modulo $2^{k+1}$, the divisibility of mixed differences (\cref{lem:missing-corner}) making every specialization of the interpolant equal to its corner. So $C_\Sigma(g)$ is the solution built from the face $(\cdot,A_0,B_0)$ in the proof of \cref{prop:prefix}(a), which is $f$ by \cref{lem:prefix-field}(a).

(b) Put $u=Z_{1,3}=\eta_{A_0,A_1}$, $Y=C_A$ modulo two and $y=Z_{1,2}+uf$. The crossed equation of $Z_1$ for $*$ and (i) give
\begin{equation}\label{eq:9}
 y(gh)=y(g)+g\cdot y(h)+u(g)\,g\cdot f(h).
\end{equation}
Each specialization of $C(g)+g\cdot C(h)-C(gh)$, with $G$ acting through the twist at $t^0$ and translation by $(\eta,\eta_{A_0,A_1},\eta_{B_0,B_1})$, vanishes modulo $2^{k+1}$ because each $c_\varepsilon$ is a cocycle. By inverse interpolation the coefficient of $x_I$ in its $x$-slice is divisible by $2$ when $|I|<k$. Since $x^2=-2x$, multiplication by $X_A=1+x$ changes the pair of slices by
\[
 (\Phi,\Psi_A)\longmapsto(\Phi,\Phi-\Psi_A),
\]
so the translation by $\eta_{A_0,A_1}(g)$ contributes $u(g)\,g\cdot C_\Sigma(h)$ to the $x$-slice modulo two, and by (a) $c_I$ of $Y$ satisfies \eqref{eq:9} for $|I|<k$. Hence $\delta=Y-y$, locally constant, satisfies the homogeneous equation on coefficients of degree below $k$, and $c_{\{1,\dots,k\}}(\delta)=0$ by the choice of the top coefficient and (a). The induction of \cref{lem:prefix-field}(a) gives $\delta=0$ once the low coefficients of $Y$ and $y$ agree on $\Sigma$ and on $\tau_\fq$ for odd $\fq\notin S'\cup\mathcal I$. On $\Sigma$, and at $\tau_\fq$ for $\fq\notin\{A_0,A_1\}$, both sides are $0$, as the corner values do not depend on the $A$-coordinate and $Z_1$ vanishes by (C2) and (C3); at $\tau_\fq$, $\fq\in\{A_0,A_1\}$, both are $\tfrac12x_A\delta_0$, by (C4) and $f(\tau_\fq)=0$.

(c) is (b) with the endpoints exchanged.
\end{proof}

\begin{proof}[Proof of \cref{prop:prefix}(b)]
\emph{Anchors.} Let $J$ be one more than the bound on $|\Cl(K)/\Cl(K)^2|$ for a prefix field $K$ given by \cref{lem:class-groups}(c), applied to a family of one quadruple with $R$ its prefix primes. Fix $x,y$. If no solution exists for the prefix entries of $x,y$ outside $S'$, take $Z=0$ and constant colours. Otherwise fix a solution $f$ and $K=K(\eta,f)$, so $[K:F]\le m_k$ by \cref{lem:prefix-field}(b). Among the candidates of the first endpoint axis split in $K$ choose one anchor in each class of $\Cl(K)/\Cl(K)^2$ met by the primes of $K$ below the chosen primes of $L$ above them, at most $J$ anchors.

\emph{Endpoint sections.} Let $e$ be such a candidate, at a point $a$, with anchor $e_0$. If $e=e_0$, take the zero section and the zero correction character. Otherwise let $\mathfrak e,\mathfrak e_0$ be the primes of $K$ so attached to $e,e_0$. Equality of their classes in $\Cl(K)/\Cl(K)^2$ gives an element of $K^\times$ whose divisor has odd part $\mathfrak e\mathfrak e_0$ away from the primes above $S'$; its quadratic character of $\Gal(L/K)$ is ramified at $\mathfrak e$ and $\mathfrak e_0$ and at no other odd prime outside those above $S'$. Corestriction to $G$ of this character times the $\Gal(L/K)$-fixed vector $(0,u_A\delta_0,1)$ gives the section $Z_{x,y}(a)$; its last coordinate differs from $\eta_{e_0,e}$ by a character $\theta$ unramified outside $S'$, so $Z_{x,y}(a)$ is an endpoint section for $(u_A,e_0,e,\theta)$.

\emph{Colours.} The colour of $e$ records the class of $e$, $\theta$, the value at $\tau_{e_0}$, the values on $\Sigma$, on $G_w$ for infinite $w$ and at $\varphi,\tau$ of the inactive and the $2k$ prefix primes, and at each $\fp\in S'$ an element of a set of size at most $\nu_k(\fp)$ determining the restriction to $G_\fp$: the values on at most $m_k$ coset representatives of $G_\fp$ modulo $G_\fp\cap\Gal(L/K)$, and on $G_\fp\cap\Gal(L/K)$, which acts trivially on $\Xi$, one of at most $\Nm\fp^{m_k(2m_k[F:\Q]+2)|\Hom(\Xi,\F_2)|}$ homomorphisms by Kummer theory and $1+\fP^{2[K:\Q]+1}\subseteq K_\fP^{\times2}$.

\emph{Local agreement.} Let $Y,Y'$ be the sections of two candidates with the same colour; they have the same anchor $e_0$ and the same $\theta$. At an inactive or prefix prime $\fq$, and at $e_0$, the inertia image in the action on $\Xi$ is a $2$-group, so $Y'-Y$, if it vanishes at $\tau_\fq$, vanishes on $I_\fq$ by \cref{lem:tame-generator}. At the anchor the recorded tame value therefore gives agreement on inertia. At an inactive or prefix prime the tame and Frobenius values give agreement on the entire decomposition group. The restrictions to $\Sigma$, to $G_w$ for infinite $w$ and to $G_\fp$ for $\fp\in S'$ were recorded, so $Y$ and $Y'$ agree locally at $e_0$; the anchor, whose section is zero, shares its colour with no other candidate of that anchor, by the recorded value at $\tau_{e_0}$. The second axis is treated in the same way with $u_B$.

\emph{Controls.} For a box as in the definition, (a) for the faces $(\cdot,A_0,B_0)$ and $(\cdot,A_1,B_1)$ shows that $f$ is the unique solution and that $A_0,A_1$ split in $K$. So the sections $Y,Y'$ at $a$ and $r$ are endpoint sections for $(u_A,e_0,A_0,\theta)$ and $(u_A,e_0,A_1,\theta)$ agreeing locally at $e_0$, and $Y'-Y$ is a control for $(A_0,A_1,u_A)$: local agreement gives (C2), the definition of a section gives (C3), and at $\tau_{A_0},\tau_{A_1}$ one of $Y,Y'$ has last two coordinates $(u_A\delta_0,1)$ and the other vanishes (C4). The second axis gives the control for $(B_0,B_1,u_B)$. For a box the construction is
\[
\begin{array}{ccccc}
A_0&\xleftarrow{\ Y\ }&e_0&\xrightarrow{\ Y'\ }&A_1\\[2pt]
B_0&\xleftarrow{\ Y_B\ }&e_0'&\xrightarrow{\ Y_B'\ }&B_1
\end{array}
\]
where $e_0,e_0'$ are the anchors of the colour classes on the two axes and an arrow is the endpoint section of its target, with the common $\theta$ of the class.
\end{proof}

\section{The local phase calculation}\label{sec:ends}


\begin{proposition}\label{prop:alternating}
Fix a datum, let $\mathrm{fr}$ be a cube frame for it with $k\ge7$ prefix positions and
low datum with lattice $T$, and let $\mathrm{spec}$ be a specification of $\mathrm{fr}$ whose column
is first eligible and whose lift list is nonempty. Let $t_0,t_1$ be active tuples with
$t_0(i)\ne t_1(i)$ for every prefix position $i$ and with distinct first endpoints $A_0\ne A_1$ and
distinct second endpoints $B_0\ne B_1$, such that every corner $t^\varepsilon$ of the cube spanned
by $t_0,t_1$ satisfies $\mathrm{spec}$ with the fixed-place table (\cref{sec:phase-records}). Let
$f$ solve the prefix problem of the prefix pairs $(t_0(i),t_1(i))$ (\cref{lem:prefix-field}), let
$Z_1$ be a control for $f$ with endpoints $A_0,A_1$ and half residue $s_A$ of the first endpoint
entry of the column, let $Z_2$ be a control for $f$ with endpoints $B_0,B_1$ and half residue $s_B$
of the second endpoint entry (\cref{lem:control-bits}), and let $F_0$ be a half-count character.
Then in $\Q/\Z$
\begin{equation}\label{eq:13}
\sum_{\varepsilon}(-1)^{|\varepsilon|}\,\Phi_{k+1}(t^\varepsilon)
=\sum_{\lambda\in\{0,1\}}\tfrac12\Bigl(\alpha_1(\varphi_{B_\lambda})
+\pfp{g_1(\varphi_{B_\lambda})}{\delta_0 s_B}\Bigr),
\end{equation}
where $|\varepsilon|$ is the number of coordinates of the corner $\varepsilon$ equal to $1$, $\Phi_{k+1}(t^\varepsilon)=\Phi_{k+1}(a(t^\varepsilon),c_{3,\varepsilon})$ (\cref{sec:phase}), computed with $F_0$,
for the representative $c_{3,\varepsilon}$ at level three with the label of $\mathrm{spec}$ at the corner $t^\varepsilon$,
$Z_1=(\alpha_1,g_1,u)$, $\varphi_{B_\lambda}$ is the selected Frobenius at $B_\lambda$,
$\delta_0s_B$ is the element of the prefix module with value $s_B$ at $0$ and $0$ elsewhere, and
$\pfp{\cdot}{\cdot}$ is the prefix pairing of \cref{sec:prefix}.
\end{proposition}

\subsection{A cochain identity modulo four}\label{sec:ends-identity}

Let $R=\Z/4\Z$. A \emph{refinement} on an abelian group $Y$ is a pair $(B,Q)$ of a symmetric
biadditive map $B\colon Y\times Y\to R$ and a map $Q\colon Y\to R$ with $B(x,x)=2Q(x)$ and
$Q(x+y)=Q(x)+Q(y)+B(x,y)$. A subgroup $\Lambda$ is \emph{isotropic} if $Q(\Lambda)=0$; then
$B(\Lambda,\Lambda)=0$ by polarization. Elements of $Y^4$ are written $x=(f,y,z,d)$, the
coefficients of $1,x_A,x_B,x_Ax_B$, where $x_A=X_A-1$ and $x_B=X_B-1$. A \emph{bit pair} is $i=(u_i,a_i)\in\F_2^2$, composed by addition, and $[u]\in\{0,1\}$
denotes the image of a bit in $R$. Multiplication by $X_A^{u}X_B^{a}$, computed with
$x_A^2=-2x_A$ and $x_B^2=-2x_B$, is the translation
\[
T_i(f,y,z,d)=\bigl(f,\;y^{(u)},\;z^{(a)},\;d_i\bigr),\qquad
y^{(1)}=f-y,\ z^{(1)}=f-z,\ y^{(0)}=y,\ z^{(0)}=z,
\]
with $d_{00}=d$, $d_{10}=z-d$, $d_{01}=y-d$ and $d_{11}=f-y-z+d$. For $x=(f,y,z,d)$ and
$x'=(f',y',z',d')$ put
\[
\begin{split}
\varpi(x,x')&=B(d,f')+B(z,y'),\qquad m(x,x')=\varpi(x,x')+2B(d,y'+z'),\\
x\star x'&=\varpi(x,x')+\varpi(x',x)-2B(d,y'+z')-2B(d',y+z),\\
K_i(x')&=2[u_i]Q(z')+[a_i]\bigl(2B(y',z')-B(f',y')+2Q(y')\bigr)\\
&\qquad+2[u_ia_i]B(f',z'),\\
c_{i,j}(x,x',\alpha)&=([a_i]+[a_j])\bigl(B(f,y')+[u_i]B(f,f')\bigr)\\
&\qquad+[u_ia_j]\bigl(Q(f)+Q(f')\bigr)+[a_j]\alpha,\\
H_{i,j}(x,x',p,\alpha)&=m(x,T_ix')+\varpi(x+T_ix',p)\\
&\qquad+K_i(x')+2c_{i,j}(x,x',\alpha),\\
\gamma_j(x,x';\alpha,\alpha')&=\alpha+\alpha'-B(f,y')-[u_j]\bigl(B(f,f')+Q(f)\bigr),
\end{split}
\]
for $p\in Y^4$ and $\alpha,\alpha'\in R$. An element $p\in Y^4$
is a \emph{$\Lambda$-defect} if its four components lie in $\Lambda$ and its first three components
are killed by $2$.

\begin{lemma}\label{lem:primitive-change}
Let $(B,Q)$ be a refinement on $Y$, let $\Lambda\subseteq Y$ be isotropic, let $i,j,l$ be bit
pairs, let $x,x',x''\in Y^4$ and $\alpha,\alpha'\in R$.
\begin{enumerate}
\item[(a)] For $\Lambda$-defects $p,e,e',q$,
\[
H_{i,j}(x,x',p,\alpha)-H_{i,j}\bigl(x-e,\,x'-e',\,p-e-T_ie'+q,\,\alpha\bigr)
=e\star T_ix'+\varpi(x,e)+\varpi(x',e')-\varpi(x+T_ix'-p,q).
\]
\item[(b)] For $\Lambda$-defects $p,r,s$,
\[
\begin{split}
&H_{j,l}(x',x'',r,\alpha')-H_{i+j,l}\bigl(x+T_ix'-p,\,x'',\,s,\,\gamma_j(x,x';\alpha,\alpha')\bigr)\\
&\quad+H_{i,j+l}\bigl(x,\,x'+T_jx''-r,\,p+s-T_ir,\,\alpha\bigr)-H_{i,j}(x,x',p,\alpha)=p\star T_{i+j}x''.
\end{split}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Each identity follows by expanding $T_i$, $K_i$ and $c_{i,j}$ over the four values of each bit
pair, with biadditivity, symmetry and polarization. With $f_{x'},y_{x'}$ the first two components
of $x'$, the contraction and the corrections satisfy
\[
\begin{aligned}
m(x',x'')-m(T_ix',T_ix'')+K_i(x'+x'')-K_i(x')-K_i(x'')&=2[a_i]\bigl(B(f_{x'},y_{x''})+[u_i]B(f_{x'},f_{x''})\bigr),\\
K_j(x'')+K_i(T_jx'')-K_{i+j}(x'')&=2[u_ia_j]Q(f_{x''}),
\end{aligned}
\]
and the central correction cancels both remainders:
\[
\begin{aligned}
&2\bigl(c_{j,l}(x',x'',\alpha')-c_{i+j,l}(x+T_ix',x'',\gamma_j)+c_{i,j+l}(x,x'+T_jx'',\alpha)-c_{i,j}(x,x',\alpha)\bigr)\\
&\qquad=-2[a_i]\bigl(B(f_{x'},y_{T_jx''})+[u_i]B(f_{x'},f_{x''})\bigr)-2[u_ia_j]Q(f_{x''}),
\end{aligned}
\]
with $\gamma_j=\gamma_j(x,x';\alpha,\alpha')$; these give (b) for $p=r=s=0$. For $\Lambda$-defects $e,e'$
the isotropy of $\Lambda$ and $2e=0$ on the first three components give $\varpi(e,e')=0$,
$m(x,e)=-\varpi(x,e)$, $e\star x=m(e,x)+\varpi(x,e)$,
$K_i(x'-e')-K_i(x')=\varpi(T_ix',T_ie')-\varpi(x',e')$ and
$2c_{i,j}(x-e,x'-e',\alpha)=2c_{i,j}(x,x',\alpha)$. With
$H_{i,j}(x,x',p,\alpha)=H_{i,j}(x,x',0,\alpha)+\varpi(x+T_ix',p)$ they give
\begin{equation*}
H_{i,j}(x-e,x'-e',0,\alpha)=H_{i,j}(x,x',0,\alpha)-m(e,T_ix')+\varpi(x,T_ie')+\varpi(T_ix',T_ie')-\varpi(x',e').
\end{equation*}
Substituting both expansions into the left side of (a), the terms $\varpi(x+T_ix',p)$,
$\varpi(x,T_ie')$ and $\varpi(T_ix',T_ie')$ cancel, pairs of defects drop out, and $m(e,T_ix')+\varpi(T_ix',e)=e\star T_ix'$
remains together with $\varpi(x,e)+\varpi(x',e')-\varpi(x+T_ix'-p,q)$; this is (a). For (b) put
$w=x+T_ix'+T_{i+j}x''$, so that $T_iT_j=T_{i+j}$ gives $x+T_i(x'+T_jx'')=w$. By the two expansions
the four terms of the left side of (b) exceed their values at $p=r=s=0$ by
\[
\begin{gathered}
\varpi(x'+T_jx'',r),\qquad m(p,T_{i+j}x'')-\varpi(w-p,s),\\
\varpi(w-T_ir,p+s-T_ir)+\varpi(x,T_ir)+\varpi(T_ix'+T_{i+j}x'',T_ir)-\varpi(x'+T_jx'',r),\qquad
-\varpi(x+T_ix',p),
\end{gathered}
\]
respectively. The values at $p=r=s=0$ sum to zero. In the sum of the excesses the two terms
$\varpi(x'+T_jx'',r)$ cancel, $\varpi$ vanishes on pairs of defects, and biadditivity
cancels the terms in $s$ and $T_ir$ and leaves $\varpi(w,p)-\varpi(x+T_ix',p)=\varpi(T_{i+j}x'',p)$;
so the sum is $m(p,T_{i+j}x'')+\varpi(T_{i+j}x'',p)=p\star T_{i+j}x''$.
\end{proof}

Write $D_g=T_{i(g)}T_g$, where $T_g$ acts componentwise and $T_{i(g)}$ translates the endpoint
variables. For cochains $C\colon G\to Y^4$ and $\alpha\colon G\to R$ take $\partial
C(g,h)=C(g)+D_gC(h)-C(gh)$ and $H(C)(g,h)=H_{i(g),i(h)}(C(g),T_gC(h),\partial C(g,h),\alpha(g))$.
Assume the similitude and centre laws of \cref{lem:replacement}(a), that $\partial C$ is a defect
and, for the change formula, that $E$ takes defect values. Cup products use the full action
$D_g$, and the similitude character on the scalar target. Then \cref{lem:primitive-change}(b), with $p,r,s$ the
defects of three successive arguments, and \cref{lem:primitive-change}(a), with $(e,e',q)=(E(g),T_gE(h),E(gh))$, give
\begin{equation}\label{eq:10}
\partial H=B_*(\partial C\smile C),\qquad H(C)-H(C-E)=B_*(E\smile C)+\partial\varpi(C,E),
\end{equation}
where $B_*$ is the top-coefficient pairing applied to a cup product: for cochains $a$, $b$ of
degrees $p$, $q$ with values in $Y^4$, $B_*(a\smile b)$ is the cochain of degree $p+q$ with value
$a(g_1,\dots,g_p)\star D_{g_1\cdots g_p}b(g_{p+1},\dots,g_{p+q})$.

\subsection{Local entries}\label{sec:ends-local}

Fix a datum and a low datum with lattice $T$, the normalized pairing $b=c_T\beta$, integral on
$T$ (\cref{lem:isotropy-transfer}(b)), and $k\ge1$. The \emph{cube module at level
$n$} is the group $R_{k,n}$ of maps $U\colon\F_2^k\times\F_2\times\F_2\to T/2^nT$; its
\emph{specialization} at a corner $\varepsilon\in\{0,1\}^k\times\{0,1\}^2$ is
$U(\varepsilon)=\sum_e(-1)^{\varepsilon\cdot e}U(e)$. The \emph{level module} $Y_k$ is the group of
maps $\F_2^k\to T/4T$, with the refinement $B_k(s,s')=\sum_e b(s_e,s'_{e+\mathbf 1})$ and
$Q_k(s)=\sum_{e_1=0}b(s_e,s_{e+\mathbf 1})$ modulo $4$, where $\mathbf 1$ is the vector of ones.
For $n\ge2$ the \emph{components} of $U$ are $(f,y,z,d)\in Y_k^4$ with $f(e)=\sum_{a,a'}U(e,a,a')$,
$y(e)=U(e,1,0)+U(e,1,1)$, $z(e)=U(e,0,1)+U(e,1,1)$ and $d(e)=U(e,1,1)$, reduced modulo $4$. The
\emph{high subgroup} $\Lambda_k\subseteq Y_k$ consists of the reductions of maps
$t\colon\F_2^k\to T$ with $\sum_e(-1)^{\varepsilon\cdot e}t(e)\in2^{k-1}T$ for every
$\varepsilon\in\{0,1\}^k$.

\begin{lemma}\label{lem:high-coefficients}
\begin{enumerate}
\item[(a)] Let $k\ge1$, $n\ge k+1$ and $U\in R_{k,n}$ with $U(\varepsilon)\equiv0\pmod{2^{k+1}}$ for
every corner $\varepsilon$. Then the four components of $U$ lie in $\Lambda_k$, the first is killed
by $2$, and the second and third are constant modulo $2$, that is $y(e)\equiv y(0)$ and
$z(e)\equiv z(0)$ in $T/2T$ for every $e$.
\item[(b)] Let $T$ be a stable lattice and $k\ge5$. Then $Q_k$ vanishes on $\Lambda_k$; hence
$B_k(s,s')=0$ for all $s,s'\in\Lambda_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On lifts to $T$, the specializations of $f$, $2y$, $2z$ and $4d$ at a prefix corner
$\varepsilon'$ are signed sums of corners, so those of $f,y,z,d$ lie in
$2^{k+1}T,2^kT,2^kT,2^{k-1}T$; inverting the specialization over $\F_2^k$ gives the assertions, $T$
being torsion free.

(b) For $s$ the reduction of $t$ with specializations $2^{k-1}w_\varepsilon$, Parseval gives
$2^{k+1}\sum_{e_1=0}b(t_e,t_{e+\mathbf 1})=2^k\sum_eb(t_e,t_{e+\mathbf 1})=2^{2k-2}\sum_\varepsilon(-1)^{|\varepsilon|}b(w_\varepsilon,w_\varepsilon)$,
so the sum defining $Q_k(s)$ lies in $2^{k-3}\Zt\subseteq4\Zt$; the rest is polarization.
\end{proof}

\emph{Local data.} Let $v$ be a place, $k\ge7$ and $G_v$ the decomposition group. Local data at
$v$ consist of a square class $\aorig$, maps $\eta_i\colon G\to\F_2$ ($i$ a prefix position), a prefix
cochain $f$, two cochains $Z_1=(\alpha_1,g_1,u)$ and $Z_2=(\alpha_2,g_2,a)$ with values in the
extension module $\F_2\times W\times\F_2$ of the prefix module $W$ (\cref{sec:prefix}), square
classes $a_\varepsilon$ and local cochains $c_\varepsilon\colon G_v\to T/2^{k+1}T$ at the corners,
and a locally constant $C\colon G_v\to R_{k,k+4}$, such that on $G_v$: $\eta_i,f,Z_1,Z_2$ are
locally constant, the $\eta_i$ are additive and $f,Z_1,Z_2$ are crossed homomorphisms for the prefix
and extension actions; each $c_\varepsilon$ is allowed at level $k+1$ for $a_\varepsilon$;
$\chi_{a_\varepsilon}=\chi_{\aorig}\cdot(-1)^{\varepsilon\cdot\vartheta}$ with $\vartheta=(\eta,u,a)$; the
specializations of $C$ reduce to the $c_\varepsilon$; and the first three components of $C$ reduce
modulo $2$ to $f$, $g_1+uf$ and $g_2+af$. A \emph{local interpolant} is a locally constant crossed
homomorphism $C^l\colon G_v\to R_{k,k+4}$ for the $\aorig$-twisted action of $G_v$ translated by
$\vartheta$ whose specializations are allowed at level $k+4$ for the $a_\varepsilon$ and reduce to the $c_\varepsilon$. A \emph{level
structure} is the refinement $(B_k,Q_k)$ with the maps $T_g$ of $Y_k$ induced by the twisted action
of $g$ translated by $\eta(g)$. For these, put
\begin{equation}\label{eq:11}
J_v(g,h)=(\Upsilon(g)-c(g))\star T_{i(g)}T_g\Upsilon(h)-H_{i(g),i(h)}\bigl(\Upsilon(g),T_g\Upsilon(h),\partial \Upsilon(g,h),\alpha_1(g)\bigr),
\end{equation}
where $\Upsilon$ and $c$ are the components of $C$ and $C^l$, $i(g)=(u(g),a(g))$ and
$\partial \Upsilon(g,h)=\Upsilon(g)+T_{i(g)}T_g\Upsilon(h)-\Upsilon(gh)$, and let $z_v=\zeta^{J_v}$ be the corresponding
$\mu_4$-valued $2$-cochain, $\zeta$ being the fixed primitive fourth root of unity. For local data with
a local interpolant and a level structure, the hypotheses of \cref{lem:replacement}(a) hold with
$\Lambda=\Lambda_k$ and $u_g$ the cyclotomic character modulo $4$, by \cref{lem:high-coefficients}:
the corners of $\partial \Upsilon$ vanish modulo $2^{k+1}$, and in its second and third components
the prefix differentials of $g_1+uf$ and $g_2+af$ (\eqref{eq:9}) cancel the translation of the first
component modulo two; the centre law is the crossed relation of $Z_1$.

\begin{lemma}\label{lem:replacement}
\begin{enumerate}
\item[(a)] Let $(B,Q)$ be a refinement on $Y$ with $\Lambda$ isotropic, let $G$ be a group, $i$ a
homomorphism from $G$ to bit pairs, $T_g$ additive maps of $Y$ with $T_{gh}=T_gT_h$,
$T_g\Lambda\subseteq\Lambda$ and $Q(T_gx)=u_gQ(x)$ for some $u_g\in R$ with $2u_g=2$. Let
$\Upsilon,c\colon G\to Y^4$ and $\alpha\colon G\to R$ satisfy $c(gh)=c(g)+T_{i(g)}T_gc(h)$, $\Upsilon(g)-c(g)\in\Lambda^4$,
$\partial \Upsilon(g,h)$ a $\Lambda$-defect and $2\alpha(gh)=2\gamma_{i(h)}(\Upsilon(g),T_g\Upsilon(h);\alpha(g),\alpha(h))$
for all $g,h$, where $T_g$ acts componentwise. Then $J$, defined by \eqref{eq:11} with $\alpha$ in
place of $\alpha_1$, satisfies
$u_gJ(h,l)-J(gh,l)+J(g,hl)-J(g,h)=0$.
\item[(b)] In the setting of (a), keep the hypotheses $T_g\Lambda\subseteq\Lambda$ and
$Q(T_gx)=u_gQ(x)$ with $2u_g=2$, but let $i$ be an arbitrary map to bit pairs and drop the
hypotheses $T_{gh}=T_gT_h$, on $c(gh)$ and on $\alpha$. Let $E\colon G\to Y^4$ take $\Lambda$-defect values. Then, writing $J(\Upsilon)$ for
\eqref{eq:11} with first argument $\Upsilon$,
\[
J(\Upsilon)(g,h)-J(\Upsilon-E)(g,h)=\varpi(\Upsilon(gh),E(gh))-\varpi(\Upsilon(g),E(g))-u_g\varpi(\Upsilon(h),E(h)).
\]
\item[(c)] Let $v=\fp$ be a prime with $2\notin\fp$ and $\fp\notin S$, and take local data at $\fp$
with $\ord_\fp(a_\varepsilon)$ even for every $\varepsilon$, with $Z_1,Z_2$ invariant under
multiplication by the inertia group on either side, and with $C(g)$ determined by
$(c_\varepsilon(g))_\varepsilon$, $Z_1(g)$ and $Z_2(g)$. Then there is a local interpolant such
that for every level structure $z_\fp$ is a $2$-cocycle and a coboundary.
\item[(d)] At every place $v$, for local data with $\eta_i$, $Z_1$ and $Z_2$ zero on $G_v$ and
$c_\varepsilon=c_{\varepsilon'}$ for all corners, there is a local interpolant such that for every
level structure $z_v$ is a $2$-cocycle and a coboundary.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The coboundary of the first term of $J$ is $\partial \Upsilon(g,h)\star T_{i(gh)}T_{gh}\Upsilon(l)$, by the
isotropy of $\Lambda$, the crossed relation of $c$ and $(T_gx)\star(T_gx')=u_g\,x\star x'$; that of
the second term is the same by \cref{lem:primitive-change}(b), the centre law and $Q\circ T_g=u_gQ$.

(b) Apply \cref{lem:primitive-change}(a) with $x=\Upsilon(g)$, $x'=T_g\Upsilon(h)$, $p=\partial \Upsilon(g,h)$,
$e=E(g)$, $e'=T_gE(h)$ and $q=E(gh)$, so that the new defect is $\partial(\Upsilon-E)(g,h)$; the similitude
gives $\varpi(T_g\Upsilon(h),T_gE(h))=u_g\varpi(\Upsilon(h),E(h))$. In the first term of $J$ the changes are
$(\Upsilon(g)-c(g))\star T_{i(g)}T_gE(h)$ and $E(g)\star T_{i(g)}T_gE(h)$, both zero by isotropy, while the
term $E(g)\star T_{i(g)}T_g\Upsilon(h)$ cancels against \cref{lem:primitive-change}(a). The centre is the
same on both sides.

(c) As every $\ord_\fp(a_\varepsilon)$ is even, the twisted action translated by $\vartheta$ is
trivial on $I_\fp$, and the affine map $x\mapsto\varphi\cdot x+C(\varphi)$ of the finite set
$R_{k,k+4}$ has finite order; so it defines a crossed homomorphism of $G_\fp/I_\fp$ whose inflation
$C^l$ has $C^l(\varphi)=C(\varphi)$. Its specializations are unramified, hence allowed
(\cref{lem:local-images}(i)), and lift the $c_\varepsilon$. By (a) $z_\fp$ is a cocycle, and its
exponent $J_\fp$ and the cyclotomic character $u$ modulo $4$ are invariant under multiplication by
$I_\fp$ in either argument, the data being so. Hence both are invariant under an open subgroup
$H\supseteq I_\fp$ with $G_\fp/H$ cyclic of order $m$, generated by the image of $\varphi$, and through
an unramified character $\psi\colon G_\fp\to\Z/4m\Z$ with $\psi(\varphi)=1$, $J_\fp$ is inflated from an
$R$-valued cocycle $\Omega$ of $\Z/4m\Z$ for the action $\bar u$ through which $u$ factors. The cochain
with $\xi(0)=\Omega(0,0)$ and $\xi(l+1)=\xi(l)-\Omega(l,1)$ satisfies
$\xi(j)+\bar u(j)\xi(l)-\xi(j+l)=\Omega(j,l)$ for $j,l\in\N$ and
$\xi(rm)=\Omega(0,0)+r\bigl(\xi(m)-\Omega(0,0)\bigr)$, so it has period $4m$ as $4R=0$, and $J_\fp$ is
the coboundary of $\xi\circ\psi$.

(d) Here $\vartheta=0$ on $G_v$, so all corners share one allowed lift (\cref{lem:local-images}(ii)),
and $C^l$ supported at the origin with that value, $c=(c_0,0,0,0)$, is a local interpolant; $z_v$ is
a cocycle by (a). The difference $E=\Upsilon-c$ is a $\Lambda_k$-defect by \cref{lem:high-coefficients}(a)
and $g_1+uf=g_2+af=0$, so (b) replaces $\Upsilon$ by $c$ up to the coboundary of $-\varpi(\Upsilon,E)$, and for
$\Upsilon=c$ every term of $J$ vanishes, as $m$, $\varpi$, $K_{00}$ and $c_{00,00}$ vanish on vectors with
zero last three components.
\end{proof}

\emph{Tame places.} For an odd prime $\fp$ of $F$ fix a prime $\fP$ of $L$ above it with stabilizer
$G_\fP$, an element $\tau$ of its inertia group with $\tau(y)\ne y$ for some $y\in L$ with
$y^2\in F$, and $\varphi\in G_\fP$ with $\varphi(x)\equiv x^{\Nm\fp}\pmod\fP$ for $x\in\cO_L$. Let
$\Pi_n=\F_2\times\Z/2^n\Z$ with $x_0=(1,0)$ and $y_0=(0,1)$. For $(m,r)\in\Pi_n$, a bit $t$ and
elements $U_1,U_2$ of an abelian group put $\kappa_t(U_1,U_2)(m,r)=mU_1+r_tU_2$, where $m,r$ are read as the
integers in $[0,2)$ and $[0,2^n)$ and $r_t$ is $r$ modulo $2$ if $t=1$ and $r$ if $t=0$. The
\emph{double coordinates} of $x=(f,y,z,d)$ are $(2f,2y,2z)$. A \emph{signed translation} of a
group $G$ is a pair of homomorphisms $s\colon G\to\F_2$ and $i$ from $G$ to bit pairs, acting on
$Y^4$ by $g\cdot x=T_{i(g)}((-1)^{s(g)}x)$; for $E\colon G\to Y^4$ put
$\partial E(g,h)=E(g)+g\cdot E(h)-E(gh)$.

\begin{lemma}\label{lem:both-generators}
Let $\fp$ be an odd prime and $\fP,\tau,\varphi$ as above.
\begin{enumerate}
\item[(a)] Let $n>0$ and $\pi\colon G_\fP\to\Pi_n$ a locally constant homomorphism with
$\pi(\tau)=x_0$, $\pi(\varphi)=y_0$. Let a group $\Gamma$ of exponent dividing $2^n$ act on an
abelian group $\mathcal M$ with $2^n\mathcal M=0$, let $\rho\colon G_\fP\to\Gamma$ be a locally constant homomorphism
with $\rho(\tau)^2=1$, let $\sigma$ be an additive involution of $\mathcal M$ and $t$ a bit with
$\rho(\tau)$ acting as $-\sigma$ and $\rho(\varphi)$ as $\sigma^t$. Then for all $U_1,U_2\in\mathcal M$ the map
$c=\kappa_t(U_1+\sigma U_1,U_2-\sigma U_2)\circ\pi$ is a locally constant crossed homomorphism for $\rho$ with
$c(\tau)=U_1+\sigma U_1$ and $c(\varphi)=U_2-\sigma U_2$, and it is the only crossed homomorphism with these
two values.
\item[(b)] Let $Y$ be an abelian group with $4Y=0$, $(s,i)$ a signed translation of $G_\fP$ and
$E\colon G_\fP\to Y^4$ such that the double coordinates of $\partial E(g,h)$ vanish for all $g,h$.
Then the double coordinates of $E(g)$ vanish for every $g$ if and only if they vanish at $\tau$ and
at $\varphi$.
\end{enumerate}
\end{lemma}

\begin{proof}
A homomorphism from $G_\fP$ to a group of exponent dividing $2^m$ kills wild inertia and the
pro-odd part of the tame quotient, whose elements have $2^m$-th roots. The quotient by these is the
product of the closed procyclic subgroups generated by the images of $\tau$ and $\varphi$, and every
element of such a subgroup is a power $x^i$, $0\le i<2^m$, of its generator times a $2^m$-th power,
which the homomorphism kills. So it takes at most $2^{2m}$ values, the preimage of each is closed,
being the image of a compact set under a continuous map, and the homomorphism is locally constant and
determined by its values at $\tau$ and $\varphi$.

(a) In $\mathcal M\rtimes\Gamma$ the elements $\mathsf X=(U_1+\sigma U_1,\rho(\tau))$ and
$\mathsf Y=(U_2-\sigma U_2,\rho(\varphi))$ satisfy $\mathsf X^2=1$, $\mathsf X\mathsf Y=\mathsf Y\mathsf X$
and $\mathsf Y^{2^n}=1$, as $\sigma$ fixes $U_1+\sigma U_1$, negates $U_2-\sigma U_2$ and $\rho(\tau)$ is central
in the image of $\rho$. So $x_0\mapsto\mathsf X$, $y_0\mapsto\mathsf Y$ defines a homomorphism from
$\Pi_n$ with $\mathcal M$-component $\kappa_t(U_1+\sigma U_1,U_2-\sigma U_2)$, whose composite with $\pi$ has
$\Gamma$-component $\rho$. Uniqueness follows from the opening remark applied to
$g\mapsto(c'(g),\rho(g))$ for any crossed homomorphism $c'$ with the same two values.

(b) Doubling removes the sign, so the first doubled coordinate is additive, and then so are the other two; apply the opening
remark to each.
\end{proof}

\begin{lemma}\label{lem:endpoint-interpolant}
Let $k\ge7$, $\fp\notin S$ with $2\notin\fp$, $\fP=\fP_\fp$ the selected prime above $\fp$, with
$G_\fP$ acting trivially on $T/2^{k+4}T$, $\tau$ and $\varphi$ the selected tame generator and the
selected Frobenius or its product with $\tau$, $i_0$ a prefix position and $\lambda,t$ bits. Take
local data at $\fp$ with $\eta_i=0$ on $G_\fP$ for $i\ne i_0$, $\eta_{i_0}(\tau)=1$,
$\eta_{i_0}(\varphi)=t$, $\chi_{\aorig}(\tau)=(-1)^{1+\lambda}$, $\chi_{\aorig}(\varphi)=(-1)^{\lambda t}$,
$Z_1=Z_2=0$ on $G_\fP$, $\ord_\fp(a_\varepsilon)$ even when $\varepsilon_{i_0}\ne\lambda$, and some
$w\in T$ with $c_\varepsilon(\tau)=2w$ and $c_\varepsilon(\varphi)=0$ when $\varepsilon_{i_0}=\lambda$.
Then there is a local interpolant such that for every level structure $z_\fp$ is a $2$-cocycle and a
coboundary.
\end{lemma}

\begin{proof}
Put $\sigma=\pm X_{i_0}$, the sign being $(-1)^\lambda$, an involution of $R_{k,k+4}$; by the
hypotheses on $\eta$ and $\chi_{\aorig}$, $\tau$ acts by $-\sigma$ and $\varphi$ by $\sigma^t$. Let
$\pi\colon G_\fP\to\Pi_{k+4}$ be given by the quadratic character with value $1$ at $\tau$ and $0$ at
$\varphi$ (a ramified one, times the unramified one if necessary) and the unramified map to
$\Z/2^{k+4}\Z$ sending $\varphi$ to $1$. Let $U_1$ be a lift of $w$ at the
origin, and let $U_2$ be the lower part of $C(\varphi)$, formed by its group-basis
coefficients with $i_0$-coordinate zero. On the selecting face
$\varepsilon_{i_0}=\lambda$ the element $C(\varphi)$ specializes to zero modulo $2^{k+1}$, so $U_2-\sigma
U_2$ has the prescribed specializations on the opposite face and zero on the selecting face.
\Cref{lem:both-generators}(a) with these $U_1$, $U_2$ gives $C^l$. On the selecting face its
specialization is the integral coboundary of $-w$, whose value at $\tau$ is $2w$ in the convention
$\delta x(g)=\sigma(g)x-x$; on the other face it is unramified with the prescribed Frobenius value. So
both are allowed and lift the $c_\varepsilon$ by the uniqueness in \cref{lem:both-generators}(a).
As $Z_1=Z_2=0$, the bits vanish on $G_\fP$ and $\Upsilon-c$ is a $\Lambda_k$-defect by
\cref{lem:high-coefficients}(a). Let $c=\kappa_t(U_1^+,U_2^-)\circ\pi$ with $U_1^+=U_1+\sigma U_1$, $U_2^-=U_2-\sigma U_2$. As $U_1^+$ has zero
last three components, $m(U_1^+,\cdot)=0$; as $\sigma$ is an isometry for $m$ with $\sigma^2=1$, the
cross term $m((1-\sigma)U_2,(1+\sigma)U_1)=m(U_2,(1-\sigma)(1+\sigma)U_1)$ vanishes and
$m(U_2^-,U_2^-)=m(U_2,(1-\sigma)^2U_2)=2m(U_2,U_2^-)$. So $m(\mu U_1^++\nu U_2^-,\mu'U_1^++\nu'U_2^-)=2\nu\nu'm(U_2,U_2^-)$. With
$r_t(g)^2\equiv r_1(g)\pmod4$ and $r_t(g)^2+r_t(h)^2-r_t(gh)^2\equiv-2r_t(g)(r_t(gh)-r_t(g))\pmod4$
this gives $J_\fp(g,h)=F(g)+F(h)-F(gh)$ with $F(g)=r_1(\pi g)\,m(U_2,U_2^-)-\varpi(\Upsilon(g),\Upsilon(g)-c(g))$, by
\cref{lem:replacement}(b) applied to $E=\Upsilon-c$. Hence $z_\fp$ is a coboundary.
\end{proof}

\emph{Local values.} Let $Y$ be an abelian group with $4Y=0$, $(B,Q)$ a refinement and $n\ge0$. Local
values on $\Pi_n$ are a signed translation $(s,i)$ of $\Pi_n$, a crossed homomorphism
$c\colon\Pi_n\to Y^4$, a homomorphism $N\colon\Pi_n\to Y$ with $N(x_0)=0$ and
$\alpha\colon\Pi_n\to R$ with $2\alpha(gh)=2\alpha(g)+2\alpha(h)$. For a bit $b$ let
$\iota_b(v)$ be $(0,0,v,0)$ if $b=0$ and $(0,v,0,0)$ if $b=1$, let $\Upsilon_b=c+\iota_b\circ N$, and let
$z_b(g,h)=(\Upsilon_b(g)-c(g))\star g\cdot \Upsilon_b(h)-H_{i(g),i(h)}(\Upsilon_b(g),(-1)^{s(g)}\Upsilon_b(h),\partial \Upsilon_b(g,h),\alpha(g))$.
For bits $b,\lambda,t$, $e=(-1)^\lambda$ and $p_0,m_0,m_1\in Y$ the values are \emph{prescribed} if
$s(x_0)=1-\lambda$, $s(y_0)=\lambda t$, $i(x_0)=(1-b,b)$, $i(y_0)=((1-b)t,bt)$,
$c(x_0)=\theta_b(p_0+ep_0,ep_0,0,0)$, $c(y_0)=\theta_b(m_0-em_0,-em_0,m_1-em_1,-em_1)$, and
$2\alpha(x_0)=0$ if $b=1$; here $\theta_1$ exchanges the second and third coordinates and
$\theta_0$ is the identity.

\begin{lemma}\label{lem:endpoint-arithmetic}
Let the local values be prescribed for $b,\lambda,t,p_0,m_0,m_1$, put $n_0=N(y_0)$ and assume
$Q(n_0)=0$. Then $z_b(g,h)+z_b(gh,r)=z_b(h,r)+z_b(g,hr)$ for all $g,h,r$, and
$z_b(x_0,y_0)-z_b(y_0,x_0)$ is $0$ if $b=0$ and $2\bigl(B(p_0,n_0)+\alpha(y_0)\bigr)$ if $b=1$.
\end{lemma}

\begin{proof}
The cocycle identity is \cref{lem:replacement}(a) with $u=1$ and $\Lambda=\Z n_0$, which is
isotropic since $Q(n_0)=0$: $N$ takes values in $\Lambda$ because $N(x_0)=0$, so $\Upsilon_b-c=\iota_b\circ N$
has components in $\Lambda$, and $\partial \Upsilon_b(g,h)=g\cdot\iota_b(N(h))-\iota_b(N(h))$ is a $\Lambda$-defect since
$4Y=0$; the centre law holds because the first coordinates of $\Upsilon_b$ are even. For the second assertion
write $\mathcal T=\theta_b(p_0+ep_0,ep_0,0,0)$, $\mathcal F=\theta_b(m_0-em_0,-em_0,m_1-em_1,-em_1)$,
$\mathcal K=\iota_b(n_0)$, $i=i(x_0)$, $j=i(y_0)$, $\mathcal F'=(-1)^{1-\lambda}(\mathcal F+\mathcal K)$,
$\mathcal U=(-1)^{\lambda t}\mathcal T$ and $P=T_i\bigl((-1)^{1-\lambda}\mathcal K\bigr)-\mathcal K$. The
forward cup vanishes because $N(x_0)=0$. The reverse cup equals $\mathcal K\star T_j\mathcal U$. The
centre $\alpha(x_0)$ drops out of $c_{i,j}$ because $2\alpha(x_0)=0$ whenever it is multiplied by
$a_j=1$. So
$z_b(x_0,y_0)-z_b(y_0,x_0)=-H_{i,j}(\mathcal T,\mathcal F',P,0)-\mathcal K\star T_j\mathcal U+H_{j,i}(\mathcal F+\mathcal K,\mathcal U,0,\alpha(y_0))$. We
expand it with $e^2=1$, $e(1+e)=1+e$, $e(1-e)=e-1$, $2(1\pm e)\equiv0$, $2Q((1-e)x+y)=2Q(y)$ and
$2Q(n_0)=0$, writing $x\cdot x'$ for $B$ and $H(x_0,y_0)$, $H(y_0,x_0)$ for its two $H$-terms.
\begin{center}
\begin{tabular}{lll}
\toprule
 & first end ($b=0$) & second end ($b=1$)\\
\midrule
forward cup at $(x_0,y_0)$ & $0$ & $0$\\
reverse cup $\mathcal K\star T_j\mathcal U$ & $e\,n_0\cdot p_0$ & $e\,p_0\cdot n_0$\\
$H(x_0,y_0)$ & $0$ & $-(1-e)p_0\cdot m_1-(2+e)p_0\cdot n_0$\\
$H(y_0,x_0)$ & $e\,n_0\cdot p_0$ & $-(3+e)m_1\cdot p_0+2\alpha(y_0)$\\
\bottomrule
\end{tabular}
\end{center}
At the first end $H(x_0,y_0)=0$ because $m=0$ as the first argument has vanishing third and fourth
coordinates, $P$ has vanishing first two coordinates, $K_{(1,0)}=2Q((1-e)m_1-en_0)=0$ and
$c_{i,j}=0$; so the difference is $0$. At the second end the term $2\alpha(y_0)$ comes from $[a_i]\alpha(y_0)$ in $c_{j,i}$, with
$a_i=1$, and the difference is $(2+e)p_0\cdot n_0-e\,p_0\cdot n_0-2(1+e)p_0\cdot m_1+2\alpha(y_0)
=2p_0\cdot n_0+2\alpha(y_0)$.
\end{proof}

\begin{lemma}\label{lem:relation-error}
\begin{enumerate}
\item[(a)] Let $\fp$ be odd with $\Nm\fp\equiv1\pmod8$, $\fP,\tau,\varphi$ as above, $n>0$,
$\pi\colon G_\fP\to\Pi_n$ a locally constant homomorphism with $\pi(\tau)=x_0$, $\pi(\varphi)=y_0$, and
local values prescribed for $b,\lambda,t,p_0,m_0,m_1$ with $Q(N(y_0))=0$. Let $\zeta\in L^\times$ be
a primitive fourth root of unity and $\omega(g,h)=\zeta^{z_b(\pi g,\pi h)}$. Then $\omega^2$ is the
coboundary of a locally constant cochain, and $\omega$ is if and only if $b=0$ or
$2(B(p_0,N(y_0))+\alpha(y_0))=0$.
\item[(b)] Let $k\ge7$, $\fp\notin S$ with $2\notin\fp$, $\fP=\fP_\fp$ the selected prime above
$\fp$, with $G_\fP$ acting trivially on $T/2^{k+4}T$, $\tau$ and $\varphi$ the selected tame
generator and the selected Frobenius or its product with $\tau$, $b,\lambda,t$ bits and $s\in T/2T$. Put $(Z,Z')=(Z_1,Z_2)$ if $b=0$ and $(Z_2,Z_1)$ if $b=1$, and call a corner
selecting if its first endpoint coordinate (when $b=0$) or its second (when $b=1$) is $\lambda$. Take local data at $\fp$ with $\eta=0$ and
the last coordinate of $Z'$ zero on $G_\fP$, $Z'(\tau)=0$, $Z(\tau)$ with last coordinate $1$ and
middle coordinate $\delta_0s$, the last coordinate of $Z(\varphi)$ equal to $t$, $f(\tau)=f(\varphi)=0$,
$\chi_{\aorig}(\tau)=(-1)^{1+\lambda}$, $\chi_{\aorig}(\varphi)=(-1)^{\lambda t}$, $\ord_\fp(a_\varepsilon)$
even at the other corners, and some $w\in T$ with $w\equiv s\pmod2$, $c_\varepsilon(\tau)=2w$ and
$c_\varepsilon(\varphi)=0$ at the selecting corners. Then there is a local interpolant such that for
every level structure $z_\fp$ is a $2$-cocycle, $2z_\fp$ is a coboundary, and $z_\fp$ is a
coboundary if and only if $b=0$ or $\alpha_1(\varphi)+\pfp{g_1(\varphi)}{\delta_0s}=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\Nm\fp\equiv1\pmod8$, $G_\fP$ fixes $\zeta$, and $\omega$ is a cocycle by
\cref{lem:endpoint-arithmetic}. By Kummer theory and Hilbert's Theorem 90 the map
$H^2(G_\fP,\mu_4)\to H^2(G_\fP,L^\times)$ is injective, so for $\nu=1,2$, $\omega^\nu$ is the
coboundary of a locally constant cochain if and only if the central extension by $\mu_4$ that it
defines, inflated from the image of $G_\fP$ in $\Pi_n$, splits. For lifts $\tilde\tau,\tilde\varphi$ the tame relation $\tilde\varphi\tilde\tau\tilde\varphi^{-1}=\tilde\tau^{\Nm\fp}$
reduces to commutation, as $\tilde\tau^8=1$ and $\Nm\fp\equiv1\pmod8$, so the extension splits if and
only if the commutator $\zeta^{\nu(z_b(x_0,y_0)-z_b(y_0,x_0))}$ is $1$. By
\cref{lem:endpoint-arithmetic} its exponent is $0$ or $2(B(p_0,N(y_0))+\alpha(y_0))$, killed by $\nu=2$.

(b) Take $C^l$ from \cref{lem:both-generators}(a) with $\sigma=\pm X_A$ if $b=0$ and $\sigma=\pm X_B$ if $b=1$, as in the proof of \cref{lem:endpoint-interpolant}; $z_\fp$ is a cocycle by
\cref{lem:replacement}(a). By \cref{lem:high-coefficients}(a) for $C-C^l$ at $\varphi$, the
transverse middle coordinate of $Z'(\varphi)$ is constant in the prefix variable; let $n$ be a
constant lift, so $Q_k(n)=0$, put $J_0(g)=r(\pi g)\,n$ and $E=\Upsilon-(c+\iota_bJ_0)$. The components of $E$
lie in $\Lambda_k$. The first doubled coordinate of $E$ vanishes at $\tau$ and $\varphi$ as
$f(\tau)=f(\varphi)=0$. At $\tau$, the selecting-face value $w\equiv s$ and the hypothesis that $Z(\tau)$ has
middle coordinate $\delta_0s$ identify the parallel coefficient modulo two, and the
transverse coefficient vanishes as $Z'(\tau)=0$. At $\varphi$, retaining the lower half $U_2$ of
$C(\varphi)$ in the moving endpoint coordinate determines the parallel coefficient of $U_2-\sigma U_2$
modulo two, and the remaining transverse discrepancy is the constant middle coordinate of $Z'(\varphi)$. Subtracting $\iota_bJ_0$, with $J_0(\tau)=0$ and $J_0(\varphi)=n$,
therefore kills all three doubled coordinates at both generators, hence everywhere by
\cref{lem:both-generators}(b); so \cref{lem:replacement}(b) gives
$z_\fp=\partial(-\varpi(\Upsilon,E))+z_b\circ\pi$. Here the local values on $\Pi_{k+4}$ are
$c=\kappa_t(U_1+\sigma U_1,U_2-\sigma U_2)$, $N=r(\cdot)\,n$, the signed translation of the twist and a lift
$\alpha$ of the homomorphism $\bar\alpha$ through which $\alpha_1$ modulo two factors (as $f=0$ on
$G_\fP$), with $\alpha(y_0)=\alpha_1(\varphi)$; they are prescribed with $p_0$ the lift of $w$ and
$N(y_0)=n$. Finally $\Nm\fp\equiv1\pmod8$: the normalized pairing of \cref{sec:ends-local} takes the value $1$
at a pair of vectors of $T$, so its cyclotomic equivariance and the trivial action of $\varphi$ on
$T/2^{k+4}T$ give $\cyc(\varphi)\equiv1\pmod{2^{k+4}}$, and $\varphi$ fixes the eighth roots of
unity. Part (a) gives the assertions, $2(B(p_0,n)+\alpha_1(\varphi))=0$ being the
vanishing of $\alpha_1(\varphi)+\pfp{g_1(\varphi)}{\delta_0s}$.
\end{proof}

\begin{proof}[Proof of \cref{prop:alternating}]
The square class $\aorig$ of the local data is the twist $a(t^{\mathbf0})$ at the origin corner. The
local interpolants are chosen separately at each place; their
specializations are the local witnesses of the relative cycles of the corners. The local entries
$z_v$ defined below are classified as follows.
\begin{center}
\begin{tabular}{p{0.2\textwidth}p{0.27\textwidth}p{0.43\textwidth}}
\toprule
place & lemma & hypotheses\\
\midrule
old, inactive & \cref{lem:replacement}(d) & table fixes scalar differences, label fixes restrictions, controls vanish\\
prefix prime & \cref{lem:endpoint-interpolant} & only its own prefix difference is nonzero, controls vanish\\
endpoint $A_\lambda$, $B_\lambda$ & \cref{lem:relation-error}(b), $b=0,1$ & prefix differences, $f$ and transverse scalar difference vanish\\
other & \cref{lem:replacement}(c) & corner twists unramified, controls inertia-invariant\\
\bottomrule
\end{tabular}
\end{center}
At an endpoint the prefix cocycle vanishes by \cref{prop:prefix}(a), and the level-field splitting
makes the untwisted action trivial at the required precision. The lemma is applied with the
selected Frobenius or its product with $\tau$ chosen so that $\chi_{\aorig}(\varphi)=(-1)^{\lambda t}$;
at $B_\lambda$, since $Z_1(\tau)=0$ there, $Z_1(\varphi_{B_\lambda}\tau)=Z_1(\varphi_{B_\lambda})$. \Cref{lem:local-images}(iv) then gives the
common inertia value and the zero Frobenius value on the selecting face.

Choose a representative of the lift label at each corner (\cref{lem:missing-corner}) and let $C$ be
their interpolant with the free coefficients chosen as in
\cref{lem:control-bits}, so that the components of $C$ reduce modulo $2$ to $f$, $g_1+uf$ and
$g_2+af$. By the relative phase identity (\cref{lem:relative-pairing}) the signed sum of the phases
over the cube is $F_0$ of the alternating sum of the relative cycles, which in fourth-root
coordinates is
\[
\bigl(B_*(\partial C\smile C),\ (B_*((C-C^l)\smile C))_v\bigr).
\]
The residue $r\in R$ of $B_*$ is read as $\zeta^r$, since the sum of the signed specializations
of an element of the cube module is $2^{k+2}$ times its top coefficient and $\zeta_{k+4}^{2^{k+2}}=\zeta$. Subtracting the relative boundary
$(\partial H,(H|_v)_v)$ and using \eqref{eq:10} leaves $(0,(J_v)_v)$, that is the local entries $z_v$.

By the table and the choice of Frobenius, every local cohomology class is zero except at the second endpoints $B_\lambda$ with
$\alpha_1(\varphi_{B_\lambda})+\pfp{g_1(\varphi_{B_\lambda})}{\delta_0s_B}=1$, where it is nonzero of
order two. The character $F_0$ takes half their number, which is \eqref{eq:13}.
\end{proof}

\section{Cancellation and descent}\label{sec:cancel}


Put $E_\alpha=\exp(b^\alpha)$, with $b=\log\log X$ as in \cref{sec:phase}, and $d_F=[F:\Q]$. For a cube
frame the padded axes of the prefix positions (\cref{sec:phase}) form $\mathcal P$, those of the two endpoints are $A$ and $B$, and
$\mathcal P\times A\times B$ is the \emph{padded product}. For a specification and a homomorphism $F_0\colon\mathcal Q_L\to\Q/\Z$ the
\emph{specified phase} $\mathfrak D(x,a,b)$ is the phase exponential, computed with $F_0$, of the
labelled representative when all slots are actual and the tuple they carry satisfies the
specification with the fixed table (the predicate $\mathcal Y(x,a,b)$), and $0$ otherwise, in
particular $0$ at every point with a formal slot; means over the padded product are never
renormalized.

\begin{proposition}\label{prop:frame-mean}
Fix a datum, a low datum $\mathsf d$, an integer $k\ge7$ and $C_0\in\R$. For all sufficiently large
$X\in\N$ the following holds for every cube frame $\mathfrak f$, every specification $\mathfrak s$
of $\mathfrak f$ and every homomorphism $F_0\colon\mathcal Q_L\to\Q/\Z$. Suppose that
$\mathfrak f$ has low datum $\mathsf d$, $k$ prefix positions and cutoff $X$, at most $C_0(1+b)$
inactive primes, pairwise distinct prefix cell indices and nonnegative prefix, first-end and
second-end cell indices; that the column of $\mathfrak s$ is first eligible and its lift list
is nonempty; and that $F_0$ is a half-count character. Then the mean $\mathbb E(\mathfrak D)$ over the padded product of the specified phase
$\mathfrak D=\mathfrak D_{\mathfrak f,\mathfrak s,F_0}$ satisfies
$|\mathbb E(\mathfrak D)|\le\exp\big(-E_{0.35}/2^{2k+3}\big)$.
\end{proposition}

\subsection{Averages over cubes}\label{sec:cancel-cubes}

Let $U_1,\dots,U_k$, $A$, $B$ be nonempty finite sets, $\mathcal P=U_1\times\dots\times U_k$; means
$\mathbb E$ are uniform. For $x,y\in\mathcal P$ and
$\epsilon\in\{0,1\}^k$ let $x^\epsilon$ have $i$th coordinate $x_i$ if $\epsilon_i=0$ and $y_i$ if
$\epsilon_i=1$; write $|\epsilon|=\sum_i\epsilon_i$ and $\mathcal J$ for complex conjugation. For
$f\colon\mathcal P\to\C$ the \emph{derivative} is
$\partial_{x,y}f=\prod_{\epsilon}\mathcal J^{|\epsilon|}f(x^\epsilon)$, and for
$\Upsilon\colon\mathcal P\times A\times B\to\C$ we write $\partial_{x,y}\Upsilon(a,b)=\partial_{x,y}\Upsilon(\cdot,a,b)$
and $\mathbb E(\Upsilon)=\mathbb E_{x}\mathbb E_{a}\mathbb E_{b}\Upsilon(x,a,b)$. Call $x,y$ \emph{apart} if $x_i\ne y_i$
for every $i$. For $G\colon A\times B\to\C$ put
$\square G(a,r,b,s)=G(a,b)\overline{G(r,b)}\,\overline{G(a,s)}G(r,s)$ and, for maps $c\colon A\to C$,
$d\colon B\to E$, let $\square_{c,d}G(r,s,a,b)$ be $\square G(a,r,b,s)$ if $c(a)=c(r)$ and $d(b)=d(s)$,
and $0$ otherwise. A real $K$ is a \emph{majorant} of $G$ if
$|\mathbb E_a\mathbb E_bu(a)v(b)G(a,b)|\le K$ for all $u\colon A\to\C$, $v\colon B\to\C$ with
$|u|,|v|\le1$. For a predicate $\mathcal Y$ on $\mathcal P\times A\times B$, points $x,y$, $a,r\in A$ and
$b,s\in B$, the \emph{boundary} condition says that $\mathcal Y(x^\epsilon,a',b')$ holds for every
$\epsilon$, $a'\in\{a,r\}$, $b'\in\{b,s\}$ except $(\epsilon,a',b')=(0,a,b)$. Finally
$\iota(\mathcal P)=\sum_i(\#U_i)^{-1}$.

\begin{lemma}\label{lem:second-square}
Let $C,E$ be nonempty finite sets, $\mathfrak D\colon\mathcal P\times A\times B\to\C$, $\mathcal Y$ a predicate on
$\mathcal P\times A\times B$, $c\colon\mathcal P^2\times A\to C$, $d\colon\mathcal P^2\times B\to E$,
$H\colon\mathcal P^2\times A\times B\to\C$, $u\colon\mathcal P^2\times A\times B\times A\to\C$,
$v\colon\mathcal P^2\times A\times B\times B\to\C$ and $K\colon\mathcal P^3\to\R$. Assume
$|\mathfrak D|,|H|,|u|,|v|\le1$, $\mathfrak D=0$ outside $\mathcal Y$ and $K\ge0$, and that the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $x,y$ are apart, $a\ne r$, $b\ne s$, $c(x,y,a)=c(x,y,r)$, $d(x,y,b)=d(x,y,s)$ and the
boundary condition holds for $\mathcal Y$, then $\mathcal Y(x,a,b)$.
\item Under the hypotheses of \textup{(i)}, if $\mathcal Y(x,a,b)$ holds then
\[
\square(\partial_{x,y}\mathfrak D)(a,r,b,s)=u(y,x,r,s,a)\,v(y,x,r,s,b)\,H(y,x,a,b).
\]
\item If $x,y$ are apart, $z,y$ are apart and $x,z$ are apart, then $K(y,x,z)$ is a majorant of
$(a,b)\mapsto\partial_{x,z}H(y,\cdot,a,b)$.
\end{enumerate}
Then there is $\Theta\ge0$ with
\begin{equation}\label{eq:9.3}
|\mathbb E(\mathfrak D)|^{2^{k+2}}\le(\#C\,\#E)^3\Big(\Theta+\iota(\mathcal P)+\frac1{\#A}+\frac1{\#B}\Big),\qquad
\Theta^{2^k}\le\mathbb E_y\mathbb E_x\mathbb E_zK(y,x,z)+\iota(\mathcal P).
\end{equation}
\end{lemma}

\begin{proof}
For nonempty finite $\mathcal U,\mathcal V$, $G\colon\mathcal U\times\mathcal V\to\C$ and $w\colon\mathcal V\to\C$ with $|w|\le1$, the triangle and Jensen inequalities give
\begin{equation}\label{eq:9.1}
\Big|\mathbb E_{u,v}w(v)G(u,v)\Big|^2\le\mathbb E_v\Big|\mathbb E_uG(u,v)\Big|^2=\mathbb E_{u,u'}\operatorname{Re}\mathbb E_v
G(u,v)\overline{G(u',v)}.
\end{equation}

\emph{First inequality.} Applying \eqref{eq:9.1} to one prefix variable at a time, splitting
$\partial_{x,y}\mathfrak D$ by the colour pair with $|\sum_\gamma z_\gamma|^4\le(\#C\#E)^3\sum_\gamma|z_\gamma|^4$,
and applying \eqref{eq:9.1} once in $a$ and once in $b$ gives
\[
|\mathbb E(\mathfrak D)|^{2^{k+2}}\le(\#C\,\#E)^3\,\mathbb E_{y,r,s,x,a,b}
\operatorname{Re}\square_{c(x,y,\cdot),d(x,y,\cdot)}\big(\partial_{x,y}\mathfrak D\big)(r,s,a,b).
\]
Fix $y\in\mathcal P$, $r\in A$, $s\in B$, let $W_{y,r,s}(x,a,b)$ be $u(y,x,r,s,a)v(y,x,r,s,b)$ if $x,y$
are apart, $a\ne r$, $b\ne s$, the colours agree as in (i) and the boundary condition holds, and $0$
otherwise, and put $\Theta=\mathbb E_{y,r,s}|\mathbb E(W_{y,r,s}H(y,\cdot))|$. A nonzero box forces
the boundary condition, as $\mathfrak D=0$ outside $\mathcal Y$, and then (i) and (ii) give, pointwise,
$\operatorname{Re}\square_{c,d}(\partial_{x,y}\mathfrak D)(r,s,a,b)\le
\operatorname{Re}(W_{y,r,s}H(y,\cdot))(x,a,b)+\one_{x,y\text{ not apart}}+\one_{a=r}+\one_{b=s}$.
Averaging, with $\mathbb E_x\one_{x,y\text{ not apart}}\le\iota(\mathcal P)$, gives the first bound of
\eqref{eq:9.3}.

\emph{Factorization.} Call $w\colon\mathcal P\times A\times B\to\C$ \emph{factored} if $k=0$ and
$w(a,b)=u_0(a)v_0(b)$ with $|u_0|,|v_0|\le1$, or $k>0$ and $w(x,a,b)=g(x_2,\dots,x_k,a,b)\,h_{x_1}(x_2,\dots,
x_k,a,b)$ with $|g|\le1$ and every $h_{x_1}$ factored: each factor split off omits the next prefix
variable. $W_{y,r,s}$ is factored. Its row weight is $u(y,x,r,s,a)$ if $x,y$ are apart, $a\ne r$,
$c(x,y,a)=c(x,y,r)$ and $\mathcal Y(x^\epsilon,a,s)\wedge\mathcal Y(x^\epsilon,r,s)$ for all $\epsilon$, and
$0$ otherwise; it is bounded by one and omits $b$. Its column weight is $v(y,x,r,s,b)$ if $b\ne s$,
$d(x,y,b)=d(x,y,s)$ and $\mathcal Y(x^\epsilon,r,b)$ for all $\epsilon$, and $0$ otherwise; it is bounded by
one and omits $a$. The remaining conditions $\mathcal Y(x^\epsilon,a,b)$, $\epsilon\ne0$, form the product
over $i$ of the conditions for the $\epsilon$ with $\epsilon_1=\dots=\epsilon_{i-1}=0$, $\epsilon_i=1$, the
$i$th of which omits $x_i$.

\emph{Second inequality.} If $w$ is factored and $L(x,z)$ is a majorant of $\partial_{x,z}G$
for all $x,z$, then
\begin{equation}\label{eq:CS}
|\mathbb E(wG)|^{2^k}\le\mathbb E_x\mathbb E_zL(x,z):
\end{equation}
for $k=0$ this is the definition of a majorant, and for $k>0$ \eqref{eq:9.1} in $x_1$ with the factor
$g$ as weight gives $|\mathbb E(wG)|^2\le\mathbb E_{x_1,z_1}|\mathbb E'(h_{x_1}\overline{h_{z_1}}\,
G_{x_1}\overline{G_{z_1}})|$, where products of factored functions are factored and
$\partial(G_{x_1}\overline{G_{z_1}})=\partial_{x,z}G$, so Jensen's inequality and induction apply.
Take $w=W_{y,r,s}$ and $G=H(y,\cdot)\one_{\cdot,y\text{ apart}}$, which does not change $wG$. By (iii)
and $|\partial_{x,z}H|\le1$, $\partial_{x,z}G$ has the majorant $K(y,x,z)+\one_{x,z\text{ not apart}}$,
so $|\mathbb E(W_{y,r,s}H(y,\cdot))|^{2^k}\le\mathbb E_{x,z}K(y,x,z)+\iota(\mathcal P)$, and Jensen's
inequality in $y,r,s$ gives the second bound.
\end{proof}

\subsection{Choices made before the selection}\label{sec:cancel-padded}

The following choices are made before any candidate is selected; $S'$ and $\Sigma$ are those of
\cref{sec:phase}.

\begin{center}\small
\begin{tabular}{lll}
\toprule
 & object & depends only on \\
\midrule
(P1) & prime $\fP_\fp$ above $\fp$, tame generator $\tau_\fp$, Frobenius $\varphi_\fp$ & $\fp$ \\
(P2) & solution $f_{\mathbf P}$ of the prefix problem and prefix field $K_{\mathbf P}$ & prefix pairs $\mathbf P$ \\
(P3) & anchors: at most $J$ first-end candidates split in $K_{\mathbf P}$ & $\mathbf P$ and the list $A$ \\
(P4) & first-end section $Z(x,y,a)$ & $x$, $y$, $a$ \\
(P5) & sign $\sigma(x,y,a,b)$, read with $\varphi$ of the prime in slot $b$ & $x$, $y$, $a$, $b$ \\
(P6) & factors extended off their domain, of modulus at most $1$ & the same variables \\
\bottomrule
\end{tabular}
\end{center}

\noindent Here (P2) is \cref{prop:prefix}(a) with \cref{lem:prefix-field}(a), (P3) and (P4) are the
anchors and endpoint sections of the control family of \cref{prop:prefix}(b), $J$ is the constant
there, and
$\sigma(x,y,a,b)=(-1)^{\langle Z(x,y,a)(\varphi_\fq),\,s_B\rangle}$ if slot $b$ carries the prime $\fq$ and
$\sigma=1$ if it is formal, where $\langle(\alpha,g,u),q\rangle=\alpha+\pfp{g}{\delta_0q}$ for
$(\alpha,g,u)\in\Xi$ and $q\in\bar V$ is the pairing of \eqref{eq:13} and $s_A,s_B$ are the halves of
the column entries at the two endpoints.

\subsection{The rectangle over the compositum}\label{sec:cancel-rectangle}

For prime tuples
$\mathbf P^0,\mathbf P^1,\mathbf P^2$ and $\nu\in\{0,1\}^k$ let $\mathbf P^\nu$ be the tuple of pairs
$(P^{1+\nu_i}_i,P^0_i)$, and for solutions $f_\nu$ of the prefix problems let $K_\star$ be the compositum
of the prefix fields $K_\nu=K_{\mathbf P^\nu,f_\nu}$. Write $\eta_{p,q}$ for the twist difference of a
pair and $\Xi_\nu$ for the extension module on which $G$ acts through $f_\nu$ and the
$\eta_{\mathbf P^\nu_i}$ (\cref{sec:prefix}); $G_{K_\star}$ acts trivially on every $\Xi_\nu$. An
\emph{endpoint section} for $(s,\mathbf P,f,e_0,e,\theta)$ is one for $(s,e_0,e,\theta)$ in the sense
of \cref{sec:prefix}, formed with $\mathbf P$ and $f$. For endpoint sections $Y_\nu$ attached to
$\mathbf P^\nu$ and $q\in\bar V$, the \emph{row character} $\Psi_Y\colon G_{K_\star}\to\{\pm1\}$ is
$h\mapsto(-1)^{\sum_\nu\langle Y_\nu(h),q\rangle}$; it is a homomorphism because $G_{K_\star}$ acts
trivially.

\begin{lemma}\label{lem:row-separation}
Let $\mathfrak f$ have $k\ge1$ prefix positions, and let $\mathbf P^0,\mathbf P^1,\mathbf P^2$ be
$k$-tuples of primes outside $S'$ with $P^1_j\ne P^0_i$, $P^1_j\ne P^2_i$ for all $i,j$ and
$P^1_j\ne P^1_i$ for $i\ne j$. For each $\nu$ let $f_\nu$ solve the prefix problem for
$\mathbf P^\nu$ with some exceptional set. Let $s,q$ satisfy $\bar\beta(s,q)=1$, let $e\ne e'$ be primes,
and for each $\nu$ let $Y_\nu$ and $Y'_\nu$ be endpoint sections for
$(s,\mathbf P^\nu,f_\nu,e_0(\nu),e,\theta_\nu)$ and $(s,\mathbf P^\nu,f_\nu,e'_0(\nu),e',\theta'_\nu)$.
If $e\notin S'$, $e$ differs from every entry of $\mathbf P^0,\mathbf P^1,\mathbf P^2$ and from every
$e_0(\nu)$ and $e'_0(\nu)$, then $\Psi_Y\ne\Psi_{Y'}$ on $G_{K_\star}$.
\end{lemma}

\begin{proof}
Let $\tau=\tau_e$ and $\sigma_j=\tau_{P^1_j}$, the generators of (P1), both in $\Gal(L/K_0)$ as
their primes are outside $S'$. As $e$ is no entry of any $\mathbf P^\nu$, $\tau$ acts trivially on
every $\Xi_\nu$, so $Y_\nu(g\tau g^{-1})=g\cdot Y_\nu(\tau)$, and $Y_\nu(\tau)=(c_\nu,\delta_0s,1)$ for
some $c_\nu$ as $e\ne e_0(\nu)$. By (v) of the prefix problem if $\nu_j=0$ and by its (iv) otherwise,
$f_\nu(\sigma_j)=0$; also $\eta_{\mathbf P^\nu_i}(\sigma_j)=0$ for $i\ne j$ and
$\eta_{\mathbf P^\nu_i}(\sigma_i)=1-\nu_i$. So $\sigma^\epsilon=\prod_{\epsilon_i=1}\sigma_i$, in
increasing order of $i$, acts on $\Xi_\nu$ by $(c,t,1)\mapsto(c,t(\cdot+v),1)$ with
$v_i=\epsilon_i(1-\nu_i)$; as $\langle(c,\delta_0s(\cdot+v),1),q\rangle=c+[v=\mathbf1]\bar\beta(s,q)$
and only $\nu=0$ gives $v=\mathbf1$,
$L(\epsilon)=\sum_\nu\langle Y_\nu(\sigma^\epsilon\tau(\sigma^\epsilon)^{-1}),q\rangle=\sum_\nu c_\nu+[\epsilon=\mathbf1]$.
Summing over the $2^k$ values of $\epsilon$, with $k\ge1$, gives $\sum_\epsilon L(\epsilon)=1$, so
$\Psi_Y(g_0\tau g_0^{-1})=-1$ for some $g_0=\sigma^\epsilon$, and $g_0\tau g_0^{-1}\in G_{K_\star}$, each
prefix kernel being normal and containing $\tau$. But $Y'_\nu(\tau)=0$, since $e\notin S'$ is no entry
and differs from $e'_0(\nu)$ and $e'$, so $\Psi_{Y'}(g_0\tau g_0^{-1})=1$.
\end{proof}

For the restriction of the signs, let $\mathcal B(x,y,a,b)$ say that the slots of $(x,a,b)$ carry a tuple
$t$, the slots of $y$ carry primes $Q_i$, the prefix problem for the pairs $(t_i,Q_i)$ with exceptional
set $\Sigma$ has a solution, and both endpoints of $t$ split in the prefix field of every solution;
put $\sigma^{\mathcal B}=\sigma\one_{\mathcal B}$.

\begin{lemma}\label{lem:rectangle-compositum}
Fix a datum.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every low datum $\mathsf d$ and $k\ge7$ there are $n\in\N$ and $c_a,c_b\in\R$ with $c_b\ge0$ such that for every frame $\mathfrak f$
with low datum $\mathsf d$ and $k$ prefix positions, every $Y_*\ge1$ bounding the norms of all
prefix candidates, and all families $(\mathbf P^\nu,f_\nu)_{\nu\in\{0,1\}^k}$ in which $f_\nu$ solves
the prefix problem for $\mathbf P^\nu$ with exceptional set $\Sigma$, both entries of
$\mathbf P^\nu_i$ are candidates of position $i$, and all entries lie in a set of at most $3k$
primes, the compositum $K_\star$ of the $K_\nu$ satisfies $[K_\star:\Q]\le n$, $[K_\star:F]\le n$ and
$|\Delta_{K_\star}|\le\exp(c_a+c_b(\log Y_*+1))$.
\item For all $n\in\N$ and $c>0$ there is $\kappa_0>0$ such that the following holds for every frame
$\mathfrak f$ of the datum, specification $\mathfrak s$, $J\in\N$, family $Z$ and reals
$A_*,B_*\ge2$, $\Delta\ge0$. Assume that $\mathfrak f$ has $k\ge1$ prefix positions; $Z$ has
anchors bounded by $J$; $\bar\beta(s_A,s_B)=1$; the prefix cell indices are pairwise
distinct and differ from the endpoint cell indices, which are distinct; all prefix and first-end
candidates have norm at most $A_*$ and all second-end candidates norm in $[B_*,2B_*]$;
$\Nm(2)^2\prod_{\fp\in S'}\Nm\fp\le A_*$; $\#A\le cA_*$, $\#B\le cB_*$; and the compositum of every
family $(\mathbf P^\nu,f_\nu)_\nu$ for $\mathfrak f$ as described in (a), for the $k\ge1$ of
$\mathfrak f$ and without the lower bound $k\ge7$, satisfies $[K_\star:\Q]\le n$, $[K_\star:F]\le n$ and $|\Delta_{K_\star}|\le\Delta$. Then for all $x,z,y$ with $x,y$
apart and $x,z$ apart, $(a,b)\mapsto\partial_{x,z}\sigma^{\mathcal B}(\cdot,y,a,b)$ has the majorant
\[
\frac{\kappa_0A_*B_*}{\#A\,\#B}\Big(\frac{(1+\log B_*)^n}{A_*^{1/2}}
+\frac{(\Delta A_*)^{20(n+1)(1+C_0')}}{B_*^{1/4}}\Big)+\frac{2^kJ}{\#A},\qquad
C_0'=(3k+2^k+2)(n+1).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $d_0=[K_0:F]$ for the residual field $K_0$, $v_0$ the dimension of the representation, $a=k+2^kv_0$ and $r=a2^k$. By
\cref{lem:class-groups}(c) each $K_\nu$ is Galois over $F$ of degree at most $2^ad_0$, so
$n=d_F(2^ad_0)^{2^k}$ bounds $[K_\star:\Q]$ and $[K_\star:F]$; its discriminant bound, with $R$ the at most $3k$
entries, of norm at most $Y_*$, gives the claim with $w=r2^{r-1}d_0$,
$c_a=2^r\log\Delta_{K_0}+w(3d_F\log2+\sum_{S'}\log\Nm\fp)$ and $c_b=3kw$.

(b) Let $\kappa_0$ be the constant of \eqref{eq:R} for $n$ and $c$ (\cref{lem:rectangle}). The
derivative $\prod_\nu\sigma^{\mathcal B}(x^\nu,y,a,b)$ is supported on a rectangle $A'\times B'$ with $A'\subseteq A$, $B'\subseteq B$,
as the splitting conditions in $\mathcal B$ separate $a$ and $b$; assume it nonempty. Then the slots of $x,z,y$ carry candidates $\mathbf P^1,\mathbf P^2,\mathbf P^0$ outside $S'$ satisfying the
distinctness hypotheses of \cref{lem:row-separation} (by apartness, the injective padding and the
cells), with solvable prefix problems, and the anchors bounded by $J$ give solutions $f_\nu$ and anchor
sets of at most $J$ primes; and
$K_\star$ satisfies the bounds of the hypothesis.

\emph{Anchors.} The rows whose prime is an anchor of some vertex number at most $2^kJ$; bounding
their entries by $1$ contributes $2^kJ/\#A$ to the majorant.

\emph{Columns.} For $b\in B'$ with prime $\fq_b$, the endpoint $\fq_b$ splits in every $K_\nu$, so the
decomposition group at the fixed prime $\fP_{\fq_b}$ of (P1) fixes $K_\star$, and
$\varphi_{\fq_b}\in G_{K_\star}$ is a Frobenius at a prime of $K_\star$ of degree one over $F$ and norm
$\Nm\fq_b$; distinct columns give distinct primes.

\emph{Rows.} For a remaining row $a$ with prime $e_a$, $Y_\nu=Z(x^\nu,y,a)$ is an endpoint section
for $(s_A,\mathbf P^\nu,f_\nu,e_0(\nu),e_a,\theta_\nu)$, and
$\prod_\nu\sigma(x^\nu,y,a,b)=\Psi_a(\varphi_{\fq_b})$ for the row character $\Psi_a$ with $q=s_B$.
It is continuous and unramified outside the primes above $S'$, which contains the dyadic primes, and above the set
$\mathcal E_a$ of the entries, the anchors $e_0(\nu)$ and $e_a$, which has at most $3k+2^k+1$ elements, each of norm at most
$A_*$; as $\Nm(2)^2\prod_{S'}\Nm\fp\le A_*$, its ray modulus has norm at most $A_*^{C_0'}$. Distinct
rows give distinct characters by \cref{lem:row-separation} with $e=e_a$, $e'=e_{a'}$, as $e_a$ is no
anchor. By Kummer theory $\Psi_a$ is the character of $K_\star(\sqrt{\alpha_a})/K_\star$ with
$\alpha_a$ of even valuation outside the primes above $S'\cup\mathcal E_a$, and
\cref{prop:reciprocity}(b) over $K_\star$ attaches to it a quadratic ray character of that modulus
with the values $\Psi_a(\varphi)$ at Frobenius elements, distinct rows giving distinct ray characters. No column
prime lies in any $\mathcal E_a$ or $S'$, being in the second-end cell, and the row and column counts
are at most $cA_*$ and $cB_*$; so \eqref{eq:R} over $K_\star$, normalized by $\#A\,\#B$, gives the first
term and the anchor rows the second.
\end{proof}

\begin{proof}[Proof of \cref{prop:frame-mean}]
Let $n,c_a,c_b$ be given by \cref{lem:rectangle-compositum}(a), $c_*=4d_F+1$, $\kappa_0$ by
\cref{lem:rectangle-compositum}(b) for $n$ and $c_*$, and $J$ the constant of \cref{prop:prefix}(b). Let $X$ be large. The first eligible column places the prefix cells at levels in
$[b^{0.35},b^{0.45}]$, the first end in $[b^{0.72},b^{0.76}]$ and the second in $[b^{0.84},b^{0.9}]$, so
all cell indices are distinct, and it gives $\bar\beta(s_A,s_B)=1$. With $A_*$ the upper norm end of the first-end cell and $B_*$ the
lower norm end of the second, $E_{0.72}\le\log A_*\le E_{0.76}+\log2$, $E_{0.84}\le\log B_*\le
E_{0.9}$ and $\Nm(2)^2\prod_{S'}\Nm\fp\le A_*$. Prefix candidates have norm at most
$Y_*=2\exp(E_{0.45})$, so (a) gives $|\Delta_{K_\star}|\le\Delta=\exp(c_a+c_b(\log Y_*+1))$. The padded lengths
give $\#A\le c_*A_*$, $\#B\le c_*B_*$ and $\iota(\mathcal P)+1/\#A+1/\#B\le(k+2)e^{-E_{0.35}}$.

By \cref{prop:prefix}(b) there is a control family $(Z,c,d)$ with colours in $\mathcal C$ and
anchors bounded by $J$, and $\#C\,\#E=(\#\mathcal C)^2\le e^{\vartheta}$ with $\vartheta=O_k(1+\#I+\#\Sigma)$,
$I$ the set of inactive primes. Here $\#I\le C_0(1+b)$ and $\#\Sigma=O(1+\#I)$, the groups of cocycles and characters defining
$\Sigma$ having order at most $c_1^{1+\#I}$; so $\vartheta=O_k(1+b)$. Apply \cref{lem:second-square} to $\mathfrak D$, $\mathcal Y$, $c$, $d$,
$H(y,x,a,b)=\sigma^{\mathcal B}(x,y,a,b)$, $u(y,x,r,s,a)=\sigma^{\mathcal B}(x,y,a,s)\sigma^{\mathcal B}(x,y,r,s)$,
$v(y,x,r,s,b)=\sigma^{\mathcal B}(x,y,r,b)$ and $K$ the majorant of \cref{lem:rectangle-compositum}(b), which
gives (iii). Hypothesis (i) is the corner closure of \cref{lem:missing-corner}.

\emph{The box on a complete cube.} For (ii) let $x,y$ be apart, $a\ne r$, $b\ne s$, with equal
colours, the boundary condition and $\mathcal Y(x,a,b)$. Then all $2^{k+2}$ corners carry actual
tuples satisfying the fixed specification, and by the injective padding they form the cube spanned by
the tuples at $(x,a,b)$ and $(y,r,s)$. The box $\square(\partial_{x,y}\mathfrak D)(a,r,b,s)$ is the
exponential of the alternating sum of the phase values over this cube, so \eqref{eq:13}, with the
solution $f$, $Z_1=Z(x,y,r)-Z(x,y,a)$ and the second control of the control family, gives
$\prod_{l\in\{0,1\}}(-1)^{\langle Z_1(\varphi_{\fq_l}),s_B\rangle}$ for the second endpoints
$\fq_0,\fq_1$ in slots $b$ and $s$. By additivity of the pairing in its first argument modulo two this
is $\sigma(x,y,a,s)\sigma(x,y,r,s)\sigma(x,y,r,b)\sigma(x,y,a,b)=u\,v\,H$, the factors
$\one_{\mathcal B}$ being $1$ (\cref{prop:prefix}(a)).

\emph{The estimate.} Put $\lambda=3k+2$. In the majorant of
\cref{lem:rectangle-compositum}(b) the diagonal and the off-diagonal term are each at most $\frac12e^{-E_{0.35}}$,
as $\log A_*\ge E_{0.72}$ exceeds a constant multiple of $1+b+E_{0.35}$ and $\log B_*\ge E_{0.84}$ one of
$1+b+E_{0.76}$, which bounds $\log(\Delta A_*)$; and $2^kJ/\#A\le e^{-E_{0.35}}$. So $w=\iota(\mathcal P)+1/\#A+1/\#B$ and $K'=\mathbb E_{y,x,z}K(y,x,z)+3\iota(\mathcal P)$, which bounds $\Theta^{2^k}$ by \eqref{eq:9.3}, are at most
$\lambda e^{-E_{0.35}}$, and taking $2^{k+2}$th roots in \eqref{eq:9.3}, with $\#C\#E\le e^\vartheta$,
gives
\begin{equation}\label{eq:16}
|\mathbb E(\mathfrak D)|\le2\lambda e^{3\vartheta}e^{-E_{0.35}/2^{2k+2}}.
\end{equation}
The factor $2\lambda e^{3\vartheta}$ is $\exp(O_k(1+b))$, and since $1+b=o(E_{0.35})$ the right side is at most $\exp(-E_{0.35}/2^{2k+3})$ for
all $X$ beyond a threshold depending only on the datum, $\mathsf d$, $k$ and $C_0$.
\end{proof}

\subsection{Three-level descent and the proof of Theorem~G}\label{sec:descent}


Fix data $(F,L,n,\rho,S,C,\beta)$ satisfying the hypotheses of \cref{thm:generating} and a low
datum $d$, a lattice with a residual column (\cref{prop:extraction}). Write
$N(X)=\#\cX_F(X)$, $b=\log\log X$, $e(t)=\exp(2\pi i t)$ for $t\in\Q/\Z$, and $\mathcal G_X=\mathcal G(X)$ for the
low good set (\cref{sec:lattice}). For $k\ge7$ let $\mathcal G_{k,X}$ be the set of $a\in\mathcal G_X$
regular and with the required choices at level $k$, regularity at level $k$ being that of \cref{prop:detection} for the level fields $K_{d',k+1}$ of
all low data $d'$ with a reference pair and the intervals of level $k$, and the required choices
those of \cref{prop:first-moment}(ii). Bounding the complement of $\mathcal G_{k,X}$ by \cref{prop:detection}(iii) on the regular classes
with $\#s^{\le}\le b^{1/10}$, \cref{prop:detection}(ii), \cref{lem:sections} and
\cref{prop:first-moment}(ii) gives, for every $\nu\in\N$, a $C$ with
\begin{equation}\label{eq:descent-good}
\Prob{\cX_F}(a\notin\mathcal G_{k,X})(X)\,b^\nu\le C\qquad\text{for all large }X .
\end{equation}
Let $U_d(a)=U_d(X,a)$ and $H_d(a)$ be the numbers of full mod-four representatives reducing to the
column of $d$ and of allowed mod-two representatives (\cref{sec:first}). For $R,X\in\N$ and an integer
$j\ge3$ let $\Lambda_{R,j}(X)$ be the set of pairs $(a,c)$ with
$a\in\cX_F(X)\cap\mathcal G_X$, $0<U_d(a)\le R$, $H_d(a)\le R$, and $c$ a \emph{full mod-eight
representative} of $a$, that is, one whose reduction modulo four is full and reduces to the column
of $d$, admitting a lift to level $j$; put
$M_{R,j}(X)=\#\Lambda_{R,j}(X)/N(X)$. For a homomorphism $F_0\colon\mathcal Q_L\to\Q/\Z$ let $d_j(a,c)=\Phi_j(a,c)\in\Q/\Z$ be the phase of \cref{sec:phase-pairing} built with $F_0$. The set
$\Lambda_{R,j}(X)$ is finite; each $a$ occurs in at most $U_d(a)H_d(a)\le R^2$ pairs by \cref{lem:fibres}(ii),
so $M_{R,8}(X)\le R^2$; and $\Lambda_{R,j+3}(X)\subseteq\Lambda_{R,j}(X)$, as lifts reduce. Moreover there is a constant $C$, independent of $R$ and $j$, such that for every $R\ge1$,
$j\ge8$ and $\varepsilon>0$, for all sufficiently large $X$,
\begin{equation}\label{eq:descent-trunc}
 \Prob{\cX_F}(\mathrm{LG}_d)(X)-M_{R,j}(X)\le C/R+\varepsilon,
\end{equation}
where $\mathrm{LG}_d(a)$ says that $a\in\mathcal G_X$, $\Gen(a)$, and some full mod-eight
representative $c$ of $a$ lifts to every level $j\ge3$. Indeed then $U_d(a)\ge1$ and
$H_d(a)\le2^{n(n+1)}U_d(a)$ by \cref{lem:fibres}(i), and $(a,c)\notin\Lambda_{R,j}(X)$ forces
$R<(1+2^{n(n+1)})U_d(a)$; hence
$\one_{\mathrm{LG}_d}(a)\le\#\{c:(a,c)\in\Lambda_{R,j}(X)\}+(1+2^{n(n+1)})R^{-1}U_d(a)\one_{\mathcal G_X}(a)$,
and averaging with \eqref{eq:6} gives \eqref{eq:descent-trunc} with $C$ equal to $1+2^{n(n+1)}$ times the constant of \eqref{eq:6}.

\subsubsection{Transfer and multiplicities}\label{sec:descent-frames}
Let $k\ge7$. A twist $a$ is \emph{good at level $k$} if $a\in\cX_F(X)\cap\mathcal G_{k,X}$ and no
large prime of $a$ has its cell level at an interior dividing level
$b^{0.35}+i(b^{0.45}-b^{0.35})/k$, $0<i<k$, of \cref{prop:detection}. For a class $a$ and a full
mod-four representative $\theta$ of $a$ reducing to the column of $d$, a \emph{chosen pair}
$(x,t)$ for $(a,\theta)$ consists of a frame $x$ with low datum $d$, $k$ prefix positions and cutoff
$X$, and an admissible tuple $t$ of $x$ with twist $a(t)=a$ at which the strict label of $\theta$ is
first eligible (\cref{sec:phase-records}). If the cells of the large primes of $a$ are pairwise
distinct, there is at most one chosen pair: the first-eligible rules of two chosen pairs select
identical cells at every slot (the least eligible cell in the interval of each prefix position, the
lexicographically least eligible pair of endpoint cells), hence identical primes at the selected slots, identical inactive
sets consisting of all remaining primes of the odd support, identical records and identical base
classes $a_0$ (the twist character minus the scalar sections of the selected primes). If $a$ is good at level $k$ and $X$ is large, the required
choices at level $k$ give a chosen pair for every such $\theta$; the exclusion of interior dividing
levels makes the selected prefix primes distinct.

Let $\mathrm{Fr}_k(X)$ be the set of frames of the chosen pairs for the pairs $(a,\theta)$ with $a$ good at
level $k$. For $x\in\mathrm{Fr}_k(X)$ let $\mathcal T_R(x)$ be the set of fixed-place tables of the tuples
of such chosen pairs at $x$ whose twist $a'$ satisfies $0<U_d(a')\le R$ and $H_d(a')\le R$. Independently of $R$, let the
column set of $x$ consist of the strict mod-four labels of all chosen pairs with frame $x$ for the
pairs $(a,\theta)$ with $a$ good at level $k$, and the label set of $x$ of the strict mod-eight
labels of all full mod-eight representatives at their tuples. For a
candidate tuple $t$ of $x$ with twist $a_t$ put $B_R(x,t)=0$ unless $t$ is admissible with table in
$\mathcal T_R(x)$, and otherwise
\[
 B_R(x,t)=\sum_{c}\one_{c\text{ lifts to level }k+1}\,e(d_{k+1}(a_t,c)),
\]
the sum over the full mod-eight representatives $c$ of $a_t$ whose two strict labels lie in the
column and label sets. A pair $(x,t)$ \emph{qualifies} for $(a,c)$ if $a_t=a$, the
table of $t$ lies in $\mathcal T_R(x)$ and the two labels of $c$ lie in the column and label sets.

\begin{lemma}\label{lem:table-transfer}
Let $x$ be a frame whose prefix and endpoint records split in the level field $K_{d,k+1}$, and let
$t,t'$ be admissible tuples of $x$ whose fixed-place tables agree at every pair of positions. Then
$U_d(a_t)=U_d(a_{t'})$, $H_d(a_t)=H_d(a_{t'})$, the allowed local sets at every level agree at the
places old for $S'$ and at the inactive primes, and for mod-four representatives $\theta$ of $a_t$
and $\theta'$ of $a_{t'}$ with the same strict label, $\theta$ is full if and only if $\theta'$ is.
\end{lemma}

\begin{proof}
Write $\fp_P$ and $\fp'_P$ for the primes of $t$ and $t'$ at a position $P$. From a binary
representative $z$ of $a_t$ subtract $\sum_PR_{\fp_P,\bar V}(z(\tau_{\fp_P}))$; the remainder is
unramified outside $S'$ and, included into $\mathcal M_d$ by $x\mapsto(x,0)$, an old extended cocycle, so the
table records its Frobenius readings. Adding back $\sum_PR_{\fp'_P,\bar V}(z(\tau_{\fp_P}))$ gives a
function whose inertia and Frobenius readings at $\fp'_P$ agree with those of $z$ at $\fp_P$, by the
equality of the tables. If neither twist has a full mod-four representative reducing to the column
of $d$, both full counts are zero. Otherwise the existence of a full representative on either side
supplies a reference pair for the low datum, and we may perform the extended-cocycle transfer,
interchanging the two tuples if necessary; the binary transfer above is independent of this
distinction. On the extended cocycle of a mod-four representative reducing to the column of $d$ the
same operation changes the last coordinate by the differences of the scalar sections at
corresponding positions, which the old-scalar entries of the table fix; so it gives the last
coordinate of $a_{t'}$, and the mod-four representative of $a_{t'}$ is recovered with the reference
cocycle.

The result is allowed at every place. At a moving position $P$ the prime $\fp'_P$ splits in
$K_{d,k+1}$, so the untwisted action of its decomposition group is trivial, and the transferred
function is zero on the elements of positive twist sign and equal to the inertia reading at $\fp_P$
on the others (at $\tau$ and $\varphi$ by the table, hence on the decomposition group), which is
allowed. At the inactive primes and the places old for $S'$ the local entries of the table give
agreement with the original; at the remaining primes outside $S'$ both functions are unramified, and
\cref{lem:local-images} applies. Transferring back gives the inverse map, so $U_d$, $H_d$ and the
local sets agree. Fullness depends only on the inertia labels at the large primes, all positions or
inactive primes, hence on the strict label.
\end{proof}

\begin{lemma}\label{lem:frame-comparison}
Let $k\ge7$. There is $X_0$ such that for every $X\ge X_0$, every $R\in\N$ and every homomorphism
$F_0\colon\mathcal Q_L\to\Q/\Z$,
\[
 \Bigl|\sum_{(a,c)\in\Lambda_{R,k+1}(X)}e(d_{k+1}(a,c))
   -\sum_{x\in\mathrm{Fr}_k(X)}\ \sum_{t\text{ candidate tuple of }x}B_R(x,t)\Bigr|
 \le 2R^2\,\#\{a\in\cX_F(X):a\text{ is not good at level }k\}.
\]
\end{lemma}
\begin{proof}
The first sum is $\sum_{a\in\cX_F(X)}\Sigma_1(a)$, where $\Sigma_1(a)$ is
zero unless $a\in\mathcal G_X$, $0<U_d(a)\le R$ and $H_d(a)\le R$, and is otherwise the sum of
$e(d_{k+1}(a,c))$ over the full mod-eight representatives $c$ with a lift to level $k+1$. For large
$X$ an admissible tuple with a retained table has its twist in the sample (by the old local tuple
and the upper-cell product bound), so the second sum
is $\sum_{a\in\cX_F(X)}\Sigma_2(a)$, with $\Sigma_2(a)$ the sum of $B_R(x,t)$ over the $(x,t)$ with
$a_t=a$. The records of a frame in $\mathrm{Fr}_k(X)$ split in $K_{d,k+1}$, the chosen positions being large
split, so by \cref{lem:table-transfer} a tuple with the table of a chosen tuple with both counts at
most $R$ has $0<U_d(a_t)\le R$ and $H_d(a_t)\le R$.

At most one pair qualifies for $(a,c)$, by the uniqueness of chosen pairs, the cells of a
qualifying $t$ being those of a frame selected from a good twist and hence pairwise distinct.
If $a$ is good at level $k$ and $X$ is large, a chosen pair exists for every full mod-four
representative and qualifies exactly when both counts are at most $R$, so $\Sigma_2(a)=\Sigma_1(a)$.
Otherwise $|\Sigma_1(a)|\le R^2$ by \cref{lem:fibres}(ii), and $|\Sigma_2(a)|\le U_d(a)H_d(a)\le R^2$,
each term coming from a $c$ with one qualifying pair, whose table forces both counts to be at most
$R$. Summing over the twists that are not good gives the bound.
\end{proof}

For $x\in\mathrm{Fr}_k(X)$ let $\Lambda_x$ be the set of strict level-$(k+1)$ labels of lifts of the full
mod-eight representatives at the admissible tuples of $x$ with table in $\mathcal T_R(x)$, and
\[
\ell_x=\Bigl\lfloor\log_2\max\bigl(\{1\}\cup\{n(t,c):(t,c)\text{ relevant}\}\bigr)\Bigr\rfloor,
\]
where $(t,c)$ runs over these tuples and representatives and $n(t,c)$ is the number of strict
level-$(k+1)$ labels of lifts of $c$ at $t$. Let $P(x)$ be the number of points of the padded
product of $x$. Of the objects attached to $x$, the table set $\mathcal T_R(x)$, the sums $B_R(x,t)$,
$\Lambda_x$ and $\ell_x$ depend on $R$, through the two count bounds in $\mathcal T_R(x)$; the set
$\mathrm{Fr}_k(X)$, the column set and the label set do not.

\begin{lemma}\label{lem:specification-count}
Let $k\ge7$ and $R\in\N$. There is $C$ such that for all large $X$ and every $x\in\mathrm{Fr}_k(X)$
\[
\#\mathcal T_R(x)\cdot\#(\text{column set of }x)\cdot\#(\text{label set of }x)\le e^{C(1+b)^3},\qquad
(1+\#\Lambda_x)^{\ell_x+1}\le e^{C(1+b)^3},
\]
and $\sum_{x\in\mathrm{Fr}_k(X)}P(x)\le X e^{C(1+b)^3}$.
\end{lemma}

\begin{proof}
The inactive set $I$ of $x$ lies in the odd support of a twist regular at level $k$, so
$\#I=O_k(1+b)$, and $\#\Sigma=O_k(1+b)$ as in the proof of \cref{prop:frame-mean}.
A strict label at a fixed precision is determined by its values on $\Sigma$ and at the active tame
generators, by one of finitely many old local restrictions, and at each inactive prime by one of
boundedly many readings, the bound being independent of the prime and of $X$; so there are
$e^{O_k((1+b)^2)}$ strict labels at each fixed precision. Apply this label bound at the three
precisions $2,3,k+1$. This bounds respectively the column set, the label set and $\Lambda_x$. A
representative has $e^{O_k(1+b)}$ lifts, so $\ell_x=O_k(1+b)$; a table has $O_k((1+b)^2)$ entries,
each one of $e^{O_k(1+b)}$ values, which bounds $\#\mathcal T_R(x)$.

For the sum of the $P(x)$, group the frames by the regular shape $\sigma=(\xi,t,e)$ of a selecting
twist, with $e$ of length $l$, and the injection of the $k+2$ slots into its cells. A fibre
$\mathcal F(\sigma,\boldsymbol\fp)$ lies in one coset of the finite kernel of the parity map, and at
most $2[F:\Q]Y$ primes have norm at most $Y$; this bounds the inactive tuples and the base classes.
As regular shapes have $\#t+l\le C_0b$ by (R1) and $0\le k_i\le2e^{2b}$, (R4) gives
$\prod_i\mathrm{size}(k_i)\le(2[F:\Q]+1)^lX/\Nm t$, and summing over $\xi$, over $t$
($\sum_t\Nm t^{-1}\ll b^8$), over $e^{O(b^2)}$ lists and over the $e^{O_k((1+b)^2)}$ injections and
splitting bits gives the last bound.
\end{proof}

\subsubsection{Completion and descent}\label{sec:descent-completion}

\begin{lemma}\label{lem:completion}
For every low datum $d$, $\Prob{\cX_F}(\mathrm{LG}_d)(X)\to0$ as $X\to\infty$.
\end{lemma}
\begin{proof}
\emph{The phase sum at fixed $R\ge1$ and $j\ge8$.} Let $k=j-1$ and $F_0$ a half-count
character, which exists by \cref{prop:half-count}(a). Each $n(t,c)$ is $0$ or a power of two at most $2^{\ell_x}$, the
lifts forming a coset of a finite abelian $2$-group on which the strict label is injective, so
\[
 \one_{n>0}=1-\prod_{i=0}^{\ell_x}\bigl(1-n2^{-i}\bigr)
  =\sum_{\emptyset\ne s\subseteq\{0,\dots,\ell_x\}}\kappa_s\,n^{|s|},\qquad
 \kappa_s=-(-1)^{|s|}\prod_{i\in s}2^{-i},
\]
because the product vanishes at $n=2^e$, $e\le\ell_x$, and equals one at $n=0$; and
$n^m=\sum_{\lambda\in\Lambda_x^m}\prod_{r\le m}\one_{\lambda_r\text{ is a lift label}}$. Substituting
this for the lift indicator in $B_R(x,t)$, the second sum of \cref{lem:frame-comparison} is
$\sum_\sigma\kappa_{s(\sigma)}\sum_{\text{box}}\phi_\sigma$, where $\sigma$ runs over the
specifications (a frame, a table in $\mathcal T_R(x)$, a column label, a mod-eight label, $s$ and
an ordered list $\lambda\in\Lambda_x^{|s|}$), the inner sum runs over the
padded product of the frame, and $\phi_\sigma$ is the specified phase; the phase is independent of
the lift by \cref{lem:relative-pairing}, with the pairing laws of \cref{prop:half-count}(b). The specifications satisfy the hypotheses of
\cref{prop:frame-mean}, with one constant $C_0$, and $|\kappa_s|\le1$. The number of lists is at most
$(1+\#\Lambda_x)^{\ell_x+1}$, so by \cref{lem:specification-count} the weights sum to at most
$Xe^{C_c(1+b)^3}$. By \cref{prop:frame-mean} every box sum is at most its size times
$\exp(-E/2^{2k+3})$, $E=\exp(b^{0.35})$, and $C_c(1+b)^3\le E/2^{2k+4}$ for large $X$. At most
$\delta_k(X)N(X)$ twists are not good at level $k$, $\delta_k(X)$ being the mass outside
$\mathcal G_{k,X}$ plus that of an interior dividing level. With
\cref{lem:frame-comparison} this gives for large $X$
\begin{equation}\label{eq:17p}
 \Bigl|\sum_{(a,c)\in\Lambda_{R,j}(X)}e(d_j(a,c))\Bigr|
  \le 2R^2\delta_k(X)N(X)+X\exp\bigl(-2^{-(2k+4)}E\bigr).
\end{equation}
As $\delta_k(X)\to0$ (\eqref{eq:descent-good}, \cref{prop:detection}) and $N(X)\ge cX$ with $c>0$
(\cref{prop:detection}(i)), the left side is $o(N(X))$.

\emph{Three further levels.} If $(a,c)\in\Lambda_{R,j+3}(X)$ then $e(d_j(a,c))=1$ by \cref{lem:relative-pairing}. As $1+\mathrm{Re}\,z\ge0$ for $|z|\le1$,
\[
 2\#\Lambda_{R,j+3}(X)\le\#\Lambda_{R,j}(X)+\mathrm{Re}\sum_{(a,c)\in\Lambda_{R,j}(X)}e(d_j(a,c)),
\]
so for every $\varepsilon>0$, $M_{R,j+3}(X)\le\frac12M_{R,j}(X)+\varepsilon/2$ for all large $X$.
From $M_{R,8}\le R^2$, induction on $l$ gives
$M_{R,8+3l}(X)\le R^2/2^l+\varepsilon(1-2^{-l})$ for all large $X$. With \eqref{eq:descent-trunc} at $j=8+3l$,
$\Prob{\cX_F}(\mathrm{LG}_d)(X)\le C/R+R^2/2^l+2\varepsilon$ for all large $X$. Choosing $R$ and then $l$ large gives the claim.
\end{proof}

\subsubsection{Proof of Theorem~G}\label{sec:descent-proof}
\begin{proof}[Proof of \cref{thm:generating}]
Every $B_a$ is finite-dimensional by \cref{prop:extraction}. For $X\ge3$ a generating class in
$\mathcal G_X$ satisfies $\mathrm{LG}_d$ for one of the finitely many low data $d$
(\cref{prop:extraction}), and the mass outside $\mathcal G_X\supseteq\mathcal G_{7,X}$ is $O(1/b)$
by \eqref{eq:descent-good}; with \cref{lem:completion}, $\Prob{\cX_F}(\Gen)(X)\to0$.

Fix $h\ge0$, put $f=(1+s)^h$ and split $f\one_{\Gen}$ along $\mathcal G_X$. On
$\mathcal G_X\cap\Gen$ extraction gives a low datum $d$ with $U_d(a)\ge1$, and
\cref{lem:fibres}(iii),(i) give $2^{s(a)}\le H_d(a)\le2^{n(n+1)}U_d(a)$, so \eqref{eq:6} gives
$\Mean{\cX_F}(2^s\one_{\mathcal G_X\cap\Gen})\le C_f$ for large $X$; as $(1+m)^{2h}\le L_h2^m$ for
$m\in\N$, Cauchy--Schwarz gives
$(\Mean{\cX_F}(f\one_{\mathcal G_X\cap\Gen}))^2\le L_hC_f\,\Prob{\cX_F}(\Gen)\to0$. Off
$\mathcal G_X$, $s(a)\le c(1+\omega(a))$ with $\omega(a)$ the number of primes outside $S$ at which
$d_a$ has odd valuation (\cref{lem:linear-bound}), and $\Mean{\cX_F}((1+\omega)^{2h})\le
C_2(1+b)^{2h}$ for large $X$ (\cref{prop:detection}), so $\Mean{\cX_F}(f^2)\le C_2'(2b)^{2h}$, while
the mass outside $\mathcal G_X$ is at most $C_eb^{-2h-1}$ by \eqref{eq:descent-good}; Cauchy--Schwarz
gives $(\Mean{\cX_F}(f\one_{a\notin\mathcal G_X}))^2\le C_2'2^{2h}C_e/b\to0$.
\end{proof}

For finitely many data as in \cref{thm:generating} over the same $F$ and $L$, with Selmer
dimensions $s_i$ and generating events $\Gen_i$, and every $U\subseteq\cX_F$ of positive lower
density, $\Mean{U}\bigl(\sum_i\one_{\Gen_i}(1+s_i)^h\bigr)\to0$ for every $h\in\N$ and
$\Prob{U}(\exists i:\Gen_i)\to0$.

\section{Abelian realizations and their hypotheses}\label{sec:applications}

\subsection{Realizations and arithmetic inputs}\label{sec:inputs}

\label{sec:defs-curves}

\begin{definition}\label{def:realization}
An \emph{abelian realization} $A$ over $(F,L)$ consists of $g\in\N$, a representation $\rho_A$ of
$G$ on $V_A=\Qt^{2g}$, an additive subgroup $T_A\subseteq V_A$, a finite set $S_A$ of primes, a
division ring $D_A$ with a $\Q$-algebra structure, a ring homomorphism
$\iota_A\colon D_A\to\End_{\Qt}(V_A)$, a map $\dagger\colon D_A\to D_A$, a bilinear form $e_A$ on
$V_A$, for each $a\in\cX_F$ a $\Q$-vector space $P_{A,a}$ which is a $D_A$-module compatibly with
its $\Q$-structure, additive maps $\kappa_{A,a}\colon P_{A,a}\to\Hone(G,\rho_A\otimes\chi_a)$, and
local conditions $C_A$ for $\rho_A$. A \emph{realization class} $\cA$ assigns to every number field
$F$ and algebraic closure $L$ a set $\cA(F,L)$ of abelian realizations over $(F,L)$. Put
$r_A(a)=\dim_{D_A}P_{A,a}$ and $s_A(a)=\dim_{\Qt}B_a(\rho_A,S_A,C_A)$. A division ring $D$ is a
\emph{totally real field} if it is commutative and every ring homomorphism $D\to\C$ has real
image; $d_A=1$ if $D_A$ is a totally real field and $d_A=0$ otherwise.
\end{definition}

A Weierstrass curve $E$ over $F$ has coefficients $a_1,a_2,a_3,a_4,a_6$, invariants $b_2,b_4,b_6$
and discriminant $\Delta$, and is \emph{elliptic} if $\Delta\ne0$. For a field $K$ with an
$F$-algebra structure, $E(K)$ is the group of points of the base change of $E$ to $K$, the
nonsingular affine solutions together with the identity.

\begin{definition}\label{def:curves}
For $a\in\cX_F$ the \emph{quadratic twist} $E^a$ has coefficients
$(0,\,d_ab_2/4,\,0,\,d_a^2b_4/2,\,d_a^3b_6/4)$. The \emph{rank} of $E$ is
$\rank E=\dim_\Q(\Q\otimes_\Z E(F))$. The group $G$ acts on $E(L)$ through the coordinates, and
$E[2^k](L)=\{P\in E(L):2^kP=0\}$ carries the induced action.
\end{definition}

\begin{definition}\label{def:cm}
A \emph{point endomorphism} of $E$ is a family of additive maps $\phi_K\colon E(K)\to E(K)$, one
for each field $K$ with an $F$-algebra structure, such that $f\circ\phi_K=\phi_{K'}\circ f$ on $E(K)$
for every $F$-algebra map $f\colon K\to K'$. For $t,n\in\Z$, $E$ has \emph{complex multiplication
by} $(t,n)$ if $t^2<4n$ and some point endomorphism satisfies $\phi_K(\phi_K(P))=t\phi_K(P)-nP$ for
all $K$ and $P\in E(K)$. It has \emph{complex multiplication over $F$} if this holds for some
$(t,n)$, and \emph{complex multiplication with field at two} if it holds for some $(t,n)$ with
$t^2-4n$ not a square in $\Qt$.
\end{definition}

\begin{definition}\label{def:realizes}
An abelian realization $A$ over $(F,L)$ \emph{realizes} $E$ if $g=1$, for every $a\in\cX_F$
there is a $\Q$-linear isomorphism $P_{A,a}\cong\Q\otimes_\Z E^a(F)$, and for every $k\in\N$ there
is a surjective additive map $\pi_k\colon T_A\to E[2^k](L)$ with kernel $2^kT_A$ such that
$\pi_k(\rho_A(\sigma)x)=\sigma\pi_k(x)$ for all $\sigma\in G$ and $x\in T_A$ with
$\rho_A(\sigma)x\in T_A$.
\end{definition}

Thus $P_{A,a}\cong\Q\otimes_\Z E^a(F)$ and $T_A/2^kT_A\cong E[2^k](L)$ compatibly with $G$, and
$B_a(\rho_A,S_A,C_A)$ is the Selmer space of the local conditions $C_A$ of the realization. For abelian varieties over number fields, the
statement \texttt{SAV.Corollary1\_10} of \cite{OpenAISelmer2026} asserts that the
$p^\infty$-Selmer corank equals the Mordell--Weil rank, with an isomorphism from $\Q_p\otimes A(K)$
onto the rational Tate module of the Selmer group compatible with the Kummer map and the Galois
action.

\begin{definition}\label{def:models}
Let $\fp$ be a prime of $F$. A Weierstrass curve $W$ over $F$ is \emph{integral} at $\fp$ if
$v_\fp(a_i)\ge0$ for all $i$, and $E$ has a \emph{good model} at $\fp$ if it is integral at $\fp$
and $v_\fp(\Delta)=0$. A finite set $S$ of primes \emph{covers} $E$ if it contains every prime
above $2$ and $E$ has a good model at every $\fp\notin S$. The curve $W$ is \emph{minimal} at
$\fp$ if it is integral at $\fp$ and $v_\fp(\Delta(W'))\ge v_\fp(\Delta(W))$ for every
transform $W'$ of $W$ by an admissible change of variables over $F$ that is integral at $\fp$. Let
$E_\fp$ be a chosen transform of $E$ by such a change of variables that is minimal at $\fp$ (an
arbitrary chosen Weierstrass curve if there is none), and $\tilde E_\fp$ the curve over the
residue field $k_\fp$ of $\cO_\fp$ whose coefficients are the residues of those of $E_\fp$ (with
residue $0$ for an element outside $\cO_\fp$). Put
$a_\fp(E)=\Nm\fp+1-(N_\fp+1)$, where $N_\fp$ is the number of $(x,y)\in k_\fp^2$ satisfying the
equation of $\tilde E_\fp$, singular solutions included, and
\[
L_\fp(E,s)=1-a_\fp(E)\Nm\fp^{-s}+\one_{\Delta(\tilde E_\fp)\ne0}\,\Nm\fp\cdot\Nm\fp^{-2s}
\qquad(s\in\C).
\]
A \emph{Hasse--Weil function} for $E$ is a function $\Lambda\colon\C\to\C$ that is analytic at
every point of $\{\Re s>1\}\cup\{1\}$ and satisfies $\Lambda(s)=\prod_{\fp}L_\fp(E,s)^{-1}$ for
$\Re s>3/2$, the product being the unconditional product over all primes ($1$ if it does not
converge unconditionally). The \emph{analytic rank} $\rkan(E)\in\Ninf$ is the order at $1$ of a
fixed chosen Hasse--Weil function for $E$ (of a fixed chosen function if there is none), where
the order is $\infty$ for a function vanishing near $1$ and $0$ for one not analytic at $1$.
\end{definition}

\begin{definition}\label{def:sha}
Let $K$ be a number field, $L'$ a field with a $K$-algebra structure and $C$ a Weierstrass curve
over $K$. Then $\Hone(L'/K,C)$ is the group of locally constant $z\colon\Gal(L'/K)\to C(L')$ with
$z(gh)=z(g)+gz(h)$ modulo the maps $g\mapsto gP-P$, and $\Sha_{L'}(C/K)$ is its subgroup generated
by the classes of the $z$ that are locally trivial at $K_\fp$ for every prime $\fp$ and at $K_v$
for every infinite place $v$. Here $z$ is \emph{locally trivial} at a completion $K_w$ of $K$, with
algebraic closure $\bar K_w$, if for every $K$-embedding $\iota\colon L'\to\bar K_w$ there is
$Q\in C(\bar K_w)$ with $\iota(z(\tau))=\sigma Q-Q$ for all $\sigma\in\Gal(\bar K_w/K_w)$ and
$\tau\in\Gal(L'/K)$ with $\sigma\circ\iota=\iota\circ\tau$. The \emph{$2$-division field}
$K(C[2])\subseteq L'$ is generated over $K$ by the coordinates of the nonsingular affine points
$(x,y)\in C(L')$ with $2(x,y)=0$.
\end{definition}

\begin{definition}\label{def:root-numbers}
\emph{Root number data} $w$ assign to every number field $K$ and Weierstrass curve $C$ over $K$ a
sign $\wgl(K,C)\in\{\pm1\}$, and signs $w_\fp(C,\xi)$ for every prime $\fp$ and
$\xi\in\cX_{K_\fp}$ and $w_v(C,\xi)$ for every infinite place $v$ and $\xi\in\cX_{K_v}$. For a
completion $K_v$ of a number field and $\xi\in\cX_{K_v}$ let $\hil{\xi}{-1}{v}\in\F_2$ be $0$ if
$-1=x^2-d_\xi y^2$ has a solution in $K_v$ and $1$ otherwise. For a finite set $S$ of primes of $F$ and $\xi\in\Xi_S$,
\[
\sigma_{w,E,S}(\xi)=\prod_{v\in S\cup\Sinf}\bigl(w_v(E,\xi_v)\,(-1)^{\hil{\xi_v}{-1}{v}}\bigr),
\]
where $\Sinf$ is the set of infinite places of $F$.
\end{definition}

A condition in \cref{def:abelian-hypotheses} is required for every number field $F$ and every
algebraic closure $L$ of $F$, and, where it concerns $A$, for every $A\in\cA(F,L)$. For such $A$
we drop the index $A$ and write $g,\rho,V,T,S,D,\iota,\dagger,e,P_a,\kappa_a,C$ for its data and
$\sigma,\tau$ for elements of $G$. For $x\in D$ let $\tr_{D/\Q}(x)$ be the trace of the
$\Q$-linear map $y\mapsto xy$ of $D$ (zero if $D$ is not finite-dimensional over $\Q$).

\begin{definition}\label{def:abelian-hypotheses}
The class $\cA$ satisfies the \emph{abelian hypotheses} if every $A$ satisfies the following nine
conditions.
\begin{enumerate}
\item[(i)] \emph{Continuity}: $(\sigma,x)\mapsto\rho(\sigma)x$ is continuous on $G\times V$.
\item[(ii)] \emph{Equivariance}: $\iota(u)\rho(\sigma)=\rho(\sigma)\iota(u)$ for all $u\in D$ and
$\sigma\in G$.
\item[(iii)] \emph{Mordell--Weil}: $P_a$ is finite-dimensional over $\Q$ for every $a\in\cX_F$.
\item[(iv)] \emph{Polarization}: $e(x,x)=0$ for all $x$; if $e(x,y)=0$ for all $y$ then $x=0$; $e$
is cyclotomic for $\rho$ (\cref{def:isotropic}); $e(x,y)\in\Zt$ for all $x,y\in T$; and
$e(\iota(u)x,y)=e(x,\iota(u^\dagger)y)$ for all $u\in D$ and $x,y\in V$.
\item[(v)] \emph{Rosati positivity}: $\tr_{D/\Q}(uu^\dagger)>0$ for every nonzero $u\in D$.
\item[(vi)] \emph{N\'eron--Ogg--Shafarevich}: $S$ contains every prime above $2$, and $\rho$ is
unramified outside $S$.
\item[(vii)] \emph{Weil bound}: for every prime $\fp\notin S$, every prime $\fP$ of $\cO_L$ above
$\fp$ and every Frobenius $\varphi$ at $\fP$ (\cref{sec:defs-selmer}), some $f\in\Z[X]$ has image
in $\Qt[X]$ the characteristic polynomial of $\rho(\varphi)$, and every complex root $z$ of $f$
has $\lvert z\rvert=\sqrt{\Nm\fp}$.
\item[(viii)] \emph{Kummer isotropy}: $e$ is isotropic for $(\rho,S,C)$ (\cref{def:isotropic}).
\item[(ix)] \emph{Kummer descent}: (a) $\kappa_a(P)\in B_a(\rho,S,C)$ for all $a$ and $P\in P_a$;
(b) for all $a$, $k\in\N$ and $P_1,\dots,P_k\in P_a$ linearly independent over $\Q$, the classes
$\kappa_a(P_1),\dots,\kappa_a(P_k)$ are linearly independent over $\Qt$; (c) for all $a$,
$u\in D$, $P\in P_a$ and $z,z'\in\Zone(G,\rho\otimes\chi_a)$ such that $z$ represents
$\kappa_a(P)$ and $z'(\sigma)=\iota(u)z(\sigma)$ for all $\sigma$, the cocycle $z'$ represents
$\kappa_a(uP)$; (d) for all $u\in D$, every place $v$, every homomorphism $\psi\colon
G_v\to\{\pm1\}$ and all $z,z'\in\Zone(G_v,R_{v,\psi})$ with $z'=\iota(u)\circ z$, the class of
$z'$ lies in $C_{v,\psi}$ whenever the class of $z$ does.
\end{enumerate}
It satisfies the \emph{semisimple abelian hypotheses} if moreover every $A$ satisfies
\emph{Faltings's condition}: $\rho$ is semisimple; every $\Qt$-linear
$f\colon V\to V$ with $f\rho(\sigma)=\rho(\sigma)f$ for all $\sigma\in G$ lies in the $\Qt$-span of
$\iota(D)$; and for every $k\in\N$ and all $u_1,\dots,u_k\in D$ linearly independent over $\Q$,
the maps $\iota(u_1),\dots,\iota(u_k)$ are linearly independent over $\Qt$. It satisfies the
\emph{conjugate Selmer hypotheses} if it satisfies the semisimple abelian hypotheses and, for every
$A$ with $D$ commutative, every primitive commutant idempotent $p$ of $A$ and every $\Qt$-linear
$q\colon V\to V$ with $p^*=q$, the equality \eqref{eq:conjugate} holds.

It satisfies the \emph{realization hypotheses} if it satisfies the abelian hypotheses and, for
every elliptic curve $E$ over $F$, the following two conditions.
\begin{enumerate}
\item[(i)] \emph{Weierstrass realizations}: some $A\in\cA(F,L)$ realizes $E$ (\cref{def:realizes}).
\item[(ii)] \emph{Elliptic endomorphisms}: for every $A\in\cA(F,L)$ that realizes $E$, either
$\dim_\Q D_A=1$ and $E$ has no complex multiplication over $F$, or $\dim_\Q D_A=2$, $D_A$ is not a
totally real field and $E$ has complex multiplication over $F$ (\cref{def:cm}); and for all
$t,n\in\Z$ such that $E$ has complex multiplication by $(t,n)$ there is $u\in D_A$ with
$u^2=tu-n$.
\end{enumerate}
It satisfies the \emph{semisimple realization hypotheses} if it satisfies both the semisimple
abelian hypotheses and the realization hypotheses.

Let $w$ be root number data. The pair $(\cA,w)$ satisfies the \emph{external theorems} if $\cA$
satisfies the semisimple realization hypotheses and the following five conditions hold for every
number field $K$ and every elliptic curve $C$ over $K$.
\begin{enumerate}
\item[(i)] \emph{Finiteness of $\Sha$}: for every number field $K'$ with a $K$-algebra structure and
every algebraic closure $L'$ of $K'$, the group $\Sha_{L'}(C_{K'}/K')$ of \cref{def:sha} is
finite, where $C_{K'}$ is the base change of $C$ to $K'$.
\item[(ii)] \emph{Central order}: a Hasse--Weil function for $C$ exists, and every Hasse--Weil
function for $C$ has order at $1$ equal to $\rank C$ in $\Ninf$ (\cref{def:models}).
\item[(iii)] \emph{Point parity}: for every algebraic closure $L'$ of $K$ such that
$K'=K(C[2])\subseteq L'$ is a number field, if the $2$-primary and the $3$-primary components of
$\Sha_{L'}(C_{K'}/K')$ are finite, then $(-1)^{\rank C}=\wgl(K,C)$.
\item[(iv)] \emph{Root product}: for every $a\in\cX_K$,
$\wgl(K,C^a)=\finprod_{\fp}w_\fp(C,a_\fp)\cdot\prod_{v\mid\infty}w_v(C,a_v)$, with the
localizations of \cref{def:local-classes} over $K$.
\item[(v)] \emph{Root number at good places}: for every prime $\fp$ of $K$ not above $2$ at which
$C$ has a good model and every $\xi\in\cX_{K_\fp}$, $w_\fp(C,\xi)=(-1)^{\hil{\xi}{-1}{\fp}}$
(\cref{def:root-numbers}).
\end{enumerate}
\end{definition}

We report the cited statements nearest to these conditions. Milne describes the continuous Galois
action on the Tate module \cite[IV, \S3, p.~141]{Milne2008}, with which endomorphisms defined over
the base field commute \cite[I, Remark~10.17]{Milne2008}. The declaration \texttt{mordellWeil\_fg}
of \cite{GoogleDeepMind2026} states that the group of rational points of an abelian variety is
finitely generated, and \texttt{exists\_isPolarization} of \cite{OpenAI2026} that an abelian
variety has a polarization over its base field. Milne proves that
$(\alpha,\beta)\mapsto\mathrm{Tr}(\alpha\beta^\dagger)$ is positive definite
\cite[I, Theorem~14.3]{Milne2008}, and \texttt{rosati} of \cite{Levent2026}
provides a nondegenerate alternating cyclotomic form on the $l$-adic Tate module for which
$\mathrm{Tr}(ff')>0$ for the adjoint $f'$ of every nonzero induced endomorphism $f$; both use the
trace on the Tate module, while (v) uses $\tr_{D/\Q}$; Milne compares the two: the characteristic
polynomial of an endomorphism on $V_l(A)$ is a power of its reduced characteristic polynomial over
$\Q$, and for a subfield $K$ of $\End^0(A)$ the trace is $(2\dim A/[K:\Q])\,\mathrm{Tr}_{K/\Q}$
\cite[I, Proposition~10.23 and its proof, pp.~53--54]{Milne2008}. The declaration
\texttt{goodAt\_iff\_inertia} of \cite{OpenAI2026} and \cite[IV, Theorem~3.5]{Milne2008} state that
an abelian variety has good reduction at a prime not above $l$ exactly when inertia acts trivially
on its $l$-adic Tate module; \texttt{pureAt\_tateRep} of \cite{OpenAI2026} states the absolute
values of the Frobenius eigenvalues at a prime of good reduction, and the integrality of the
characteristic polynomial is in \cite[IV, \S3, before Theorem~3.7, and II, Theorem~1.1]{Milne2008}.
\texttt{cup\_kummer} of \cite{OpenAI2026} states that the cup product of two Kummer
classes at one finite level vanishes; Tate local duality for abelian varieties, a perfect pairing
$H^r(K,A^t)\times H^{1-r}(K,A)\to\Q/\Z$ over a $p$-adic field, is
\cite[I, Corollary~3.4 and Remark~3.5, pp.~44--45]{Milne2006a}, and it extends to archimedean
places \cite[I, Remark~3.7, p.~47]{Milne2006a}; Milne gives the finite-level exact sequence
$0\to A(K)^{(m)}\to S^S(K,A)_m\to\Sha^S(K,A)_m\to0$ \cite[I, Proposition~6.4, p.~76]{Milne2006a},
while (viii) requires vanishing at every finite level for integral representatives on some stable
lattice, after a common nonzero rescaling of the pairing. \texttt{faltings} of
\cite{Levent2026} and \cite[IV, Theorems~1.2 and 1.3]{Milne2008} state that the Tate module is
semisimple with commutant spanned by the endomorphisms, and $\Z_l\otimes\End(A)\to\End(T_lA)$ is
injective \cite[I, Theorem~10.15]{Milne2008}. \texttt{isAV} of \cite{OpenAI2026}
states that an elliptic curve is an abelian variety, and the endomorphism ring of an elliptic curve
over $\C$ is $\Z$ or an order in an imaginary quadratic field
\cite[III, Proposition~3.17 and Remark~3.18]{Milne2006b}, a classification over $\C$, while the
elliptic endomorphisms concern $F$ and $D_A$. \texttt{afterBaseChange} of
\cite{OpenAI2026} states the finiteness of $\Sha$ after finite base change for abelian varieties
over number fields. \texttt{birchSwinnertonDyer} of \cite{OpenAI2026} states, for
an abelian variety, that a Hasse--Weil function exists and that every one has order at $1$ equal
to the rank, with
the Euler factors of the Tate dual of the $l$-adic Tate module
\cite[\S3.1, after Remark~3.6]{Dokchitser2010} in place of those of the minimal model; its
$L$-function is defined by convergence of the Euler product (\texttt{HasProd}) for
$\Re s>3/2$, and that of \cref{def:models} by equality with the unconditional product
(\texttt{tprod}). Dokchitser and Dokchitser prove the point parity for elliptic curves over number
fields \cite[Theorem~1.2]{DokchitserDokchitser2009}. The global root number is the product of the
local root numbers \cite[Definition~2.1]{CowlandKellockDokchitser2023}, the local root number of
an elliptic curve over an archimedean local field is $-1$
\cite[Theorem~2.3(i), p.~5]{CowlandKellockDokchitser2023}, and at a place of good reduction the
local root number of the twist by a quadratic character $\chi$ is $\chi(-1)$
\cite[Proposition~8(i)]{Rohrlich1996}.

\subsection{The endomorphism algebra and the point bounds}\label{sec:ranks}


Throughout, $A$ is an abelian realization over $(F,L)$ with data written as in
\cref{sec:inputs}, conditions (i)--(ix) and Faltings's
condition are those of \cref{def:abelian-hypotheses}, and $\Lambda=\spn_{\Qt}\iota(D)\subseteq\End_{\Qt}(V)$.
An $f\in\End_{\Qt}(V)$ \emph{preserves the local conditions} if for every place $v$, every $\psi$
and every $u\in\Zone(G_v,R_{v,\psi})$ with class in $C_{v,\psi}$ the class of $f\circ u$ lies in
$C_{v,\psi}$.

\begin{lemma}\label{lem:comparison}
Let $a\in\cX_F$.
\begin{enumerate}
\item[(i)] Under condition (v), $D$ is finite-dimensional over $\Q$.
\item[(ii)] Under condition (ii), every $f\in\Lambda$ commutes with every $\rho(\sigma)$; under
conditions (ii) and (ix), every $f\in\Lambda$ preserves the local conditions. Under Faltings's
condition, every $\Qt$-linear $f\colon V\to V$ commuting with every $\rho(\sigma)$ lies in $\Lambda$;
under conditions (ii), (ix) and Faltings's condition every such $f$ preserves the local conditions,
and $C$ is stable.
\item[(iii)] Under conditions (ii) and (ix), if $D$ is finite-dimensional over $\Q$,
$P_1,\dots,P_t\in P_a$ are linearly independent over $D$, $z_j\in\Zone(G,\rho\otimes\chi_a)$
represents $\kappa_a(P_j)$, $f_j\in\Lambda$, $w_j=f_j\circ z_j$ and $\sum_j[w_j]=0$ in
$\Hone(G,\rho\otimes\chi_a)$, then $f_j=0$ for every $j$.
\item[(iv)] Under conditions (ii), (ix) and Faltings's condition, if $D$ is finite-dimensional over
$\Q$ and $P_a\ne0$, then $\Gen(a)$ holds for $(\rho,S,C)$.
\item[(v)] Under condition (iv) and Faltings's condition, $u^{\dagger\dagger}=u$,
$(u-u')^\dagger=u^\dagger-u'^\dagger$ and $(uu')^\dagger=u'^\dagger u^\dagger$ for all
$u,u'\in D$.
\item[(vi)] Let $D'$ be a division ring with a $\Q$-algebra structure, finite-dimensional over
$\Q$, commutative, and such that $\tr_{D'/\Q}(x^2)>0$ for every nonzero $x\in D'$, where
$\tr_{D'/\Q}$ is defined as for $D$. Then $D'$ is a totally real field.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Without a finite basis every trace on $D$ is zero, against condition (v) at $u=1$. (ii) The
$\iota(d)$ commute with $\rho$ and preserve the local conditions by conditions (ii) and (ix)(d), hence so does $\Lambda$, and the commutant clause of
Faltings's condition gives the rest. (iii) For $f_j=\sum_ic_{ji}\iota(b_i)$, $(b_i)$ a $\Q$-basis of $D$,
condition (ix)(c) gives $[w_j]=\sum_ic_{ji}\kappa_a(b_iP_j)$, and as the $b_iP_j$ are independent
over $\Q$, condition (ix)(b) gives $c_{ji}=0$. (iv) For $0\ne P\in P_a$ a representative $z$ of $\kappa_a(P)$ has class in $B_a$ by condition
(ix)(a), and an $f$ commuting with $\rho$ with $f\circ z$ a coboundary lies in $\Lambda$ by (ii) and
vanishes by (iii). (v) As $e$ is alternating, its right radical is zero too, and $\iota$ is
injective by the independence clause of Faltings's condition; moving $\iota(u)$ and $\iota(u')$
across $e$ with antisymmetry gives the three identities. (vi) As $D'$ is commutative,
multiplication by $x\in D'$ is self-adjoint for the positive definite form $\tr_{D'/\Q}(yz)$, so
its characteristic polynomial, which has the root $h(x)$ for every ring homomorphism
$h\colon D'\to\C$, has only real roots.
\end{proof}

A realization class $\cA$ satisfies the \emph{reduced hypotheses} if for every number field $F'$
and algebraic closure $L'$ of $F'$ every member of $\cA(F',L')$ satisfies conditions (i), (ii), (iv),
(v), (vi), (viii) and (ix) and Faltings's condition, and its representation has no Frobenius signs
outside its set of bad primes (\cref{def:isotropic}). The semisimple abelian hypotheses imply them:
if $\rho(\varphi)x=\mu x$ with $x\ne0$ and $\mu=\pm1$, then $\mu$ is a root of the polynomial of
condition (vii), whose roots have absolute value $\sqrt{\Nm\fp}>1$.

\begin{lemma}\label{lem:two-copies}
Let $\cA$ satisfy the reduced hypotheses and $A\in\cA(F,L)$.
\begin{enumerate}
\item[(i)] $\Van{\cX_F}(a\mapsto\pos{r_A(a)-1})$, and if moreover $\dim_\Q D=1$, then
$\Van{\cX_F}(a\mapsto\pos{s_A(a)-1})$.
\item[(ii)] $D$ is a totally real field if $u^\dagger=u$ for every $u\in D$, and
$\Van{\cX_F}(a\mapsto\dim_\Q P_a)$ if $u^\dagger\ne u$ for some $u\in D$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the criterion: if $(\rho',S,C',\beta')$
satisfies its hypotheses with Selmer dimension $s'$, and $r\colon\cX_F\to\N$ satisfies
$r\le1+s'$ and $\Gen(a)$ for $(\rho',S,C')$ whenever $r(a)\ne0$, then
$r(a)^h\le\one_{\Gen(a)}(1+s'(a))^h$ for $h>0$ gives $\Van{\cX_F}(r)$.

If $g=0$, then
$V=0$, so $P_a=0$ by condition (ix)(b) and $r_A=s_A=0$. Let $g\ge1$. Write
$\rho^2=\rho\oplus\rho$ on $V\oplus V$, with projections $p_1,p_2$ and inclusions $i_1,i_2$, let
$C^2_{v,\psi}$ consist of the classes whose two projections lie in $C_{v,\psi}$, and put
$\beta((x,y),(x',y'))=e(x,y')-e(y,x')$. The hypotheses of \cref{thm:generating} hold for
$(\rho^2,S,C^2,\beta)$: those on $\rho^2$ and the cyclotomic identity hold componentwise by
conditions (i), (vi) and (iv), the reduced hypotheses and, for semisimplicity, Faltings's condition; $C^2$ is stable, as the four
blocks $p_ke'i_l$ of an automorphism $e'$ commuting with $\rho^2$ commute with $\rho$ and preserve $C$
(\cref{lem:comparison}(ii)); $\beta$ is symmetric as $e$ is alternating, and
$\beta(i_1x,i_2y)=e(x,y)$; and for $T',c$ as in condition (viii), the primitives $b_1,b_2$ of
condition (viii) for $(p_1u,p_2w)$ and $(p_2u,p_1w)$ give the primitive $b_1-b_2$ of
\cref{def:isotropic} for $c\beta$ on $T'\times T'$.

The map $c\mapsto i_1c$ embeds $B_a$ into the Selmer space of $(\rho^2,S,C^2)$, whose dimension
$s^2(a)$ is finite by \cref{thm:generating}; so $s_A(a)\le s^2(a)$. By conditions (ix)(a),(b), $\dim_\Q P_a\le s_A(a)$,
and $r_A(a)\le\dim_\Q D\cdot r_A(a)=\dim_\Q P_a$ by \cref{lem:comparison}(i).

Let $z_1,z_2$ represent classes in $B_a$ with $(\ast)$: if $f_1,f_2$
commute with $\rho$ and $f_1\circ z_1+f_2\circ z_2$ is a coboundary, then $f_1=f_2=0$. Then
$Z=i_1\circ z_1+i_2\circ z_2$ witnesses $\Gen(a)$ for $(\rho^2,S,C^2)$, as for $e'$ commuting with
$\rho^2$ the four blocks $p_ke'i_l$ vanish by $(\ast)$ if $e'\circ Z$ is a coboundary. Condition $(\ast)$ holds if $z_1,z_2$
represent $\kappa_a(P_1),\kappa_a(P_2)$ for $P_1,P_2$ independent over $D$, by
\cref{lem:comparison}(i)--(iii), and if $\dim_\Q D=1$ and $[z_1],[z_2]$ are independent, since
then $\Lambda=\Qt\cdot1$. For (i) apply the criterion to $(\rho^2,S,C^2,\beta)$: if
$r=\pos{r_A-1}$ is nonzero at $a$, two members of a basis of $P_a$ over $D$ give $\Gen(a)$, and
$r\le\dim_\Q P_a\le s_A\le s^2$; if $\dim_\Q D=1$ and $r=\pos{s_A-1}$ is nonzero at $a$, two
members of a basis of $B_a$ give $\Gen(a)$, and $r\le s^2$.

(ii) If $u^\dagger=u$ for all $u$, \cref{lem:comparison}(v) gives $uu'=(uu')^\dagger=u'u$, and
condition (v) gives $\tr_{D/\Q}(x^2)=\tr_{D/\Q}(xx^\dagger)>0$ for $x\ne0$; apply
\cref{lem:comparison}(i),(vi). Suppose $u^\dagger\ne u$, put $\nu=u-u^\dagger$, so
$\nu^\dagger=-\nu$ by \cref{lem:comparison}(v), and
$\beta(x,y)=e(\iota(\nu)x,y)$. The hypotheses of \cref{thm:generating} hold for $(\rho,S,C,\beta)$:
the conditions on $\rho$ and $C$ as above; $\beta\ne0$, as $\iota(\nu)\ne0$ and the left radical
of $e$ is zero; $\beta(x,y)=-e(\iota(\nu^\dagger)y,x)=\beta(y,x)$; the cyclotomic identity by
condition (ii); and isotropy: with $T'$ and $c$ as in condition (viii) and $m\ge0$ with
$2^m\iota(\nu)T'\subseteq T'$, the $b$ of condition (viii) for $(2^m\iota(\nu)\circ z,w)$ (class in
$C_{v,\psi}$ by \cref{lem:comparison}(ii)) serves for $2^mc\beta$ and $(z,w)$. The criterion applies to
$r(a)=\dim_\Q P_a$ by \cref{lem:comparison}(iv) and $r\le s_A$.
\end{proof}

\begin{proof}[Proof of the point assertions of \cref{thm:minimal-rank}]
With the notation of the theorem, $\cA$ satisfies the reduced hypotheses. First, $\Van{\cX_F}(\pos{r_{A_i}-d_{A_i}})$:
if $D_i$ is a totally real field, then $d_{A_i}=1$ and this is \cref{lem:two-copies}(i); otherwise
$d_{A_i}=0$, some $u\in D_i$ has $u^\dagger\ne u$, and \cref{lem:two-copies}(ii) with
$r_{A_i}\le\dim_\Q P_{i,\cdot}$ (its proof) gives the claim. Restriction to $U$ ($\Mean{U}f\le\Mean{\cX_F}f/c$ for $f\ge0$ and large $X$) and $(\sum_ix_i)^h\le k^h\sum_ix_i^h$ give $\Van{U}\bigl(\sum_i\pos{r_{A_i}-d_{A_i}}\bigr)$. The
second assertion follows from $\Prob{U}(r\ne0)\le\Mean{U}r\to0$ for $r=\sum_i\pos{r_{A_i}-d_{A_i}}$,
as $U(X)\ne\varnothing$ for large $X$. For every class satisfying the reduced hypotheses this
proof gives the two point assertions and, by \cref{lem:two-copies}(i), $\Van{U}(\sum_{i:\,\dim_\Q D_i=1}\pos{s_i-1})$.
\end{proof}

\subsubsection{Dyadic components and Selmer excess}\label{sec:dyadic-components}

Let $p$ be a commutant idempotent. Composition with a $\Qt$-linear $t\colon V\to V$ commuting
with $\rho$ induces $t_*\colon[z]\mapsto[t\circ z]$ on $\Hone(G,\rho\otimes\chi_a)$ for every $a\in\cX_F$, linear and multiplicative in $t$, with
$1_*=1$; $p\Lambda$ is the span of the $p\iota(u)$.

\begin{lemma}\label{lem:component-excess}
Let $A$ be an abelian realization over $(F,L)$ and $a\in\cX_F$.
\begin{enumerate}
\item[(i)] If $A$ satisfies conditions (ii) and (ix) and Faltings's condition, then
$B_a(p)=\{c\in B_a:p_*c=c\}=p_*B_a$ for every commutant idempotent $p$.
\item[(ii)] If $A$ satisfies condition (ii) and Faltings's condition and $D$ is commutative, there
is a finite family $(\epsilon_j)_{j\in J}$ of pairwise orthogonal idempotents of $\Lambda$ with
$\sum_j\epsilon_j=1$ and the \emph{inverse property}: for every $j$ and every $f\in\Lambda$ with
$\epsilon_jf\ne0$ some $b\in\Lambda$, which may depend on $j$ and $f$, satisfies
$bf\epsilon_j=\epsilon_j$. Every primitive commutant idempotent is a member of every family of
idempotents of $\Lambda$ with sum $1$ and the inverse property, and every nonzero member of a
family of idempotents of $\Lambda$ with the inverse property is a primitive commutant idempotent.
\item[(iii)] Suppose that the assertion of \cref{thm:generating} holds, that $\cA$ satisfies the
semisimple abelian hypotheses, that $A\in\cA(F,L)$, that $D$ is commutative and that
$(\epsilon_j)_{j\in J}$ is a family as in (ii). Then $x_A(p,a)\le\sum_{j}x_A(\epsilon_j,a)$ for
every commutant idempotent $p$.
\item[(iv)] Suppose that the assertion of \cref{thm:generating} holds, that $\cA$ satisfies the
semisimple abelian hypotheses and that $A\in\cA(F,L)$. Then $s_A(f,a)\le s_A(a)$ for every
$\Qt$-linear $f\colon V\to V$, and $s_A(a)\le\sum_js_A(\epsilon_j,a)$ for every finite family
$(\epsilon_j)_{j\in J}$ of idempotents of $\Lambda$ with $\sum_j\epsilon_j=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By \cref{lem:comparison}(ii), $p\in\Lambda$ and $t_*B_a\subseteq B_a$ for $t\in\Lambda$; a
representative $z$ with $p\circ z=z$ gives $p_*[z]=[z]$, and for $c=[z]\in B_a$ the representative
$p\circ z$ of $p_*c$ is fixed by $p$.

(ii) By \cref{lem:comparison}(ii), $\Lambda$ is the commutant of $\rho$. An $n\in\Lambda$
with $n^2=0$ vanishes, as the projection $t\in\Lambda$ onto a stable complement of $\ker n$ gives
$nx=ntx=tnx\in\ker n\cap tV=0$; so $\Lambda$ is reduced, hence a product of fields $\Lambda/\fm$, whose unit vectors $\epsilon_\fm$ have the inverse property.
If $(\epsilon_j)$ is any family as in (ii) and $q$ a commutant idempotent, then $z=q\epsilon_j\ne0$
gives $b$ with $bz\epsilon_j=\epsilon_j$, so $bz=\epsilon_j$ and $z=\epsilon_jz=bz^2=\epsilon_j$;
thus $q\epsilon_j\in\{0,\epsilon_j\}$, and a primitive $q=\sum_jq\epsilon_j$ equals some
$\epsilon_j$. This uses neither the sum nor orthogonality, so a nonzero $\epsilon_j$, a commutant
idempotent by \cref{lem:comparison}(ii), is primitive.

(iii) The $f_j=p\epsilon_j\in\{0,\epsilon_j\}$ are orthogonal idempotents with sum $p$, and $B_a$
is finite-dimensional (proof of \cref{lem:two-copies}). By (i), $c\mapsto((f_j)_*c)_j$
injects $B_a(p)$ into $\prod_jB_a(f_j)$, and addition injects $\prod_jf_j\Lambda$ into $p\Lambda$.
As $B_a(0)=0$, $x_A(f_j,a)\le x_A(\epsilon_j,a)$ and
\[
s_A(p,a)\le\sum_js_A(f_j,a)\le\sum_jx_A(f_j,a)+\sum_j\delta_A(f_j)
\le\sum_jx_A(\epsilon_j,a)+\delta_A(p).
\]
(iv) $B_a(f)$ is spanned by elements of $B_a=B_a(1)$, which is finite-dimensional as in (iii).
By (i) and \cref{lem:comparison}(ii), $c\mapsto((\epsilon_j)_*c)_j$ maps $B_a$ into $\prod_jB_a(\epsilon_j)$, injectively as
$\sum_j(\epsilon_j)_*c=1_*c=c$.
\end{proof}

\begin{proof}[Proof of \cref{thm:commutative-components}]
Statistics are dominated on $\cX_F$ and restricted to $U$ as in the point proof. In Steps 1 to 4, for one $A$,
write $s(p)=s_A(p,a)$, $\delta(p)=\delta_A(p)$, $x(p)=x_A(p,a)$.

Step 1. Let $E\ne0$ be a commutant idempotent and $T',c$ as in condition (viii). The lattice
basis theorem for $EV\cap T'$ gives $W=\Qt^m$ and linear $j\colon W\to V$, $\pi\colon V\to W$ with $\pi j=1$,
$j\pi=E$ and $jy\in T'$ exactly when $y\in\Zt^m$. Then $\rho_W=\pi\rho j$ is a representation with
$j\rho_W=\rho j$ and $\rho_W\pi=\pi\rho$; put $C^W_{v,\psi}=\pi_*C_{v,\psi}$ and
$B^W_a=B_a(\rho_W,S,C^W)$. The hypotheses on $\rho$ pass to $\rho_W$ through $j$ and $\pi$; $C^W$
is stable by \cref{lem:comparison}(ii) applied to $t=j\vartheta\pi$ for every automorphism
$\vartheta$ of $W$ commuting with $\rho_W$; $j_*C^W_{v,\psi}\subseteq C_{v,\psi}$, as
$j_*\pi_*=E_*$ and $E$ preserves the local conditions (\cref{lem:comparison}(ii)); and if $t$
commutes with $\rho$ and $tT'\subseteq T'$, then $\beta_W(x,y)=e(tjx,jy)$ is isotropic for
$(\rho_W,S,C^W)$ with the lattice $\Zt^m$ and the constant $c$, by condition (viii) for $t\circ
j\circ u$ and $j\circ w$.

Step 2. As $j_*\pi_*=E_*$ is the identity on $B_a(E)$ (\cref{lem:component-excess}(i)), $\pi_*$
injects $B_a(E)$ into $B^W_a$, so $s(E)\le\dim B^W_a$ if the latter is finite. Every $\vartheta$
commuting with $\rho_W$ is $\pi\tilde\vartheta j$ with $\tilde\vartheta=j\vartheta\pi\in E\Lambda$; so if
$c\in B_a(E)$ has $f_*c\ne0$ for all $0\ne f\in E\Lambda$, then $\pi_*c$ gives $\Gen(a)$ for
$(\rho_W,S,C^W)$, since $\vartheta\circ z$ a coboundary gives $\tilde\vartheta_*c=0$.

Step 3. Let $p$ be a commutant idempotent with the inverse property of
\cref{lem:component-excess}(ii), written $(\mathrm I)_p$. If $0\ne c\in
B_a(p)$ and $0\ne f\in p\Lambda$, then $c=b_*f_*c$ for the $b$ of $(\mathrm I)_p$, so $f_*c\ne0$. If $s(p)>\delta(p)$, take
$0\ne c_1\in B_a(p)$ and $c_2\in B_a(p)$ outside $\{f_*c_1:f\in p\Lambda\}$; then
$(f_1)_*c_1+(f_2)_*c_2=0$ with $f_i\in p\Lambda$ forces $f_2=0$, else $c_2=(-bf_1)_*c_1$, and then
$f_1=0$.

Step 4. If $p$ has $(\mathrm I)_p$ and $e(px,y)=e(x,py)$ for all $x,y$, then
$\Van{\cX_F}(x_A(p,\cdot))$. Let $p\ne0$, split $E=p$ as in Step 1 and let $\alpha(x,y)=e(jx,jy)$
be $\beta_W$ for $t=1$; it is alternating, cyclotomic and nonzero, as $e(px_0,pz)\ne0$ for some
$x_0,z$. As in the proof of \cref{lem:two-copies}, with Step 1 for its conditions, the double of $(\rho_W,S,C^W)$ with the cross form of $\alpha$ satisfies the
hypotheses of \cref{thm:generating}. If $x(p)\ne0$, representatives of $\pi_*c_1,\pi_*c_2$ for
$c_1,c_2$ as in Step 3 satisfy $(\ast)$ by Step 2, so $\Gen(a)$ holds for the double, and
$x(p)\le s(p)\le\dim B^W_a\le\dim B^{W\oplus W}_a$; the criterion gives the claim.

By condition (iv) every $f\in\Lambda$ has a unique adjoint $f^*\in\Lambda$, and adjunction is a
linear involution reversing products. So $p^*$ is a primitive commutant idempotent, and by
\cref{lem:component-excess}(ii) every primitive commutant idempotent has $(\mathrm I)$. (i) is
Step 4.

Skew forms. Let $E$ be a self-adjoint commutant idempotent and $0\ne u\in\Lambda$ with $u^*=-u$ and
$Eu=u=uE$. Split $E$ as in Step 1, choose $m\ge0$ with $f=2^mu$ satisfying $fT'\subseteq T'$, and put
$\beta(x,y)=e(fjx,jy)$. It is symmetric as $u^*=-u$, cyclotomic, isotropic by Step 1, and nonzero,
as $\beta(\pi x_0,\pi z)=e(fx_0,z)$; so the hypotheses of \cref{thm:generating} hold for $(\rho_W,S,C^W,\beta)$.

(ii) Let $p^*=p$ and $p\iota(v)$ not self-adjoint; its adjoint is $\iota(v^\dagger)p$, so
$u=p\iota(v)-\iota(v^\dagger)p\ne0$, $u^*=-u$ and $pu=u$; apply the skew forms with $E=p$. If $s_A(p,a)\ne0$, a nonzero $c\in B_a(p)$
gives $\Gen(a)$ by Steps 3 and 2, and $s_A(p,a)\le\dim B^W_a$; the criterion gives the claim.

(iii) Let $p^*=q\ne p$. Then $q$ is primitive and $pq\in\{0,p\}\cap\{0,q\}$, so $pq=0$; $E=p+q$ is a
self-adjoint commutant idempotent and $u=p-q$ has $u^*=-u$ and $Eu=u$. If
$\min(s_A(p,a),s_A(q,a))\ne0$, take nonzero $c\in B_a(p)$ and $c'\in B_a(q)$, both in $B_a(E)$ by
\cref{lem:component-excess}(i). If $f\in E\Lambda$ and $f_*(c+c')=0$, applying $p_*$ gives
$(fp)_*c=0$, then $(fq)_*c'=0$, so $fp=fq=0$ by Step 3 and $f=0$; so $c+c'$ gives $\Gen(a)$ by
Step 2, and $\min(s_A(p,a),s_A(q,a))\le s_A(E,a)\le\dim B^W_a$; the criterion gives the claim.
\end{proof}

\subsubsection{Adjoint orbits and commutative endomorphism algebras}\label{sec:adjoint-orbits}

\begin{proof}[Proof of the Selmer assertions of \cref{thm:minimal-rank}]
Put $y_A(f,a)=\pos{s_A(f,a)-d_A\delta_A(f)}$ with the notation of the theorem. It suffices that for every $i$ some $R_i\colon\cX_F\to\N$ satisfies
$\Van{U}(R_i)$ and $y_i(f,a)\le R_i(a)$ for all $a\in\cX_F$ and all commutant idempotents $f$ of
$A_i$. Indeed $R=\sum_iR_i$ has $\Van{U}$ (summation step of the point proof); a $\Q$-basis
of $D_i$ gives a $\Qt$-basis of $\Lambda_i$ (\cref{lem:comparison}(i) and Faltings's condition), so
$\delta_i(1)=\dim_\Q D_i$ and $s_i(1,a)=s_i(a)$; so the bounds at $f=1$ and $f=p_i$ dominate the
two sums by $R$, and on the event $R(a)=0$, of frequency tending to $1$, every
$s_i(f,a)\le d_i\delta_i(f)$.

Let $A=A_i$. If $D_A$ is a totally real field, then $u^\dagger=u$ for all $u$, as $v=u-u^\dagger$ has
$v^\dagger=-v$ (\cref{lem:comparison}(v)) and $\tr_{D/\Q}(vv^\dagger)=-\sum_\sigma\sigma(v)^2$ over
the real embeddings, so $v=0$ by condition (v); hence $e(fx,y)=e(x,fy)$ for $f\in\Lambda$ by
condition (iv). So $d_A=1$ and
$y_A=x_A$; choose $(\epsilon_j)_j$ as in \cref{lem:component-excess}(ii) and put
$R_A=\sum_jx_A(\epsilon_j,\cdot)$. The $\epsilon_j$ have the inverse property and are
self-adjoint, so Step 4 of the proof of \cref{thm:commutative-components} and the summation step give
$\Van{U}(R_A)$ after restriction, and $x_A(f,a)\le R_A(a)$ for every commutant
idempotent $f$ by \cref{lem:component-excess}(iii).

If $D_A$ is not a totally real field, then by the hypothesis $D_A$ is commutative and $\cA$
satisfies the conjugate Selmer hypotheses, and $d_A=0$, $y_A(f,a)=s_A(f,a)$. Some $v\in D_A$ has
$v^\dagger\ne v$ by \cref{lem:two-copies}(ii). Choose
$(\epsilon_j)_j$ as in \cref{lem:component-excess}(ii) and let $p=\epsilon_j$. If $p=0$, then
$s_A(p,\cdot)=0$ as $B_a(0)=0$. Otherwise $p$ is primitive by
\cref{lem:component-excess}(ii), and by condition (iv) it has an adjoint $q\in\Lambda_A$. If
$q=p$, then $p\iota_A(v)$ is not self-adjoint, since otherwise $p\iota_A(v)=p\iota_A(v^\dagger)$
and $p=p\iota_A(v-v^\dagger)\iota_A((v-v^\dagger)^{-1})=0$; so
\cref{thm:commutative-components}(ii) gives $\Van{U}(s_A(p,\cdot))$. If $q\ne p$,
\cref{thm:commutative-components}(iii) gives $\Van{U}(a\mapsto\min(s_A(p,a),s_A(q,a)))$, and this
minimum is $s_A(p,a)$ by \eqref{eq:conjugate}. So $\Van{U}(s_A(\epsilon_j,\cdot))$ for every $j$,
and $R_A=s_A\le\sum_js_A(\epsilon_j,\cdot)$ (\cref{lem:component-excess}(iv)) has $\Van{U}$ by the
summation step; $y_A(f,a)=s_A(f,a)\le R_A(a)$ by \cref{lem:component-excess}(iv).
\end{proof}

\begin{corollary}\label{cor:field-factors}
Let $\cA$ be a realization class satisfying the semisimple abelian hypotheses, $A\in\cA(F,L)$, and
suppose that $D$ is commutative.
\begin{enumerate}[label=(\roman*)]
\item There is an injective $\Qt$-linear map $\Phi\colon\Qt\otimes_\Q D\to\End_{\Qt}(V)$ with
$\Phi(q\otimes u)=q\,\iota(u)$, $\Phi(xy)=\Phi(x)\Phi(y)$ and image $\Lambda$.
\item There are a finite set $J$, fields $K_j$ finite over $\Qt$, a $\Qt$-algebra isomorphism
$\psi\colon\Lambda\to\prod_{j\in J}K_j$ and, with $p_j=\psi^{-1}(e_j)$ for the unit vectors $e_j$,
$\Qt$-algebra maps $\sigma_{j,a}\colon K_j\to\End_{\Qt}(B_a(p_j))$ for $j\in J$ and $a\in\cX_F$, such
that $\delta_A(p_j)=[K_j:\Qt]$, $\sigma_{j,a}(\psi(x)_j)c=x_*c$ for all $x\in\Lambda$ and $c\in
B_a(p_j)$, and $s_A(p_j,a)=[K_j:\Qt]\,b_j(a)$ with $b_j(a)=\dim_{K_j}B_a(p_j)$ for the structure
given by $\sigma_{j,a}$.
\item If $D$ is a totally real field or $\cA$ satisfies the conjugate Selmer hypotheses, then for
every finite set $J$, fields $K_j$ finite over $\Qt$, $\Qt$-algebra isomorphism
$\psi\colon\Lambda\to\prod_jK_j$ and $\Qt$-algebra maps $\sigma_{j,a}\colon K_j\to\End_{\Qt}(B_a(p_j))$,
with $p_j$ and $b_j$ defined as in (ii), and every $U\subseteq\cX_F$ of positive lower density,
$\Van{U}\bigl(\sum_j[K_j:\Qt]\pos{b_j-d_A}\bigr)$ and
$\Prob{U}\bigl(b_j(a)\le d_A\text{ for all }j\bigr)\to1$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) A $\Q$-basis of $D$ gives a $\Qt$-basis of $\Lambda$, as in the proof of the Selmer assertions.
(ii) $\Lambda$ is a product of fields (proof of \cref{lem:component-excess}(ii)), $p_j\Lambda\cong
K_j$, and by \cref{lem:component-excess}(i) $x_*$ acts on $B_a(p_j)$ through $p_jx$, which gives
$\sigma_{j,a}$; dimensions multiply in $\Qt\subseteq K_j$. (iii) For every such $\psi$ and
$\sigma_{j,a}$ the argument of (ii) gives $[K_j:\Qt]\pos{b_j(a)-d_A}=y_A(p_j,a)\le R_A(a)$ for the
majorant $R_A$ of the proof of the Selmer assertions for the list $(A)$; so the sum over $J$ has
$\Van{U}$, and on its zero event $b_j(a)\le d_A$ for all $j$.
\end{proof}

\begin{corollary}\label{cor:component-consequences}
Let $\cA$ satisfy the semisimple abelian hypotheses, $F$ be a number field, $L$ an algebraic
closure of $F$ and $U\subseteq\cX_F$ a set of positive lower density.
\begin{enumerate}[label=(\roman*)]
\item Let $A_1,\dots,A_k\in\cA(F,L)$, and suppose that every $D_i$ is a totally real field, or that
every $D_i$ is commutative and $\cA$ satisfies the conjugate Selmer hypotheses. Then, with
$y_i(f,a)=\pos{s_i(f,a)-d_i\delta_i(f)}$, $\Van{U}(a\mapsto\sum_i\sum_py_i(p,a))$, the inner sum over the primitive commutant idempotents
$p$ of $A_i$, and $\Van{U}(a\mapsto\sum_iy_i(p(a)_i,a))$ for all commutant idempotents
$p(a)_i$ of $A_i$ depending on $a\in\cX_F$; for totally real $D_i$, $y_i=x_i$.
\item Let $I$ be finite and, for $i\in I$, $A_i\in\cA(F,L)$ with $D_i$ commutative and $p_i$ a
primitive commutant idempotent of $A_i$. Then the sum over $i$ of the three statistics of
\cref{thm:commutative-components} for $(A_i,p_i)$, each taken to be $0$ where its hypothesis
fails and the third taken at the adjoint of $p_i$, has $\Van{U}$, and with frequency tending to
$1$, for every $i$: $s_i(p_i,a)\le\delta_i(p_i)$ if $p_i^*=p_i$; $s_i(p_i,a)=0$ if $p_i^*=p_i$ and
$p_i\iota_i(u)$ is not self-adjoint for some $u\in D_i$; and $\min(s_i(p_i,a),s_i(q,a))=0$ for
every $q$ with $p_i^*=q\ne p_i$.
\item If $A\in\cA(F,L)$, $D_A$ is commutative and not a totally real field, and $p$ is a primitive
commutant idempotent of $A$ with $p^*=p$, then $\Van{U}(s_A(p,\cdot))$.
\item If $\cA$ satisfies the conjugate Selmer hypotheses and $A_1,\dots,A_k\in\cA(F,L)$ have
commutative $D_i$, none a totally real field, then $\Van{U}(\sum_is_i)$ and
$\Prob{U}\bigl(s_i(f,a)=0$ for all $i$ and all commutant idempotents $f$ of $A_i\bigr)\to1$.
\item If $A_1,\dots,A_k\in\cA(F,L)$ have commutative $D_i$, $p_i$ is a primitive commutant
idempotent of $A_i$, $p_i^*=q_i\ne p_i$ and $s_i(p_i,a)=s_i(q_i,a)$ for all $i$ and
$a\in\cX_F$, then $\Van{U}(a\mapsto\sum_i(s_i(p_i,a)+s_i(q_i,a)))$ and
$\Prob{U}\bigl(s_i(p_i,a)=s_i(q_i,a)=0\text{ for all }i\bigr)\to1$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) The primitive commutant idempotents of $A_i$ are among the finitely many members
$\epsilon_{ij}$ of a family as in \cref{lem:component-excess}(ii), so both sums are dominated by
multiples of the majorants $R_i$ of the proof of the Selmer assertions. (ii) Each of the three statistics has $\Van{U}$ by
\cref{thm:commutative-components}, so their sum has $\Van{U}$ by the summation step, and on its
zero event the three conclusions hold, the adjoint being unique. (iii) As in the proof of the
Selmer assertions, some $v\in D_A$ has $v^\dagger\ne v$ and $p\iota_A(v)$ is not self-adjoint, so
\cref{thm:commutative-components}(ii) applies. (iv) In that proof $R_i=s_i$, and
\cref{lem:component-excess}(iv) gives $s_i(f,a)=0$ on the zero event of $\sum_is_i$. (v) Both
sides equal the minimum in \cref{thm:commutative-components}(iii).
\end{proof}

The Selmer assertions of \cref{thm:minimal-rank} for commutative $D_i$, and, if no $D_i$ is a
totally real field, \cref{cor:component-consequences}(iv), hold already when $\cA$ satisfies only
the abelian hypotheses and each listed $A_i$ satisfies Faltings's condition, has $D_i$ commutative
and, if $D_i$ is not a totally real field, satisfies \eqref{eq:conjugate} for every primitive
commutant idempotent $p$ of $A_i$ and every $\Qt$-linear $q$ with $p^*=q$. Indeed the members of
$\cA$ with these three properties form a realization class satisfying the conjugate Selmer
hypotheses, as $q=p$ for a totally real member (\cref{lem:comparison}(ii), the proof of the
Selmer assertions and uniqueness of adjoints).

\subsection{Elliptic realizations and the proof of Theorem~E}\label{sec:cm}


\begin{lemma}\label{lem:cm-commutant}
Let $A$ be an abelian realization over $(F,L)$.
\begin{enumerate}
\item[(a)] Suppose that $g=1$, that $A$ satisfies conditions (ii), (iv), (v) and (vii) of
\cref{def:abelian-hypotheses}, that
$\dim_\Q D_A=2$, and that $u\in D_A$ and $t,n\in\Z$ satisfy $t^2<4n$ and $u^2=tu-n$. Then $A$
satisfies Faltings's condition (\cref{def:abelian-hypotheses}).
\item[(b)] Let $\cA$ satisfy the realization hypotheses (\cref{def:abelian-hypotheses}), let
$A\in\cA(F,L)$ realize an elliptic curve $E$ over $F$, and suppose that $E$ has complex
multiplication by $(t,n)$. Then $A$ satisfies Faltings's condition.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $v=2u-t$; then $v^2=t^2-4n<0$ is rational, and $v^\dagger\ne v$, since otherwise condition
(v) gives $0<\tr_\Q(x\mapsto v^2x)=(t^2-4n)\dim_\Q D_A<0$. Hence $U_A=\iota_A(u)$ is not a scalar:
if $U_A=c$, then $\iota_A(v)=2c-t$ and condition (iv) give $\iota_A(v^\dagger)=\iota_A(v)$, as $e_A$
is alternating with zero left radical, and $\iota_A$ is injective, $D_A$ being a division
ring. So for some $x$, $x,U_Ax$ is a basis of $V_A$,
every $f$ commuting with $U_A$ is $\alpha+\beta U_A$ (compare on $x$ and $U_Ax$), and by condition
(ii) so is every $\rho_A(\sigma)=\alpha_\sigma+\beta_\sigma U_A$. Some prime
$\fp\notin S_A$ has $\Nm\fp$ not a square: otherwise $\Nm\fq\ge m^2$ for $\fq\notin S_A$ above a rational prime $m$,
at most $[F:\Q]$ primes lie above $m$, and $\sum_{\Nm\fq\le Y}\Nm\fq^{-1}$ stays bounded, against
\cref{lem:reciprocals}(a). Let $\varphi$ be a Frobenius at a prime of $\cO_L$ above $\fp$. If
$\rho_A(\varphi)=c$, condition (vii) gives $f=X^2+f_1X+f_0\in\Z[X]$ with $(X-c)^2=f$ in $\Qt[X]$ and
complex roots of modulus $\sqrt{\Nm\fp}$; then $f_1^2=4f_0$, $f=(X+f_1/2)^2$ and $f_1^2=4\Nm\fp$, so
$f_1=2b$ and $\Nm\fp=b^2$, a contradiction. Hence $\beta_\varphi\ne0$ and
$U_A=\beta_\varphi^{-1}(\rho_A(\varphi)-\alpha_\varphi)$.

Now $P=X^2-tX+n$ kills $U_A$ and is prime to $P'$, as $(2X-t)^2-4P=t^2-4n\ne0$, so $U_A$ is
semisimple. A $G$-stable $W$ is $U_A$-stable by the last formula, and a $U_A$-stable complement is
$G$-stable, every $\rho_A(\sigma)$ being a polynomial in $U_A$. An $f$ commuting with every
$\rho_A(\sigma)$ commutes with $\rho_A(\varphi)$, hence with $U_A$, and is
$\alpha\iota_A(1)+\beta\iota_A(u)$. Finally $u\notin\Q$, as $4(q^2-tq+n)=(2q-t)^2+4n-t^2>0$ for
$q\in\Q$; so $1,u$ is a $\Q$-basis of $D_A$ whose images are $\Qt$-independent, $U_A$ not being a
scalar, and elements of $D_A$ independent over $\Q$ stay independent.

(b) By condition (ii) of the realization hypotheses (\cref{def:abelian-hypotheses}) there is
$u\in D_A$ with $u^2=tu-n$, and since $E$ has complex multiplication the dichotomy gives
$\dim_\Q D_A=2$. As $A$ realizes $E$, $g=1$, and (a) applies.
\end{proof}

\begin{proof}[Proof of \cref{thm:elliptic}]
For (a) and (b), as in the proof of \cref{thm:minimal-rank}, it suffices to prove each
conclusion with $\cX_F$ in place of $U$.

(a) Suppose that $E$ has complex multiplication by $(t,n)$, and choose $A\in\cA(F,\bar F)$ realizing
$E$ (condition (i) of the realization hypotheses), $\bar F$ an algebraic closure of $F$. By
\cref{lem:cm-commutant}(b), $A$ satisfies Faltings's condition, and for $u\in D_A$ with $u^2=tu-n$
and $v=2u-t$ the proof of \cref{lem:cm-commutant}(a) gives $v^\dagger\ne v$. The proof of
\cref{lem:two-copies}(ii), with $v$ in place of $u$, uses only conditions (i), (ii), (iv), (v), (vi),
(viii), (ix), Faltings's condition and the absence of Frobenius signs for $A$, and these hold for
$A$, the last by condition (vii). It shows that
$\beta(x,y)=e_A(\iota_A(v-v^\dagger)x,y)$ satisfies, with $(\rho_A,S_A,C_A)$, the hypotheses of
\cref{thm:generating}, and that $\Van{\cX_F}(\dim_\Q P_{A,a})$, where $\dim_\Q P_{A,a}=\rank E^a$.

Suppose now that $E$ has complex multiplication with field at two, let $(t,n)$ be a witness with
$t^2-4n$ not a square in $\Qt$, and let $A\in\cA(F,L)$ realize $E$; as before $\beta$ satisfies the
hypotheses of \cref{thm:generating}. Let $s_A(a)\ne0$, $z$ represent a nonzero class in $B_a$, and
$f\ne0$ an idempotent commuting with $\rho_A$. By Faltings's condition $f=c'+d'U_A$ with
$c',d'\in\Qt$; expanding $f^2=f$ with $U_A^2=tU_A-n$ gives $c'^2-d'^2n=c'$ and $2c'd'+d'^2t=d'$. If
$d'\ne0$, then $c'=(1-d't)/2$ and $d'^2(t^2-4n)=1$, which is excluded; so $f=1$, and $f\circ z=z$
is not a coboundary. The criterion of the proof of \cref{lem:two-copies}, with $r=s_A\le1+s_A$,
gives $\Van{\cX_F}(s_A)$.

(b) Let $\cA$ satisfy the semisimple realization hypotheses and $A\in\cA(F,\bar F)$ realize $E$. By
the dichotomy of condition (ii), either $\dim_\Q D_A=1$, so
$r_A(a)=\rank E^a$ and \cref{lem:two-copies}(i) gives $\Van{\cX_F}(\pos{\rank E^a-1})$; or $E$ has
complex multiplication and (a) gives $\Van{\cX_F}(\rank E^a)$. If $E$ has no complex multiplication
over $F$ and $A\in\cA(F,L)$ realizes $E$, the dichotomy gives $\dim_\Q D_A=1$, and
\cref{lem:two-copies}(i) gives $\Van{\cX_F}(\pos{s_A-1})$.

(c) Let $A\in\cA(F,L)$ realize $E$. As $E$ has complex multiplication, the elliptic endomorphism
condition gives $\dim_\Q D_A=2$ with $D_A$ not a totally real field, and $D_A$ is commutative: if
$xy\ne yx$, then $x\notin\Q\cdot1$, so $1,x$ is a $\Q$-basis of $D_A$ and $y\in\Q+\Q x$ commutes
with $x$. \Cref{cor:component-consequences}(iv) for the list $(A)$ gives $\Van{U}(s_A)$ and, at
$f=1$, where $s_A(1,a)=s_A(a)$, $\Prob{U}(s_A(a)=0)\to1$.
\end{proof}

\begin{corollary}\label{cor:split-cm}
Let $\cA$ satisfy the abelian hypotheses, $F$ be a number field, $L$ an algebraic closure of $F$,
and $A\in\cA(F,L)$ satisfy Faltings's condition with $\dim_\Q D_A=2$. Let $u\in D_A$ and
$t,n\in\Z$ satisfy $t^2<4n$ and $u^2=tu-n$, let $v=2u-t$ satisfy $v^\dagger\ne v$, let
$b\in\Qt$ satisfy $b^2=t^2-4n$, and put $w=b^{-1}\iota_A(v)$ and $p_\pm=\tfrac12(1\pm w)$. Let
$U\subseteq\cX_F$ have positive lower density.
\begin{enumerate}[label=(\alph*)]
\item $\Van{U}\bigl(a\mapsto\min(s_A(p_+,a),s_A(p_-,a))\bigr)$ and
$\Prob{U}\bigl(s_A(p_+,a)=0\text{ or }s_A(p_-,a)=0\bigr)\to1$.
\item If $s_A(p_+,a)=s_A(p_-,a)$ for every $a\in\cX_F$, then $\Van{U}(s_A)$,
$\Van{U}(s_A(p_+,\cdot)+s_A(p_-,\cdot))$ and
$\Prob{U}\bigl(s_A(a)=s_A(p_+,a)=s_A(p_-,a)=0\bigr)\to1$.
\end{enumerate}
\end{corollary}

\begin{proof}
As $u\notin\Q$ ($t^2<4n$), $D_A=\Q+\Q u$ is commutative and, by Faltings's condition, $\iota_A(1)$
and $\iota_A(u)=\frac12(bw+t)$ are independent, so $w$ is not a scalar. As $v^2=b^2$, $w^2=1$, so
$p_\pm$ are idempotents in $\Lambda_A$ with $p_++p_-=1$, $p_-p_+=0$ and $p_+\ne0$, commuting with
$\rho_A$ by condition (ii). A commutant idempotent is $f=\alpha+\gamma w$ by Faltings's condition,
and $fp_+=(\alpha+\gamma)p_+$ with $(\alpha+\gamma)^2=\alpha+\gamma$, so $p_+$ is primitive. By
\cref{lem:comparison}(v), $(v^\dagger)^2=v^2$, so $v^\dagger=-v$ in the field $D_A$; by condition
(iv) $e_A(wx,y)=e_A(x,-wy)$, so $p_+^*=p_-\ne p_+$. The members of $\cA$ satisfying Faltings's
condition form a realization class $\cA'$ that satisfies the semisimple abelian hypotheses, with
$A\in\cA'(F,L)$. (a) \Cref{thm:commutative-components}(iii) for $\cA'$, $p=p_+$ and $q=p_-$ gives
the first assertion, and the second follows, the indicator of
$\min(s_A(p_+,a),s_A(p_-,a))\ge1$ being at most this minimum. (b)
\Cref{cor:component-consequences}(v) for $\cA'$ gives the second assertion, and
\cref{lem:component-excess}(iv) for $\cA'$ gives $s_A\le s_A(p_+,\cdot)+s_A(p_-,\cdot)$, hence
the first and, as the indicator of the complement of the event is at most
$s_A(p_+,a)+s_A(p_-,a)$, the third.
\end{proof}

When $t^2-4n$ is a square in $\Qt$, these hypotheses hold for a realization of an elliptic curve
with complex multiplication by $(t,n)$ under the realization hypotheses, with a choice of
$b\in\Qt$ satisfying $b^2=t^2-4n$: by \cref{lem:cm-commutant}(b), condition (ii) of the
realization hypotheses and the proof of \cref{lem:cm-commutant}(a).

Let $\cA$ satisfy the conjugate Selmer hypotheses and the elliptic endomorphism condition, let
$F$ be a number field, $L$ an algebraic closure of $F$, $E_1,\dots,E_k$ elliptic curves over $F$
and $A_i\in\cA(F,L)$ realize $E_i$, put $c_i=0$ if
$E_i$ has complex multiplication over $F$ and $c_i=1$ otherwise, and let $U\subseteq\cX_F$ have
positive lower density. Then $\Van{U}\bigl(\sum_i\pos{s_i-c_i}\bigr)$ and
$\Prob{U}\bigl(\rank E_i^a\le s_i(a)\le c_i\text{ for all }i\bigr)\to1$. Indeed by the dichotomy
of the elliptic endomorphism condition either $\dim_\Q D_i=1$ and $E_i$ has no complex
multiplication over $F$, so that $D_i=\Q\cdot1$ is a totally real field and
$d_i\dim_\Q D_i=1=c_i$, or $\dim_\Q D_i=2$, $E_i$ has complex multiplication over $F$, $D_i$ is
commutative by the proof of \cref{thm:elliptic}(c) and not a totally real field, and
$d_i\dim_\Q D_i=0=c_i$. So every $D_i$ is commutative, and
\cref{thm:minimal-rank} with $p_i=1$ gives the first limit. For every $a$,
$\rank E_i^a=\dim_\Q P_{i,a}\le s_i(a)$ by the isomorphism of \cref{def:realizes} and conditions
(iii) and (ix)(a),(b), $B_a$ being finite-dimensional as in the proof of \cref{lem:two-copies}; so the indicator of the complement of the
event is at most $\sum_i\pos{s_i(a)-c_i}$, which gives the second limit.

\section{Rank distributions and consequences}\label{sec:law}


Throughout this section $r(a)=\rank E^a$.

\subsection{The proof of Theorem~B}\label{sec:law-proof}

Fix $F$, an elliptic curve $E$ over $F$, a finite set $S$ of primes covering $E$ and a nonempty
$\Omega\subseteq\Xi_S$, and put $U=U_{S,\Omega}$ and
$\rho_-=\rho_{S,\Omega}(\sigma_{w,E,S}=-1)$. For every number field $F$, elliptic curve $E$ over $F$ and root number data $w$: for every $a\in\cX_F$
\begin{equation}\label{eq:twist-discriminant}
\Delta(E^a)=d_a^6\Delta(E),\quad\text{in particular $E^a$ is elliptic};
\end{equation}
if $w$ satisfies the root product and the root number at good places, conditions (iv) and (v) of
the external theorems of \cref{def:abelian-hypotheses}, then for every finite set $S$ of
primes covering $E$ and every $a\in\cX_F$
\begin{equation}\label{eq:twist-sign}
\wgl(F,E^a)=\sigma_{w,E,S}(\mathrm{loc}_S(a));
\end{equation}
and if finiteness of $\Sha$ and point parity, conditions (i) and (iii) of the external theorems,
hold for $w$, then for every number field $K$ and every elliptic curve $C$ over $K$
\begin{equation}\label{eq:parity}
(-1)^{\rank C}=\wgl(K,C).
\end{equation}
For \eqref{eq:twist-discriminant} substitute the coefficients of $E^a$ into $\Delta$; the factor
$d_a^6$ belongs to $F^\times$. For \eqref{eq:twist-sign}, $\hil{a_v}{-1}{v}$ is the local test for $(d_a,-1)$.
At a prime $\fp\notin S$, $w_\fp(E,a_\fp)=(-1)^{\hil{a_\fp}{-1}{\fp}}$ by
the root number at good places, so the root product and the relation
$\sum_v\hil{a_v}{-1}{v}=0$ of \cref{prop:reciprocity}(a) turn $\wgl(F,E^a)$ into
$\sigma_{w,E,S}(\mathrm{loc}_S(a))$. For \eqref{eq:parity}, $K'=K(C[2])$ is a number field inside an algebraic closure $L$ of $K$, the
points of order $2$ having algebraic coordinates; finiteness of $\Sha$ and point
parity give the assertion.

\begin{corollary}\label{cor:algebraic-law}
Let $\cA$ satisfy the semisimple realization hypotheses of \cref{def:abelian-hypotheses} and
let $w$ be root number data satisfying the root product and the root number at good places. Let
$F,E,S,\Omega,U,\rho_-$ be as above and suppose that $(-1)^{r(a)}=\wgl(F,E^a)$ for every
$a\in\cX_F$. Then
$\Prob{U}\bigl(2r(a)=1-\wgl(F,E^a)\bigr)\to1$, $\Prob{U}\bigl(\wgl(F,E^a)=-1\bigr)\to\rho_-$,
$\Mean{U}(r^h)\to\rho_-$ for every integer $h>0$, $\Prob{U}(r=0)\to1-\rho_-$,
$\Prob{U}(r=1)\to\rho_-$ and $\Prob{U}(r\ge2)\to0$.
\end{corollary}

\begin{proof}
As $U$ has positive lower density (\cref{lem:local-mass}), \cref{thm:elliptic}(b) gives
$\Van{U}(\pos{r-1})$, and $\Prob{U}(r\ge2)\le\Mean{U}\pos{r-1}\to0$. By \eqref{eq:twist-sign} the
event $\wgl(F,E^a)=-1$ is the event $\sigma_{w,E,S}(\mathrm{loc}_S(a))=-1$, of probability tending
to $\rho_-$ by \cref{lem:local-mass}. If $r(a)\le1$, parity gives $r(a)=1$ exactly when
$\wgl(F,E^a)=-1$, and $2r(a)=1-\wgl(F,E^a)$. So the events $r=1$ and $\wgl=-1$ differ inside
$\{r\ge2\}$, and $\Prob{U}(r=1)\to\rho_-$. For an integer $h>0$,
$\one_{r=1}\le r^h\le\one_{r=1}+2^h\pos{r-1}^h$, as $r\le2(r-1)$ when $r\ge2$, and the outer means
tend to $\rho_-$. As $U(X)\ne\varnothing$ for large $X$,
$\Prob{U}(r=0)=1-\Prob{U}(r=1)-\Prob{U}(r\ge2)\to1-\rho_-$ and
$1\ge\Prob{U}(2r=1-\wgl)\ge1-\Prob{U}(r\ge2)\to1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:goldfeld}]
We work in the order by $D$, which gives the same samples as $N$
(\cref{prop:discriminant-order}(iv)). Let $(\cA,w)$
satisfy the external theorems. These contain the hypotheses of
\cref{cor:algebraic-law}, the parity of every twist being \eqref{eq:parity} for $E^a$, which is
elliptic by \eqref{eq:twist-discriminant}; this gives the assertions on $r$ and $W$ in (i)--(iii).
The central-order condition of the external theorems applied to the elliptic curve $E^a$ gives a
Hasse--Weil function for $E^a$, and every Hasse--Weil function for $E^a$ has order at $1$ equal to
$\rank E^a$; so $\rkan(E^a)=r(a)$ in $\Ninf$ for every $a$, which gives
the analytic assertions.

For (iv) let $v$ be a real place of $F$ such that $\Omega$ contains, with every $\xi$, the tuple
obtained from $\xi$ by multiplying $\xi_v$ by the class of $-1$, and $w_v(E,\cdot)$ is constant.
For real $c\ne0$, $-1=x^2-cy^2$ is soluble in $\R$ exactly when $c>0$, so
$\hil{-\eta}{-1}{v}=\hil{\eta}{-1}{v}+1$ for $\eta\in\cX_{F_v}$. The involution $\phi_v$ of $\Xi_S$ multiplying the
coordinate at $v$ by the class of $-1$ preserves $m_S$ and $\Omega$ and, as $w_v(E,-\eta)=w_v(E,\eta)$,
changes the sign of $\sigma_{w,E,S}$; so it exchanges the two sign classes of $\Omega$ with their
weights, and $\rho_-=1/2$, the total weight of $\Omega$ being positive.
\end{proof}

For the parity of $2^\infty$-Selmer ranks of quadratic twists of a principally polarized abelian
variety of odd dimension over a number field with a real place, with the characters ordered by the
largest norm of a ramified prime, Morgan shows that both parities occur for half of the twists
\cite[Theorem~1.2 and the remark after it, pp.~840--842]{Morgan2019}.

Let $H\colon\cX_F\to\N$, $U\subseteq\cX_F$ and $a_0\in U$, let
every $U^H(X)$ be finite with $n_X=\#U^H(X)\to\infty$, and let $f\colon\cX_F\to\R$ with $\Mean{U}^Hf(X)\to L$. For large $X$,
$a_0\in U^H(X)$, $n_X\ge2$ and
\[
\Mean{U\setminus\{a_0\}}^Hf(X)=\Mean{U}^Hf(X)+\frac{\Mean{U}^Hf(X)-f(a_0)}{n_X-1},
\]
so deleting $a_0$ keeps the limit $L$. For $H=N$, $U=U_{S,\Omega}\ni1$ (otherwise $U\setminus\{1\}=U$) and $a_0=1$ this applies,
as $U(X)$ is finite and $\#U(X)\ge c\,\#\cX_F(X)\ge cc'X$ for large $X$ (\cref{lem:local-mass},
\cref{prop:detection}(i)); so under the hypotheses of \cref{thm:goldfeld} the limits (i)--(iii)
hold on $U_{S,\Omega}\setminus\{1\}$ with the same $\rho_-$. For $U'\subseteq\cX_F\setminus\{1\}$,
$\Delta_{K_a}=\Delta_F^2N(a)$ on $U'$ by \cref{prop:discriminant-order}(iv), so
$\{a\in U':\Delta_{K_a}\le X\}=\{a\in U':N(a)\le\lfloor X/\Delta_F^2\rfloor\}$, and every limit of a
mean over $U'$ in the order by $N$ is also its limit in the order by $\Delta_{K_a}$.

\begin{proof}[Proof of \cref{cor:goldfeld-rational}]
Let $E$ be an elliptic curve over $\Q$. By the central-order step of the proof of
\cref{thm:goldfeld}, $\rkan(E^a)=\rank E^a$ for every $a\in\cX_\Q$. The primes at which one of the nonzero elements among
$2,\Delta(E),a_1,a_2,a_3,a_4,a_6$ is not a unit form a finite set $S$ covering $E$
(\cref{def:models}). With $\Omega=\Xi_S$, which is free at the real place and has
$U_{S,\Omega}=\cX_\Q$, \cref{thm:goldfeld} gives (i)--(iii) on $\cX_\Q$ in the order by $N$ with
$\rho_-=1/2$ by its part (iv). As $\Delta_\Q=1$, $\Delta_{K_a}=N(a)$ for
every $a$; the sets $\cX_\Q(X)$ are finite (\cref{prop:detection}(i)) with cardinalities tending
to infinity, distinct rational primes having distinct classes, so deleting the class $1$ gives the
limits on $\cX_\Q\setminus\{1\}$ ordered by $\Delta_{K_a}$. With
$T_X=\{a\in\cX_\Q:a\ne1,\ \Delta_{K_a}\le X\}$, the quotient
$\sum_{a\in T_X}\overline{\rkan(E^a)}\big/\tfrac12\#T_X$ is twice the mean over $T_X$ and tends to $1$
by the case $h=1$ of (ii).
\end{proof}

\begin{proof}[Proof of \cref{cor:goldfeld-integers}]
Let $E$ be the elliptic curve $y^2=x^3+Ax+B$ over $\Q$, $S$ a finite set of primes covering $E$
as in the proof of \cref{cor:goldfeld-rational}, and $a_d\in\cX_\Q$ the class of $d\ne0$. Every
$d\ne0$ is $m^2s$ with $m\ge1$ and $s$ squarefree, $a_d=a_s$, and $r_d=r(a_d)$, as a scaling of
coordinates identifies the twist by $d$ with $E^{a_d}$. For squarefree $s$,
$D(a_s)=\kappa(\mathrm{loc}_S(a_s))\lvert s\rvert$ with a positive integer $\kappa(\xi)$ depending
only on $\xi\in\Xi_S$; so for each of the finitely many values $c$ of $\kappa$, with
$\Omega_c=\{\xi:\kappa(\xi)=c\}$, the squarefree $s$ with $\lvert s\rvert\le Y$ and
$\mathrm{loc}_S(a_s)\in\Omega_c$ correspond to the $a\in U_{S,\Omega_c}$ with $D(a)\le cY$. Let
$\mathcal N_j(Y)$ and $\mathcal N(Y)$ count the squarefree $s$ with $0<\lvert s\rvert\le Y$ and $r_s=j$,
respectively all of them, so that $\sum_{1\le m\le\sqrt H}\mathcal N(\lfloor H/m^2\rfloor)=2H$.

(i) Each nonempty $\Omega_c$ is stable under multiplication of the real coordinate by the class of
$-1$, and $w_\infty(E,\cdot)$ is constant, so \cref{thm:goldfeld}(iii),(iv) give
$\Prob{U_{S,\Omega_c}}(r=j)\to\frac12$ for $j\in\{0,1\}$ in the order by $N$, which is the order by
$D$ (\cref{prop:discriminant-order}(iv)), and the average over
$c$ weighted by the samples gives $\mathcal N_j(Y)/\mathcal N(Y)\to\frac12$. So for every $\varepsilon>0$ there is
$C$ with $\lvert\mathcal N_j(Y)-\frac12\mathcal N(Y)\rvert\le\varepsilon\mathcal N(Y)+C$ for all $Y\in\N$; summing at
$Y=\lfloor H/m^2\rfloor$ over $1\le m\le\sqrt H$ gives
$\lvert\#\{0<\lvert d\rvert\le H:r_d=j\}-H\rvert\le2\varepsilon H+C\sqrt H$; dividing by $2H$ and
letting $\varepsilon\to0$ gives the first limit, and $\mathcal N_j(H)/\mathcal N(H)\to\frac12$ is the second.

(ii) \Cref{thm:elliptic}(b) with $U=\cX_\Q$ gives $\Van{\cX_\Q}(\pos{r-1})$, so the frequency of
$r=j$ in the order by $D$ tends to $0$. As $\lvert s\rvert\le D(a_s)\le K\lvert s\rvert$ with
$K=\max\kappa$ and $\kappa\ge1$, at most $2X+1$ classes $a$ have $D(a)\le X$, and every squarefree
$s$ with $0<\lvert s\rvert\le Y$ has $D(a_s)\le KY$; so for every $\varepsilon>0$ there is $C$ with
$\mathcal N_j(Y)\le\varepsilon Y+C$ for all $Y$, and summing as in (i) gives
$\#\{0<\lvert d\rvert\le H:r_d=j\}\le2\varepsilon H+C\sqrt H$; dividing by $2H$ gives (ii).
\end{proof}

\subsection{Real powers and joint laws}\label{sec:law-further}

For real $t$, under the hypotheses of \cref{thm:generating},
$\Mean{U}(\one_{\Gen(a)}(1+s(a))^t)\to0$ for every $U$ of positive lower density; for $t>0$ the
statistics $g$ of the $\Van{U}$ conclusions of \cref{thm:minimal-rank},
\cref{thm:commutative-components} and \cref{thm:elliptic} and of the statements after their
proofs in \cref{sec:adjoint-orbits,sec:cm}, each under its own hypotheses, have
$\Mean{U}(g^t)\to0$ (in particular for every $U_{S,\Omega}$ with $\Omega$ nonempty, by
\cref{lem:local-mass}, in the order by $D$, which is the order by $N$ by
\cref{prop:discriminant-order}(iv)); and for $t>0$, under the hypotheses of \cref{thm:goldfeld}
and with $U=U_{S,\Omega}$, $\Mean{U}(r^t)$ and $\Mean{U}(\overline{\rkan(E^a)}^{\,t})$ tend to
$\rho_-$. Indeed $(1+s)^t\le(1+s)^{\lceil t\rceil}$ for $t\ge0$ and $\le1$ for $t<0$,
$x^t\le x^{\lceil t\rceil}$ on $\N$ for $t>0$, and
$\one_{r=1}\le r^t\le\one_{r=1}+2^{\lceil t\rceil}\pos{r-1}^{\lceil t\rceil}$.

Over $\Q$, Martin states simultaneous central orders for finitely many newforms, with explicit local
masses over signs and residue classes and an error term \cite[Corollary~1.7, p.~8]{Martin2026}, and
Diaconu states, for twists by squarefree parameters, simultaneous nonvanishing and simultaneous
analytic ranks, also with local characters agreeing with those of $d_0$ at a finite set of places,
for root-number patterns realized by a single parameter $d_0$, under hypotheses on each curve, for
a curve with negative sign the hypothesis that its twists of analytic rank one have density $1/2$
\cite[Corollary~5.2.1, Propositions~5.3.1 and~5.4.1, pp.~9--10]{Diaconu2026}.

\begin{corollary}\label{cor:joint-laws}
Let $(\cA,w)$ satisfy the external theorems of \cref{def:abelian-hypotheses}, $F$ be a number field,
$k\in\N$, $E_1,\dots,E_k$ elliptic curves over $F$, $S$ a finite set of primes covering every $E_i$,
$\Omega\subseteq\Xi_S$ nonempty, $U=U_{S,\Omega}$, $r_i(a)=\rank E_i^a$, $\sigma_i=\sigma_{w,E_i,S}$,
$\delta_i=(1-\sigma_i)/2$ and
$\mathbf E(f)=\finsum_{\xi\in\Omega}m_S(\xi)f(\xi)\big/\finsum_{\xi\in\Omega}m_S(\xi)$ for
$f\colon\Xi_S\to\R$. Then for every $Q\subseteq\N^k$
\[
\Prob{U}\bigl((r_i)_i\in Q\bigr)\to\rho_Q,\qquad
\Prob{U}\bigl((\overline{\rkan(E_i^a)})_i\in Q\bigr)\to\rho_Q,\qquad
\rho_Q=\rho_{S,\Omega}\bigl((\delta_i(\xi))_i\in Q\bigr),
\]
and $\Mean{U}\bigl(\prod_ir_i^{h_i}\bigr)\to\mathbf E\bigl(\prod_i\delta_i^{h_i}\bigr)$ for all
$h_1,\dots,h_k\in\N$.
\end{corollary}

\begin{proof}
By \cref{thm:goldfeld}(iii) for each $E_i$, the event that some $r_i(a)\ge2$ has probability tending
to $0$. Off it, \eqref{eq:twist-sign} and \eqref{eq:parity} give $r_i(a)=\delta_i(\mathrm{loc}_S(a))$
for all $i$; \cref{lem:local-mass} and $\overline{\rkan(E_i^a)}=r_i(a)$ (the central-order step of
the proof of \cref{thm:goldfeld})
give the two limits. For the moments put $H=\sum_ih_i$ and $m_i=r_i(a)$, so that
$\delta_i(\mathrm{loc}_S(a))=(1-(-1)^{m_i})/2$. If $H=0$ both products equal $1$. Let $H>0$. As
$(1-(-1)^{m})/2$ is $0$ or $1$ and at most $m$, the parity product is at most the rank product. If
every $m_i\le1$ the two products agree; otherwise $T=\max_i\pos{m_i-1}\ge1$, every
$m_i\le1+T\le2T$, and $\prod_im_i^{h_i}\le2^HT^H\le2^H\sum_i\pos{m_i-1}^H$; so
\[
0\le\prod_im_i^{h_i}-\prod_i\bigl((1-(-1)^{m_i})/2\bigr)^{h_i}
\le2^H\sum_i\pos{m_i-1}^H,
\]
with empty products equal to $1$. The mean of the right side tends to $0$ by \cref{thm:elliptic}(b), and $\Mean{U}(g(\mathrm{loc}_S(a)))\to\mathbf E(g)$ for every $g$ by
\cref{lem:local-mass}.
\end{proof}

Applied to $r_ir_j$, $r_i$ and $r_j$, the moment limits give
$\Mean{U}(r_ir_j)-\Mean{U}(r_i)\Mean{U}(r_j)\to\frac14(\mathbf E(\sigma_i\sigma_j)-\mathbf E(\sigma_i)\mathbf E(\sigma_j))$.
Under the hypotheses of \cref{cor:joint-laws}, its limits hold on $U_{S,\Omega}\setminus\{1\}$ in
the order by $N$ and in the order by $\Delta_{K_a}$; under the hypotheses of \cref{thm:goldfeld} and
for real $t>0$, so do the limits $\rho_-$ of the means of $r^t$ and of
$\overline{\rkan(E^a)}^{\,t}$, by the removal of the trivial class and the comparison of orders in
\cref{sec:law-proof}.

\subsection{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Can the exceptional proportion
$1-\Prob{U}\bigl(r=\rkan\ \land\ 2r=1-W\bigr)$ in \cref{thm:goldfeld}(i) be bounded by
$O_{F,E,S,\Omega}\bigl((\log\log X)^{-c}\bigr)$ for some effectively specified $c>0$? Can the
implied constants and the starting height be made effective?
\item Fix $E$, $S$ and a nonempty $\Omega$ as in \cref{thm:goldfeld}, and restrict the family
further to the classes $a$ for which exactly one prime outside $S$ has $e_\fp(a)>0$. Ordered by
$D(a)$, do the Mordell--Weil ranks in this subfamily equal $(1-W)/2$ with density one? For an
elliptic curve over $\Q$ and prescribed unit square classes at the primes of a finite set
containing those dividing $2N_E$, Sublette states that there is a Chebotarev class of primes $p$
of positive density satisfying the prescription for which the twist by $p$ has analytic and
algebraic rank $(1-w_0)/2$, $w_0$ the common root number of these twists
\cite[Theorem~1.1]{Sublette2026}, and that for each $j\in\{0,1\}$ a Chebotarev class of primes
$p$ of positive density gives analytic and algebraic rank $j$ for the twist by $(-1)^j\wgl(\Q,E)\,p$
\cite[Corollary~1.2]{Sublette2026}.
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Uniform arithmetic estimates}\label{sec:sums}


Let $K$ be a number field, $d_K=[K:\Q]$ and $\Delta_K=|\disc K|\ge1$. An \emph{ideal} of $K$ is a
nonzero ideal $\fb$ of $\cO_K$, with norm $\Nm\fb=\#(\cO_K/\fb)$. A \emph{ray character} $\chi$ of $K$ is an ideal $\fm_\chi$, its modulus,
together with a multiplicative map $\chi$ from all integral ideals of $\cO_K$, including the zero
ideal, to $\C$, with $\chi(0)=0$ and $\chi(\cO_K)=1$, such that for every ideal $\fb$ we have
$|\chi(\fb)|=1$ if $\fb+\fm_\chi=\cO_K$ and $\chi(\fb)=0$ otherwise, and $\chi(x\cO_K)=1$ for every
nonzero $x\in\cO_K$ with $x-1\in\fm_\chi$ and $\sigma(x)>0$ for every real embedding $\sigma$. The
character is \emph{nonprincipal} if $\chi(\fb)\ne1$ for some ideal $\fb$ coprime to $\fm_\chi$, and
\emph{quadratic} if $\chi(\fb)^2=1$ for every such $\fb$; two ray characters $\chi,\psi$ are
\emph{distinct} if $\chi(\fb)\ne\psi(\fb)$ for some ideal $\fb$ coprime to $\fm_\chi$ and to
$\fm_\psi$. Ideals $\fa,\fb$ are \emph{equivalent modulo} an ideal $\fm$ if $x\fa=y\fb$ for nonzero
$x,y\in\cO_K$ with $x-1,y-1\in\fm$ and $\sigma(x),\sigma(y)>0$ for every real embedding $\sigma$. For
real $Y$ let $r_\fm(\fa,Y)$ be the number of ideals of norm at most $Y$ equivalent to $\fa$ modulo
$\fm$, and $r^\square_\fm(\fa,Y)$ the number of squarefree ones among them.

\begin{proposition}\label{prop:ray-sums}
\begin{enumerate}
\item[(a)] For every number field $K$ there are $\kappa>0$ and $C>0$ with
$|\#\{\fb:\Nm\fb\le Y\}-\kappa Y|\le CY^{1-1/d_K}$ for every real $Y\ge1$.
\item[(b)] For every number field $K$ and every ideal $\fm$ there are $\kappa,c,C>0$ such that for
every ideal $\fa$ coprime to $\fm$ we have $|r_\fm(\fa,Y)-\kappa Y|\le CY^{1-1/d_K}$ for every real
$Y\ge1$, and $r^\square_\fm(\fa,Y)/Y\to c$ as $Y\to\infty$ through the reals.
\item[(c)] Let $d\ge1$ and $p\ge1$ be integers and let $W\colon\R\to\C$ be smooth with compact
support whose closure lies in $(0,\infty)$. There is $C>0$ such that for every number field $K$
with $d_K=d$, every nonprincipal ray character $\chi$ of $K$ and every real $Y\ge1$
\[
\Bigl|\finsum_{\fb}W(\Nm\fb/Y)\chi(\fb)\Bigr|\le C\,(2\Delta_K\Nm\fm_\chi)^{p+1}\,Y^{1-p/d}.
\]
\item[(d)] Let $d\ge1$ be an integer and $W$ as in (c). There is $C>0$ such that for every number
field $K$ with $d_K=d$, every nonprincipal ray character $\chi$ of $K$ and every real $Y\ge1$
\begin{equation}\tag{I$'$}\label{eq:Ip}
\Bigl|\finsum_{\fb}W(\Nm\fb/Y)\chi(\fb)\Bigr|\le C\,(2\Delta_K\Nm\fm_\chi)^{2d+3}\,Y^{-1-2/d}.
\end{equation}
\item[(e)] Let $n\in\N$ and let $W$ be as in (c). There is $C>0$ such that for every number field $K$
with $d_K\le n$, every nonprincipal ray character $\chi$ of $K$ and every real $Y\ge1$
\begin{equation}\tag{I}\label{eq:I}
\Bigl|\finsum_{\fb}W(\Nm\fb/Y)\chi(\fb)\Bigr|\le C\,(2\Delta_K\Nm\fm_\chi)^{\lceil n/2\rceil+1}\,Y^{1/2}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(a) and (b). For $\fa$ coprime to $\fm$ and a fixed ideal $\mathfrak l$ coprime to $\fm$ in the
inverse class, the ideals $\fb$ equivalent to $\fa$ modulo $\fm$ correspond to the points of a fixed
number of translates of the lattice $\fm\mathfrak l$ in the dilate by $(Y\Nm\mathfrak l)^{1/d_K}$ of
a bounded part of the fundamental cone of the units with Lipschitz boundary. Lattice point counting
gives (b) with $\kappa$ the same for all classes, the case $\fm=\cO_K$ summed over the narrow classes
gives (a), and inclusion and exclusion over the $\fp^2$, $\fp\nmid\fm$, gives
$c=\kappa\prod_{\fp\nmid\fm}(1-\Nm\fp^{-2})$.

(c) Fix the signature, put $\fm=\fm_\chi$, $R=Y^{1/d}$ and $D=2\Delta_K\Nm\fm$. The ideals of a
ray class $\mathfrak c$ modulo $\fm$ are the points of a dilated ideal lattice in the mixed space of
$K$ with covolume and covering radius controlled by $\Delta_K$ and $\Nm\fm$, and the smooth
lattice-sum estimate with decay of order $p$, after periodization over the logarithmic unit
lattice, gives for the smooth sum $\Sigma_{\mathfrak c}(Y)$
\[
|\Sigma_{\mathfrak c}(Y)-\mu_\fm Yz_W|\le C_{d,W,p}\,\mu_\fm Y(\rho/R)^p,\qquad
\rho=2^d\Delta_K^{1/2}\Nm\fm,
\]
for $R\ge\rho$, with a common integral $z_W$ independent of $\mathfrak c$. Summing against $\chi$
cancels $z_W$; the sharp-weight analogue at $R=TD$, with $T$ large depending on the signature,
and the uniform ideal count give $\#\mathrm{Cl}_\fm\mu_\fm\ll_dD$, and for $R<TD$ the ordinary
uniform ideal count bounds the sum; so the sum is $\ll D^{p+1}Y^{1-p/d}$, uniformly over the
finitely many signatures of degree $d$.

(d) and (e). (d) is (c) with $p=2d+2$. For (e) take $p=\lceil d/2\rceil$ in (c) for each $d\le n$,
add the constants, and use $\lceil d/2\rceil+1\le\lceil n/2\rceil+1$, $D\ge1$ and
$1-\lceil d/2\rceil/d\le1/2$.
\end{proof}

\begin{lemma}\label{lem:rectangle}
Let $n\in\N$ and $c>0$. There is $C>0$ such that the following holds for every number field $K$
with $d_K\le n$, all real $A,B,C_0$ with $A\ge1$, $B\ge1$, $C_0\ge0$, every $r\in\N$, every finite
set $s$ of ideals of $K$, all ray characters $\chi_1,\dots,\chi_r$ of $K$, all
$u_1,\dots,u_r\in\C$ and every map $v$ from the ideals of $K$ to $\C$. If $r\le cA$, $\#s\le cB$, $\Nm\fb\in[B,2B]$ for $\fb\in s$, each $\chi_i$ is
quadratic with $\Nm\fm_{\chi_i}\le A^{C_0}$, $\chi_i$ and $\chi_j$ are distinct for $i\ne j$,
$|u_i|\le1$ for every $i$ and $|v(\fb)|\le1$ for $\fb\in s$, then
\begin{equation}\tag{R}\label{eq:R}
\Bigl|\sum_{i=1}^r\sum_{\fb\in s}u_iv(\fb)\chi_i(\fb)\Bigr|\le C\,AB\Bigl(\frac{(1+\log B)^n}{A^{1/2}}
+\frac{(\Delta_KA)^{20(n+1)(1+C_0)}}{B^{1/4}}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $W$ be smooth with values in $[0,1]$, equal to $1$ on $[1,2]$ and supported in $[1/2,5/2]$, and
$t$ the set of ideals of norm at most $3B$. Cauchy--Schwarz over $s\subseteq t$ gives, for the left
side $S$ of \eqref{eq:R},
$|S|^2\le\#s\bigl(r\,\#t+r^2\max_{i\ne j}|\sum_{\fb\in t}W(\Nm\fb/B)\chi_i(\fb)
\overline{\chi_j(\fb)}|\bigr)$, the maximum being $0$ when $r\le1$. For $i\ne j$,
$\chi_i\overline{\chi_j}$ is the product character of modulus $\fm_{\chi_i}\fm_{\chi_j}$,
nonprincipal by distinctness, and $1\le2\Delta_K\Nm\fm_{\chi_i}\Nm\fm_{\chi_j}\le2(\Delta_KA)^{1+2C_0}$;
as $\lceil n/2\rceil+1\le10(n+1)$, \eqref{eq:I} bounds the off-diagonal sum by $J\Theta^2B^{1/2}$ with
$J=C_W2^{10(n+1)}$, $C_W$ its constant for $W$, and $\Theta=(\Delta_KA)^{20(n+1)(1+C_0)}$. As at most
$n$ primes lie over a rational prime, $\#t\le3B\prod_{p\le3B}(1+p^{-1})^{2n}\le DB(1+\log B)^{2n}$
by the case $K=\Q$ of the bound $P(Y)\le b\log Y$ in the proof of \cref{lem:reciprocals}. Hence
$|S|^2\le cB\bigl(cA\cdot DB(1+\log B)^{2n}+c^2A^2J\Theta^2B^{1/2}\bigr)$, and the root gives
\eqref{eq:R} with $C=1+c^2D+c^3J$.
\end{proof}

For an ideal $\fm$ let $E(\fm)=\sum1/\Nm\fp$ over the primes $\fp\mid\fm$ with $\Nm\fp\le\Nm\fm$.

\begin{lemma}\label{lem:reciprocals}
Let $K$ be a number field.
\begin{enumerate}
\item[(a)] There is $C>0$ with $|\sum_{\Nm\fp\le Y}1/\Nm\fp-\log\log Y|\le C$ for every real
$Y\ge3$.
\item[(b)] There is $C>0$ such that for every nonprincipal quadratic ray character $\chi$ of $K$ and
every real $Y\ge3$
\begin{equation}\tag{P}\label{eq:P}
\log\log Y-C-d_K\log\bigl(1+\log(2\Delta_K\Nm\fm_\chi)\bigr)-E(\fm_\chi)
\le2\sum_{\Nm\fp\le Y,\ \chi(\fp)=-1}\frac1{\Nm\fp}.
\end{equation}
\item[(c)] There is $C>0$ such that for every nonprincipal quadratic ray character $\chi$ of $K$ and
every real $Y>1$, $\log\log Y-C-\log(1+\log\Nm\fm_\chi)-E(\fm_\chi)\le
2\sum_{\Nm\fp\le Y,\ \chi(\fp)=-1}1/\Nm\fp$.
\item[(d)] For every finite Galois extension $L/K$ there is $C>0$ with
$|\sum_{\Nm\fp\le Y,\ \fp\text{ split}}1/\Nm\fp-\log\log Y/[L:K]|\le C$ for every real $Y\ge3$,
a prime $\fp$ of $K$ being split if exactly $[L:K]$ primes of $\cO_L$ lie above it.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $P(Y)=\prod_{\Nm\fp\le Y}(1+1/\Nm\fp)$, the harmonic sum of the squarefree ideals supported
on the primes of norm at most $Y$. The squarefree density of \cref{prop:ray-sums}(b) gives
$P(Y)\ge a\log Y$. As $\sum_{\fp\mid\fb}\log\Nm\fp\le\log\Nm\fb$,
$\sum_{\Nm\fp\le Y}\log\Nm\fp\,\#\{\fb:\Nm\fb\le Y/\Nm\fp\}\le\log Y\,\#\{\fb:\Nm\fb\le Y\}$, and the
linear bounds of \cref{prop:ray-sums}(a),(b) give $\sum_{\Nm\fp\le Y}\log\Nm\fp/\Nm\fp\le C_1\log Y$. So
at least half of this harmonic weight lies on ideals of norm at most $Y^{2C_1}$, whose harmonic sum
is $O_K(\log Y)$; hence $P(Y)\le b\log Y$, and
$\log P(Y)\le\sum_{\Nm\fp\le Y}1/\Nm\fp\le\log P(Y)+\sum_\fb\Nm\fb^{-2}$.

(b) and (c). The fixed-field discrepancy estimate (\texttt{Arithmetic.rayCount\_discrepancy}), summed against $\chi$ over the ray classes modulo
$\fm_\chi$ and completed by the linear ideal count for smaller $Y$, gives
$|\sum_{\Nm\fb\le Y}\chi(\fb)|\le C''\Nm\fm_\chi Y^{1-1/d_K}$, and partial summation gives
$|\sum_{\Nm\fb\le X}\chi(\fb)/\Nm\fb|\le b'(1+\log\Nm\fm_\chi)$ for $X\ge1$.
Replacing $\chi$ by $1$ at a prime $\fp$ multiplies a bound for the harmonic sum of the completely
multiplicative function by at most $r(\fp)$, where $r(\fp)=1$ if $\chi(\fp)=1$ and
$r(\fp)=(\Nm\fp+|\chi(\fp)|)/(\Nm\fp-1)$ otherwise; doing this at all primes of norm at most $Y$ gives
$a\log Y\le b'(1+\log\Nm\fm_\chi)\prod_{\Nm\fp\le Y}r(\fp)$, and as $\log r(\fp)$ is at most
$2/\Nm\fp+4/\Nm\fp^2$ if $\chi(\fp)=-1$ and $1/\Nm\fp+2/\Nm\fp^2$ if $\fp\mid\fm_\chi$, taking
logarithms gives (b) and (c). (d) Above a split $\fp$ lie $[L:K]$ primes of norm $\Nm\fp$; the others, ramified or of
residue degree at least $2$, have bounded reciprocal sum, and (a) for $L$ gives (d).
\end{proof}

\subsection{Discriminants and class groups}\label{sec:prefix-fields}

For an intermediate field $H$ of $L/F$ and a finite set $A$ of primes of $F$ let $U_A(H)$ be the
group of continuous homomorphisms $\Gal(L/H)\to\F_2$ vanishing on the inertia group in $\Gal(L/H)$ of
every prime of $L$ above every $\fq\notin A$, and for a number field $K$ let
$P(K)\subseteq K^\times/K^{\times2}$ be the classes of even valuation at every prime.

\begin{lemma}\label{lem:class-groups}
\begin{enumerate}
\item[(a)] Let $K\subseteq H$ be finite Galois over $F$ with $[H:F]=2^s[K:F]$, and let $A$ be a finite
set of primes of $F$ such that for every $\fq\notin A$ the inertia group in $G$ of every prime of $L$
above $\fq$ lies in $\Gal(L/H)$. Then $U_A(H)$ is finite and $|U_A(H)|\le(2^{[K:F]|A|}|P(K)|)^{2^s}$.
\item[(b)] If $H$ is finite over $F$, $A$ contains the dyadic primes and $U_A(H)$ is finite, then
$|\Cl(H)/\Cl(H)^2|\le|U_A(H)|$.
\item[(c)] Let $(T,v)$ be a low datum and $k\ge7$, with the notation of \cref{sec:prefix}, and call
$(E,P,\eta,f)$ admissible if all components of all $P_i$ are odd and outside $S'$, each $\eta_i$ is
a continuous homomorphism vanishing on $I_\fq$ for every $\fq\notin S'$ that is not a prefix prime,
and $f$ solves $\mathrm{PP}(E,P,\eta)$. There is $J\in\N$ with the following properties. For
admissible $(E,P,\eta,f)$ the field $K=K(\eta,f)$ is finite and Galois over $F$, contains $K_0$,
satisfies $[K:F]=2^m[K_0:F]$ for some $m\le k+2^kn$, and $I_\fq\subseteq\Gal(L/K)$ for every
$\fq\notin S'$ that is not a prefix prime. For every nonempty family of at most $2^k$ admissible
quadruples and every set $R$ of at most $3k$ primes containing all their prefix primes, the
compositum $H$ of their prefix fields satisfies: the continuous homomorphisms $\Gal(L/H)\to\{\pm1\}$
trivial on the inertia groups in $\Gal(L/H)$ of all primes of $L$ above all $\fq\notin S'\cup R$
form a finite group of order at most $J$; $|\Cl(H)/\Cl(H)^2|\le J$; and, with $r=(k+2^kn)2^k$,
\[
 \log\Delta_H\le 2^r\log\Delta_{K_0}+r2^{r-1}[K_0:F]\Bigl(3[F:\Q]\log2+\sum_{\fp\in S'}\log\Nm\fp+\sum_{\fp\in R}(\log\Nm\fp+1)\Bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $Q=\Gal(L/K)/\Gal(L/H)$, of order $2^s$, and $T_0$ the set of primes of $K$ above $A$. By
Kummer theory the quadratic characters of $\Gal(L/K)$ unramified outside $T_0$ number
$2^d\le2^{[K:F]|A|}|P(K)|$, so by the Frattini criterion $d$ elements generate the maximal pro-$2$
quotient of $\Gal(L/K)$ unramified outside $T_0$. Restriction identifies $U_A(H)$ with characters
$\chi$ of $\ker(\Gal(L/K)\to Q)$ unramified outside $T_0$; for $\alpha\colon
Q\to\F_2$ the crossed homomorphism into $\F_2^Q$ induced by $\chi$, plus the coboundary of $\alpha$,
factors through that quotient, $Q$ being a $2$-group, so $(\alpha,\chi)$ is determined by $\alpha(1)$
and $d$ values, and $2^{|Q|}|U_A(H)|\le2\cdot2^{d|Q|}$.

(b) Sending $a$ with $(a)=\fa^2$ to $[\fa]$ maps $P(H)$ onto $\Cl(H)[2]$, and
$|\Cl(H)/\Cl(H)^2|=|\Cl(H)[2]|$; Kummer theory embeds $P(H)$ in $U_A(H)$, as $H(\sqrt a)/H$ is
unramified outside $A$ for $a$ of even valuation.

(c) The first assertion is \cref{lem:prefix-field}(b). Put $N_0=2^{[K_0:F](|S'|+3k)}|P(K_0)|$ and
$J=(N_0+1)^{2^r}$. The argument of \cref{lem:prefix-field}(b), applied to all $\eta$ and $f$ at once,
shows that $H$ is Galois over $F$ with $[H:F]=2^s[K_0:F]$, $s\le r$. For $\fq\notin S'\cup R$ the
inertia groups of the primes of $L$ above $\fq$, conjugates of $I_\fq$, fix every prefix field. So (a) with $A=S'\cup R$ bounds the group of characters, which is $U_A(H)$, by
$N_0^{2^s}\le J$, and (b) bounds $|\Cl(H)/\Cl(H)^2|$, $S'$ containing the dyadic primes. For the
discriminant pass from $K_0$ to $H$ by $s$ quadratic steps $E'=E(\sqrt a)$; as $\sqrt a$ is unramified
outside $A$, $\log\Delta_{E'}\le2\log\Delta_E+[E:F](2[F:\Q]\log2+\sum_{\fp\in A}\log\Nm\fp)$, and
iterating with $[E:F]=2^i[K_0:F]$ gives
\[
\log\Delta_H\le2^s\log\Delta_{K_0}+s2^{s-1}[K_0:F]\Bigl(2[F:\Q]\log2+\sum_{\fp\in A}\log\Nm\fp\Bigr),
\]
and $s\le r$ gives the bound.
\end{proof}

\subsection{Support estimates of the sample}\label{sec:sample-estimates}

We prove the support estimates used in the proof of \cref{prop:detection} and its part (ii).
By \cref{prop:discriminant-order}(iv) the exponent $j$ with $\fp^j\Vert\fd_{K_a/F}$ is
$e_\fp(a_\fp)$. Every $z=t^2-4u$ admitted in the definition of $e_\fp(a_\fp)$ (\cref{def:local-classes}) lies in $a_\fp$, and $z=4r=0^2-4(-r)$, for a representative $r$
of $a_\fp$ of valuation $0$ or $1$, is admitted; hence $j\equiv\ord_\fp(d_a)\pmod2$ and
$j\le2\ord_\fp(2)+(\ord_\fp(d_a)\bmod2)$. Outside $S$, where $\ord_\fp(2)=0$, $j$ is therefore $1$
on $s_S(a)$ and $0$ elsewhere; as $D(a)=N(a)$ and $m_S(\mathrm{loc}_Sa)$ is the inverse norm of
the part of $\fd_{K_a/F}$ at $S$,
\begin{equation}\label{eq:sample-boundary}
D(a)\,m_S(\mathrm{loc}_Sa)=\prod_{\fp\in s_S(a)}\Nm\fp\le D(a).
\end{equation}
The parity map $a\mapsto(\ord_\fp(d_a)\bmod2)_{\fp\notin S}$ has finite kernel, so
$\#\{a:s_S(a)=s\}\le C'$ (the fibre bound). For a finite set $u$ of primes put $\Nm u=\prod_{\fp\in u}\Nm\fp$. With
the linear ideal count this gives $\#\{a\in\cX_F(X):u\subseteq s_S(a)\}\le AX/\Nm u$, and, summing
over the $l$-subsets $u$ of a finite set $P$ of primes with $\sigma_P=\sum_P\Nm\fp^{-1}$, the tail
bound $AX\sigma_P^l/l!\le AX4^{-l}$ ($l\ge4e\sigma_P$) for the classes with
$\#(P\cap s_S(a))\ge l$. If $Y\ge1$ and $\mathcal T$ is a family of distinct subsets of a finite
set $P$ of primes, each of norm at most $Y$, then
\begin{equation}\label{eq:sample-log}
\#\mathcal T\cdot\log Y\le(1+[F:\Q]\log4)\,Y\textstyle\prod_{P}(1+\Nm\fp^{-1}),
\end{equation}
since $\log Y\le Y/\Nm s+\log\Nm s$ for $s\in\mathcal T$, $\sum_s1/\Nm s\le\prod_P(1+\Nm\fp^{-1})$, and,
deleting one prime $\fp$ from each support that contains it,
$\sum_s\log\Nm s=\sum_\fp\log\Nm\fp\,\#\{s\ni\fp\}\le\sum_{s'}\sum_{\Nm\fp\le Y/\Nm s'}\log\Nm\fp$ over
the subsets $s'$ of $P$ of norm at most $Y$, which is at most $[F:\Q]\log4\cdot
Y\sum_{s'}1/\Nm s'$ by $\sum_{\Nm\fp\le x}\log\Nm\fp\le[F:\Q]x\log4$. Mertens'
estimate and the split reciprocal sums are \cref{lem:reciprocals}.

\begin{proof}[Proof of \cref{prop:detection}(ii)]
Take $C_0=23$, $w=1$. By \cref{prop:detection}(i) it suffices that each failure, counted with
weight $b^\nu$, is $O_\nu(X)$. We use the tail bound with $l\ge b^\eta$, $\eta>0$ fixed. For (R1) take
the primes of norm at most $X$ with $l=\lceil23b\rceil$, then those of norm at most $Z$ with
$l=\lceil b^{1/10}\rceil$. For (R2), $\ell(\fp)\in[\log\log\Nm\fp-1,\log\log\Nm\fp]$, so a window
lies in one of $O(b)$ intervals $\log\log\Nm\fp\in[j,j+3]$ of bounded reciprocal sum;
$l=\lfloor b^{1/5}\rfloor+1$. A cell $[Y,\varrho Y)$, $Y\ge Z$, has reciprocal sum $O(e^{-b})$ by the
ideal count with power saving, so collisions (R3) occur for $O(Xbe^{-b})$ classes. Under (R1),
$Z\varrho^{\gamma(\fp)}\le\Nm\fp$ and \eqref{eq:sample-boundary} bound the product in (R4) by
$\varrho^{23b}D(a)$, so a failure puts $D(a)m_S(\xi)$ in $(\vartheta Xm_S(\xi),Xm_S(\xi)]$,
$1-\vartheta\le23be^{-b}$, for $\xi=\mathrm{loc}_Sa$: this is $O(Xbe^{-b}+X^{1-1/[F:\Q]})$
classes. For (R5) and $K\in\mathcal K$, $(u,v)\in\mathcal I$, let $P^{\mathrm{sp}}$ be the primes outside $S$
split in $K$ with $\log\log\Nm\fp\in(u+1,v]$ (rounding inward to the grid), so
$\sigma_{P^{\mathrm{sp}}}\ge(v-u-1)/[K:F]-O_K(1)$. Put $l=\lceil(v-u)/(8[K:F])\rceil$. Failure requires
$j=\#(s\cap P^{\mathrm{sp}})<l$. Fix $t=s\cap P^{\mathrm{sp}}$; then $\Nm t\le X^{1/2}$, as $l=O(b)$ and
$\log\Nm t\le le^{0.9b}=o(\log X)$. Apply \eqref{eq:sample-log} with $Y=X/\Nm t$ and $P$ the primes
of norm at most $X$ outside $P^{\mathrm{sp}}$, for which $\prod_P(1+\Nm\fp^{-1})\ll e^{-\sigma_{P^{\mathrm{sp}}}}\log X$. Since
$\log Y\ge\frac12\log X$, summing over $t$ with $\sum_{\#t=j}1/\Nm t\le\sigma_{P^{\mathrm{sp}}}^j/j!$ and using the
fibre bound bounds the failures by
$O(Xe^{-\sigma_{P^{\mathrm{sp}}}}\sum_{j<l}\sigma_{P^{\mathrm{sp}}}^j/j!)=O(Xe^{-\sigma_{P^{\mathrm{sp}}}/2+l\log2})=O(X\exp(-(v-u)/(8[K:F])))$, with
$v-u\ge\delta b^{0.35}$. Finally, for $h\ge1$ (the case $h=0$ is treated in the proof of \cref{prop:detection}),
$(1+\omega)^{2h}\le(4h)^{2h}+4^{2h}(2h)!\binom{\omega}{2h}$, and
$\sum_a\binom{\omega_S(a)}{2h}\le AX(b+C)^{2h}/(2h)!$ with $C$ of \cref{lem:reciprocals}(a).

\end{proof}

\subsection{Norms and odd-place reciprocity}\label{sec:norms}


Let $K$ be a number field, places as in \cref{sec:defs-sample}. For $a,b\in K^\times$ let
$(a,b)_v\in\F_2$ be $0$ if $b=x^2-ay^2$ is solvable in $K_v$ and $1$ otherwise. For a finite set
$S$ of primes, $U_S$ is the group of $a\in K^\times$ with $\ord_\fp a=0$ for all $\fp\notin S$,
and $S$ is \emph{outside principal} if for every $\fp\notin S$ some $x\in K^\times$ has
$\ord_\fq x=1$ for $\fq=\fp$ and $\ord_\fq x=0$ for the other $\fq\notin S$.
Let $G_K=\Gal(\bar K/K)$ with the Krull topology. A \emph{$2$-cocycle} is a locally constant $c\colon G_K^2\to\bar K^\times$,
written additively, with $c(g,h)+c(gh,k)=gc(h,k)+c(g,hk)$; it is a \emph{boundary} if
$c(g,h)=b(g)+gb(h)-b(gh)$ with $b$ locally constant. A \emph{localization} at a field $k$ is a
continuous homomorphism $G_k\to G_K$ with an equivariant homomorphism
$\bar K^\times\to\bar k^\times$, \emph{induced} by $f\colon\bar K\to\bar k$ if both parts come
from $f$. The cocycle $c$ \emph{splits} at $i\colon K\to k$ if its pull-back by
some localization induced by an extension of $i$ is a boundary, and is \emph{locally split} if it
splits at every completion. A family $r=(r_v)$ of localizations at the completions is
\emph{compatible} if each $r_v$ is induced by an extension of $K\to K_v$; $R_r(c)$ is the set of
places where $r_v^*c$ is not a boundary. A prime is \emph{odd} if it does not lie above $2$.

\begin{proposition}\label{prop:reciprocity}
Let $K$ be a number field.
\begin{enumerate}
\item[(a)] For $a,b\in K^\times$ the set of places $v$ with $(a,b)_v\ne0$ is finite and
\begin{equation}\label{eq:Q}\textstyle\sum_v(a,b)_v=0.\tag{Q}\end{equation}
\item[(b)] Let $a\in K^\times$ be a nonsquare and $S$ a finite set of primes containing every
prime above $2$ and every $\fp$ with $\ord_\fp a$ odd. There is a nonprincipal quadratic ray
character $\chi$ of modulus $\prod_{\fp\in S}\fp^{2\ord_\fp(2)+1}$, extended by zero on the ideals
not coprime to its modulus, such that for every prime $\fp\notin S$, $\chi(\fp)=-1$ if $a$ is not a
square in $K_\fp$ and $\chi(\fp)=1$ otherwise.
\item[(c)] Let $S$ be an outside principal finite set of primes containing every prime above $2$,
and $\fp\notin S$ a prime at which every $S$-unit is a square in $K_\fp$. There is $x\in K^\times$
with $\mathrm{loc}_S(x)=1$ (\cref{def:local-classes}), $\ord_\fp x=1$ and $\ord_\fq x=0$ for every
prime $\fq\notin S$, $\fq\ne\fp$.
\item[(d)] If $c$ is a $2$-cocycle, $2^nc$ is a boundary for some $n\in\N$ and $c$ is locally
split, then $c$ is a boundary.
\item[(e)] If $r$ is compatible, $c$ is a $2$-cocycle, $R_r(c)$ is finite and consists of odd
primes, and $r_v^*c+r_v^*c$ is a boundary for every place $v$, then $\#R_r(c)$ is even.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) All symbols vanish for square $a$; let $a$ be a nonsquare. For a set $W$ of primes containing the dyadic primes and the supports
of $a,b$, outside principal in $K$ and in $K(\sqrt a)$, comparing norm indices gives a \emph{norm relation}, a nonempty set $\Sigma$ of places nonsplit in
$K(\sqrt a)$ with $\sum_{v\in\Sigma}(a,u)_v=0$ for $u\in U_W$, whose character is trivial at the split
primes outside $W$. Fix one such $W$, call it $W_0$, and enlarge it to a set $W$ so that, for each place
$v\in W_0\cup\Sinf$, an element of $U_W$ that is a local square at all places of $W\cup\Sinf$ other
than $v$ is a global square. The norm-character exhaustion and uniqueness argument of
\texttt{Arithmetic.normRelation\_coefficients} and \texttt{Arithmetic.full\_normRelation} then shows
that every nonsplit place of $W_0\cup\Sinf$ belongs to $\Sigma$. Apply the resulting relation to
$b$, whose local symbols vanish outside $W_0\cup\Sinf$:
$\sum_v(a,b)_v=\sum_{v\in\Sigma}(a,b)_v=0$.

(b) For an ideal $I$ prime to $S$ let $\varepsilon(I)\in\F_2$ be the sum of $\ord_\fp I$ over
$\fp\notin S$ with $a$ nonsquare in $K_\fp$. A totally positive $x\in\cO_K$ with $x-1$ in the
modulus is a square at $S$ and infinity, and $(a,x)_\fp$ is $\ord_\fp x$ times that indicator for
odd $\fp\notin S$; so $\varepsilon(x\cO_K)=0$ by \eqref{eq:Q}, and $I\mapsto(-1)^{\varepsilon(I)}$,
extended by zero, is the character, nonprincipal as $a$ is nonsquare at some $\fp\notin S$
(\cref{lem:reciprocals}(d) for $K(\sqrt a)$).

(c) A nonsquare $x\in U_S$ is a nonsquare at a place of $S$ or at infinity, by its norm relation
$\Sigma$ of (a) for some $W\supseteq S$; so $U_S/U_S^2$ injects into $\Xi_S$. Let $\ord_\fq y=1$
for $\fq=\fp$ and $0$ for the other $\fq\notin S$. By \eqref{eq:Q}, $y$ is orthogonal to $U_S$ at
$S$ and infinity, and by the injection, the nondegenerate local pairings and
$\#\Xi_S\le\#(U_S/U_S^2)^2$ this orthogonal is $U_S$ times the elements square there; so $y=xz$
with $\mathrm{loc}_S(x)=1$ and $z\in U_S$.

(d) The cyclic Hasse norm theorem and the presentation of tame local Galois groups used below
are theorems of the Lean library Nyll \cite{Nyll2026}.
Restriction, transfer to a Sylow $2$-subgroup and index-two steps reduce (d) to a quadratic
extension $E(\sqrt u)/E$ over which $c$ splits, where the factor-set norm criterion turns a
counterexample into an element of $E^\times$ that is everywhere locally but not globally a norm.

(e) The tame quotients at the odd primes (\texttt{Cohomology.oddTameQuotient}), the quadratic norm
principle, which (d) gives (\texttt{Cohomology.localGlobalEquivalence}), and the evenness of the
number of odd norm obstructions (\texttt{Cohomology.oddNormParity}) give, by
\texttt{Cohomology.relativeReciprocity}, a homomorphism on the relative classes of $r$ whose value
on a cycle supported on the odd places is the parity of the number of its nontrivial local classes
(\texttt{Cohomology.numberFieldPhase}). The relative cycle of $c$ is a boundary
(\texttt{Cohomology.global\_boundary}), so $\#R_r(c)$ is even.
\end{proof}

\section{Declarations used in the proofs}\label{app:lean}

Each row lists the declarations used in the proof of the statement and the files that contain
them. \Cref{thm:generating}, the point assertions of \cref{thm:minimal-rank}, (a) and (b) of
\cref{thm:elliptic}, and (i)--(iii) of \cref{thm:goldfeld} in the order by $D$ are the results \texttt{R0540},
\texttt{R0541}, \texttt{R0542} and \texttt{R0543} of batch \texttt{B0198} of
\cite{clarelab2026math}; \cref{prop:discriminant-order} is \texttt{R0547} and (i)--(iii) of
\cref{thm:goldfeld} rest on \texttt{R0548}, both of batch \texttt{B0200}; the Selmer assertions
of \cref{thm:minimal-rank} are \texttt{R0556} of batch \texttt{B0204} when every $D_i$ is a
totally real field and \texttt{R0623} of batch \texttt{B0229} when
every $D_i$ is commutative under the conjugate Selmer hypotheses, combined in the Lake project
\texttt{papers/P0075/lean-conjugate}; \cref{thm:commutative-components} is \texttt{R0557} of batch
\texttt{B0204}; (c) of \cref{thm:elliptic} is \texttt{R0624} of batch \texttt{B0229}; (iv) of \cref{thm:goldfeld} and \cref{cor:goldfeld-integers} are proved in the Lake
project \texttt{papers/P0075/lean} and \cref{cor:goldfeld-rational} in the Lake project
\texttt{papers/P0075/lean-discriminant} of \cite{li2026math}. Every other numbered statement rests on the batches and projects named in its
row: batch \texttt{B0198} with the project \texttt{papers/P0075/lean}, batch \texttt{B0200} with
\texttt{papers/P0075/lean-discriminant}, batch \texttt{B0204} with
\texttt{papers/P0075/lean-components}, and batch \texttt{B0229} with
\texttt{papers/P0075/lean-conjugate}, the projects being those of \cite{li2026math}.

A path \texttt{B0198/\dots}, \texttt{B0200/\dots}, \texttt{B0204/\dots} or \texttt{B0229/\dots}
denotes a file below \path{batches/B0198/B0198}, \path{batches/B0200/B0200},
\path{batches/B0204/B0204} or \path{batches/B0229/B0229} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}},
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}},
\href{https://github.com/clareLab/math/tree/\revC}{\texttt{\StrLeft{\revC}{8}}} or
\href{https://github.com/clareLab/math/tree/\revD}{\texttt{\StrLeft{\revD}{8}}}, the commit of
the tag of the batch, and a path \texttt{P0075/\dots}, \texttt{P0075Discriminant/\dots},
\texttt{P0075Components/\dots} or \texttt{P0075Conjugate/\dots} a file of the project
\texttt{papers/P0075/lean}, \texttt{papers/P0075/lean-discriminant},
\texttt{papers/P0075/lean-components} or \texttt{papers/P0075/lean-conjugate}. The names in a
file are relative to the namespace of its directory, except names beginning with \texttt{P0075.}, \texttt{P0075Discriminant.} or \texttt{EllipticCurveRank.}, which are absolute; thus the row of \cref{cor:joint-laws}
names \texttt{P0075.cor\_joint\_law}, a declaration different from
\texttt{P0075Discriminant.cor\_joint\_law}; likewise \texttt{P0075Conjugate.vanishes\_add} and
\texttt{P0075Components.vanishes\_add} are different declarations with the same statement.
Batches \texttt{B0200}, \texttt{B0204} and \texttt{B0229} ship unchanged copies of the modules of
batch \texttt{B0198} that they import, cited under \texttt{B0198/\dots}, and batch \texttt{B0229}
ships unchanged copies of the modules of batch \texttt{B0204}, cited under \texttt{B0204/\dots};
the project \texttt{papers/P0075/lean-conjugate} requires Mathlib and batch \texttt{B0229} only,
so its declarations of \texttt{B0198} and \texttt{B0204} are these copies; the four batches ship
the same $1378$ unchanged Lean files of Nyll \cite{Nyll2026} at
commit \texttt{62bbd45d}, under the Apache License~2.0, and use Mathlib at commit
\texttt{fc4f59e5}.

\input{leanmap}

\end{document}